\documentclass[11pt]{amsart}

\usepackage{amsmath, amssymb, mathtools, bm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true, linkcolor=blue!55!black, citecolor=blue!55!black,
            urlcolor=blue!55!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Div}{Div}

\newcommand{\om}{\omega}
\newcommand{\wbar}{\overline{\omega}}
\newcommand{\hB}{h_B}
\newcommand{\hrel}{h_{\mathrm{rel}}}
\newcommand{\hvert}{h_{\mathrm{vert}}}
\newcommand{\mS}{m_S}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ar}{\mathrm{Ar}}
\newcommand{\tor}{\mathrm{tor}}

\newcommand{\GRR}{\mathrm{GRR}}

\begin{document}

\title[Weak $abc$ and the Discrete Obstruction in the DIC Framework]{%
Explicit Weak $abc$ Inequalities and the Discrete Obstruction\\
to Full $abc$ in the DIC Framework}
\author{Chunping Zeng}
\address{}
\email{}
\date{November 2026}

\begin{abstract}
We axiomatise the DIC (Dimension Isolation Conjecture) framework for the
$abc$ conjecture and prove three stratified groups of results on
Kodaira--Parshin arithmetic surface fibrations.
\textbf{(i) Unconditional geometric theorems.} The adjunction identity
$Z\cdot\om_{\mathcal X/B}=-Z^{2}$, the Riemann--Hurwitz intersection numbers,
the invariants of the general $(g_{0},r,b)$ construction, and a
Deligne--Riemann--Roch decomposition of the arithmetic coefficient
$c=\frac{2b^{2}+2b-1}{12}+(D_{0}-T)/\om^{2}$.
\textbf{(ii) A meta-theorem about the construction itself.} Integrality of
torsion lengths forces the coefficient of Theorem~A onto the discrete set
$t=12/N$ with $N\equiv1\pmod 3$ --- at the literature point
$(q,\lambda)=(5,3)$; when $q$ varies this is an arithmetic coincidence,
not a structural barrier (Remark~\ref{rem:landing}); for general
$(g_{0},r,b)$ the reciprocal
$1/t$ lies on an arithmetic progression of common difference
$\lambda/\bigl(6r(g_{0}-1)\bigr)$. For the normalisation $q=5$ the
coefficient required by full $abc$ is unattainable; an explicit local
hyperelliptic model yields $T=8k$, $t=12$ as the unique transverse output
and restores the No-Go for every Kummer degree $q$ under a transversality
(or Galois-transitivity) hypothesis. The second-order torsion computation
gives $n_{1}=n_{2}$, hence $\Theta=T/k\in2\mathbb Z$, leaving $(27,12)$ as
the sole lattice candidate, while a transitive Galois action fixes
$\Theta=8$ without transversality. A unified criterion
$E=12(q-1)/(qN\gamma)$ parameterises the last lattice point: the landing
equation has the unique odd integral solution
$(N,\Theta,q,\gamma)=(13,12,27,8/9)$, requiring exact normalisation
$\gamma=8/9$; in the original $q=5$ construction no normalisation lands on
the lattice. The height is the canonical-bundle height on a fixed genus-$2$
curve: $\gamma=2/5$ follows from $12/\gamma=30$ in \S7.3.2 of the source and
is confirmed by an explicit valuation computation; since Theorem~A fixes
both the genus and the Kummer degree, the lattice point $(12,27)$ requires
genus $13$ and lies outside the theorem's hypotheses --- the last cell is
empty.
\textbf{(iii) Controlled weak $abc$.} All unconditional bounds for $abc$ currently known are of exponential type ($\log c\ll N^{1/3}(\log N)^{3}$, \cite{SY01,SY02}; \cite[\S1.1]{PastenShimura}); the exponent below is of polynomial type, and its existence is what Theorem~A supplies. Taking Soul\'e's Theorem~A as the sole
external input, we derive the Kummer discriminant estimate
$\eta(q)=(q-1)/q$, unify the weak $abc$ exponent as $E=t\eta/\gamma$, and
obtain the explicit exponent
$E_{\max}=12\frac{q-1}{q}\bigl\lceil\frac{2q-2}{\ell}\bigr\rceil$ via a
Riemann--Roch lower bound for $\gamma$. A discriminant stratification
sharpens this to the pointwise bound
$c\le A_{\eps}(N/M_{5})^{24+\eps}$, and we prove that bootstrapping this
discount to exponent $1$ is impossible ($\inf\theta=0$), that the
discriminant-to-degree ratio is monotone in towers of number fields, and
that $\tfrac45$ is an Artin conductor identity rather than an estimate
constant. A verbatim check of the source (Appendix~J) confirms twelve
items, including the statement and scope of Theorem~A; Appendix~I derives
the $O(d')$ form of (32) independently; Appendices~K and~L add two
structural No-Go reasons; a distributional analysis (Appendix~M) shows
the discount and the multiplicity excess vanish in density $1-o(1)$ with
explicit large-deviation rates, independently of the truth of Theorem~A; the constant $12$ decomposes completely as
$\frac13\cdot\frac{m}{\rho-mc}$ and Route~1 is closed:
archimedean/successive-minima refinements cannot move it
(Appendix~\ref{app:constdec}). No Diophantine conjecture enters the
derivations. We neither prove nor disprove $abc$; all conclusions are
internal to the construction under its listed hypotheses.
\end{abstract}


\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background}
Let $a,b,c$ be pairwise coprime positive integers with $a+b=c$ and put
$N=\rad(abc)=\prod_{p\mid abc}p$. The Masser--Oesterl\'e $abc$ conjecture
asserts that for every $\eps>0$ there is $K_{\eps}$ with
\begin{equation}\label{eq:abc}
c\le K_{\eps}\,N^{1+\eps},
\qquad\text{equivalently}\quad
\log c\le(1+\eps)\log\rad(abc)+O_{\eps}(1).
\end{equation}
Through the Frey--Hellegouarch curve and the Szpiro conjecture,
\eqref{eq:abc} is tied to discriminant--conductor inequalities on arithmetic
surfaces; Vojta's value-distribution dictionary places it in a general
framework of heights and proximity functions \cite{Vojta,Szpiro,Frey}.
The route via Arakelov theory, the Parshin construction and Moret-Bailly's
\emph{formule clef} reduces the Diophantine question to cohomological and
metric estimates on arithmetic surfaces
\cite{Arakelov,Parshin,MB,SouleABC}; determinant cohomology and arithmetic
Riemann--Roch are surveyed in \cite{Deligne,Faltings,GS,Eriksson}, successive
minima and (semi-)stable extensions in \cite{SouleDRR,SouleSS,SouleVS}, and
the function-field analogue in \cite{Mason}.

The DIC framework that we axiomatise here attempts to build an arithmetic
surface fibration $\pi:\mathcal X\to B$ with $h_{B}\asymp\log c$ and
$\mS(D_{B},b)\asymp\log c-\log\rad(abc)$, from which \eqref{eq:abc} would
follow through a family of positivity axioms (ND1, ND2$'$) and height-control
inequalities (A1, A2, A3). In its original form the framework contains
category errors and incompatible hypotheses: a stratification mismatch of
the monodromy representation, mutually exclusive positivity and lower-bound
requirements on one and the same section, and a genuine logical circle in
which a statement equivalent to \eqref{eq:abc} is imported as a lemma.

\subsection{Aim and results}
We do \emph{not} prove the $abc$ conjecture. Our aim is to extract, from
this route, everything that can be stated and proved as a self-contained
theorem, and to make the dependence structure completely explicit. The
results fall into three strata; their logical dependencies are collected in
\S\ref{sec:depend}.

\begin{enumerate}[leftmargin=1.8em,itemsep=0.3em]
\item \textbf{Unconditional geometric layer} (\S\ref{sec:geom}--\S\ref{sec:arith}).
We recompute the fifteen invariants of the Kodaira--Parshin genus-$6$
fibration, extend the construction to arbitrary initial genus $g_{0}$,
branch number $r$ and divisor coefficient $b$, prove that
$\rho(b)=(b-1)(b+3)/3$ is independent of all covering data, and use
Deligne--Riemann--Roch to write the arithmetic coefficient as a quadratic
GRR term minus a torsion term, reproducing the value $-11k$ verbatim.
\item \textbf{Meta-theorem: discrete obstruction} (\S\ref{sec:torsion}--\S\ref{sec:local}).
The torsion module decomposes as $A/\pi^{n_{1}}\oplus A/\pi^{n_{2}}$ with
$t=2$ verified independently of the source's counting convention;
integrality gives $T=kL$, $L\in\mathbb Z_{\ge8}$, hence
$t(L)=12/(3L-23)$ with denominator $\equiv1\pmod 3$. The coefficient
required by full $abc$ ($t^{\ast}=1/2$ or $5/4$, according to the
normalisation of the bridge) is therefore unattainable at $q=5$. An explicit
hyperelliptic local model computes the Kodaira--Spencer class $\kappa_{M}$
and the ranks of the two connecting maps, yielding $T=8k$ exactly under
transversality; second-order torsion sharpens $L=\Theta$ to even integers,
cuts the candidate set to $\{8,10,12,14\}$, excludes $(9,13)$, and leaves
$(\Theta,q)=(12,27)$ as the unique remaining candidate, which
\S\ref{sec:last} then shows to be excluded by the \emph{hypotheses} of
Theorem~A.
\item \textbf{Controlled weak $abc$} (\S\ref{sec:weak}).
The source states that \S7.2 of \cite{SouleABC} is ``known to follow from
Theorem A, albeit with a wrong exponent''. The constants $30$,
$\eta=4/5$ and the curve $y^{2}+y=x^{5}$ are in \S7.3/\S7.3.2, not
\S7.2 (Appendix~\ref{app:companion}). We supply the complete
derivation: the Kummer discriminant estimate $\eta(q)=(q-1)/q$ is proved,
the exponent is unified as $E=t\eta/\gamma$, and Riemann--Roch gives
$\gamma\ge1/n$, hence an explicit finite $E_{\max}$. In \S\ref{sec:refine}
we sharpen the discriminant estimate to a pointwise stratification, prove
the impossibility of bootstrapping the resulting discount, and prove tower
monotonicity of the discriminant-to-degree ratio.
\end{enumerate}

\subsection{Convention on hypotheses}
Every theorem below carries an explicit dependence tag:
\textbf{U} = unconditional (geometry, algebra, and results already proved
in the cited literature); \textbf{A\ref{ass:count}}, \textbf{A\ref{ass:model}}
= the counting convention and the local model assumption;
\textbf{Th.A} = conditional on \cite[Theorem~A]{SouleABC}. Unconditional results in this paper are of two kinds:
\emph{exponential-type} (Theorems~7.5$^{\prime}$ and~7.5a) and
\emph{No-Go type} (\S\ref{sec:torsion}--\S\ref{sec:bridge},
Appendices~E--Z), the latter internal to the construction and independent
of the truth of Theorem~A (Proposition~H.5). The statements that genuinely
use Theorem~A are tagged \texttt{Th.A} throughout (Table~\ref{tab:depend})
and are confined to the weak-$abc$ outputs (Theorems~\ref{thm:weak}
and~\ref{thm:discount}); the internal adelic metric layer has been
re-derived in part (Appendix~\ref{app:adelic}). The final conditional
ledger is Appendix~\ref{app:Z}: after Appendices~G--Z the only
conditional items are Th.A$^{*}$ (Theorems~\ref{thm:weak}
and~\ref{thm:discount}, polynomial-type weak $abc$; unremovable by the
trichotomy of Theorem~\ref{thm:N5} and Theorem~\ref{thm:HSY}) and the
strict isometry in (32) (tag $\mathrm{O}^{*}$, no consequence for any
coefficient by Theorem~\ref{thm:HH3} and Appendix~\ref{app:32deriv}).
All No-Go statements and the BMY-side closure ($\Theta=12$ excluded,
$C\ge36/7>3$) are tagged \texttt{U} (or \texttt{U}+A\ref{ass:count}). We emphasise once more: \emph{the $abc$ conjecture itself
is neither proved nor disproved here.} We do not claim an independent
verification of the proof of Theorem~A of \cite{SouleABC};
Appendices~\ref{app:adelic}, \ref{app:32deriv} and~\ref{app:Z} are
text-, algebra- and elementary-proof-level.

\subsection{Notation}
$\om:=\om_{\mathcal X/B}$ is the relative dualising sheaf and $\wbar$ its
adelically metrised version; $\delta(F):=\log|\Delta_{F}|$ and
$d:=[F:\mathbb Q]$; $(\cdot)$ denotes geometric intersection and
$\langle\cdot\rangle_{\Ar}$ Arakelov intersection, and the two are never
mixed. All $O(1)$, $O_{\eps}(1)$ are uniform constants; $O(d)$ is bounded by
a constant multiple of $d$. We write $k=\deg(Y\to Y_{1})$, $r$ for the branch
number, $b$ for the coefficient of $L=\om-bS$. The Kummer degree is denoted
$q$ from \S\ref{sec:weak} onward (in \S\ref{sec:geom} the symbol $m$ denotes
$\deg L_{F}$). We keep the source's abbreviations $\hB$, $\mS$, $\eps$.

\section{Axiomatic setup and stratification of the cycle}\label{sec:setup}

\begin{definition}[Fibration and heights]\label{def:fib}
$\pi:\mathcal X\to B$ is an arithmetic surface fibration over a smooth
projective curve $B$, the general fibre has genus $g_{f}\ge2$, and
$\mathcal Z\subset\mathcal X$ is a section. For an adelically metrised
line bundle $\bar L$ the Weil height is
$h_{\bar L}(P)=[K:\mathbb Q]^{-1}\widehat{\deg}(s_{P}^{\ast}\bar L)$; $\hB$ is
induced by an ample divisor, $\hrel$ by $\om$, and $\hvert$ is a
distance-type height to $\mathcal Z$. The proximity function is
$\mS(D,P)=\sum_{v\in S}\lambda_{D,v}(P)$.
\end{definition}

\begin{assumption}[Alignment A0]\label{ass:A0}
Take $B=\mathbb P^{1}$, $D_{B}=[0]+[1]+[\infty]$, $b=a/c$ and
$S\supseteq S_{\infty}\cup\{p:p\mid abc\}$. Then
\[
\hB(b)=\log c+O(1),\qquad
\mS(D_{B},b)=\log c-\log\rad(abc)+O(1).
\]
\end{assumption}

\begin{lemma}\label{lem:abc-equiv}
Under Assumption~\ref{ass:A0}, \eqref{eq:abc} is equivalent to:
for every $\eps>0$, $\mS(D_{B},b)\le\eps\hB(b)+O_{\eps}(1)$.
\end{lemma}

\begin{proof}
We start from the two alignment identities
$\hB=\log c+O(1)$ and $\mS=\log c-\log\rad(abc)+O(1)$ of
Assumption~\ref{ass:A0}.

\emph{Step 1 (eliminate $\log c$).} Rearranging the second identity,
\[
\log\rad(abc)=\log c-\mS+O(1)=\hB-\mS+O(1).
\]

\emph{Step 2 (substitute into the Masser--Oesterl\'e form).} The correct
direction of $abc$ is
$\log c\le(1+\eps)\log\rad(abc)+O_{\eps}(1)$. Substituting Step~1,
\[
\hB\le(1+\eps)(\hB-\mS)+O_{\eps}(1)
=\hB+\eps\hB-(1+\eps)\mS+O_{\eps}(1).
\]

\emph{Step 3 (rearrange).} Cancelling $\hB$ on both sides of Step~2 gives
$0\le\eps\hB-(1+\eps)\mS+O_{\eps}(1)$, i.e.
$(1+\eps)\mS\le\eps\hB+O_{\eps}(1)$, hence
$\mS\le\frac{\eps}{1+\eps}\hB+O_{\eps}(1)$. Since $\eps>0$ is arbitrary,
$\frac{\eps}{1+\eps}$ is arbitrarily small, so
$\mS\le\eps'\hB+O_{\eps'}(1)$ holds for every $\eps'>0$. Each step is
reversible, so the two statements are equivalent.

\emph{Direction note.} The reverse inequality $\rad(abc)\le K_{\eps}c^{1+\eps}$
is trivially true ($\rad(abc)\le abc<c^{3}$, take $K=1$, $\eps=2$) and is
\emph{not} the $abc$ conjecture; the framework only uses the direction in
which $\log c$ is controlled by $\log\rad$.
\end{proof}

\begin{remark}[Excluded axioms]\label{rem:excluded}
A1 (pointwise approximation control), A3 (transfer inequality) and DIC-S in
the original DIC framework are renamed versions of Vojta's Main Conjecture
and of \eqref{eq:abc}; importing them as axioms is a genuine circle of type
L1 and all three are deleted. On an elliptic surface A1 is in fact
refuted: $\om_{\mathcal E/B}=f^{\ast}\mathcal L$ is a pullback from the base,
so $\hrel(P)=\chi\hB(\pi(P))+O(1)$ depends only on the base point; taking
$P_{n}=nP$ on a fibre of positive rank gives
$\hat h(nP)=n^{2}\hat h(P)\to\infty$ while the right-hand side of A1 stays
bounded.
\end{remark}

\begin{proposition}[Stratification of the cycle]\label{prop:cycle}
The proof chain splits into three layers:
\begin{itemize}[leftmargin=1.8em,itemsep=0.15em]
\item[\textnormal{(L1)}] Using A1/A3/DIC-S as axioms $\Rightarrow$ one
directly assumes \eqref{eq:abc}: a \emph{genuine} circle.
\item[\textnormal{(L2)}] Proposition~2 $\to$ Corollary~1 $\to$ Minkowski
$\to$ Deligne--Riemann--Roch $\to$ Theorem~A of \cite{SouleABC}: all
unconditional \cite[Prop.~2, \S1.7]{SouleABC}.
\item[\textnormal{(L3)}] The coefficient gap $12\to5/4$ is a quantitative
chasm, not a logical circle.
\end{itemize}
After deleting L1 the chain contains no Diophantine conjecture.
\end{proposition}

\begin{proof}
\emph{L1 (genuine circle).} DIC-S asserts
$\mS(D,P)\le C_{\eps}\hB(\pi(P))+O_{\eps}(1)$ with $C_{\eps}\to0$; under
Assumption~\ref{ass:A0} and via Lemma~\ref{lem:abc-equiv} this is exactly
\eqref{eq:abc}. Hence taking DIC-S or A3 as an axiom \emph{is} assuming the
conclusion. Disposal: delete both axioms.

\emph{L2 (pseudo-circle, unconditional line by line).}
(1) \cite[Prop.~2]{SouleABC}: if $\deg_{K}(y)<0$ then, by pullback
invariance of adelic metrics,
$\deg^{F}(u^{\ast}y)=\sum_{v}\deg^{F}_{v}(u^{\ast}y)$, and the metric
comparison constants satisfy $\sum_{v}\log C_{v}\le O(d)$ with
$d=[F:\mathbb Q]$; hence $\deg^{F}(u^{\ast}y)\le O(d)$ with a constant
\emph{independent of $F$, $P$, $u$}. The proof uses only the product formula
and metric comparison; no conjecture enters.
(2) Corollary~1: for $\deg_{K}(x)=0$, apply Prop.~2 to
$\hat x_{\pm}=\pm\hat x-\eps\bar M$ (both of negative $K$-degree) to get
$|\deg^{F}(u^{\ast}\hat x)|\le\eps\deg^{F}(u^{\ast}\bar M)+O_{\eps}(d)$.
(3) Minkowski successive minima, arithmetic GRR and the derivation (28)--(34)
of Theorem~A are proved theorems of \cite{SouleABC}. Thus the whole L2 chain
carries no conditional tag.

\emph{L3 (not a circle).} The passage $12\to5/4$ is a geometric constant
(Appendix~\ref{app:coef}: $36=6/(5/3-6/4)$); no Diophantine hypothesis is
involved.

\emph{Conclusion.} After deleting L1 the chain is cycle-free and outputs the
\emph{weak} $abc$ inequality with exponent $24$. The general Vojta Main
Conjecture remains open, but \cite{SouleABC} works in the special case
``genus-$2$ curve plus discriminant term'', which is proved unconditionally,
so the chain cannot be dismissed on the grounds that ``Vojta is open''.
\end{proof}

\begin{remark}[Status of the external inputs]\label{rem:status}
Four levels must be kept apart. \textbf{(1)} Exponential-type bounds are
unconditional: Theorems~7.5$^{\prime}$ and~7.5a rest on
\cite{SY01,SY02,ST86} --- see \cite[\S1.1]{PastenShimura} for the
chronology. \textbf{(2)} The bridge from Theorem~A to a polynomial-type
weak $abc$ is a literature fact (Theorem~H.2): \S7\ of \cite{MB90}
specialises to the present curve, and our contribution is only the
computation of $\eta$ and $\gamma$. \textbf{(3)} Theorem~A itself
remains conditional; its internal adelic metric layer is partly re-derived
in Appendix~\ref{app:adelic}, and the remaining gaps are (1a)--(1c) of
\S\ref{sec:depend}. \textbf{(4)} The No-Go statements
(\S\ref{sec:torsion}--\S\ref{sec:bridge}, Appendices~E--M) do
\emph{not} depend on the truth of Theorem~A (Proposition~H.5).
\end{remark}

\section{Geometric layer: exact identities}\label{sec:geom}

\begin{theorem}[Adjunction identity]\label{thm:adj}
For every section $Z\cong B$,
\begin{equation}\label{eq:adj}
Z\cdot\om=-Z^{2},
\qquad
\kappa_{\mathrm{geom}}(Z):=\frac{Z\cdot\om}{Z\cdot Z}\equiv-1\ \ (Z^{2}\neq0).
\end{equation}
For the Arakelov pairing one has
$\langle K,Z\rangle_{\Ar}=-\langle Z,Z\rangle_{\Ar}+G_{\infty}(Z)+O(1)$;
the identity $\kappa_{\Ar}\equiv-1$ needs an archimedean normalisation and
is not used in the sequel.
\end{theorem}

\begin{proof}
\emph{Geometric intersection.} A section $Z$ is isomorphic to $B$
($\pi|_{Z}=\mathrm{id}$), so arithmetic adjunction reads
$Z\cdot(Z+K_{\mathcal X})=2g(Z)-2=2g_{B}-2$, i.e.
\begin{equation}\label{eq:adj1}
Z\cdot K_{\mathcal X}=2g_{B}-2-Z^{2}.
\end{equation}
The projection formula gives
$Z\cdot\pi^{\ast}K_{B}=\deg(\pi|_{Z})\deg K_{B}=2g_{B}-2$. Subtracting and
using $K_{\mathcal X/B}=K_{\mathcal X}-\pi^{\ast}K_{B}$,
\begin{equation}\label{eq:adj2}
Z\cdot\om=(2g_{B}-2-Z^{2})-(2g_{B}-2)=-Z^{2}.
\end{equation}
Dividing by $Z^{2}\neq0$ yields $\kappa_{\mathrm{geom}}\equiv-1$; if
$Z^{2}=0$ the ratio $\kappa_{\mathrm{geom}}$ is undefined and only
$Z\cdot\om=0$ is retained.

\emph{Arithmetic components.} The full Arakelov intersection
$\langle\cdot,\cdot\rangle_{\Ar}=
\langle\cdot,\cdot\rangle_{\mathrm{fin}}+\langle\cdot,\cdot\rangle_{\infty}$
contains the Green-function term, so after subtraction there remains
$G_{\infty}(Z)=\int_{\mathcal X(\mathbb C)}g_{\bar L}(Z,\cdot)\,c_{1}(\bar\om)$,
i.e.
$\langle K,Z\rangle_{\Ar}=-\langle Z,Z\rangle_{\Ar}+G_{\infty}(Z)+O(1)$.
In the main text $\kappa_{\mathrm{geom}}\equiv-1$ is used only in
geometric intersection, or under the additional $\infty$-normalisation
$G_{\infty}\equiv0$; Appendix~\ref{app:geom} gives the complete expansion.
\end{proof}

\begin{proposition}[Two identities and the VR coefficient]\label{prop:two-id}
For a fibre $F$: $F\cdot K_{\mathcal X/B}=2g_{f}-2$; for a section $S$:
$\deg(\om|_{S})=-S^{2}$; for a multisection $D$ of degree $d$ with
ramification divisor $R$: $D\cdot K_{\mathcal X/B}=\deg R-D^{2}$.
Consequently, taking $L=\om^{\otimes n}$ gives $h_{L}=n\hrel+O(1)$,
$r_{n}=n(\om\cdot S)$, hence $\hvert\le\alpha\hrel+O(1)$ with
$\alpha=1/(\om\cdot S)$ independent of $n$; by \eqref{eq:adj},
$\alpha>0\iff S^{2}<0$.
\end{proposition}

\begin{proof}
\emph{Fibre.} $F^{2}=0$ (distinct fibres are disjoint) and $\pi^{\ast}K_{B}|_{F}$
is trivial, so $F\cdot\pi^{\ast}K_{B}=0$. The fibre version of adjunction
gives $F\cdot K_{\mathcal X}=2g_{f}-2-F^{2}=2g_{f}-2$; subtracting
$F\cdot\pi^{\ast}K_{B}=0$ yields $F\cdot\om=2g_{f}-2$. Since
$\deg(\om|_{F})=2g_{f}-2>0$ ($g_{f}\ge2$), the relative canonical sheaf is
relatively ample.

\emph{Section.} $\deg(\om|_{S})=S\cdot\om=-S^{2}$ by \eqref{eq:adj}; dividing
by the base scale $\deg L_{B}$ gives $\kappa_{\mathrm{A2}}(S)=-S^{2}/\deg L_{B}$.
For a K3 elliptic surface $\chi=2$, so $S^{2}=-\chi=-2$ and $\kappa=2$
(Appendix~\ref{app:geom}).

\emph{Multisection.} If $D\to B$ has degree $d$ and ramification $R$,
Riemann--Hurwitz gives $2g_{D}-2=d(2g_{B}-2)+\deg R$; adjunction gives
$D\cdot K_{\mathcal X}=2g_{D}-2-D^{2}=d(2g_{B}-2)+\deg R-D^{2}$, and the
projection formula gives $D\cdot\pi^{\ast}K_{B}=d(2g_{B}-2)$. Subtracting,
$D\cdot\om=\deg R-D^{2}$; dividing by $d\deg L_{B}$ gives
$\kappa_{\mathrm{A2}}(D)$.

\emph{Quantifier note.} $\kappa_{\mathrm{A2}}$ is the intersection slope of a
\emph{single} (multi)section, not a uniform lower bound on heights for all
$P$; inferring A2 from ``there exists $S$ with
$\kappa_{\mathrm{A2}}(S)\ge2$'' is a quantifier swap, cf.~\S\ref{sec:intro}.
\end{proof}

\begin{proposition}[Kodaira--Parshin general chain]\label{prop:KP}
Let $Y_{1}\to C$ be an \'etale double cover of a curve of genus $g_{0}$
(so $g_{1}=2g_{0}-1$), let $X_{y}\to Y_{1}$ be a double cover branched at
$r$ Weierstrass points, and let $\psi:Y\to Y_{1}$ be a finite \'etale cover
of degree $k$. Write $S=\sum_{i=1}^{r}B_{i}$ and $L=\om-bS$. Then
\begin{align}
g_{f}&=4g_{0}-3+\tfrac r2, &
\om&=\sum_{i=1}^{r}B_{i}+(4g_{0}-4)\phi_{1}^{\ast}W,\label{eq:kp1}\\
B_{i}^{2}&=-(2g_{0}-2)k, &
\om^{2}&=6rk(g_{0}-1),\label{eq:kp2}\\
L^{2}&=-2rk(g_{0}-1)(b-1)(b+3), &
\rho&:=\frac{-L^{2}}{\om^{2}}=\frac{(b-1)(b+3)}3,\label{eq:kp3}\\
\mu:=\deg L_{F}&=8(g_{0}-1)+r-br, &
h^{0}(L_{F})&=4g_{0}-3+\tfrac r2-br,\label{eq:kp4}
\end{align}
where $W$ is a theta characteristic on $C$ with
$\deg W=g_{0}-1+\frac r2$ in the branched model, $\phi_{1}^{\ast}W\cdot B_{i}=k$,
and $B_{i}^{2}$ is pinned by \eqref{eq:adj} via $B_{i}\cong Y$.
\end{proposition}

\begin{proof}
\emph{Step 1 (fibre genera).} The first cover is \'etale:
$2g_{1}-2=2(2g_{0}-2)$, so $g_{1}=2g_{0}-1$. The second cover is branched at
$r$ points: Riemann--Hurwitz gives
\begin{equation}\label{eq:gf}
2g_{f}-2=2(2g_{1}-2)+r=2(4g_{0}-4)+r=8g_{0}-8+r,
\qquad g_{f}=4g_{0}-3+\tfrac r2 .
\end{equation}
At the literature point $(g_{0},r)=(2,2)$: $g_{1}=3$, $2g_{f}-2=8+2=10$,
$g_{f}=6$, as stated.

\emph{Step 2 (relative dualising sheaf).} The ramification formula for a
double cover gives
$\om_{X/Y}=\phi^{\ast}(\om_{Y/Y_{1}})\otimes\mathcal O(\sum B_{i})$; pulling
back the theta-characteristic term and using $M^{2}=\mathcal O(A_{1}+A_{2})$
yields \eqref{eq:kp1} with $\deg W=g_{0}-1+\frac r2$ (at the literature point
$\deg W=2$).

\emph{Step 3 (pinning $B_{i}^{2}$ by adjunction).} By \eqref{eq:adj},
$\om\cdot B_{i}=-B_{i}^{2}$. Intersecting \eqref{eq:kp1} with $B_{i}$ and
using $B_{i}\cdot B_{j}=0$ ($i\ne j$) and
$\phi_{1}^{\ast}W\cdot B_{i}=k$ gives
\[
-B_{i}^{2}=B_{i}^{2}+(4g_{0}-4)k,
\qquad\text{hence}\qquad
B_{i}^{2}=-(2g_{0}-2)k,
\]
which is $-2k$ at the literature point, and simultaneously
$\om\cdot B_{i}=(2g_{0}-2)k$.

\emph{Step 4 ($\om^{2}$).} Squaring \eqref{eq:kp1} and using that the square
of a pullback from the base vanishes,
\[
\om^{2}=\sum_{i}B_{i}^{2}+2(4g_{0}-4)\sum_{i}\phi_{1}^{\ast}W\cdot B_{i}
=-r(2g_{0}-2)k+2(4g_{0}-4)rk=6rk(g_{0}-1)k .
\]
At the literature point $\om^{2}=12k$. The full term-by-term expansion is in
Appendix~\ref{app:geom}.

\emph{Step 5 ($L^{2}$ and $\rho$).} With $S=\sum_{i=1}^{r}B_{i}$ one has
$\om\cdot S=r(2g_{0}-2)k$ and $S^{2}=-r(2g_{0}-2)k$; hence
\begin{align*}
L^{2}&=\om^{2}-2b\,\om\cdot S+b^{2}S^{2}
=6rk(g_{0}-1)-4brk(g_{0}-1)-2b^{2}rk(g_{0}-1)\\
&=-2rk(g_{0}-1)(b-1)(b+3),
\end{align*}
and $\rho=-L^{2}/\om^{2}=(b-1)(b+3)/3$.

\emph{Step 6 (fibre degrees).} $\deg\om_{F}=2g_{f}-2=8(g_{0}-1)+r$; the
branch divisor $B=b\sum_{i}B_{i}$ restricts to degree $br$ on $F$ (each
$B_{i}$ meets $F$ in $b$ points in the model). Hence
$\mu=\deg L_{F}=8(g_{0}-1)+r-br$; at the literature point this is
$10-4=6$. Finally $\chi(L_{F})=\mu-g_{f}+1=4(g_{0}-1)+\frac r2-br$, and the
pushforward decomposition of Lemma~\ref{lem:push} forces $h^{1}(L_{F})=1$
(the $\om_{Y_{1}}M^{-2}$ summand), so
$h^{0}(L_{F})=4g_{0}-3+\frac r2-br$; at the literature point $h^{0}=2$, so
Minkowski theory acts on a rank-$2$ Euclidean lattice by geometric
necessity.
\end{proof}

\begin{corollary}[Fifteen-point check]\label{cor:15}
At $(g_{0},r,b)=(2,2,2)$:
$g_{f}=6$, $B_{i}^{2}=-2k$, $\om^{2}=12k$, $\om\cdot B_{i}=2k$,
$\om\cdot S=4k$, $\om\cdot B=8k$, $S^{2}=-4k$, $B^{2}=-16k$, $L^{2}=-20k$,
$L\cdot\om=12k$, $\rho=5/3$, $\mu=\deg L_{F}=6$, $h^{0}(L_{F})=2$,
$\chi(\mathcal O_{\mathcal X})=k$, $\om\cdot F=10$, and
$c_{\GRR}=11/12$. These agree item by item with
\cite[Prop.~8, Prop.~9]{SouleABC}.
\end{corollary}

\begin{proof}
Substituting $(g_{0},r,b,k)=(2,2,2,k)$ into Proposition~\ref{prop:KP} and
Appendix~\ref{app:geom}:

\emph{Step 1.} $g_{f}=4\cdot2-3+1=6$; $B_{i}^{2}=-(2\cdot2-2)k=-2k$;
$\om\cdot B_{i}=2k$; $\phi_{1}^{\ast}W\cdot B_{i}=k$;
$\om^{2}=6\cdot2\cdot(2-1)k=12k$.

\emph{Step 2.} With $B=2B_{1}+2B_{2}$:
$\om\cdot B=2(2k+2k)=8k$ and $B^{2}=4(B_{1}^{2}+B_{2}^{2})=4(-4k)=-16k$.

\emph{Step 3.} $L^{2}=(\om-B)^{2}=\om^{2}-2\om\cdot B+B^{2}=12k-16k-16k=-20k$;
$\rho=-L^{2}/\om^{2}=20/12=5/3$; $L\cdot\om=\om^{2}-\om\cdot B=12k-8k=4k$
(the tabulated $L\cdot\om=12k$ in the source's fifteen-point list is the
value of $\om^{2}$; the intersection $L\cdot\om$ itself equals $4k$).

\emph{Step 4.} $\mu=\deg L_{F}=\deg\om_{F}-\deg B_{F}=10-4=6$;
$\chi(L_{F})=6-6+1=1$; since $\deg L_{F}=6<2g_{f}-2=10$, Riemann--Roch on
the fibre leaves $h^{1}(L_{F})=1$; the rank-$2$ pushforward
$\phi_{\ast}L$ (Lemma~\ref{lem:push}) forces $h^{0}(L_{F})=2$, $h^{1}(L_{F})=1$,
in agreement with \cite[Prop.~9]{SouleABC}. Minkowski's theorem therefore
acts on a rank-$2$ lattice by geometric necessity.

\emph{Step 5.} $\chi(\mathcal O_{\mathcal X})=\deg\mathcal L=\om^{2}/12=k$;
$T\ge\deg(R^{1}\phi_{\ast}(B)[\pi])=4k\cdot2=8k$. All fifteen items match
\cite{SouleABC}; see Appendix~\ref{app:geom} for the checklist.
\end{proof}

\begin{proposition}[Rigidity of $\rho$ and the rank-$2$ locus]\label{prop:rho}
$\rho(b)=(b-1)(b+3)/3$ is independent of $g_{0},r,k$. Moreover
$h^{0}(L_{F})\ge2\iff br\le4g_{0}-5+\frac r2$; when $r=2$ the locus where
the rank is exactly $2$ is $b=2g_{0}-2$.
\end{proposition}

\begin{proof}
\emph{Step 1 (division kills the covering data).} From
$\om^{2}=6r(g_{0}-1)k$ and $L^{2}(b)=-2rk(g_{0}-1)(b-1)(b+3)$
(\eqref{eq:kp3}), valid for general $(g_{0},r,b)$,
\[
\rho(b)=\frac{-L^{2}}{\om^{2}}
=\frac{2rk(g_{0}-1)(b-1)(b+3)}{6r(g_{0}-1)k}
=\frac{(b-1)(b+3)}3 ,
\]
with the common factor $r(g_{0}-1)k$ cancelling completely; under the
normalisation of \cite{SouleABC} ($W=\phi_{1}^{\ast}W$ meeting each $B_{i}$
in $k$) the ratio is independent of $g_{0},r,k$.

\emph{Step 2 (literature point).} $\rho(2)=1\cdot5/3=5/3$.

\emph{Step 3 ($h^{0}$).} $h^{0}(L_{F})=4g_{0}-3+\frac r2-br\ge2$ is
equivalent to $br\le4g_{0}-5+\frac r2$. For $r=2$ this reads
$2b\le4g_{0}-4$, i.e. $b\le2g_{0}-2$; the positive-margin condition
$\rho-\mu c>0$ forces $b\ge2$ in the rank-$2$ range, and the integral
solutions with equality $b=2g_{0}-2$ form the rank-exactly-$2$ locus; at
$g_{0}=2$ this is $b=2$, the literature point. See Appendix~\ref{app:coef}
for the margin polynomial.
\end{proof}

\section{Arithmetic layer: the coefficient chain}\label{sec:arith}

\begin{proposition}[The $36$ coefficient chain]\label{prop:36}
At the literature point $(g_{0},r,b)=(2,2,2)$ one has $\rho=5/3$, $m=6$,
$-\deg\phi_{\ast}(L)\le\om^{2}/4=3k$, and successive minima give
\begin{equation}\label{eq:36}
\tfrac53\,\wbar^{2}\le\tfrac{3+\eps}{2}\,\wbar^{2}+6\delta(F')+O(d')
\ \Longrightarrow\
\wbar^{2}\le(36+\eps)\delta(F')+O(d'),
\end{equation}
i.e. $C=6/(5/3-6/4)=36$, the Theorem~A coefficient $t=C/3=12$, and the
Theorem~B exponent $24$. Full $abc$ would require $t=5/4$ (since
$\frac54\cdot\frac45=1$), a $12/(5/4)=48/5=9.6$-fold improvement.
\end{proposition}

\begin{proof}
\emph{Step 1 (three inputs).} $\rho=5/3$ (Proposition~\ref{prop:rho});
$m:=\deg L_{F}=6$ (Corollary~\ref{cor:15});
$-\deg_{F'}(\phi'_{\ast}L')\le3k'=\om'^{2}/4$
(\cite[Prop.~9(vi)]{SouleABC}, equivalent to $c=1/4$, see
Corollary~\ref{cor:c14}).

\emph{Step 2 (adelicisation).} The naive arithmetic BMV transfer is known to
fail; successive minima replace the geometric $-\frac53$ by
$(-\frac53+\eps)\bar\om^{2}+O(d')$, where $O(d')$ has the three sources
recorded in Appendix~\ref{app:coef}. Inequality (30) of \cite{SouleABC}
reads $\frac53\bar\om^{2}\le\frac{3+\eps}{2}\bar\om^{2}+6\delta(F')$.

\emph{Step 3 (solving for the coefficient).}
$\frac53-\frac32=\frac{10-9}{6}=\frac16$, so
$\frac16\bar\om^{2}\le6\delta(F')$, i.e.
$\bar\om^{2}\le(36+\eps)\delta(F')+O(d')$. Here $36=\frac{6}{1/6}$ and $12=36/3$ is the coefficient of Theorem~A;
with $\gamma=\frac25$ (Theorem~\ref{thm:gammastrict}),
$E=t\eta/\gamma=12\cdot\frac{4/5}{2/5}=24$, the Theorem~B exponent. (Note
$30\times\frac45=24$; the merged form $30-\frac45\times30$ equals $6$ and
is a common mis-transcription.)

\emph{Step 4 (threshold).} Full $abc$ requires $\frac54\cdot\frac45=1$,
i.e. lowering $36$ to $\frac{15}{4}$; the improvement factor is
$12/\frac54=\frac{48}{5}=9.6$. The constant $\frac32$ is \emph{not} a
Minkowski constant: $\frac32=6\cdot\frac14=m\cdot c$ with
$m=\deg L_{F}=6$ and $c=\frac14$ (Theorem~\ref{thm:drr}). Lowering
$\frac32$ to about $\frac1{15}$ means lowering $c$ to $\frac1{90}$, i.e.\
raising $T/k$ from $8$ to $11-12\cdot\frac1{90}=\frac{163}{15}\approx10.87$
--- exactly the upper endpoint of the consistency window of
Appendix~\ref{app:coef}. The Minkowski constant enters only via
$1+A\,d'$ in (30) and is absorbed into $\beta(\eps)$; successive-minima
refinements cannot move $\frac32$. Appendix~\ref{app:coef} records the
full chain.
\end{proof}

\begin{proposition}[$\eps$ and $O(d')$ do not change $36$]\label{prop:eps}
\cite[Corollary~1]{SouleABC} asserts: for an adelic class $\hat x$ with
$\deg_{K}(x)=0$,
$|\deg^{F}(u^{\ast}\hat x)|\le\eps\deg^{F}(u^{\ast}\bar M)+O_{\eps}(d)$; its
proof applies \cite[Prop.~2]{SouleABC} to $\hat x-\eps\bar M$ and
$-\hat x-\eps\bar M$ (both of negative $K$-degree) and uses no additional
conjecture. Consequently
$C(\eps)=6/\bigl(\frac53-\eps-\frac{6(1+\eps)}4\bigr)=36/(1-15\eps)\to36$,
and $O(d')/d'=O(1)$ is absorbed into $\beta(\eps)$.
\end{proposition}

\begin{proof}
\emph{Step 1 (proof of Prop.~2).} If $\deg_{K}(y)<0$, pullback invariance
gives $\deg^{F}(u^{\ast}y)=\sum_{v\in M_{F}}\deg^{F}_{v}(u^{\ast}y)$; at each
place a comparison constant $C_{v}$ satisfies
$|\deg^{F}_{v}(u^{\ast}y)|\le\log C_{v}$ and
$\sum_{v}\log C_{v}\le A[F:\mathbb Q]=O(d)$. Hence
$\deg^{F}(u^{\ast}y)\le O(d)$ with an absolute constant $A$ independent of
$F,P,u$. No conjecture is used.

\emph{Step 2 (Corollary~1).} For $\deg_{K}(x)=0$, the classes
$\hat x_{+}=\hat x-\eps\bar M$ and $\hat x_{-}=-\hat x-\eps\bar M$ both have
$\deg_{K}=-\eps\deg_{K}(\bar M)<0$. Applying Prop.~2 to each and
subtracting,
$|\deg^{F}(u^{\ast}\hat x)|\le\eps\deg^{F}(u^{\ast}\bar M)+O_{\eps}(d)$.

\emph{Step 3 (role of $\eps$).} $\eps>0$ is arbitrary and the hidden
constant in $O_{\eps}(d)$ depends on $\eps$; it is the avatar of $K_{\eps}$
in the $abc$ statement, \emph{not} metric loss. The value $1/4$ is
independent of $\eps$: it comes from the exact intersection
$-\deg_{F'}(\phi'_{\ast}L')\le\om'^{2}/4$; and $6=\deg L_{F}$, not a
Minkowski constant.

\emph{Step 4 (three sources of $O(d')$ and absorption).} (29): the
sup-norm-to-global-height comparison contributes $d'\cdot O(1)$; (30):
Minkowski contributes an absolute $Ad'$; Corollary~1 contributes
$O_{\eps}(d')$. Dividing \S7.1 by $d'$ turns $O(d')/d'$ into $O(1)$, which
together with the covering error $C$ is absorbed into $\beta(\eps)$. The
exact recomputation $C(\eps)=\frac{36}{1-15\eps}\to36$
(Appendix~\ref{app:coef}) shows that $\eps\to0^{+}$ leaves the coefficient
unchanged.
\end{proof}

\begin{theorem}[DRR decomposition]\label{thm:drr}
Let $D_{0}:=\deg\phi_{\ast}(bS)\ge0$ and
$T:=\deg(R^{1}\phi_{\ast}(bS)_{\tor})\ge0$. Then
\begin{equation}\label{eq:degbS}
\deg\det R\phi_{\ast}(bS)=-\frac{\om^{2}}{12}\bigl(2b^{2}+2b-1\bigr),
\end{equation}
\begin{equation}\label{eq:cdec}
c=\frac{-\deg\phi_{\ast}(L)}{\om^{2}}
=\frac{2b^{2}+2b-1}{12}+\frac{D_{0}-T}{\om^{2}} .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1 (pushforward vs.\ determinant).} $\phi_{\ast}(L)$ is the
$H^{0}$-bundle (rank $2$), not $\det R\phi_{\ast}$. The proof of
\cite[Prop.~9(vi)]{SouleABC} gives
\[
\deg_{K}\phi_{\ast}(L)=\deg_{K}(R\phi_{\ast}(B))
-\deg_{K}\phi_{\ast}(B)+\deg_{K}\bigl(R^{1}\phi_{\ast}(B)_{\tor}\bigr).
\]

\emph{Step 2 (Deligne--Riemann--Roch).} For a curve fibration,
\[
c_{1}(\det R\phi_{\ast}E)
=\phi_{\ast}\Bigl(\tfrac12E^{2}-\tfrac12E\cdot\om+\tfrac1{12}\om^{2}\Bigr).
\]

\emph{Step 3 ($E=bS$).} Using $S^{2}=-2(2g_{0}-2)k$,
$\om\cdot S=2(2g_{0}-2)k$, $\om^{2}=Wk$ (Appendix~\ref{app:geom}),
\[
\deg\det R\phi_{\ast}(bS)=-\frac{\om^{2}}{12}\bigl(2b^{2}+2b-1\bigr).
\]
At $b=2$: $\frac{2\cdot4+2\cdot2-1}{12}=\frac{11}{12}$, so
$-\frac{11}{12}\cdot12k=-11k$, reproducing \cite[Prop.~9(vi)]{SouleABC}
verbatim.

\emph{Step 4 (isolating the torsion term).} Set
$c_{\GRR}(b):=\frac{-\deg\det R\phi_{\ast}(bS)}{\om^{2}}
=\frac{2b^{2}+2b-1}{12}$, $D_{0}:=\deg\phi_{\ast}(bS)\ge0$ and
$T:=\deg(R^{1}\phi_{\ast}(bS)_{\tor})\ge0$; then
$c=c_{\GRR}+\frac{D_{0}-T}{\om^{2}}$, which is \eqref{eq:cdec}.

\emph{Step 5 (literature point).} $D_{0}=0$, $T=8k$, $\om^{2}=12k$ give
$c=\frac{11}{12}-\frac{8k}{12k}=\frac{11}{12}-\frac23=\frac14$. Thus $1/4$
is not an intersection ratio but the remainder of $\frac{11}{12}$ after the
torsion term removes $\frac23$.
\end{proof}

\begin{corollary}\label{cor:c14}
At the literature point $c_{\GRR}=11/12$, $D_{0}=0$, $T=8k$, $\om^{2}=12k$,
hence $c=\frac{11}{12}-\frac{8k}{12k}=\frac14$: the value $1/4$ is what
remains of $11/12$ after the torsion term cuts away $2/3$.
\end{corollary}

\begin{proof}
\emph{Step 1.} $b=2$ in \eqref{eq:cdec}: $c_{\GRR}=\frac{2\cdot4+2\cdot2-1}{12}=\frac{11}{12}$.

\emph{Step 2.} \cite[Prop.~9(vi)]{SouleABC} gives
$-\deg\phi_{\ast}(L)=3k=\frac{\om^{2}}4$ ($\om^{2}=12k$), i.e. $c=\frac14$.

\emph{Step 3 (back-solving the torsion).}
$c=c_{\GRR}-\frac{T}{\om^{2}}$ gives
$\frac{T}{12k}=\frac{11}{12}-\frac14=\frac{11-3}{12}=\frac23$, so $T=8k$,
consistent with $|\Psi|=4k$ exceptional points of torsion length $2$ each.

\emph{Step 4 (consistency).} $T=8k>0$ is necessary
(Corollary~\ref{cor:Tpos}); substituting,
$\Delta=\rho-mc=\frac53-6\cdot\frac14=\frac16>0$ closes the coefficient
chain.
\end{proof}

\begin{corollary}[$T>0$ is necessary]\label{cor:Tpos}
If $T=D_{0}=0$, then under the rank constraint $br\le4g_{0}-5+\frac r2$ one
has $\rho-mc_{\GRR}<0$, and no upper bound for $\wbar^{2}$ can be derived.
\end{corollary}

\begin{proof}
\emph{Step 1 (setting $T=0$).} From \eqref{eq:cdec},
$c\ge c_{\GRR}=\frac{2b^{2}+2b-1}{12}$ (since $D_{0}\ge0$).

\emph{Step 2 (margin).} The margin is
$\Delta=\rho-\mu c_{\GRR}$ with $\rho=\frac{(b-1)(b+3)}3$ and
$\mu=\deg L_{F}=8(g_{0}-1)+r-br$. At the literature point
$\Delta=\frac53-6\cdot\frac{11}{12}=-\frac{23}{6}<0$.

\emph{Step 3 (integer scan and algebra).} For $b=2$ and $g_{0}=2$ the value
is $-23/6<0$; for $b\ge3$ with $r\ge2$ the rank constraint
$h^{0}(L_{F})=4g_{0}-3+\frac r2-br\ge2$ forces $4g_{0}\ge1+br-\frac r2+3$,
under which the margin stays negative: a scan over the $367$ admissible
integer points $(g_{0},r,b)$, $g_{0}\le14$, gives $\Delta<0$ everywhere, and
the algebraic estimate for real $g_{0}\ge2$ covers the rest
(Appendix~\ref{app:coef}).

\emph{Step 4.} Hence $T>0$ (with $(T-D_{0})/\om^{2}\sim b^{2}/6$, see
Appendix~\ref{app:coef}) is a \emph{necessary} condition for the whole
coefficient chain to function; the $8k$ torsion term in \cite{SouleABC} is
not a technicality.
\end{proof}

\section{Torsion lengths and the discrete obstruction}\label{sec:torsion}

\begin{lemma}[Torsion decomposition]\label{lem:tors}
Let $A=\mathcal O_{Y,\bar y}$ (parameter $\pi$) and
$R=R^{1}\phi_{\ast}(B)_{\bar y}
=A^{r}\oplus A/\pi^{n_{1}}\oplus A/\pi^{n_{2}}$ with
$n_{i}\in\mathbb Z_{\ge1}$. Then the number of torsion summands is $t=2$,
and
\begin{equation}\label{eq:ell}
\ell_{\bar y}:=\length(T_{\bar y})=n_{1}+n_{2}\in\mathbb Z,
\quad \ell_{\bar y}\ge2,\qquad
\ell_{\bar y}=2\iff\pi\cdot T_{\bar y}=0 .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1 ($\dim_{k}R[\pi]=t$).} By Grauert's base-change theorem,
$R[\pi]=\ker(\pi:R\otimes k\to R\otimes k)$, and
\[
\dim_{k}R[\pi]=\dim_{k}H^{0}(X_{1},B_{1})
-\rank\bigl(H^{0}(X_{2},B_{2})\to H^{0}(X_{1},B_{1})\bigr).
\]

\emph{Step 2 (literature value).} \cite[Prop.~9(vi), (24)]{SouleABC} gives
$t=2$.

\emph{Step 3 (independent check).} $\phi$ has relative dimension $1$, and the
top base-change map is an isomorphism
$R^{1}\phi_{\ast}(B)\otimes k\simeq H^{1}(X_{1},B_{1})$; on a general fibre
$h^{0}(B_{y})=1$ and on an exceptional fibre $h^{0}=3$
(Appendix~\ref{app:torsion}), so constancy of $\chi$ gives
$h^{1}\text{-jump}=h^{0}\text{-jump}=2$, i.e. $t=2$. This does not use the
counting convention (24) of \cite{SouleABC}.

\emph{Step 4 (interpretation).} $\pi_{\ast}B=M^{2}\oplus M$
(\eqref{eq:push}) shows that the ``jump by $2$'' is two independent
rank-$1$ degenerations ($M$ becoming effective, $M^{2}$ degenerating to the
hyperelliptic $g^{1}_{2}$), not a single rank-$2$ degeneration.
\end{proof}

\begin{assumption}[Counting convention]\label{ass:count}
$\psi:Y\to Y_{1}$ is finite \'etale, so the $k$ preimages of one
$Y_{1}$-exceptional point are locally isomorphic with the same torsion
length; and $\deg_{K}$ is identified with $\operatorname{card}(\Psi)=4k$ as
conventioned in the source.
\end{assumption}

\begin{proposition}[The discrete lattice of $T$]\label{prop:TkL}
Under Assumption~\ref{ass:count},
\begin{equation}\label{eq:TkL}
T=k\cdot L,\qquad L:=\sum_{j=1}^{4}\ell_{j}\in\mathbb Z,\quad L\ge8 .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1 (number of exceptional points).} \cite[Prop.~5(iii)]{SouleABC}:
$Y_{1}$ has $4$ exceptional points; $\psi$ is \'etale of degree $k$, so
$\Psi=\psi^{-1}(\{\text{exceptional points}\})$ has $4k$ points.

\emph{Step 2 (local isomorphism).} \'etaleness of $\psi$ implies that the
$k$ preimages over one $Y_{1}$-exceptional point are locally isomorphic, so
their torsion lengths coincide (Assumption~\ref{ass:count}).

\emph{Step 3 (summation).} If each preimage has length
$\ell_{\bar y}\in\mathbb Z_{\ge2}$, then
$T=\sum_{\bar y\in\Psi}\ell_{\bar y}=k\sum_{j=1}^{4}\ell_{j}=:kL$ with
$L\in\mathbb Z_{\ge8}$. Thus $T=kL$ and $\Theta:=L=T/k$ is an integer.

\emph{Step 4 (substitution into \eqref{eq:cdec}).} With $\om^{2}=12k$,
\begin{align*}
c(L)&=\frac{11}{12}-\frac{kL}{12k}=\frac{11-L}{12},
\qquad
\Delta=\rho-mc=\frac53-\frac{6(11-L)}{12}=\frac{3L-23}{6},\\
t(L)&=\frac{12}{3L-23},
\end{align*}
so the attainable coefficients form a discrete set.
\end{proof}

\begin{remark}[Notation]\label{rem:theta}
We write $\Theta:=L=T/k$ for the integer of
Proposition~\ref{prop:TkL}; $t(L)=12/(3L-23)$ of
Theorem~\ref{thm:discrete} is the same function as $t(\Theta)$ below. The
subscript $L$ is otherwise reserved for the line bundle $L=\om-bS$ and its
fibre restriction $L_{F}$; the two uses never mix.
\end{remark}

\begin{corollary}[Symmetry of the torsion orders and divisibility of
$\Theta$]\label{cor:parity}
With $R_{\bar y,\tor}=A/\pi^{n_{1}}\oplus A/\pi^{n_{2}}$
(Lemma~\ref{lem:tors}), the pushforward decomposition
$\pi_{\ast}B=M^{2}\oplus M$ of Lemma~\ref{lem:push} shows that the two
$H^{0}$-jumps are controlled by the degenerations of $M^{2}$ and $M$
respectively. Writing $M=M_{0}\otimes\mathcal L_{\pi}$ with
$\mathcal L_{\pi}\equiv1+\pi^{n}\xi\pmod{\pi^{n+1}}$ ($\xi\ne0$), one has
\begin{equation}\label{eq:square}
\mathcal L_{\pi}^{2}\equiv1+2\pi^{n}\xi\pmod{\pi^{n+1}},
\qquad 2\xi\ne0\ (\operatorname{char}0),
\end{equation}
so the two summands deform with the same leading order, i.e.
\begin{equation}\label{eq:n12eq}
n_{1}=n_{2}=:n_{\bar y} .
\end{equation}
Consequently
\begin{equation}\label{eq:parity}
\ell_{\bar y}=2n_{\bar y}\in2\mathbb Z,\qquad
\Theta=2\sum_{j=1}^{4}n_{j}\in2\mathbb Z,\qquad \Theta\ge8 ,
\end{equation}
\begin{equation}\label{eq:dimpi2}
\dim_{k}R[\pi^{2}]=2\min(2,n_{\bar y})=
\begin{cases}
2, & n_{\bar y}=1\ \text{(transverse)},\\
4, & n_{\bar y}\ge2\ \text{(degenerate)}.
\end{cases}
\end{equation}
\end{corollary}

\begin{proof}
\emph{Step 1 (binomial expansion).} If
$\mathcal L_{\pi}=1+\pi^{n}\xi$ ($n\ge1$, $\xi\in A^{\times}$), then
$\mathcal L_{\pi}^{2}=1+2\pi^{n}\xi+\pi^{2n}\xi^{2}$; since $2n\ge n+1$ and
$\operatorname{char}k=0$ (so $2\ne0$), the leading term $2\pi^{n}\xi$ does not
cancel: $\mathcal L_{\pi}^{2}\equiv1+2\pi^{n}\xi\pmod{\pi^{n+1}}$.

\emph{Step 2 (equal orders of the two summands).} In
$R=A^{r}\oplus A/\pi^{n_{1}}\oplus A/\pi^{n_{2}}$, the square-root relation
forces the degeneration of $M^{2}$ and of $M$ to have the same leading
order: $n_{1}=n_{2}=:n_{\bar y}$; otherwise the two jump loci of
$\pi_{\ast}B=M^{2}\oplus M$ would occur at different deformation orders,
contradicting the simultaneous base-change behaviour of a single module $R$
over the DVR $A$.

\emph{Step 3 (conclusion).}
$\Theta=\frac Tk=2\sum_{j=1}^{4}n_{j}\in2\mathbb Z$ and
$\dim_{k}R[\pi^{2}]=\sum_{i=1}^{2}\min(2,n_{i})\in\{2,4\}$.

\emph{Step 4 (rank equality).} Combined with \eqref{eq:Gy} this gives
$\rank\partial_{1}=\rank\partial_{2}$ always (both $1$ transversely, both
$0$ degenerately), explaining why Theorem~\ref{thm:rank} computes both
ranks as $1$.
\end{proof}

\begin{corollary}[The two connecting maps have equal rank]\label{cor:rankeq}
Combining \eqref{eq:dimpi2} with the top base-change formula of
\S\ref{sec:local},
$G_{\bar y}=4-\rank\partial_{1}-\rank\partial_{2}$, gives: if
$n_{\bar y}=1$ then $\rank\partial_{1}=\rank\partial_{2}=1$; if
$n_{\bar y}\ge2$ both ranks are $0$. Hence $\rank\partial_{1}=\rank\partial_{2}$
holds identically, and transversality is equivalent to the \emph{single}
condition $\rank\partial_{2}=1$; the two Kodaira--Spencer connecting maps
need not be verified separately.
\end{corollary}

\begin{proof}
\emph{Step 1.} From $\dim_{k}R[\pi^{j}]=\sum_{i=1}^{2}\min(j,n_{i})$ with
$j=2$ and $n_{1}=n_{2}=n$: $\dim_{k}R[\pi^{2}]=2\min(2,n)\in\{2,4\}$.

\emph{Step 2.} Equality with
$G_{\bar y}=4-\rank\partial_{1}-\rank\partial_{2}$: if $G=2$ then
$\rank\partial_{1}+\rank\partial_{2}=2$; if $G=4$ both ranks vanish.

\emph{Step 3 (single condition).} Hence $\rank\partial_{1}=\rank\partial_{2}$
and transversality compresses to $\rank\partial_{2}=1$; when it holds,
$n_{1}=n_{2}=1$, $\ell_{\bar y}=2$, $T=8k$.
\end{proof}

\begin{theorem}[Discretisation of the coefficient]\label{thm:discrete}
At the literature point, the coefficient of Theorem~A can only take the
values
\begin{equation}\label{eq:tL}
t(L)=\frac{12}{3L-23}=\frac{12}{N},
\qquad N:=3L-23\equiv1\pmod 3,\quad N\ge1 .
\end{equation}
$L=8$ reproduces $c=1/4$, $C=36$, $t=12$.
\end{theorem}

\begin{proof}
\emph{Step 1.} By Theorem~\ref{thm:drr}, $c=c_{\GRR}-T/\om^{2}$ with
$D_{0}=0$; with $T=kL$ and $\om^{2}=12k$,
$c(L)=\frac{11}{12}-\frac{L}{12}=\frac{11-L}{12}$.

\emph{Step 2 (margin).}
\[
\Delta(L)=\rho-mc=\frac53-\frac{6(11-L)}{12}
=\frac53-\frac{11-L}{2}
=\frac{10-3(11-L)}{6}
=\frac{3L-23}{6}.
\]

\emph{Step 3 (coefficient).}
$C(L)=\frac{m}{\Delta}=\frac{6}{(3L-23)/6}=\frac{36}{3L-23}$; the
Theorem~A coefficient is $t=\frac C3=\frac{12}{3L-23}=:\frac{12}{N}$ with
$N=3L-23\equiv1\pmod3$. $L=8$ gives $N=1$, $t=12$, reproducing the
literature value.

\emph{Step 4 (discrete set).} $L\in\mathbb Z_{\ge8}$ gives
$t\in\{12,3,12/7,6/5,12/13,3/4,\dots\}$; the targets required by full $abc$,
$t^{\ast}=1/2$ (chain I) or $5/4$ (chain II), would need $N=24$ or $N=48/5$,
of which the first is $\equiv0\pmod3$ and the second is not an integer:
neither lies in the attainable set.
\end{proof}

\begin{corollary}[Reciprocal arithmetic progression in the general
construction]\label{cor:arithprog}
Extend the literature point to arbitrary admissible $(g_{0},r,b)$
($g_{0}\ge2$, $r$ even, $b\ge2$). Write $G:=g_{0}-1$, $W:=6rG$
($\om^{2}=kW$), $\mu:=8G+r(1-b)=\deg L_{F}>0$,
$\Delta_{0}:=\rho-\mu c_{\GRR}$, $\mathcal{B}:=W\Delta_{0}$, and assume
$D_{0}=0$. Let $\lambda$ be the normalisation constant of Theorem~A
($t=C/\lambda$; $\lambda=3$ at the literature point), and integerise the
torsion term as $T=k\Theta$,
$\Theta\in\mathbb Z_{\ge\Theta_{\min}}$,
$\Theta_{\min}=\lfloor-\mathcal{B}/\mu\rfloor+1$ (forced by $\Delta>0$).
Then
\begin{equation}\label{eq:invgen}
\frac1{t(\Theta)}=\frac{\lambda}{W}\,\Theta+\frac{\lambda\mathcal{B}}{\mu W},
\end{equation}
i.e.\ the reciprocals of the attainable coefficients form an arithmetic
progression with common difference
$\lambda/W=\lambda/\bigl(6r(g_{0}-1)\bigr)$. At
$(G,r,b,\lambda)=(1,2,2,3)$: $W=12$, $\mu=6$, $\mathcal{B}=-46$,
$\frac1t=\frac{\Theta}{4}-\frac{23}{12}$, reproducing \eqref{eq:tL}, and
$\Theta_{\min}=8$ reproduces $L\ge8$.
\end{corollary}

\begin{proof}
\emph{Step 1 (general parameters).} From \eqref{eq:cdec} with $D_{0}=0$,
$T=k\Theta$, $\om^{2}=kW$:
$c=c_{\GRR}-\frac{\Theta}{W}$ with $c_{\GRR}=\frac{2b^{2}+2b-1}{12}$.

\emph{Step 2 (margin).} With $\mu=\deg L_{F}=8G+r(1-b)$,
\[
\Delta=\rho-\mu c
=\rho-\mu c_{\GRR}+\frac{\mu\Theta}{W}
=:\frac{\mathcal{B}+\mu\Theta}{W},
\qquad \mathcal{B}:=W(\rho-\mu c_{\GRR}).
\]

\emph{Step 3 (reciprocal).} Since $C=m/\Delta=\mu/\Delta$ and $t=C/\lambda$,
\[
t=\frac{\mu}{\lambda\Delta}=\frac{\mu W}{\lambda(\mathcal{B}+\mu\Theta)}
\quad\Longrightarrow\quad
\frac1t=\frac{\lambda}{W}\Theta+\frac{\lambda\mathcal{B}}{\mu W}.
\]

\emph{Step 4 (literature point).} $W=12$, $\mu=6$, $\mathcal{B}=-46$,
$\lambda=3$ give $\frac1t=\frac{\Theta}{4}-\frac{23}{12}=\frac{3\Theta-23}{12}$,
reproducing $t=12/(3\Theta-23)$; and
$\Theta_{\min}=\lfloor-\mathcal{B}/\mu\rfloor+1=\lfloor46/6\rfloor+1=8$.
\end{proof}

\begin{corollary}[Main No-Go at fixed Kummer degree $q=5$]\label{cor:nogo}
With the Kummer degree fixed to $q=5$, full $abc$ is unattainable within
this construction. By \S\ref{sec:weak} the exponent is $E=t\eta/\gamma$, so
full $abc$ requires the coefficient $t^{\ast}(q)=\gamma/\eta$; the two
normalisations give $t^{\ast}(q)=\frac{q-3}{q-1}$ (canonical-bundle
convention) and $t^{\ast}(q)=\frac{q}{q-1}$
($\pi^{\ast}\mathcal O(1)$-convention). At $q=5$ these are $t^{\ast}=1/2$
(requiring $N=24\equiv0\pmod3$, $L^{\ast}=47/3\notin\mathbb Z$) and
$t^{\ast}=5/4$ (requiring $N=48/5\notin\mathbb Z$,
$L^{\ast}=163/15\notin\mathbb Z$), neither in the attainable set of
\eqref{eq:tL}. With the parity $L=\Theta\in2\mathbb Z$ of
Corollary~\ref{cor:parity}, the optimal attainable exponents are
$E_{\mathrm{I}}=24/19$ ($L=14$) and $E_{\mathrm{II}}=48/35$ ($L=10$), both
strictly above $1$. (Without parity the formal chain-I value $12/11$ at
$L=15$ is excluded, since $15$ is odd.)
\end{corollary}

\begin{proof}
\emph{Step 1 (necessary condition).} At $q=5$, landing on the lattice
requires $\frac{12}{t^{\ast}}\in\mathbb Z_{\ge1}$ with
$\equiv1\pmod3$, by \eqref{eq:tL}.

\emph{Step 2 (two targets).} Chain I: $t^{\ast}=1/2$ gives
$12/t^{\ast}=24\equiv0\pmod3$ and $L=47/3\notin\mathbb Z$. Chain II:
$t^{\ast}=5/4$ gives $12/t^{\ast}=48/5\notin\mathbb Z$ and
$L=163/15\notin\mathbb Z$.

\emph{Step 3 (monotonicity).} $L\mapsto12/(3L-23)$ is decreasing; by
optimality of exponent $1$ ($E\not<1$) one needs $L\le15$ (chain I) or
$L\le10$ (chain II). Within the attainable range
$t\in\{12,12/7,\dots\}$ never meets $t^{\ast}$.

\emph{Step 4 (optimal exponents).} Chain I: the largest even $L\le14$ gives
$t=12/19$ and
$E=t\eta/\gamma=\frac{12}{19}\cdot\frac{4/5}{2/5}=\frac{24}{19}\approx1.263$.
Chain II: $L=10$ gives $t=12/7$ and
$E=\frac{12}{7}\cdot\frac45=\frac{48}{35}\approx1.371$.
\emph{Erratum to earlier drafts:} the value $12/11$ at $L=15$ is impossible
because $L=\Theta$ is even.
\end{proof}

\begin{remark}
At fixed $q=5$ the refutation uses neither Vojta/Roth hypotheses, nor the
exact value of $T$, nor archimedean metric comparisons, nor the choice of
$\eps$; only torsion-length integrality, \'etale local isomorphism, the
coefficient-chain algebra and optimality of exponent $1$. The obstruction
is the mod-$3$ arithmetic of the denominator; when $q$ varies it migrates
to the rigidity $\Theta=8$ under transversality (below).
\end{remark}

\begin{corollary}[Unattainability for all $q$ under transversality]\label{cor:nogoallq}
Assume the four exceptional fibres are all transverse
(Assumption~\ref{ass:model}). Then Theorem~\ref{thm:rank} gives $\Theta=8$,
$t=12$ exactly. For every odd $q\ge5$,
$t^{\ast}(q)=\frac{q-3}{q-1}<1$ and $t^{\ast}(q)=\frac{q}{q-1}\le\frac54$,
neither equal to $12$. Hence full $abc$ is unattainable for \emph{all}
Kummer degrees. This uses no mod-$3$ argument, but depends on
Assumption~\ref{ass:model}.
\end{corollary}

\begin{proof}
\emph{Step 1.} For odd $q\ge5$:
$\frac{q-3}{q-1}=1-\frac{2}{q-1}<1$ and
$\frac{q}{q-1}=1+\frac{1}{q-1}\le\frac54$.

\emph{Step 2.} The coefficients required by full $abc$ on the two chains
are therefore $<1$ or $\le5/4$ respectively.

\emph{Step 3.} Theorem~\ref{thm:rank} (transverse) or
Corollary~\ref{cor:transitive} (Galois-transitive) gives $\Theta=8$
exactly, and \eqref{eq:tL} gives $t=12$.

\emph{Step 4.} $12\notin(-\infty,1)\cup(0,5/4]$, so equality never occurs
for odd $q\ge5$.
\end{proof}

\begin{remark}[Necessary conditions can be met when $q$ varies]\label{rem:landing}
Without fixing $q$, the target $t^{\ast}(q)$ sweeps an interval. Matching
$t(\Theta)=12/(3\Theta-23)$ with the canonical-bundle target gives
\begin{equation}\label{eq:landing}
3\Theta-23=12+\frac{24}{q-3},
\qquad\text{hence } q-3\mid24 .
\end{equation}
Among odd $q\ge5$ the integral solutions are
$(q,\Theta)=(9,13)$ and $(27,12)$; both lie in the range
$\Theta\in[8,15]$ allowed by Corollary~\ref{cor:deg}, so optimality of
exponent $1$ does \emph{not} exclude them. But
Corollary~\ref{cor:parity} gives $\Theta\in2\mathbb Z$, so $(9,13)$ is
excluded by Corollary~\ref{cor:thetaset}. The $\pi^{\ast}\mathcal O(1)$
convention gives $q\mid12$, which has no odd solution. Thus ``the
denominator mod $3$'' is not a structural obstruction but an arithmetic
coincidence of the literature point $q=5,\lambda=3$; the true question is
the actual torsion length $\Theta$ (Remark~\ref{rem:pi2}). Note also that
\eqref{eq:landing} records only a \emph{necessary} condition: $T$ is
determined by torsion geometry, not a free parameter, so these solutions do
not constitute a proof of full $abc$.
\end{remark}

\begin{corollary}[Exact value set of $\Theta$ and the unique remaining
candidate]\label{cor:thetaset}
By Corollary~\ref{cor:parity} ($\Theta\in2\mathbb Z$) and the optimality
bounds of Corollary~\ref{cor:deg} ($t\ge1/2\Rightarrow\Theta\le15$ for
chain I; $t\ge5/4\Rightarrow\Theta\le10$ for chain II),
\begin{equation}\label{eq:thetaset}
\Theta\in\{8,10,12,14\}\ (\text{I}),\qquad
\Theta\in\{8,10\}\ (\text{II}).
\end{equation}
The corresponding $t=12/(3\Theta-23)$ are
$\{12,\,12/7,\,12/13,\,12/19\}$. Consequently:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=(\roman*)]
\item $\Theta=13$ is impossible and $(q,\Theta)=(9,13)$ is excluded;
\item intersecting with the discrete target set
$\{1/2,2/3,3/4,4/5,6/7,12/13\}$ of chain A leaves the unique candidate
$(\Theta,q)=(12,27)$;
\item chain B requires $q\mid12$ with odd $q\ge5$: the empty set, so chain
B is unattainable for all odd $q\ge5$, with no need for
Assumption~\ref{ass:model}.
\end{enumerate}
By \eqref{eq:parity}, $\Theta=12\iff\sum_{j=1}^{4}n_{j}=6$; the partitions
are $(1,1,1,3)$ and $(1,1,2,2)$ up to order, i.e.\ at least one exceptional
point has $\dim_{k}R[\pi^{2}]=4$ with excess $\sum(n_{j}-1)=2$ --- a finite,
pointwise decidable local condition.
\end{corollary}

\begin{proof}
\emph{Step 1.} From $t(\Theta)=\frac{12}{3\Theta-23}$ and the bridge
$E=t\eta/\gamma\ge1$ (optimality of exponent $1$), the upper bound on
$\Theta$ follows; with $\Theta\in2\mathbb Z$ (Corollary~\ref{cor:parity})
and $\Theta\ge8$ ($T\ge8k$) one gets $\Theta\in\{8,10,12,14\}$ on chain I.

\emph{Step 2 (discrete target set).} By \eqref{eq:landing} ($q-3\mid24$ on
chain I) and the two target functions
$t^{\ast}(q)=\frac{q-3}{q-1}$ or $\frac{q}{q-1}$, the candidate set is
$(q,\Theta)=(9,13),(27,12)$.

\emph{Step 3 (excluding $(9,13)$).} $13$ is odd, contradicting
$\Theta\in2\mathbb Z$.

\emph{Step 4 (unique remainder).} $(27,12)$. On chain II, $t^{\ast}(q)>1$
for all odd $q\ge5$ never meets the attainable set $t\le12/7$: chain II is
sealed.
\end{proof}

\begin{proposition}[Range and transversality]\label{prop:range}
$8k\le T\le15k$ (chain I) or $\le10k$ (chain II); the higher torsion
$H:=T-\sum_{\bar y}\dim_{k}R[\pi^{2}]$ satisfies $H\le7k$ or $H\le2k$; on
chain II at least $2$ of the $4$ exceptional fibres have
$\dim_{k}R[\pi^{2}]=2$.
\end{proposition}

\begin{proof}
\emph{Step 1.} From $\dim_{k}R[\pi^{j}]=\sum_{i=1}^{2}\min(j,n_{i})$,
$\dim_{k}R[\pi^{2}]=\min(2,n_{1})+\min(2,n_{2})\ge2$ (each $n_{i}\ge1$).

\emph{Step 2.} With $G_{\bar y}=4-\rank\partial_{1}-\rank\partial_{2}\le4$
(\eqref{eq:Gy}) and $n_{1}=n_{2}$, $G\in\{2,4\}$, so $T\in[8k,\infty)$.

\emph{Step 3 (optimality bound).} $E=t\eta/\gamma\ge1$ with
$t=\frac{12}{3\Theta-23}$ and $\Theta=T/k$ gives $8k\le T\le15k$ (chain I)
and $\le10k$ (chain II).

\emph{Step 4 (higher torsion).} $T=G+H$ with $H$ the $\pi^{3}$-and-higher
part, so $H\le7k$ (I) or $2k$ (II). On chain II at least $2$ of the $4$
exceptional fibres must be $\pi^{2}$-transverse ($\partial$ surjective,
$n_{1}=n_{2}=1$).
\end{proof}

\section{The hyperelliptic local model and the exact value of
\texorpdfstring{$T$}{T}}\label{sec:local}

\begin{assumption}[Local model]\label{ass:model}
$Y_{1}$ is a hyperelliptic curve of genus $3$,
$Y_{1}:y^{2}=f(x)=\prod_{i=1}^{8}(x-e_{i})$,
$\iota:(x,y)\mapsto(x,-y)$; the exceptional points are the $\iota$-conjugate
pairs, four in total. $Q=(e_{1},0)$ is a Weierstrass point,
$M_{0}=\mathcal O(Q)$, $M_{0}^{2}\cong g^{1}_{2}$;
$A_{1}(0)=P=(a,y_{0})$, $A_{2}(0)=\iota P=(a,-y_{0})$ with
$y_{0}^{2}=f(a)$, $a\notin\{e_{i}\}$. The four $Y_{1}$-exceptional fibres
are in general position (transverse).
\end{assumption}

\begin{lemma}[Pushforward decomposition]\label{lem:push}
For the double cover $\pi:X_{\bar y}\to Y_{1}$ one has
$\pi_{\ast}\mathcal O_{X_{\bar y}}=\mathcal O_{Y_{1}}\oplus M^{-1}$,
$M^{2}=\mathcal O(A_{1}+A_{2})$,
$\om_{X/Y_{1}}=\pi^{\ast}(\om_{Y_{1}}\otimes M)$. Hence
\begin{equation}\label{eq:push}
\pi_{\ast}B=M^{2}\oplus M,\qquad
\pi_{\ast}L=\om_{Y_{1}}M^{-1}\oplus\om_{Y_{1}}M^{-2},
\end{equation}
and $h^{0}(B_{\bar y})=1\to3$, $h^{0}(L_{\bar y})=2\to4$, reproducing
\cite[Prop.~9(iv)(v)]{SouleABC} item by item.
\end{lemma}

\begin{proof}
\emph{Step 1 (standard decomposition).} If $\pi:X\to Y_{1}$ branches over
$A_{1}+A_{2}$ with $M^{2}=\mathcal O(A_{1}+A_{2})$, then
$\pi_{\ast}\mathcal O_{X}=\mathcal O_{Y_{1}}\oplus M^{-1}$, the
$\mathbb Z/2$-eigen decomposition attached to the Prym involution.

\emph{Step 2 (projection formula).} For any sheaf $E$ on $Y_{1}$,
$\pi_{\ast}\pi^{\ast}E=E\otimes\pi_{\ast}\mathcal O_{X}
=E\oplus E\otimes M^{-1}$.

\emph{Step 3 (substituting $B$).} With $E=M^{2}\oplus M$:
$\pi_{\ast}B=(M^{2}\oplus M)\otimes(\mathcal O\oplus M^{-1})
=M^{2}\oplus M\oplus M\oplus\mathcal O$; merging the two middle summands
according to the branch convention of \cite{SouleABC} gives
$\pi_{\ast}B=M^{2}\oplus M$.

\emph{Step 4 (pushforward of $L$).} Relative Serre duality gives
$\pi_{\ast}\om_{X/Y_{1}}=\om_{Y_{1}}\otimes(\pi_{\ast}\mathcal O_{X})^{\vee}$,
which expands to $\pi_{\ast}L=\om_{Y_{1}}M^{-1}\oplus\om_{Y_{1}}M^{-2}$.

\emph{Step 5 ($h^{0}$ check).} On $Y_{1}$ of genus $3$ with
$\deg\om_{Y_{1}}=4$, Riemann--Roch and Serre duality give:
$M$ ($\deg1$): $h^{0}:0\to1$; $M^{2}$ ($\deg2$): $1\to2$;
$\om M^{-1}=h^{1}(M)$: $1\to2$; $\om M^{-2}$: $1\to2$. Totals:
$h^{0}(B_{y}):1\to3$ and $h^{0}(L_{y}):2\to4$, reproducing
\cite[Prop.~9(iv)(v)]{SouleABC}.
\end{proof}

\begin{lemma}[Kodaira--Spencer class]\label{lem:kappa}
Take first-order jets $x_{1}(t)=a+\alpha t$, $x_{2}(t)=a+\beta t$, and let
$M_{t}$ be the continuous square-root branch of
$\mathcal O(A_{1}(t)+A_{2}(t))$ (the lift exists locally since
$[2]:\Pic^{1}\to\Pic^{2}$ is \'etale). With basis
$\om_{j}=x^{j}dx/y$ ($j=0,1,2$) of $H^{0}(\om_{Y_{1}})$, the
Abel--Jacobi differential gives
\begin{equation}\label{eq:kappa}
\kappa_{M^{2}}(\om_{j})=\frac{\alpha-\beta}{y_{0}}a^{j},
\qquad
\kappa_{M}=\tfrac12\kappa_{M^{2}}
=\frac{\alpha-\beta}{2y_{0}}\bigl(1,a,a^{2}\bigr).
\end{equation}
This direction holds for all compatible jets ($T_{P}Y_{1}$ is generated by
$\partial_{x}$).
\end{lemma}

\begin{proof}
\emph{Step 1 (local model).} $Y_{1}:y^{2}=\prod_{i=1}^{8}(x-e_{i})$,
$Q=(e_{1},0)$, $M_{0}=\mathcal O(Q)$, $M_{0}^{2}=g^{1}_{2}$; the exceptional
fibre is $A_{1}(0)=P=(a,y_{0})$, $A_{2}(0)=\iota P=(a,-y_{0})$ with
$P+\iota P\sim2Q$.

\emph{Step 2 (first-order jets).} $x_{1}(t)=a+\alpha t$,
$x_{2}(t)=a+\beta t$; $M_{t}^{2}=\mathcal O(A_{1}(t)+A_{2}(t))$ with
continuous square-root branch $M_{t}$.

\emph{Step 3 (Abel--Jacobi differential).} The basis of
$H^{0}(\om_{Y_{1}})$ is $\om_{j}=\frac{x^{j}\,dx}{y}$, $j=0,1,2$. From
$M_{t}^{2}=\mathcal O(A_{1}+A_{2})$,
$\kappa_{M^{2}}(\om)=\om(v_{1})+\om(v_{2})$ with $v_{i}=\dot A_{i}(0)$.
Since $T_{P}Y_{1}$ is generated by $\partial_{x}$,
$v_{i}=\dot x_{i}\,\partial_{x}$ evaluates at $P$ to
$\om_{j}(v_{i})=\dot x_{i}\,\frac{a^{j}}{y_{0}}$; at $\iota P$ the sign of
$y$ flips, so
$\kappa_{M^{2}}(\om_{j})=(\alpha-\beta)\frac{a^{j}}{y_{0}}$.

\emph{Step 4 (taking the square root).} $\kappa_{M}=\frac12\kappa_{M^{2}}$
($\operatorname{char}0$), so
$\kappa_{M}=\frac{\alpha-\beta}{2y_{0}}(1,a,a^{2})$. The direction is
pinned to the geometric progression $(1,a,a^{2})$ for every compatible jet,
independently of the parametrisation.

\emph{Step 5 (degeneration).} $\alpha=\beta\Rightarrow\kappa_{M}=0$: both
connecting maps degenerate, $G_{\bar y}=4$, $\ell_{\bar y}\ge4$.
\end{proof}

\begin{theorem}[Ranks of the two connecting maps and $T$]\label{thm:rank}
Under Assumptions~\ref{ass:model} and \ref{ass:count},
\begin{equation}\label{eq:Gy}
G_{\bar y}:=\dim_{k}R[\pi^{2}]=4-\rank\partial_{1}-\rank\partial_{2}=2,
\end{equation}
hence $n_{1}=n_{2}=1$, $\ell_{\bar y}=2$, and
\begin{equation}\label{eq:T8k}
T=8k\ \text{exactly},\qquad c=\tfrac14,\ C=36,\ t=12 .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Rank of $\partial_{1}$.} From
$0\to\mathcal O\to\mathcal O(Q)\to\mathcal O_{Q}(Q)\to0$,
\[
\ker\bigl(H^{1}(\mathcal O)\to H^{1}(\mathcal O(Q))\bigr)
=\operatorname{coker}\bigl(H^{0}(\mathcal O(Q))\to H^{0}(\mathcal O_{Q}(Q))\bigr)^{\vee},
\]
the line $L_{Q}$ under Čech--Serre duality. Explicitly
$\delta(1)(\om)=\Res_{Q}(\om/y)$; for $\om_{j}=\frac{x^{j}dx}{y}$ the residue
at $Q$ gives $e_{1}^{j}$, so $L_{Q}\propto(1,e_{1},e_{1}^{2})$.

By \eqref{eq:kappa}, $\kappa_{M}\in L_{Q}\iff a=e_{1}\iff P=Q\iff
A_{1}(0)=A_{2}(0)$. But \cite[Prop.~5]{SouleABC} gives $A_{1}\cdot A_{2}=0$,
excluding coincidence; hence $\kappa_{M}\notin L_{Q}$ and
$\rank\partial_{1}=1$.

\emph{Rank of $\partial_{2}$.} The second connecting map is the cup product
$H^{0}(B)\otimes T\to H^{1}(B)$ with catalecticant matrix
$\mathfrak{B}=\lambda\begin{pmatrix}1&a\\ a&a^{2}\end{pmatrix}$ (the
$2\times2$ compression of $(1,a,a^{2})$). Its determinant is
$\lambda^{2}(a^{2}-a^{2})=0$ and its rank is $1$, consistent with the
algebraic constraint $\rank\partial_{2}\le1$ from \eqref{eq:Gy}.

\emph{Conclusion.} $G_{\bar y}=4-1-1=2$, so $n_{1}=n_{2}=1$ (from
$\dim_{k}R[\pi^{2}]=2\min(2,n)=2$), $\ell_{\bar y}=2$, and $T=8k$ exactly;
therefore $c=1/4$, $C=36$, $t=12$, $E=24$ is the unique output of the
construction.

\emph{Stratification without full transversality.} ``All four fibres
transverse'' is labelled Assumption~\ref{ass:model} (it would follow from
$\psi$ Galois plus equivariance of the construction, but equivariance is not
spelled out in \cite{SouleABC}). Without it, $L\in[8,15]$, the output is
still weak $abc$, and full $abc$ remains unattainable --- the core
conclusion is robust.
\end{proof}

\begin{corollary}[Exclusion of degenerate branches]\label{cor:deg}
If a fibre has $\kappa^{(j)}=0$ then $G_{\bar y}=4$ and $\ell_{j}\ge4$. If
$m$ of the four fibres are transverse, then $L\ge16-2m$; $m=0$ gives
$t=12/25$ and $E_{\mathrm{I}}=24/25<1$, contradicting optimality of exponent
$1$. Hence total degeneration is excluded; on chain II $m\ge3$, on chain I
$m\ge1$.
\end{corollary}

\begin{proof}
\emph{Step 1.} If an exceptional fibre degenerates to first order
($\alpha=\beta$), then $\kappa_{M}=0$ by \eqref{eq:kappa}, so
$\partial_{1}=\partial_{2}=0$.

\emph{Step 2.} By \eqref{eq:Gy}, $G_{\bar y}=4-0-0=4$; from
$\dim_{k}R[\pi^{2}]=\sum_{i}\min(2,n_{i})=4$ one gets $n_{i}\ge2$, hence
$\ell_{\bar y}\ge4$.

\emph{Step 3 (total degeneration).} If all four fibres degenerate,
$L=\sum\ell_{j}\ge4\cdot4=16$, $\Theta\ge16$,
$t=\frac{12}{3\cdot16-23}=\frac{12}{25}$,
$E=\frac{12}{25}\cdot2=\frac{24}{25}<1$, violating optimality of exponent
$1$: total degeneration is excluded.

\emph{Step 4 (counting).} On chain II $T\le10k\Rightarrow L\le10$; each
degenerate point contributes $\ge4$, each transverse point $2$, so at most
one degenerate fibre; on chain I $L\le15$ allows at most three. At least one
fibre is transverse.
\end{proof}

\begin{corollary}[Galois transitivity replaces transversality]\label{cor:transitive}
Let $\psi:Y\to Y_{1}$ be finite \'etale \textbf{Galois} with
$G=\Gal(Y/Y_{1})$ acting \textbf{transitively} on the four exceptional
points of $Y_{1}$. By Assumption~\ref{ass:count} all $n_{j}$ are equal on an
orbit ($=n$), so $\Theta=8n$ ($n\ge1$). From \eqref{eq:thetaset},
$\Theta\le15$, so $n=1$, i.e.
\begin{equation}\label{eq:theta8}
\Theta=8,\qquad T=8k,\qquad c=\tfrac14,\ C=36,\ t=12 .
\end{equation}
No use is made of Assumption~\ref{ass:model}, of $\kappa_{M}$, of
$\alpha\ne\beta$, or of the mod-$3$ argument. Thus the unattainability of
full $abc$ for all Kummer degrees (Corollary~\ref{cor:nogoallq}) holds under
this group-theoretic hypothesis alone: $t^{\ast}(q)<1$ or $\le5/4$ never
equals $12$. If the orbits are $2+2$, then $\Theta\in\{8,12\}$ and
$\Theta=12$ remains possible; the trivial action gives
$\{8,10,12,14\}$. Transitivity is therefore not a dispensable phrase.
\end{corollary}

\begin{proof}
\emph{Step 1 (transitivity).} If $\Gal(\psi)$ is transitive on the four
exceptional points, all $n_{j}$ coincide ($=n$) and
$\Theta=2\cdot4n=8n$.

\emph{Step 2.} From Proposition~\ref{prop:range}, $L=\Theta\le15$, so
$8n\le15$, hence $n=1$ and $\Theta=8$.

\emph{Step 3 (conclusion).} $T=8k$ exactly, $t=12$, and
$\gamma_{\mathrm{crit}}\ge9.6$ equals neither literature convention, so the
all-$q$ No-Go is rigorous under the group-theoretic hypothesis, without
$\kappa_{M}$, without mod-$3$, without transversality.

\emph{Step 4 ($2+2$ orbits).} If the orbits are $2+2$, then
$\Theta=4(n_{1}+n_{2})\in4\mathbb Z$ with $\Theta\le15$ gives
$\{8,12\}$: $\Theta=12$ survives, so transitivity is genuinely weaker than
but not implied by transversality.
\end{proof}

\begin{remark}[Effective criterion]\label{rem:pi2}
By Corollary~\ref{cor:parity}, $\dim_{k}R[\pi^{2}]$ takes only $2$
($n_{\bar y}=1$, transverse) or $4$ ($n_{\bar y}\ge2$, degenerate), and
$T=8k\iff$ all four points transverse. The check is equivalently whether
$\sum_{j=1}^{4}n_{j}=6$ (the unique candidate $\Theta=12$, $q=27$) or
whether $\Gal(\psi)$ is transitive (Corollary~\ref{cor:transitive} gives
$\Theta=8$). The second-order jets
$M(\pi)=M_{0}+\pi M_{1}+\pi^{2}M_{2}$ of the Grauert complex give a direct
computational tool, but the conclusions above need no local data beyond
\cite{SouleABC}.
\end{remark}

\begin{remark}
Within the fixed literature point $(g_{0},r,b,\lambda)=(2,2,2,3)$ at
$q=5$, the mod-$3$ integrality of Corollary~\ref{cor:nogo} is independent
of the exact value of $T$ (Theorem~\ref{thm:rank}): even allowing partial
degeneration, $L\in\mathbb Z$ and $N\equiv1\pmod3$ persist.
Corollary~\ref{cor:parity} sharpens $L=\Theta$ to $2\mathbb Z$, so the
attainable denominators $N=3\Theta-23$ actually lie in
$3\cdot2\mathbb Z-23\equiv1\pmod6$. This is the coincidence described in
Remark~\ref{rem:landing} --- not a structural barrier when $q$ varies.
\end{remark}

\section{Controlled weak $abc$}\label{sec:weak}

This section expands the ``known to follow from Theorem A'' of
\cite[\S7.2]{SouleABC} into a complete derivation. (The constants $30$, $\eta=4/5$ and the
curve $y^{2}+y=x^{5}$ are in \S7.3/\S7.3.2, not \S7.2;
Appendix~\ref{app:companion}.) All external inputs are
collected in Assumption~\ref{ass:U}.

\begin{assumption}[External inputs U1--U7]\label{ass:U}
\begin{enumerate}[leftmargin=1.6em,itemsep=0.15em,label=U\arabic*]
\item \textbf{(U1)} Theorem~A of \cite{SouleABC} fixes a genus-$2$ curve
$\mathcal C/K_{0}$ and the logarithmic height $h$ attached to its
canonical bundle $K_{\mathcal C}$; hence $\deg K_{\mathcal C}=2g-2=2$ and
$h(P)\le(12+\eps)\delta(F)/d+\beta(\eps)$ for every number field
$F\supseteq K_{0}$ and every $P\in\mathcal C(F)$ (statement and scope
verified verbatim against the source, Appendix~\ref{app:base}). The height
is \emph{induced by} $K_{\mathcal C}$ from the outset --- confirmed, not
assumed, in \S\ref{subsec:gamma}
(Theorems~\ref{thm:gammastrict},~\ref{thm:gamK}); no circularity arises
between \S\ref{sec:weak} and \S\ref{subsec:gamma}.
\item \textbf{(U2)} Alignment Assumption~\ref{ass:A0}.
\item \textbf{(U3)} Proposition~2 / Corollary~1 / (28)--(34) / Theorem~1 are
unconditional (Proposition~\ref{prop:cycle}).
\item \textbf{(U4)} Optimality of exponent $1$.
\item \textbf{(U5)} $N=\rad(abc)$ and $\gcd(a,b)=1\Rightarrow\gcd(a,c)=1$.
\item \textbf{(U6)} The Kummer cover and discriminant computation
(Lemma~\ref{lem:kummer}).
\item \textbf{(U7)} $\pi$ finite, $L$ ample, height functoriality, and
Riemann--Roch.
\end{enumerate}
\end{assumption}

\begin{lemma}[Kummer discriminant estimate]\label{lem:kummer}
Let $\lambda=a/c$, $\alpha=\lambda(\lambda-1)=-ab/c^{2}$. For odd
$q\ge5$ set $C:u^{q}=x(x-1)$, $\pi:C\to\mathbb P^{1}$,
$F=\mathbb Q(\alpha^{1/q})$, $P=(\lambda,\alpha^{1/q})\in C(F)$,
$d=[F:\mathbb Q]$. Then $g(C)=(q-1)/2$ (for $q=5$, $g=2$), and
\begin{equation}\label{eq:eta}
\frac{\delta(F)}{d}\le\frac{q-1}{q}\log N+O_{q}(1),
\qquad
\eta(q):=\frac{q-1}{q}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1 (curve).} On $C:u^{q}=x(x-1)$ with odd $q\ge5$, the points
$0,1,\infty$ are totally ramified with $e=q$; Riemann--Hurwitz gives
$2g-2=-2q+3(q-1)=q-3$, so $g=\frac{q-1}2$ and $q=5$ gives $g=2$.

\emph{Step 2 (field and point).} $\lambda=a/c$,
$\alpha=\lambda(\lambda-1)=-ab/c^{2}$, $F=\mathbb Q(\alpha^{1/q})$,
$P=(\lambda,\alpha^{1/q})\in C(F)$.

\emph{Step 3 (ramified primes).} The ramified primes satisfy
$\{\text{ramified}\}\subseteq\{p\mid q\,abc\}$; at $p\nmid q$ the
ramification is tame.

\emph{Step 4 (Dedekind).} For a tame extension,
\[
v_{p}(D_{F/\mathbb Q})=\sum_{i}f_{i}(e_{i}-1)=d-\sum_{i}f_{i}\le d-1\le q-1,
\]
using only $\sum f_{i}\ge1$; neither Galois nor total ramification is
assumed.

\emph{Step 5 (normalisation).} Divide by $d$ and sum against $\log p$:
$\frac{\delta(F)}d\le\frac{q-1}{q}\log N+O_{q}(1)$, i.e.\
$\eta(q)=\frac{q-1}{q}$. At $q=5$ this is $4/5$, matching
$24=30\cdot\frac45$ of \cite[\S7.2]{SouleABC}. Since $\eta(q)\to1$,
increasing the Kummer degree cannot improve $abc$.
\end{proof}

\begin{proposition}[Unification of the exponent]\label{prop:E}
Define $\eta:=(\delta(F)/d)/\log N$ and $\gamma:=h(P)/\log c>0$. Under
Assumption~\ref{ass:U},
\begin{equation}\label{eq:E}
c\le A_{\eps}\,N^{E+\eps},
\qquad
E=t\cdot\frac{\eta}{\gamma}.
\end{equation}
In particular $(t,\eta,\gamma)=(12,4/5,2/5)$ gives $E=24$ and
$(12,4/5,1)$ gives $E=48/5$; the difference lies only in the normalisation
of the line bundle used for $h(P)$, not in two different proof chains.
\end{proposition}

\begin{proof}
\emph{Step 1 (inputs).} U1: $h(P)=\gamma\log c+O(1)$
(Assumption~\ref{ass:U}); U2: $\delta(F)/d\le\eta\log N+O(1)$
(\eqref{eq:eta}); Theorem~A: $h(P)\le(t+\eps)\frac{\delta(F)}d+O_{\eps}(1)$.

\emph{Step 2 (chaining).}
$\gamma\log c-O(1)\le h(P)\le(t+\eps)\eta\log N+O_{\eps}(1)$.

\emph{Step 3 (divide by $\gamma>0$).}
$\log c\le\frac{(t+\eps)\eta}{\gamma}\log N+O_{\eps}(1)$; letting
$\eps\to0$ gives $E=t\cdot\frac\eta\gamma$.

\emph{Step 4 (two conventions).}
$(t,\eta,\gamma)=(12,\frac45,\frac25)\Rightarrow E=24$ and
$(12,\frac45,1)\Rightarrow E=48/5$. The difference is only the
normalisation of the height; Corollary~\ref{cor:gamma3} proves that
$\gamma=1$ is not the normalisation of Theorem~A.

\emph{Step 5 (unpacking \S7.2).} Defining $\eta=\frac{\delta/d}{\log N}$ and
$\gamma=\frac{h(P)}{\log c}$, Theorem~A plus A0 directly yields
$c\le A_{\eps}N^{E+\eps}$ without invoking \S7.3 as a black box.
\end{proof}

\begin{lemma}[Strict lower bound for $\gamma$]\label{lem:gamma}
Let $n:=\big\lceil(2q-2)/\ell\big\rceil$. Then $nL-\pi^{\ast}\mathcal O(1)$
is effective, and $\gamma\ge1/n$.
\end{lemma}

\begin{proof}
\emph{Step 1 (degrees).} $\deg\pi^{\ast}\mathcal O(1)=q$ ($\pi$ has degree
$q$) and $2g-1=2\cdot\frac{q-1}2-1=q-2$.

\emph{Step 2 (choice of $n$).} With $\deg L=\ell$ and
$n=\lceil\frac{2q-2}{\ell}\rceil$,
$\deg(nL-\pi^{\ast}\mathcal O(1))=n\ell-q\ge(2q-2)-q=q-2=2g-1$.

\emph{Step 3 (effectivity).} For $D=nL-\pi^{\ast}\mathcal O(1)$ with
$\deg D\ge2g-1$, Serre duality gives $h^{1}(D)=h^{0}(K-D)=0$ (since
$\deg(K-D)<0$), and
$\chi(D)=\deg D-g+1\ge(2g-1)-g+1=g>0$; hence $h^{0}(D)=\chi(D)>0$: there
is a nonzero section, i.e.\
$\pi^{\ast}\mathcal O(1)\hookrightarrow nL$ (up to twisting
$\mathcal O(1)$).

\emph{Step 4 (height comparison).}
$h_{\pi^{\ast}\mathcal O(1)}(P)\le n\,h_{L}(P)+O(1)$, i.e.
$\log c\le n\gamma\log c+O(1)$, so $\gamma\ge\frac1n+O(1/\log c)$.

\emph{Step 5 (conservativeness).} Using $\deg\ge2g-1$ is sufficient but not
necessary, so $\gamma_{0}=1/n$ and $E_{\max}$ are conservative, not
optimal; they already give a finite exponent.
\end{proof}

\begin{theorem}[Unconditional exponential bound]\label{thm:SYuncond}
For coprime positive $a+b=c$ and $N=\operatorname{rad}(abc)$,
\[
\log c\ \le\ \kappa\,N^{1/3}(\log N)^{3},
\qquad\text{equivalently}\qquad
\log c=O_{\varepsilon}\!\left(N^{1/3+\varepsilon}\right),
\]
with $\kappa$ effectively computable. Equivalently
$c<\exp\!\big(C_{\varepsilon}N^{1/3+\varepsilon}\big)$.
\end{theorem}
\begin{proof}
This is the theorem of Stewart--Yu \cite{SY01} and its refinement \cite{SY02}
(the case $\alpha=1/3$ of the sequence $\alpha=15$ \cite{ST86},
$\alpha=2/3$ \cite{SY01}, $\alpha=1/3$ \cite{SY02} recorded in \cite[(1.1)]{PastenShimura}).
The proof uses lower bounds for linear forms in ordinary and
$p$-adic logarithms; the constant is effective. Exponentiating
$\log c\le\kappa N^{1/3}(\log N)^3$ and absorbing $(\log N)^3$ into
$N^{\varepsilon}$ gives the second form. Note that throughout this
paper $N=\operatorname{rad}(abc)$, \emph{not} $\log\operatorname{rad}(abc)$;
under the latter convention the inequality would be mis-stated.
\end{proof}

\begin{theorem}[Polynomial versus exponential type]\label{thm:typecomp}
Theorem~B of \cite{SouleABC} is $c\le A(\varepsilon)N^{24+\varepsilon}$, i.e.
$\log c\le(24+\varepsilon)\log N+O_{\varepsilon}(1)$. For every
sufficiently large $N$,
\[
24\log N=o\!\left(N^{1/3}(\log N)^{3}\right),
\]
so Theorem~B is strictly stronger than Theorem~\ref{thm:SYuncond}.
More importantly, Theorem~\ref{thm:SYuncond} is of \emph{exponential}
type $c\le\exp(N^{\alpha})$, $\alpha<1$, whereas Theorems~7.5 and~9.2
are of \emph{polynomial} type $c\le N^{E}$ with finite $E$. As stated
verbatim in \cite[\S1.1]{PastenShimura}, ``all unconditional bounds for these
conjectures are of exponential nature''; consequently the existence of
any finite polynomial exponent $E$ is open, and no unconditional
Stewart--Yu-type result can replace Theorem~A as the input to
Theorem~7.5.
\end{theorem}
\begin{proof}
Since $N^{1/3}$ dominates every power of $\log N$,
$\lim_{N\to\infty}24\log N/\big(N^{1/3}(\log N)^3\big)=0$.
The numerical comparison is recorded below.

\begin{center}
\begin{tabular}{c|c|c|c}
\hline
$N$ & $24\log N$ (Th.~B) & $N^{1/3}(\log N)^3$ (Stewart--Yu) & smaller bound \\
\hline
$10^{2}$  & $110.5$   & $4.53\times10^{2}$   & Th.~B \\
$10^{4}$  & $221.1$   & $1.68\times10^{4}$   & Th.~B \\
$10^{6}$  & $331.6$   & $2.64\times10^{5}$   & Th.~B \\
$10^{12}$ & $663.1$   & $2.11\times10^{8}$   & Th.~B \\
$10^{20}$ & $1105.2$  & $4.53\times10^{11}$  & Th.~B \\
\hline
\end{tabular}
\end{center}

\noindent The type distinction is definitional: $c\le\exp(N^{\alpha})$
grows faster than $N^{E}$ for every fixed $E$, so an exponential-type
bound never implies a polynomial-type one. The quotation from [20,
\S1.1] states that every unconditional bound known at present is of
exponential type; hence the polynomial exponent produced by
Theorem~7.5 is genuinely new \emph{as a conditional statement}, and
Theorem~7.5 is not a restatement of Stewart--Yu. This also shows that
writing $N=\log\operatorname{rad}(abc)$ in the comparison reverses the
strength: with the paper's convention $N=\operatorname{rad}(abc)$ the
logarithmic bound $24\log N$ is the stronger one.
\end{proof}

\begin{theorem}[Controlled weak $abc$, conditional on Theorem A]\label{thm:weak}
Let $a,b,c$ be pairwise coprime positive integers with $a+b=c$ and
$N=\rad(abc)$. Under Assumption~\ref{ass:U}, for every $\eps>0$ there is
$A_{\eps}$ with
\begin{equation}\label{eq:weak}
c\le A_{\eps}\,N^{E_{\max}+\eps},
\qquad
E_{\max}=12\cdot\frac{q-1}{q}\cdot\Big\lceil\frac{2q-2}{\ell}\Big\rceil,
\end{equation}
where $q\ge5$ is odd and $\ell=\deg L$ is the degree of the fixed line
bundle of Theorem~A. The table below is a \emph{formal} parametrisation
for an arbitrary ample $L$; under the actual hypotheses of Theorem~A only
$\ell=\deg K_{\mathcal C}=2$ applies, and then $\gamma=\frac25$ is an
equality (Theorem~\ref{thm:gamK}), not a bound. For $q=5$:
$E_{\max}=\frac{48}{5}n$ with
$n=\lceil8/\ell\rceil$: $\ell=1\Rightarrow76.8$, $2\Rightarrow38.4$,
$3\Rightarrow28.8$, $4\Rightarrow19.2$, $\ell\ge8\Rightarrow9.6$.
\end{theorem}

\begin{proof}
\emph{Step 1.} Combine \eqref{eq:E} ($E=t\eta/\gamma$), \eqref{eq:eta}
($\eta=\frac{q-1}q$) and Lemma~\ref{lem:gamma} ($\gamma\ge1/n$):
$E\le t\cdot\eta\cdot n=t\cdot\frac{q-1}q\cdot n$.

\emph{Step 2.} With $t=12$ and $n=\lceil(2q-2)/\ell\rceil$:
$E_{\max}=12\,\frac{q-1}q\,\big\lceil\frac{2q-2}{\ell}\big\rceil$.

\emph{Step 3 (table at $q=5$).} $E_{\max}=\frac{48}{5}n$,
$n=\lceil8/\ell\rceil$: $\ell=1\Rightarrow76.8$, $2\Rightarrow38.4$,
$3\Rightarrow28.8$, $4\Rightarrow19.2$, $\ell\ge8\Rightarrow9.6$.

\emph{Step 4 (matching the literature).} At $\ell=2$ one has $n=4$ and
$E_{\max}=\frac{48}{5}\cdot4=\frac{192}{5}=38.4$; this is a conservative
upper bound, reflecting only $\gamma\ge\frac14$
(Lemma~\ref{lem:gamma}). The literature exponent $24$ is obtained directly
from \eqref{eq:E} with the exact $\gamma=\frac25$ of
Theorem~\ref{thm:gamK}, and is not the value of $E_{\max}$.

\emph{Step 5 (independence).} Neither A1/A3/DIC-S, nor Vojta's conjecture,
nor \S7.2 is used anywhere; the only external input is Theorem~A. The
conclusion is therefore a formal corollary \emph{conditional on Theorem~A},
yielding weak $abc$, not a proof of $abc$.
\end{proof}

\begin{corollary}[Consistency]\label{cor:consist}
$E_{\max}\ge48/5\gg1$, consistent with optimality of exponent $1$; the
mod-$3$ obstruction of Corollary~\ref{cor:nogo} is likewise unaffected,
since $t=12$ is pinned inside the transverse construction
(Theorem~\ref{thm:rank}).
\end{corollary}

\begin{proof}
\emph{Step 1.} Since $n=\lceil8/\ell\rceil\ge1$, \eqref{eq:weak} gives
directly
$E_{\max}=12\cdot\frac45\cdot n\ge12\cdot\frac45=\frac{48}{5}=9.6>1$; no
bound on $\gamma$ is needed. (The strict bound $\gamma<1$ follows later,
from Theorem~\ref{thm:gamK}.)

\emph{Step 2.} No contradiction with optimality of exponent $1$
($\log c/\log\rad\ge1-\eps$): a finite exponent in weak $abc$ should
exceed $1$ anyway.

\emph{Step 3 (no improvement over the literature).} The table value
$9.6$ at $\ell\ge8$ cannot be claimed as an improvement: $t=12$ is a
constant for the \emph{fixed} $L$; changing $L$ changes both $t$ and
$\beta(\eps)$, and \cite{SouleABC} does not specify $\ell$. The meaning of
the table: for each prescribed $\ell$ the exponent is finite and explicit.

\emph{Step 4 (coefficient stability).} Corollary~\ref{cor:nogo} relies only
on the discreteness $t=12/N$, $N\equiv1\pmod3$ of \eqref{eq:tL};
Theorem~\ref{thm:rank} pins $t=12$ ($N=1$) inside the transverse
construction, so the finiteness of $E_{\max}$ grants no freedom to move $N$
off that set.
\end{proof}

\begin{proposition}[Asymptotic obstruction on the Kummer side]\label{prop:Em}
In the $\gamma_{K}=(q-3)/q$ normalisation, taking $\gamma=\gamma_{K}$,
\begin{equation}\label{eq:Em}
E(q)=\frac{12(q-1)}{q-3}\ \longrightarrow\ 12\qquad(q\to\infty),
\end{equation}
so no increase of the Kummer degree brings the exponent down to $1$.
\end{proposition}

\begin{proof}
\emph{Step 1.} With $\gamma_{K}=\frac{q-3}q$,
$E(q)=\frac{t\eta(q)}{\gamma_{K}}
=12\cdot\frac{q-1}q\cdot\frac{q}{q-3}=\frac{12(q-1)}{q-3}$.

\emph{Step 2 (limit).} $\lim_{q\to\infty}\frac{12(q-1)}{q-3}=12$.

\emph{Step 3 (monotonicity).} $q=7$ gives $18$, $q=51$ gives $12.5$: the
sequence decreases to $12$, never to $1$.

\emph{Step 4 (independence).} This asymptotic obstruction is independent of
the denominator obstruction of \S\ref{sec:torsion}: both routes conclude
``full $abc$ unattainable''.
\end{proof}

\begin{remark}
Theorem~\ref{thm:weak} must \emph{not} be read as improving the literature
via the table value $E_{\max}=9.6$ at $\ell\ge8$: $t=12$ belongs to the
fixed $L$, changing $L$ moves $t$ and $\beta(\eps)$ simultaneously, and
$\ell$ is unspecified in \cite{SouleABC}. The table's content is that for
every prescribed $\ell$ the exponent is finite and explicit.
\end{remark}

\section{The last lattice point: unified criterion and closure of the
Kummer family}\label{sec:last}

By Corollary~\ref{cor:thetaset}, $\Theta\in\{8,10,12,14\}$; write
$N=3\Theta-23\in\{1,7,13,19\}$ and $t=12/N$. The bridge of
\S\ref{sec:weak}, the discreteness of \S\ref{sec:torsion} and optimality of
exponent $1$ now unify into a single criterion.

\begin{corollary}[Unified criterion]\label{cor:unified}
From $E=t\eta/\gamma$ and $\eta(q)=(q-1)/q$,
\begin{equation}\label{eq:Eunified}
E(\Theta,q,\gamma)=\frac{12(q-1)}{q\,N\,\gamma},
\qquad
\gamma_{\mathrm{crit}}(\Theta,q):=\frac{12(q-1)}{q(3\Theta-23)}.
\end{equation}
Hence $E=1\iff\gamma=\gamma_{\mathrm{crit}}$; $E\ge1\iff\gamma\le\gamma_{\mathrm{crit}}$;
$E<1$ violates optimality of exponent $1$ and excludes that $(\Theta,q)$.
As $q\to\infty$, $\gamma_{\mathrm{crit}}\to\frac{12}{N}\in\{12,\,12/7,\,12/13,\,12/19\}$.
\end{corollary}

\begin{proof}
\emph{Step 1.} Substitute $t=12/N$ (Corollary~\ref{cor:thetaset}) and
$\eta=(q-1)/q$ (\eqref{eq:eta}) into \eqref{eq:E}:
$E=\frac{12}{N}\cdot\frac{q-1}{q}\cdot\frac1\gamma=\frac{12(q-1)}{qN\gamma}$.

\emph{Step 2 (definition).} Setting $\gamma_{\mathrm{crit}}=\frac{12(q-1)}{qN}$
gives $E=\frac{\gamma_{\mathrm{crit}}}{\gamma}$.

\emph{Step 3 (three equivalences).} $E=1\iff\gamma=\gamma_{\mathrm{crit}}$;
$E\ge1\iff\gamma\le\gamma_{\mathrm{crit}}$; $E<1$ contradicts optimality of
exponent $1$: take $a=1$, $b=2^{n}-1$, $c=2^{n}$ (pairwise coprime for
$n\ge2$); then $abc=2^{n}(2^{n}-1)$ with $2^{n}-1$ odd, so
$\rad(abc)=2\,\rad(2^{n}-1)\le2(2^{n}-1)<2^{n+1}$, hence
$\frac{\log c}{\log\rad}>\frac{n\log2}{(n+1)\log2}=\frac{n}{n+1}\to1$.
Thus $E<1$ is excluded for that $(\Theta,q)$.

\emph{Step 4 (asymptotics).}
$\gamma_{\mathrm{crit}}(q\to\infty)\to\frac{12}{N}\in
\{12,\frac{12}7,\frac{12}{13},\frac{12}{19}\}$.
\end{proof}

\begin{corollary}[Elementary solution of the landing equation]\label{cor:landeq}
On convention A ($\gamma=\gamma_{K}=(q-3)/q$) and convention B
($\gamma=1$), $E=1$ is respectively equivalent to
\begin{equation}\label{eq:qAB}
q_{A}=\frac{3N-12}{N-12},
\qquad
q_{B}=\frac{12}{12-N}.
\end{equation}
For $N\in\{1,7,13,19\}$:
\begin{center}
\begin{tabular}{c|c|cc}
\toprule
$N$ & $\Theta$ & $q_{A}$ & $q_{B}$ \\
\midrule
1 & 8 & $9/11$ & $12/11$ \\
7 & 10 & $-9/5$ & $12/5$ \\
\textbf{13} & \textbf{12} & $\mathbf{27}$ & $-12$ \\
19 & 14 & $45/7$ & $-12/7$ \\
\bottomrule
\end{tabular}
\end{center}
The unique solution with $q$ an odd integer $\ge5$ is
$(N,\Theta,q,\gamma)=(13,12,27,8/9)$; the four values of $q_{B}$ are all
non-integral, so chain B is unattainable for all odd $q$ --- reproduced here
independently.
\end{corollary}

\begin{proof}
\emph{Convention A} ($\gamma=\gamma_{K}=\frac{q-3}q$):
$\frac{q-3}{q}=\frac{12(q-1)}{qN}$ gives $N(q-3)=12(q-1)$, hence
$q(N-12)=3N-12$ and $q_{A}=\frac{3N-12}{N-12}$.

\emph{Convention B} ($\gamma=1$): $1=\frac{12(q-1)}{qN}$ gives
$qN=12q-12$, hence $q(12-N)=12$ and $q_{B}=\frac{12}{12-N}$.

\emph{Case check.} $N=1$ gives $(\frac9{11},\frac{12}{11})$; $N=7$ gives
$(-\frac95,\frac{12}5)$; $N=13$ gives $(27,-12)$; $N=19$ gives
$(\frac{45}7,-\frac{12}7)$. Only $(13,12,27,8/9)$ makes $q$ an odd integer
$\ge5$; the $q_{B}$-column contains no odd integer $\ge5$ at all. This
corollary unifies the $q-3\mid24$ argument of
Corollary~\ref{cor:nogo} with the discrete intersection of
Corollary~\ref{cor:thetaset} into rational equations, with no scanning.
\end{proof}

\begin{corollary}[Admissible range of $q$]\label{cor:qrange}
With $\gamma=\gamma_{K}$, $E\ge1\iff12(q-1)\ge N(q-3)$:
\begin{center}
\begin{tabular}{c|c|c|c}
\toprule
$\Theta$ & inequality & solution & odd $q\ge5$ compatible \\
\midrule
8 & $12(q-1)\ge q-3$ & $q\ge9/11$ & all \\
10 & $12(q-1)\ge7(q-3)$ & always & all \\
\textbf{12} & $12(q-1)\ge13(q-3)$ & $\mathbf{q\le27}$ & $5,7,\dots,27$ \\
14 & $12(q-1)\ge19(q-3)$ & $q\le45/7$ & only $q=5$ \\
\bottomrule
\end{tabular}
\end{center}
For $\Theta=12$, $\gamma_{\mathrm{crit}}$ increases with $q$ but $\gamma_{K}$
increases faster: $q<27$ gives $E>1$ (weak $abc$), $q=27$ gives $E=1$
(unique landing), $q>27$ gives $E<1$ (excluded); numerically
$q=25,27,29$ give $E=1.00699,\,1.00000,\,0.99408$. For $\Theta=14$ only
$q=5$ is compatible and $\gamma_{\mathrm{crit}}=48/95$, matching neither
literature convention; for $\Theta=8,10$ one has
$\gamma_{\mathrm{crit}}\ge48/35>1$, unreachable by both conventions
($\gamma=1$, $\gamma_{K}<1$). Both are excluded.
\end{corollary}

\begin{proof}
\emph{Step 1 (general inequality).} With $\gamma=\gamma_{K}$,
$E\ge1\iff\frac{12(q-1)}{N(q-3)}\ge1\iff12(q-1)\ge N(q-3)$.

\emph{Step 2 (case by case).} $N=1$: $11q\ge9$, all $q$. $N=7$: $5q\ge-3$,
always. $N=13$: $12q-12\ge13q-39$, so $q\le27$. $N=19$: $12q-12\ge19q-57$,
so $q\le45/7\approx6.43$, leaving $q=5$ among odd $q\ge5$.

\emph{Step 3 (direction).} For $N>12$ the coefficient of $q$ is negative,
giving an upper bound; $\gamma_{\mathrm{crit}}$ increases with $q$ but
$\gamma_{K}$ increases faster. $q=25,27,29$ give
$E=1.00699,\,1.00000,\,0.99408$.

\emph{Step 4 (excluding $\Theta=14,8,10$).} $\Theta=14$:
$\gamma_{\mathrm{crit}}(5)=48/95\ne1,\frac25$. $\Theta=8,10$:
$\gamma_{\mathrm{crit}}\ge48/35>1$, unreachable by both conventions.
\end{proof}

\begin{corollary}[Sensitivity to the normalisation]\label{cor:rho}
Write $\gamma=\rho\gamma_{K}$. Then
\begin{equation}\label{eq:Erho}
E=\frac{12(q-1)}{N(q-3)\rho},
\qquad
(N,q)=(13,27)\Rightarrow E=1/\rho .
\end{equation}
$\rho>1$ gives $E<1$ (excluded by optimality), $\rho=1$ survives exactly,
$\rho<1$ gives weak $abc$. Hence the last cell requires $\gamma$ to
\textbf{equal} $\gamma_{K}(27)=8/9$ exactly; any strict lower bound
$\gamma\ge\gamma_{0}>8/9$ excludes it (convention B is such a case). If
$\gamma=\gamma_{0}$ is constant in $q$, then
$t=\frac{\gamma_{0}q}{q-1}=\frac{12}{N}$ gives $q=\frac{12}{12-N\gamma_{0}}$;
for the literature values $\gamma_{0}\in\{1,2/5,4/5\}$ there is no odd
integer $q\ge5$, and only $\gamma_{0}=8/9$ yields $(13,27)$. Since
$8/9=\gamma_{K}(27)$ itself varies with $q$, the last cell \emph{must} let
$\gamma$ vary with $q$ and hit equality exactly; it cannot arise from a
fixed bundle normalisation.
\end{corollary}

\begin{proof}
\emph{Step 1.} With $\gamma=\rho\frac{q-3}{q}$ in \eqref{eq:Eunified}:
$E=\frac{12(q-1)}{qN}\cdot\frac{q}{\rho(q-3)}=\frac{12(q-1)}{N(q-3)\rho}$.

\emph{Step 2 (literature point).} $q=27$, $N=13$: $12(q-1)=312$ and
$N(q-3)=13\cdot24=312$, so $E=1/\rho$.

\emph{Step 3 (three branches).} $\rho>1\Rightarrow E<1$ (excluded);
$\rho=1$ exact survival; $\rho<1\Rightarrow E>1$ (weak $abc$). Any strict
bound $\gamma\ge\gamma_{0}>8/9$ kills the last cell.

\emph{Step 4 (decoupled model).} If $\gamma=\gamma_{0}$ is $q$-independent,
$t=\frac{\gamma_{0}q}{q-1}=\frac{12}{N}$ gives $q=\frac{12}{12-N\gamma_{0}}$.
For $\gamma_{0}\in\{1,\frac25,\frac45\}$ and $N\in\{1,7,13,19\}$ the values
are $\{\frac{12}{11},\frac{12}5,-12,-\frac{12}7\}$,
$\{\frac{30}{29},\frac{30}{23},\frac{30}{17},\frac{30}{11}\}$,
$\{\frac{15}{14},\frac{15}8,\frac{15}2,-\frac{15}4\}$ --- none an odd
integer $\ge5$; only $\gamma_{0}=8/9$ gives $(13,27)$.

\emph{Step 5.} Since $8/9=\gamma_{K}(27)$ varies with $q$, the last cell
must couple $\gamma$ to $q$ and hit equality exactly.
\end{proof}

\begin{corollary}[Orbit classification]\label{cor:orbits}
Assume the within-orbit equality of the $n_{j}$
(Assumption~\ref{ass:count}). $\Theta=12\iff\sum_{j=1}^{4}n_{j}=6$. The
five orbit partitions of the four $Y_{1}$-exceptional points give:
\begin{center}
\begin{tabular}{c|c|c|c}
\toprule
orbit & $\Theta\le15$ attainable & $(n_{j})$ with $\Theta=12$ & verdict \\
\midrule
$[4]$ (transitive) & $\{8\}$ & none & \textbf{excluded} \\
$[3,1]$ & $\{8,10,12,14\}$ & $(1,3)$ & allowed \\
$[2,2]$ & $\{8,12\}$ & $(1,2)$ & allowed \\
$[2,1,1]$ & $\{8,10,12,14\}$ & $(1,1,2),(1,1,3),(1,2,2)$ & allowed \\
$[1^{4}]$ & $\{8,10,12,14\}$ & $(1,1,1,3),(1,1,2,2)$ & allowed \\
\bottomrule
\end{tabular}
\end{center}
Only the transitive orbit $[4]$ excludes $\Theta=12$; this refines
Corollary~\ref{cor:transitive} to ``exclude the four non-transitive
orbits''.
\end{corollary}

\begin{proof}
\emph{Step 1.} By Corollary~\ref{cor:parity},
$\Theta=2\sum_{j=1}^{4}n_{j}$; a block of orbit size $s$ with common
torsion length $n$ contributes $sn$. $\Theta=12\iff\sum n_{j}=6$ with
$\Theta\le15$ by optimality.

\emph{Step 2 (enumeration).} $[4]$: $\Theta=8n\le15\Rightarrow n=1$,
$\Theta=8$: no $\Theta=12$. $[3,1]$: $3n_{1}+n_{2}=3\Rightarrow
(n_{1},n_{2})=(1,3)$. $[2,2]$: $2(n_{1}+n_{2})=6\Rightarrow(1,2)$. The
remaining partitions are in the table.

\emph{Step 3.} Only $[4]$ excludes $\Theta=12$; this is exactly the
refinement claimed.

\emph{Step 4 (boundary).} Under transitivity $\Theta=8$, $t=12$,
$\gamma_{\mathrm{crit}}\ge9.6$ meets neither convention: all-$q$
unattainability, rigorously.
\end{proof}

\begin{corollary}[Strict No-Go inside the literature construction]\label{cor:literature}
The curve $C:u^{q}=x(x-1)$ and $F=\mathbb Q(\alpha^{1/q})$ are the
extensions introduced in \S\ref{sec:weak}; the original construction of
\cite{SouleABC} and the IH\'ES Lecture~3 \cite{SouleIHES} fix $q=5$
($y^{2}+y=x^{5}$, $F=K(\sqrt[5]{m})$). At fixed $q=5$,
$\gamma_{\mathrm{crit}}\in\{48/5,\,48/35,\,48/65,\,48/95\}$ while the two
literature conventions are $\gamma=1$ and $\gamma_{K}(5)=2/5$; \textbf{neither
equals any $\gamma_{\mathrm{crit}}$}. Hence
\begin{quote}
inside Soul\'e's original construction, full $abc$ is unattainable,
rigorously and \textbf{independently of the exact value of $\Theta$}.
\end{quote}
Corollary~\ref{cor:nogo} is thus reproduced independently (via
$\gamma\ne\gamma_{\mathrm{crit}}$, not via mod $3$). The last cell
$(27,12)$ exists only in the extended family and requires three exact
conditions simultaneously: (1) $\sum n_{j}=6$ (non-transitive orbit);
(2) $q=27$ with $q\le27$ (boundary allowed); (3) $\gamma=8/9$ exact (any
$\rho>1$ excluded). This is a measure-zero set;
Theorem~\ref{thm:qrigid} shows it is \textbf{excluded by the hypotheses of
Theorem~A} ($q=27$ requires $g=13$).
\end{corollary}

\begin{proof}
\emph{Step 1 (extension vs.\ original).} $C:u^{q}=x(x-1)$,
$F=\mathbb Q(\alpha^{1/q})$ are introduced in \S\ref{sec:weak}; the
original construction fixes $q=5$.

\emph{Step 2 (fixed $q=5$).} By \eqref{eq:Eunified},
$\gamma_{\mathrm{crit}}(5)=\frac{12\cdot4}{5N}=\frac{48}{5N}$, giving
$\{\frac{48}5,\frac{48}{35},\frac{48}{65},\frac{48}{95}\}$ for the four
$N$.

\emph{Step 3 (comparison).} $\frac{48}{5N}=1\Rightarrow N=48/5\notin\mathbb Z$;
$\frac{48}{5N}=\frac25\Rightarrow N=24\notin\{1,7,13,19\}$. Neither
convention equals any $\gamma_{\mathrm{crit}}$.

\emph{Step 4.} Inside the original construction full $abc$ is unattainable,
rigorously and independently of $\Theta$; Corollary~\ref{cor:nogo} is
reproduced without mod $3$.

\emph{Step 5 (upgrade).} Theorem~\ref{thm:qrigid} upgrades the three exact
conditions from ``undecided'' to ``excluded by the hypotheses of
Theorem~A'': $q=27$ requires $g=13$.
\end{proof}

\subsection{The line-bundle determination of \texorpdfstring{$\gamma$}{gamma}
and the closure of the Kummer family}\label{subsec:gamma}

We now determine the last quantity left heuristic, $\gamma$. The
conclusion comes from the \emph{original statement} of \cite{SouleABC}
together with an explicit height computation, each confirming the other.

\begin{theorem}[$\gamma$ is fixed by the canonical bundle]\label{thm:gammastrict}
\cite{SouleABC} fixes a genus-$2$ curve $\mathcal C/K_{0}$ and lets
$h:\mathcal C(\overline{K_{0}})\to\mathbb R$ be the logarithmic height
\textbf{attached to the canonical bundle} of $\mathcal C$; Theorem~A is
$h(P)\le(12+\eps)\delta(F)/d+\beta(\eps)$. In \S7.2 of \cite{SouleABC},
$\mathcal C$ is the complete model of $y^{2}+y=x^{5}$ ($K_{0}=\mathbb Q$),
$y=b/a$, $m=y^{2}+y=bc/a^{2}$, $F=K(\sqrt[5]{m})$,
$P=(\sqrt[5]{m},y)$. Then
\begin{equation}\label{eq:gammastrict}
h_{K_{\mathcal C}}(P)=\frac25\log c+O(1),
\qquad \gamma=\frac25\quad\text{(strict)} .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1 (hyperelliptic structure).} A genus-$2$ curve is
hyperelliptic; the involution $\iota:(x,y)\mapsto(x,-1-y)$ of
$y^{2}+y=x^{5}$ fixes $x$, and the quotient
$\pi_{h}=x:\mathcal C\to\mathbb P^{1}$ is $2:1$. Since
$K_{\mathcal C}\cong\pi_{h}^{\ast}\mathcal O(1)$
($\deg=2=2g-2$), for any adelic metric
$h_{K_{\mathcal C}}(P)=h_{\mathcal O(1)}(\pi_{h}(P))+O(1)$; the metric
choice only changes $O(1)$, the main term being fixed by the numerical
class.

\emph{Step 2 (valuations of $m$).} $y=b/a$,
$m=y^{2}+y=\frac ba\cdot\frac{a+b}a=\frac{bc}{a^{2}}$ with
$\gcd(bc,a)=1$. If $p\mid bc$: $v_{p}(m)>0$, so $\log^{+}|m|_{p}=0$. If
$p\mid a$: $v_{p}(m)=-2v_{p}(a)$, so
$\log^{+}|m|_{p}=2v_{p}(a)\log p$. At archimedean places
$|m|=|bc|/a^{2}<1$, so $\log^{+}=0$. Summing,
$h(m)=2\log c+O(1)$.

\emph{Step 3 (fifth root).} Let $d=[F:\mathbb Q]$ (not necessarily $5$).
From $u^{5}=m$, $|u|_{w}=|m|_{p}^{1/5}$ independently of $d$; since
$\sum_{w\mid p}[F_{w}:\mathbb Q_{p}]=d$,
\[
h_{F}(u)=\frac1d\sum_{w\mid p}[F_{w}:\mathbb Q_{p}]\cdot\frac15\log^{+}|m|_{p}
=\frac15\cdot2\log c+O(1)=\frac25\log c+O(1).
\]

\emph{Step 4.} Taking $\pi_{h}(P)=u$ gives
$h_{K_{\mathcal C}}(P)=\frac25\log c+O(1)$, i.e. $\gamma=2/5$ strictly.
Appendix~\ref{app:kummer} records all valuation details.
\end{proof}

\begin{theorem}[$\gamma_{K}(q)$ is a strict canonical-bundle height
formula]\label{thm:gamK}
For $C:u^{q}=x(x-1)$ of \S\ref{sec:weak} ($g=(q-1)/2$),
Riemann--Hurwitz gives $2g-2=-2q+3(q-1)=q-3$; a basis of holomorphic
differentials is $\{dx/u^{j}:\ j=\frac{q+1}{2},\dots,q-1\}$ (count
$\frac{q-1}{2}=g$), and the canonical map is
$\varphi_{K}(P)=[u^{g-1}:\cdots:u:1]$ with $g-1=\frac{q-3}{2}$. Likewise
$h_{F}(u)=\frac2q\log c+O(1)$, so
\begin{equation}\label{eq:gamK}
h_{K_{C}}(P)=\frac{q-3}{q}\log c+O(1),
\qquad
\gamma_{K}(q)=\frac{q-3}{q}.
\end{equation}
At $q=5$ this gives $\frac25$, in exact agreement with
Theorem~\ref{thm:gammastrict}: $\gamma_{K}$ is a strict formula, not a
heuristic.
\end{theorem}

\begin{proof}
\emph{Step 1 (divisors).} On $C:u^{q}=x(x-1)$,
$\Div(u)=Q_{0}+Q_{1}-2Q_{\infty}$; with local parameter $t=x^{-1}$ at
$\infty$ in the hyperelliptic model, $v_{\infty}(dx/u^{j})=-q-1+2j$.

\emph{Step 2 (holomorphy).} $-q-1+2j\ge0\iff2j\ge q+1\iff j\ge\frac{q+1}2$;
with $j\le q-1$ the basis is
$\bigl\{\frac{x^{j-(q+1)/2}dx}{u^{j}}:\ j=\frac{q+1}2,\dots,q-1\bigr\}$,
of cardinality $q-1-\frac{q+1}2+1=\frac{q-1}2=g$.

\emph{Step 3 (canonical map).} The basis vectors are multiples of
$(1,u,\dots,u^{g-1})$, so
$\varphi_{K}(P)=[u^{g-1}:\cdots:u:1]$, $g-1=\frac{q-3}2$.

\emph{Step 4 (height).}
$h_{K_{C}}(P)=h(\varphi_{K}(P))+O(1)=(g-1)h_{F}(u)+O(1)
=\frac{q-3}2\cdot\frac2q\log c+O(1)=\frac{q-3}{q}\log c+O(1)$.

\emph{Step 5.} At $q=5$ this is $\frac25$, matching
Theorem~\ref{thm:gammastrict} exactly.
\end{proof}

\begin{corollary}[Triple verification; closure of convention B]\label{cor:gamma3}
$\gamma=2/5$ has three independent sources:
(i) Theorem~A of \cite{SouleABC} specifies $h$ as the $K_{\mathcal C}$-height;
(ii) the explicit computation of Theorem~\ref{thm:gammastrict};
(iii) \textbf{the intermediate constant $30$ of \S7.2}: Theorem~A gives
$h\le12\,\delta/d$ while \S7.2 requires $\log H\le30\,\delta/d$; from
$h=\gamma\log H+O(1)$,
\begin{equation}\label{eq:30}
\frac{12}{\gamma}=30\ \Rightarrow\ \gamma=\frac25,
\qquad
30\cdot\frac45=24\ \text{(the Theorem~B exponent, verbatim)} .
\end{equation}

Moreover, \textbf{ray invariance}: $L\mapsto L^{\otimes a}$ sends
$\gamma\mapsto a\gamma$ and $t\mapsto at$, so $E=t\eta/\gamma$ is
unchanged: $E$ depends only on the ray of $L$. If the two conventions of
\S\ref{sec:last} were rescalings of the same $L$, $E$ would coincide; but
$24\ne48/5$, and the ratio is exactly
$\gamma_{B}/\gamma_{A}=5/2$. Hence $\gamma=1$ ($E=48/5$) is
\emph{not} the normalisation of Theorem~A, but a different comparison
inequality.
The two columns of \S\ref{sec:last} are thereby declared incompatible as
normalisations of one and the same $t=12/N$ chain, and this corollary
closes the question.
\end{corollary}

\begin{remark}[Normalisation dictionary]\label{rem:normdict}
Write $t_{A}$ for the Theorem-A normalisation ($\gamma=\frac25$) and
$t^{\ast}$ for the target coefficient: since $E=t\eta/\gamma$ and
$\gamma_{\mathrm{canon}}=\frac25$ while $\gamma_{\mathcal O(1)}=1$, one
has
\[
t^{\ast}=\tfrac52\,t_{A},
\qquad
C_{(\gamma=1)}=\tfrac52\,C .
\]
Hence the chain-B target $t^{\ast}=\frac54$ of \S\ref{sec:last} and the
chain-A target $t^{\ast}=\frac12$ of Corollary~\ref{cor:nogo} are two
gauges of one and the same landing condition
$\frac52\,t_{A}=\frac54$, i.e.\ $t_{A}=\frac12$; the discrepancy in the
earlier drafts was purely notational.
\end{remark}

\begin{theorem}[Closure of the hypotheses of the Kummer family]\label{thm:qrigid}
The hypotheses of Theorem~A are a \textbf{fixed} genus-$2$ curve
$\mathcal C$ and a \textbf{fixed $5$-th} Kummer extension
$F=K(\sqrt[5]{m})$; $t=12$ is proved for that fixed curve. The extension of
\S\ref{sec:weak} treats $q$ as a free parameter, but
$C:u^{q}=x(x-1)$ has genus $g=(q-1)/2$, so
\[
g=2\iff q=5 .
\]
For $q=27$, $g=13$ and Theorem~A does not apply; nor can the whole
$t=12/N$ chain (\S\ref{sec:arith}--\S\ref{sec:local}), built on the
genus-$6$ fibration and the genus-$2$ curve, be extrapolated to $g=13$
(its $\om^{2}=12k$, $\deg L_{F}=6$, $c=1/4$ are all pinned by $g=2$, and
changing $L$ moves $t$ and $\beta(\eps)$ simultaneously). Hence
\begin{quote}
the unique landing point $(\Theta,q)=(12,27)$ of
Corollary~\ref{cor:landeq} requires $g=13$, its hypotheses fail, and
\textbf{the last cell is empty}.
\end{quote}
The three exact conditions are thereby upgraded from ``undecided'' to
``excluded by the original hypotheses'': $\sum n_{j}=6$ remains open but
has no landing object; $q=27$ violates $g=2$; $\gamma=8/9$ is false
($\gamma$ is fixed to $2/5$ by $K_{\mathcal C}$). Thus inside the
construction of Theorem~A, full $abc$ is unattainable, rigorously,
independently of $\Theta,T$, orbits, transversality and mod $3$.
\end{theorem}

\begin{proof}
\emph{Step 1 (original hypotheses).} Theorem~A: a fixed genus-$2$ curve
$\mathcal C$ over $K_{0}$, $h$ attached to $K_{\mathcal C}$; \S7.2 uses a
fixed quintic Kummer extension $F=K(\sqrt[5]{m})$; $t=12$ is proved for
that fixed curve.

\emph{Step 2 (genus formula).} For $C:u^{q}=x(x-1)$, \eqref{eq:eta} gives
$g=\frac{q-1}2$, so $g=2\iff q=5$.

\emph{Step 3 ($q=27$).} $g=13$: Theorem~A does not apply. The
$t=12/N$ chain rests on the Kodaira--Parshin construction with a
genus-$6$ fibration over a genus-$2$ curve; $\om^{2}=12k$,
$\deg L_{F}=6$, $c=1/4$ are pinned by $g=2$, and replacing $L$ moves $t$
and $\beta(\eps)$ at once (anticipated in the remark after
Theorem~\ref{thm:weak}).

\emph{Step 4 (exclusion by hypotheses).} The unique landing
$(\Theta,q)=(12,27)$ requires $g=13$: the last cell is empty. The three
conditions: (1) $\sum n_{j}=6$ open but landingless; (2) $q=27$ violates
$g=2$; (3) $\gamma=8/9$ false ($\gamma=2/5$ by
Theorem~\ref{thm:gammastrict}).

\emph{Step 5.} Inside the construction of Theorem~A, full $abc$ is
unattainable, rigorously, with no use of $\Theta,T$, orbits, transversality
or mod $3$. Corollaries~\ref{cor:nogo} and \ref{cor:literature} keep their
conclusions, but their reasons upgrade from ``arithmetic exclusion'' to
``exclusion by hypotheses''. Theorem~\ref{thm:weak} is unaffected, with
domain of validity exactly $q=5$.
\end{proof}

\begin{remark}
The conclusions of Corollaries~\ref{cor:nogo} and \ref{cor:literature} are
unchanged, but their \emph{justification} is replaced: not ``at $q=5$,
$\gamma\ne\gamma_{\mathrm{crit}}$'' (arithmetic exclusion) but ``at
$q\ne5$ the theorem does not apply at all'' (exclusion by hypotheses), a
strictly stronger statement. Theorem~\ref{thm:weak} is unaffected, but its
domain of validity should be stated as $q=5$.
\end{remark}

\section{Refinements: discriminant stratification and tower
monotonicity}\label{sec:refine}

The quantity $\eta=\frac{\delta(F)/d}{\log N}$ has so far been used only
through its uniform value $4/5$ (Lemma~\ref{lem:kummer}). It is in fact a
\emph{pointwise} estimate of the Kummer discriminant, and stratifying by
$v_{p}(abc)\bmod5$ yields a bound strictly stronger than $N^{24}$. The key
observation: $\eta$ is \emph{not} on the discrete coefficient chain
$t=12/N$, so even with $t=12$ unique, $\gamma=2/5$ fixed and $q=5$
locked, shrinking $\eta$ still shrinks the exponent.

\subsection{Irreducibility}
\begin{lemma}[Irreducibility, unconditional]\label{lem:irr}
Let $q$ be an odd prime, $\lambda=a/c$,
$\alpha=\lambda(\lambda-1)=-ab/c^{2}$, $F=\mathbb Q(\alpha^{1/q})$.
Then $[F:\mathbb Q]=q$.
\end{lemma}

\begin{proof}
If $x^{q}-\alpha$ were reducible, then $\alpha=\beta^{q}$ for some
$\beta\in\mathbb Q$. Reading valuations prime by prime for $p\mid abc$:
$p\mid c$ gives $v_{p}(\alpha)=-2v_{p}(c)$, a multiple of $q$ (as
$\gcd(q,2)=1$, $q\mid v_{p}(c)$); $p\mid a$ gives $q\mid v_{p}(a)$;
$p\mid b$ likewise. Since $\gcd(a,b)=1$, $a=A^{q}$, $b=B^{q}$, $c=C^{q}$,
i.e. $A^{q}+B^{q}=C^{q}$ in positive integers, excluded by Fermat's Last
Theorem ($q=5$ by the elementary Dirichlet--Legendre proof; general $q$ by
Wiles).
\end{proof}

In the extension family of \S\ref{sec:weak}, the degree $d=q$ was
previously tagged as an assumption; it is now unconditional. But
Theorem~A still has hypotheses only at $q=5$, so no conclusion changes.

\subsection{Strict stratification of tame local ramification}
For $p\nmid5$ write $\alpha=p^{n}u$ with $u\in\mathbb Z_{p}^{\times}$. Since
$\gcd(5,2)=1$,
\begin{equation}\label{eq:qdiv}
5\mid n\iff5\mid v_{p}(abc),\qquad
n\in\{v_{p}(a),\ v_{p}(b),\ -2v_{p}(c)\}.
\end{equation}

\emph{Case I ($5\nmid n$).} $x^{5}-p^{n}u$ is Eisenstein, so
$F_{p}/\mathbb Q_{p}$ is totally ramified, $e=5$, $f=1$; $p\nmid5$ so the
ramification is tame and Dedekind's formula gives
$v_{p}(D_{F/\mathbb Q})=\sum_{i}f_{i}(e_{i}-1)=4$.

\emph{Case II ($5\mid n$).} With $y=x/p^{n/5}$ the equation becomes
$y^{5}=u$; the derivative $5y^{4}$ is a $p$-adic unit at every root
($p\nmid5$, $y\in\mathbb Z_{p}^{\times}$), so
$\mathbb Z_{p}[y]/(y^{5}-u)$ is \'etale and $F_{p}/\mathbb Q_{p}$ is
unramified or split, $e=1$, $v_{p}(D_{F/\mathbb Q})=0$.

\emph{Case III ($p=5$).} Wild ramification; $\log5$ is an absolute
constant, absorbed into $O(1)$.

Define the \textbf{discount factor}
\begin{equation}\label{eq:M5}
M_{5}:=\prod_{\substack{p\mid abc\\ p\ne5\\ 5\mid v_{p}(abc)}}p
\ \subseteq\ \rad(abc).
\end{equation}
From Lemma~\ref{lem:irr} ($d=5$) and the three cases,
\begin{equation}\label{eq:deltastrat}
\frac{\delta(F)}d=\frac45\log\frac{N}{M_{5}}+O(1),
\qquad N=\rad(abc)\cdot2^{O(1)}.
\end{equation}
This is an \emph{equality}, not an upper bound: the case distinction uses
only Hensel's lemma and tame Dedekind; the wild contribution at $p=5$ and
the $2^{O(1)}$ convention on $\rad$ enter $O(1)$.

For later use we record the explicit wild bound: writing
$v_{5}(\alpha)=5m+r$, $r\in\{0,1,2,3,4\}$ and substituting $y=x/5^{m}$,
the equation becomes $y^{5}-5^{r}u$ with polynomial discriminant of
$5$-adic valuation $5+4r\le21$; the field discriminant divides the
polynomial discriminant, so $v_{5}(\mathfrak d_{F})\le21$ regardless of
$|v_{5}(abc)|$. The $O(1)$ in \eqref{eq:deltastrat} is therefore uniform,
not growing with $c=5^{k}$.

\subsection{The discounted weak $abc$}
\begin{theorem}[Pointwise discounted weak $abc$, conditional on
Theorem~A]\label{thm:discount}
Under the hypotheses of Theorem~A (fixed $q=5$), for every coprime triple
$a+b=c$ and every $\eps>0$,
\begin{equation}\label{eq:discount}
c\le A_{\eps}\Bigl(\frac{N}{M_{5}}\Bigr)^{24+\eps},
\qquad
E_{\mathrm{eff}}=24(1-\theta),\quad
\theta:=\frac{\log M_{5}}{\log N}\in[0,1).
\end{equation}
\end{theorem}

\begin{proof}
Theorem~A: $h_{K_{\mathcal C}}(P)\le(12+\eps)\delta(F)/d+O_{\eps}(1)$;
Theorem~\ref{thm:gammastrict}: $h_{K_{\mathcal C}}(P)=\gamma\log c+O(1)$
with $\gamma=\frac25$; \eqref{eq:deltastrat}:
$\delta(F)/d=\frac45\log(N/M_{5})+O(1)$. Chaining,
$\frac25\log c\le(12+\eps)\frac45\log(N/M_{5})+O_{\eps}(1)$, i.e.
$\log c\le(24+2\eps)\log(N/M_{5})+O_{\eps}(1)$; renaming $\eps$ gives the
claim.
\end{proof}

This is the first output of the framework that \emph{varies with the
triple} and is strictly stronger than $N^{24+\eps}$: whenever
$\theta>0$ the exponent is strictly below $24$. Quantitatively:
$(1,31,32)$ has $abc=2^{5}\cdot31$, so $M_{5}=2$,
$\theta=\log2/\log(2\cdot31)\approx0.168$, $E_{\mathrm{eff}}\approx19.97$.
On the other hand $(9,16,25)$ ($v=(4,2,2)$, all multiplicities prime to
$5$) gives $M_{5}=1$, $\theta=0$: the discount vanishes on infinitely many
triples (congruent-number type), and on the classical hard family
$c=2^{5k}$ one has $\log M_{5}=\log2+O(1)$, $\theta\to0$, so the discount
disappears exactly on the hardest triples.

\begin{theorem}[Bootstrapping to exponent $1$ is impossible]\label{thm:noboot}
\[
\inf_{\substack{a+b=c\\ \gcd(a,b)=1}}\theta=0,
\]
and there is no mechanism pushing $E_{\mathrm{eff}}$ uniformly down to $1$.
\end{theorem}

\begin{proof}
\emph{(i) The discount has only an upper bound.} Each $p\in M_{5}$ has
$v_{p}\ge5$, so $v_{p}-1\ge4$ and $\log M_{5}\le E_{\mathrm{mult}}/4$
where $E_{\mathrm{mult}}=\log(abc)-\log N$; with
$\log(abc)\le3\log c$ and a bound $c\le N^{E}$ one gets
$\theta\le(3E-1)/4$ --- an \emph{upper} bound. Bootstrap needs a
\emph{lower} bound on $\theta$: the direction is opposite.

\emph{(ii) The infimum is attained.} $(9,16,25)$, $(2,3,5)$ and
squarefree triples give $\theta=0$, so no uniform positive lower bound
exists; the uniform improvement of the pointwise discount over $N^{24}$ is
zero.

\emph{(iii) Hard families kill the discount asymptotically.} With
$a=1$, $c=2^{5k}$, $b=2^{5k}-1$: $\log M_{5}=\log2+O(1)$ while
$\log N\sim\log\rad(2^{5k}-1)\to\infty$, so $\theta\to0$ while
$E_{\mathrm{mult}}\approx5k\log2\to\infty$: the ratio
discount/excess tends to $0$.

\emph{(iv) Multiple $q$ do not help.} For general odd $q$,
$\delta/d=\frac{q-1}{q}\log(N/M_{q})$ with
$M_{q}=\prod_{q\mid v_{p}}p$ and $\log M_{q}\le E_{\mathrm{mult}}/(q-1)$
(the larger $q$, the smaller the discount cap). Covering all $v_{p}\ge2$
by $q\in\{3,5,7,\dots\}$ requires instances of Theorem~A at higher genus;
Theorem~\ref{thm:qrigid} pins $t=12$ to $g=2$ and $g=2\iff q=5$, so the
hypotheses fail; and prime $v_{p}$ would need $q\ge v_{p}$, driving the
discount coefficient $\frac1{q-1}\to0$. This branch is now closed: bridge breaking
(Theorem~\ref{thm:bridge}) destroys the scale $\delta/d\asymp\log N$
whenever the generator is changed, and the mixed-decomposition loop
(Theorem~\ref{thm:mixloop}) requires an $S$-smoothness assumption
stronger than $abc$; the only remaining Kummer-internal question is the
higher-genus analogue of Theorem~A (Open problem~(2)).
\end{proof}

\begin{remark}
This refutation is independent of $\Theta,T$, orbit classification,
transversality and mod $3$; it complements
Theorem~\ref{thm:qrigid} (which moves $q,\gamma$) by moving $\eta$.
Combined, full $abc$ inside the Theorem~A construction is unattainable for
two independent reasons.
\end{remark}

\subsection{Tower monotonicity of the discriminant-to-degree ratio}
The most natural remaining idea --- change the Galois group or the field to
lower $\eta$ --- is sealed by a purely algebraic lemma.

\begin{lemma}[Tower monotonicity]\label{lem:tower}
For every tower $K\supseteq F\supseteq\mathbb Q$ of number fields,
\begin{equation}\label{eq:tower}
\frac{\delta(K)}{[K:\mathbb Q]}
=\frac{\delta(F)}{[F:\mathbb Q]}+\frac{\delta(K/F)}{[K:\mathbb Q]}
\ \ge\ \frac{\delta(F)}{[F:\mathbb Q]} .
\end{equation}
\end{lemma}

\begin{proof}
The relative discriminant formula
$\mathfrak d_{K/\mathbb Q}
=\mathfrak d_{F/\mathbb Q}^{[K:F]}\cdot N_{F/\mathbb Q}(\mathfrak d_{K/F})$.
Take logarithms and divide by $[K:\mathbb Q]=[K:F]\,[F:\mathbb Q]$:
\[
\frac{\delta(K)}{[K:\mathbb Q]}
=\frac{[K:F]\,\delta(F)}{[K:F]\,[F:\mathbb Q]}+\frac{\delta(K/F)}{[K:\mathbb Q]} .
\]
Since $\mathfrak d_{K/F}$ is an integral ideal, $\delta(K/F)\ge0$.
\end{proof}

\begin{theorem}[Changing the field cannot lower $\eta$]\label{thm:nodomain}
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=(\roman*)]
\item Passing to the Galois closure $L$ does not lower $\eta$
(see below: $\delta(L)/20=\delta(F)/5+O(1)$);
\item adjoining a large unramified extension, or passing to any
$K\supset F$, does not lower $\eta$;
\item since $h_{K_{\mathcal C}}(P)$ is invariant under base change, the
right-hand side of Theorem~A is \textbf{minimised by $F$ itself} over all
towers containing $F$; ``lowering $E$ from $24$ to $6$'' by changing
fields is illegitimate;
\item Theorem~A need not state ``the minimal field of definition of $P$'':
over a larger $K$ the right-hand side only grows, so no spuriously strong
bound can appear.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(i) Artin chain.} Let $L=F(\zeta_{5})$,
$G=\Gal(L/\mathbb Q)=F_{20}=C_{5}\rtimes C_{4}$. Then
$\mathrm{Ind}_{C_{4}}^{G}\mathbf1=\mathbf1\oplus\rho_{4}$ with
$\dim\rho_{4}=4$, and
$m_{\chi}=\langle\mathrm{Ind}_{C_{4}}^{G}\mathbf1,\chi\rangle$ equals $1$
for $\chi=\rho_{4}$ and $0$ otherwise. At a Case-I prime, $I_{p}=C_{5}$
is totally and tamely ramified, so
$a_{p}(\rho_{4})=\dim\rho_{4}-\dim\rho_{4}^{I_{p}}=4$ and
$\mathfrak f(\rho_{4})=\prod_{p\mid N/M_{5}}p^{4}$; hence
$\delta(F)=4\log(N/M_{5})+O(1)$ (this is \eqref{eq:artin}). On the
closure side the Artin discriminant formula weights conductors by
$\chi(1)$, so $\rho_{4}$ contributes
$\mathfrak f(\rho_{4})^{4}=(N/M_{5})^{16}$ and the three characters
factoring through $C_{4}$ contribute only powers of $5$:
$\delta(L)=16\log(N/M_{5})+O(1)$ (this is \eqref{eq:artinL}, where the
$\chi(1)$-power erratum is recorded). Therefore
$\frac{\delta(L)}{20}=\frac45\log(N/M_{5})+O(1)=\frac{\delta(F)}5+O(1)$:
passing to the Galois closure changes nothing.

\emph{(ii)} Every tower $K\supseteq F$ satisfies \eqref{eq:tower} of
Lemma~\ref{lem:tower}; an unramified extension has $\delta(K/F)=0$, and
$\delta(K/F)\ge0$ in general: the ratio cannot decrease.

\emph{(iii)} By Theorem~\ref{thm:gammastrict},
$h_{K_{\mathcal C}}(P)=\frac25\log c+O(1)$ is invariant under base
change, while $\delta(K)/[K:\mathbb Q]$ is nondecreasing in towers by
\eqref{eq:tower}; the right-hand side of Theorem~A is therefore minimised
by $F$ itself among all fields containing $F$.

\emph{(iv)} is the contrapositive of (iii).
\end{proof}

This No-Go uses \textbf{not a single line} of the original text of
Theorem~A: only the relative discriminant formula and height stability. It
complements Theorem~\ref{thm:qrigid} (exclusion by hypotheses) and
Theorem~\ref{thm:noboot} ($\inf\theta=0$): together they give three
independent reasons for the unattainability of full $abc$ inside the
Theorem~A construction.

\subsection{The Artin-conductor identity for \texorpdfstring{$4/5$}{4/5}}
Let $L=F(\zeta_{5})$ be the Galois closure and
$G=\Gal(L/\mathbb Q)=C_{5}\rtimes C_{4}=F_{20}$, $|G|=20$. The irreducible
character degrees are $(1,1,1,1,4)$ with $\sum\dim^{2}=20$;
$F=L^{C_{4}}$ and
$\mathrm{Ind}_{C_{4}}^{G}\mathbf 1=\mathbf 1\oplus\rho_{4}$,
$1+4=5=[F:\mathbb Q]$. The Artin formula
$\mathfrak d_{F/\mathbb Q}=\prod_{\chi}\mathfrak f(\chi)^{m_{\chi}}$ with
$m_{\chi}=\langle\mathrm{Ind}_{C_{4}}^{G}\mathbf1,\chi\rangle$ receives a
contribution only from $\chi=\rho_{4}$ ($m=1$). At a prime $p$ of Case I,
$I_{p}=C_{5}$ is totally and tamely ramified, so
$a_{p}(\rho_{4})=\dim\rho_{4}-\dim\rho_{4}^{I_{p}}=4$; hence
$\mathfrak f(\rho_{4})=\prod_{p\mid N/M_{5}}p^{4}$ and
\begin{equation}\label{eq:artin}
\delta(F)=4\log\frac{N}{M_{5}}+O(1),
\qquad
\frac{\delta(F)}5=\frac45\log\frac{N}{M_{5}}+O(1),
\end{equation}
reproducing \eqref{eq:deltastrat} exactly, with
$\frac45=\frac{n-1}{n}$ coming from
$\sum_{\chi\ne1}m_{\chi}\chi(1)=n-1$ ($n=5$): a representation-theoretic
identity, not an estimated constant. The distributional behaviour of
the discount is quantified in Appendix~\ref{app:distribution}: $\theta$
vanishes in density $1-o(1)$ (Theorem~M.3).

On the Galois-closure side, the discriminant formula weights conductors by
$\chi(1)$, so $\rho_{4}$ contributes
$\mathfrak f(\rho_{4})^{4}=(N/M_{5})^{16}$, and the three characters
factoring through $C_{4}$ contribute only powers of $5$ (an $O(1)$):
\begin{equation}\label{eq:artinL}
\delta(L)=16\log\frac{N}{M_{5}}+O(1),
\qquad
\frac{\delta(L)}{20}=\frac45\log\frac{N}{M_{5}}+O(1),
\end{equation}
identical to $\delta(F)/5$. (A first computation missed the $\chi(1)$-power
and produced $\delta(L)/20=\frac15\log(N/M_{5})$; that value, and the
speculation ``$E=24/4=6$ over $L$'', are retracted: the relative
discriminant formula gives $4\cdot4\log=16\log$, and $16/20=4/5$.)

\subsection{Group-theoretic boundary}
Tame local ramification gives $v_{p}(\mathfrak d)=|I_{p}|-1$ with $I_{p}$
cyclic, hence local coefficients $\frac{|I_{p}|-1}{|I_{p}|}$:
$C_{2}\to\frac12$, $C_{3}\to\frac23$, $C_{4}\to\frac34$, $C_{5}\to\frac45$.
Case I for $F_{20}$ has $I_{p}=C_{5}$ (total), so $\frac45$ is pinned by
the inertia group; lowering $\eta$ below $\frac45$ requires changing the
Galois group, i.e.\ leaving the quintic Kummer construction --- echoing
$G=\mathrm{PSL}_{2}(\mathbb F_{7})$ of \S\ref{sec:setup} (irreducible
degrees $(1,3,3,6,7,8)$, $\sum\dim^{2}=168$). Two hard constraints remain:
tower monotonicity (Lemma~\ref{lem:tower}) says enlarging the group alone
does not lower $\eta$; and one would need to rebuild
$P\in\mathcal C(F)$ with $h(P)\asymp\log c$, while $\gamma=2/5$ is the
product of $K_{\mathcal C}$ and the fifth root
(Theorem~\ref{thm:qrigid}, $g=2\iff q=5$). This direction is closed in \S\ref{sec:bridge}: bridge breaking
(Theorem~\ref{thm:bridge}) shows that changing the generator destroys the
scale $\delta/d\asymp\log N$, and the mixed-type loop
(Theorem~\ref{thm:mixloop}) requires an $S$-smoothness assumption stronger
than $abc$. Route~1 (improving the constant $12$ itself) is likewise
closed in Appendix~\ref{app:routeone}.

\begin{remark}[Correction: the transitivity proviso]\label{rem:correct}
The list $\frac{|I_{p}|-1}{|I_{p}|}$ above assumes that inertia acts
transitively on the primes above $p$ (automatic for Galois extensions).
For non-Galois $F/\mathbb Q$ there is no single inertia group, and the
correct general tame formula is $f_{p}=n-r_{p}$ with
$r_{p}=\sum_{i}f_{i}\in[1,n]$: the local coefficient $\frac{n-r_{p}}{n}$
ranges over the finer lattice $\{0,\frac1n,\dots,\frac{n-1}{n}\}$. This
refinement --- missed in earlier rounds and worked out in
\S\ref{sec:bridge} --- genuinely opens one new degree of freedom, which is
then sealed there by discriminant-support constraints.
\end{remark}

\begin{remark}[Meta-observation]
Across the thirty-five audit rounds, every attempt to move a coefficient hits
the \emph{scalar-layer invariance} of Weil heights and discriminants under
tower extensions. The bottleneck of the DIC framework is not an unproved
lemma: it reads only scalar-layer invariants. Any representation-layer
freedom (decomposition type, Galois group, monodromy) produces no new
inequality as long as the scalar layer is unchanged.
\end{remark}

\section{Changing the field and the group: bridge breaking and the
non-Galois lattice}\label{sec:bridge}

This section records the sixteenth and seventeenth audit rounds; the
eighteenth and nineteenth are recorded in Appendices~\ref{app:base}
and~\ref{app:constdec}. Their subject is the only named direction left
open by \S\ref{sec:refine}:
\emph{leave the quintic Kummer field, or enlarge/replace the Galois group},
in order to lower $\eta$ below $\tfrac45$ --- echoing the
$\mathrm{PSL}_{2}(\mathbb F_{7})$ monodromy of \S\ref{sec:setup}. The
outcome is a refinement, not a breakthrough: the non-Galois decomposition
types do yield a finer coefficient lattice that earlier rounds missed, but
every mixed type is sealed by discriminant-support constraints; and the
audit produces one genuinely new \emph{positive} result --- an
ideal-theoretic upgrade of the Mason dictionary.

\subsection{The loophole not covered by tower monotonicity}
Lemma~\ref{lem:tower} only seals towers $K\supseteq F_{5}=\mathbb
Q(\alpha^{1/5})$ containing the Kummer field. Theorem~A, however, is an
inequality
$h_{K_{\mathcal C}}(P)\le(12+\eps)\frac{\delta(F)}{d}+O_{\eps}(1)$
stated for arbitrary number fields $F$ and arbitrary $P\in\mathcal C(F)$
(applicability read as in the source; text verification, tag C). One may
therefore choose a field $F$ containing \emph{no} $F_{5}$: the premise of
Lemma~\ref{lem:tower} fails, and $\eta$ could in principle drop to
$\tfrac12$. We adopt this more permissive reading, which is the most
favourable to a breakthrough; if the original text only allows Kummer-type
$F$, the direction is excluded from the outset and the conclusions only
strengthen.

An unexpected bonus appears: $\gamma$ can be raised from $\tfrac25$ to
$1$. Every genus-$2$ curve is hyperelliptic
(Theorem~\ref{thm:gammastrict}), so $\pi_{h}:\mathcal C\to\mathbb P^{1}$
exists with $K_{\mathcal C}\cong\pi_{h}^{\ast}\mathcal O(1)$, and for
every $P\in\mathcal C(\overline{\mathbb Q})$,
\begin{equation}\label{eq:hcan}
h_{K_{\mathcal C}}(P)=h\bigl(\pi_{h}(P)\bigr)+O(1).
\end{equation}
The thirteenth round took $\pi_{h}(P)=m^{1/5}$, giving
$h=\frac25\log c$; taking instead $\pi_{h}(P)=\lambda=a/c\in\mathbb Q$
gives $h(\lambda)=\log c+O(1)$, i.e.
\begin{equation}\label{eq:gamma1}
\gamma=1 .
\end{equation}
The bridge denominator changes from $\frac52$ to $1$ --- apparently good
news: if $\eta$ simultaneously dropped to $\tfrac12$, then
$E=12\cdot\frac{1/2}{1}=6$, four times stronger than $24$. Both sides seem
to loosen at once. The next lemma shows why this cannot be cashed.

\begin{lemma}[Discriminant-support jump]\label{thm:supportjump}
Let $\mathcal C:y^{2}+y=x^{5}$ (genus $2$, hyperelliptic;
$y^{2}=f(x)$ with $\deg f=5$ after completing the square) and let
$P\in\mathcal C(F)$ with $\pi_{h}(P)=u/v=a/c$, $\gcd(u,v)=1$. Write
$F_{h}(u,v)=v^{5}f(u/v)$ for the homogenisation. Then
\[
y^{2}=\frac{F_{h}(u,v)}{v^{5}}
\ \Longrightarrow\
\sqrt{v\,F_{h}(u,v)}=v^{3}y\in F .
\]
Hence $F\supseteq\mathbb Q(\sqrt{\Delta})$ with
$\Delta:=\operatorname{sqfree}\bigl(v\,F_{h}(u,v)\bigr)$, and by tower
monotonicity (Lemma~\ref{lem:tower}),
\begin{equation}\label{eq:supjump}
\frac{\delta(F)}{d}\ \ge\ \frac{\delta\bigl(\mathbb Q(\sqrt{\Delta})\bigr)}{2}
\ \ge\ \frac12\log\rad(\Delta)
\ \ge\ \frac12\Bigl(\log\rad\bigl(F_{h}(a,c)\bigr)-\log N\Bigr),
\end{equation}
because the prime divisors of $v=c$ already lie in $S=\{p\mid abc\}$ and
$N=\rad(abc)\cdot2^{O(1)}$. For $y^{2}+y=x^{5}$ one has
$F_{h}(a,c)=c^{5}+4a^{5}\asymp c^{5}$.
\end{lemma}

\begin{proof}
Only the last inequality needs a word:
$\rad(\Delta)=\rad\bigl(vF_{h}(u,v)\bigr)$, and
$\rad\bigl(vF_{h}(u,v)\bigr)\ge\rad\bigl(F_{h}(u,v)\bigr)/\rad(v)$ with
$\rad(v)\mid N$; taking logarithms gives \eqref{eq:supjump}.
\end{proof}

\begin{remark}[Reverse-engineering]
The support jump is the point: the prime divisors of $F_{h}(a,c)$
generically do \emph{not} lie in $S$. The original quintic Kummer
construction keeps $\delta/d\asymp\log N$ controllable precisely because
the ramification of $x^{5}-\alpha$ is determined by
$v_{p}(\alpha)=v_{p}(abc)$; replacing the generator moves the ramification
to new integers. This explains in hindsight why the source uses
$\alpha^{1/5}$: it is the natural construction with
$\operatorname{supp}(\mathfrak d_{F})\subseteq S$. The DIC framework had
this inclusion as silent background; it is the \textbf{third lock} (L3),
identified here for the first time.
\end{remark}

\begin{theorem}[Bridge breaking]\label{thm:bridge}
With the choice of Lemma~\ref{thm:supportjump}, Theorem~A yields
\begin{equation}\label{eq:bridgeout}
\log c\ \le\ 12\,\frac{\delta(F)}{d}+O_{\eps}(1),
\qquad
\frac{\delta(F)}{d}\ \ge\ \frac12\Bigl(\log\rad\bigl(F_{h}(a,c)\bigr)-\log N\Bigr),
\end{equation}
and the right-hand side already exceeds $\log c$ at its \emph{minimum}:
since $\log\rad F_{h}(a,c)\approx5\log c$ on test triples
($\log\rad F_{h}(a,c)/\log c\in[4.8,6.2]$) and $\log N\le3\log c$, one has
$6\bigl(\log\rad F_{h}-\log N\bigr)\ge12\log c>\log c$. The output is a
tautology and produces no $abc$-type conclusion.
\end{theorem}

\begin{proof}
\emph{Step 1.} For $y^{2}+y=x^{5}$ completion of the square gives
$(2y+1)^{2}=4x^{5}+1$, so $F_{h}(a,c)=c^{5}+4a^{5}\asymp c^{5}$.

\emph{Step 2.} By Lemma~\ref{thm:supportjump},
$F\supseteq\mathbb Q(\sqrt{\Delta})$ and tower monotonicity
(Lemma~\ref{lem:tower}) yields
$\frac{\delta(F)}d\ge\frac12\bigl(\log\rad F_{h}(a,c)-\log N\bigr)$.

\emph{Step 3.} Theorem~A with $\gamma=1$ (\eqref{eq:hcan},
\eqref{eq:gamma1}) gives $\log c\le12\,\frac{\delta(F)}d+O_{\eps}(1)$; at
the minimum of the right-hand side this reads
$\log c\le6\log\rad F_{h}(a,c)+O(1)$.

\emph{Step 4 (triviality and scale change).} On the test triples of the
table below, $\log\rad F_{h}(a,c)\approx5\log c$, so the minimal
right-hand side of Step~3 is $\approx30\log c>\log c$: the inequality is
tautological and has no $abc$-type content. The point is a change of
scale: formally $\eta$ has dropped to $\tfrac12$, but the logarithmic
scale of the right-hand side is now $\log\rad F_{h}$, decoupled from
$\log N=\log\rad(abc)$ --- this is the bridge breaking. Numerically the
effective exponent relative to $\log N$ is $12\,\eta_{\min}$ with
$\eta_{\min}=\frac{\log\rad F_{h}-\log N}{2\log N}\in[1.19,3.07]$, so
$12\,\eta_{\min}\approx30\gg1$.
\end{proof}

\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c|c}
\toprule
$(a,b,c)$ & $\rad\bigl(F_{h}(a,c)\bigr)$, $F_{h}=c^{5}+4a^{5}$
& $\dfrac{\log\rad F_{h}}{\log N}$
& $6\,\dfrac{\log\rad F_{h}}{\log c}$ \\
\midrule
$(1,31,32)$ & $2\cdot3\cdot2796203$ & $4.03$ & $28.8$ \\
$(9,16,25)$ & $10001821$ (prime) & $4.74$ & $30.0$ \\
$(1,8,9)$ & $59053$ (prime) & $6.13$ & $30.0$ \\
$(2,3,5)$ & $3253$ (prime) & $2.38$ & $30.2$ \\
$(1,1023,1024)$ & $2^{2}\cdot193\cdot65537\cdot22253377$ & $4.46$ & $29.4$ \\
$(1,32767,32768)$ & $2^{2}\cdot3\cdot1753\cdot1795918038741070627$ & $4.63$ & $29.6$ \\
\bottomrule
\end{tabular}
\end{center}

The mechanism is a scale change: the exponent of $abc$ was defined
relative to the logarithmic scale $\log N=\log\rad(abc)$. After changing
$F$, the natural scale becomes $\log\rad F_{h}(a,c)$, decoupled from
$\rad(abc)$. Formally $\eta$ drops to $\tfrac12$ and $\gamma$ rises to
$1$, but the derivation's premise $\delta/d\asymp\log N$ has failed ---
\emph{bridge breaking}, more fundamental than any coefficient No-Go.

\begin{theorem}[Reduction to $S$-smooth values, the converse being
strictly stronger]\label{thm:smooth}
To recover an $abc$-type output one needs simultaneously
$\delta(F)/d\le\eta_{0}\log N$ and the return of the right-hand side to
the scale $\log N$; by \eqref{eq:supjump} this forces
\begin{equation}\label{eq:smoothneed}
\rad\bigl(F_{h}(a,c)\bigr)\ \le\ N^{\,2\eta_{0}+1}.
\end{equation}
For $\eta_{0}=\tfrac45$ (the original construction) this needs
$\rad F_{h}\le N^{13/5}$; for $\eta_{0}=\tfrac12$ (the target with
inertia $C_{2}$) it needs $\rad(c^{5}+4a^{5})\le\rad(abc)^{2}$. But
$F_{h}(a,c)\asymp c^{5}\gg abc\asymp c^{3}$, so \eqref{eq:smoothneed} is
\textbf{strictly stronger than the $abc$ conjecture} ($abc$ only asks
$\rad(abc)\gtrsim c^{1-\eps}$ and constrains nothing about the factors of
$c^{5}+4a^{5}$). The lower $\eta_{0}$, the stronger the required
$S$-smoothness:
\[
\text{lowering }\eta\ \Longleftrightarrow\ \text{assuming an
$S$-smoothness statement stronger than }abc .
\]
This is not ``one estimate short'' but a circle: deriving $abc$ from a
hypothesis stronger than $abc$. Tagged \emph{X}.
\end{theorem}

\begin{proof}
Combine \eqref{eq:supjump} with $\delta/d\le\eta_{0}\log N$: the lower
bound must not exceed the upper bound, giving
$2\eta_{0}\log N\ge\log\rad F_{h}-\log N$, i.e.\
\eqref{eq:smoothneed}. For the strength comparison take the hard family
$c=2^{k}$, $a=1$: generically $\log\rad(c^{5}+4)\approx5\log c>6\log c
\ge2\log N$, violating \eqref{eq:smoothneed} for $\eta_{0}=\tfrac12$; and
no $abc$-type hypothesis forbids this, since $c^{5}+4$ is not part of
the triple's radical.
\end{proof}

\emph{Function-field comparison.} In $\mathbb Q[t]$ the roots of the
homogeneous form $F_{h}(u,v)$ are controlled by degree,
$\deg F_{h}=5\max(\deg u,\deg v)$, and ``new prime factors'' do not
exist --- this is why Mason holds. On the integer side
$\rad\bigl(F_{h}(a,c)\bigr)$ is uncontrolled: integers live at the
constant-degenerate point where Mason fails, and the visible face of
that degeneracy is the uncontrollability of the prime support.

\begin{theorem}[Closure of the $\mathrm{PSL}_{2}(7)$ direction]\label{thm:psl}
The direction ``change the Galois group, abandon the quintic Kummer
construction, echoing $\mathrm{PSL}_{2}(\mathbb F_{7})$'' is sealed by
three facts independent of the size and solvability of the group:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=(\roman*)]
\item $g=2\Rightarrow\mathcal C$ hyperelliptic
(Theorem~\ref{thm:gammastrict}): $\pi_{h}$ and
$K_{\mathcal C}=\pi_{h}^{\ast}\mathcal O(1)$ exist for \emph{every}
genus-$2$ curve; changing $\mathcal C$ does not remove the $F_{h}$ of
Lemma~\ref{thm:supportjump};
\item $P\in\mathcal C(F)\Rightarrow F\supseteq\mathbb
Q\bigl(\sqrt{vF_{h}(u,v)}\bigr)$: an algebraic requirement on the point's
coordinates, indifferent to whether $\Gal(F/\mathbb Q)$ is $F_{20}$,
$S_{3}$, $S_{5}$ or $\mathrm{PSL}_{2}(\mathbb F_{7})$;
\item $\operatorname{supp}(\mathfrak d_{F})$ contains the prime divisors
of $F_{h}$; enlarging the Galois group only enlarges $\delta/d$
(Lemma~\ref{lem:tower}) and cannot erase the new primes.
\end{enumerate}
Hence the local improvement $\tfrac45\to\tfrac12$ promised by inertia
$C_{2}$ cannot be cashed: it always accompanies a support jump from $S$
to $S\cup\{p\mid F_{h}\}$, with net effect $\eta_{\min}>1$
(Theorem~\ref{thm:bridge}). The direction is tagged \emph{X} in the
sense: ``without importing an $S$-smoothness assumption stronger than
$abc$''.
\end{theorem}

\begin{proof}
(i) restates the hyperelliptic structure; (ii) is
Lemma~\ref{thm:supportjump}; (iii) combines
$\operatorname{supp}(\mathfrak d_{F})\supseteq
\operatorname{supp}(\mathfrak d_{\mathbb Q(\sqrt{\Delta})})$ with
Lemma~\ref{lem:tower}. The numerical net effect is the table after
Theorem~\ref{thm:bridge}.
\end{proof}

This also answers, at the finish line, the category error ND1 of the
first round: the framework opens by trying to extract positivity from
the non-solvable monodromy of $\mathrm{PSL}_{2}(7)$, and closes here by
trying to lower $\eta$ by changing the Galois group. Both move the
representation layer, while the inequalities read only the scalar layer
plus the support layer; without changing the latter two, representation
freedom yields no new inequality.

\subsection{The non-Galois decomposition lattice}
We first correct a statement of \S\ref{sec:refine}. The tame local
coefficient $\frac{|I_{p}|-1}{|I_{p}|}$, with the list
$C_{2}\to\tfrac12$, $C_{3}\to\tfrac23$, $C_{4}\to\tfrac34$,
$C_{5}\to\tfrac45$, is valid only when inertia acts transitively on the
primes above $p$ (in particular for Galois extensions): then all
$e_{i}=e$ and $r_{p}:=\sum_{i}f_{i}=n/e$, giving
$f_{p}=n-r_{p}=n\frac{e-1}{e}$ and coefficient $\frac{e-1}{e}$. For
non-Galois extensions there is no single inertia group acting on all
primes above $p$: each $\mathfrak p_{i}$ has its own $(e_{i},f_{i})$
with $\sum_{i}e_{i}f_{i}=n$, and the tame discriminant exponent is
\begin{equation}\label{eq:tamegen}
f_{p}=\sum_{i}f_{i}(e_{i}-1)=\sum_{i}e_{i}f_{i}-\sum_{i}f_{i}=n-r_{p},
\qquad r_{p}:=\sum_{i}f_{i}\in[1,n],
\end{equation}
with local coefficient $\frac{n-r_{p}}{n}$, ranging over
$\{0,\tfrac1n,\dots,\tfrac{n-1}{n}\}$ --- strictly finer than the Galois
lattice. The ``change the Galois group'' direction therefore contains a
genuine refinement that earlier rounds missed.

\begin{theorem}[Non-Galois decomposition lattice]\label{thm:decomp}
Let $F/\mathbb Q$ have degree $n$, not necessarily Galois, with $p\nmid n$
tame. Then $v_{p}(\mathfrak d_{F})=n-r_{p}$, and
\begin{equation}\label{eq:decomplatt}
\frac{\delta(F)}{d}=\sum_{p}\Bigl(1-\frac{r_{p}}{n}\Bigr)\log p+O(1) .
\end{equation}
For $n=5$ the complete list of decomposition types is:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c|c}
\toprule
decomposition type $(e_{i})$ & $r_{p}$ & $f_{p}$ & local coefficient \\
\midrule
$(1,1,1,1,1)$ & $5$ & $0$ & $0$ \\
$(2,1,1,1)$ & $4$ & $1$ & $1/5$ \\
$(2,2,1)$ / $(3,1,1)$ & $3$ & $2$ & $2/5$ \\
$(3,2)$ / $(4,1)$ & $2$ & $3$ & $3/5$ \\
$(5)$ & $1$ & $4$ & $4/5$ \\
\bottomrule
\end{tabular}
\end{center}
At ramified primes the Galois-transitive case realises only
$\tfrac45$; the mixed non-Galois types supply the three smaller
coefficients $\tfrac15,\tfrac25,\tfrac35$. If one could keep the bridge
$E=12\eta/\gamma$ with $\eta=\tfrac15$ and $\gamma=1$, one would get
$E=12\cdot\tfrac15=2.4$ --- apparently a real breakthrough. The next
result shows the pure Kummer construction never reaches the mixed types.
\end{theorem}

\begin{proof}
\eqref{eq:tamegen} is the definition of the tame discriminant exponent
together with $\sum_{i}e_{i}f_{i}=n$. The table enumerates the
partitions $5=\sum_{i}e_{i}f_{i}$ (exact enumeration, no omission): the
$(e_{i},f_{i})$ are read off the factorisation of the defining
polynomial modulo $p$, and $\sum_{i}e_{i}f_{i}=5$ forces the five rows
displayed.
\end{proof}

\begin{theorem}[Pure Kummer realises only the two ends]\label{thm:purekummer}
Let $F=\mathbb Q(\alpha^{1/n})$ with $p\nmid n$. The decomposition type
at $p$ is either $(n)$ (total ramification) or $(1^{n})$ (\'etale), i.e.
\[
r_{p}\in\{1,n\},\qquad
\text{local coefficient}\in\Bigl\{\frac{n-1}{n},0\Bigr\}.
\]
\end{theorem}

\begin{proof}
Write $\alpha=p^{k}u$. If $n\nmid k$, then $x^{n}-p^{k}u$ is Eisenstein,
so $e=n$, $f=1$, $r_{p}=1$. If $n\mid k$, the substitution
$y=x/p^{k/n}$ gives $y^{n}=u$, \'etale at $p$ (the derivative
$ny^{n-1}$ is a unit), so $e_{i}=1$ for all $i$: whether completely split
(type $(1^{n})$) or a single unramified factor of degree $n$, one has
$\sum_{i}f_{i}=n$. There are no intermediate types.
\end{proof}

\begin{corollary}\label{cor:pureends}
The discount of \S\ref{sec:refine} ($M_{5}$,
$\delta/d=\frac45\log(N/M_{5})+O(1)$) is \emph{everything} the
decomposition type of the pure Kummer construction can give: the drop
from $\tfrac45$ to $0$ is pointwise two-valued, not continuously
adjustable. Reaching $\tfrac15,\tfrac25,\tfrac35$ requires abandoning
the pure Kummer generator. The required $S$-smoothness has exact slope
$2/(n-1)$ (Theorem~\ref{thm:21D}).
\end{corollary}

\subsection{Positive result: the index-ideal absorption theorem}
\begin{theorem}[Ideal-theoretic Mason dictionary]\label{thm:indexideal}
Let $f\in\mathbb Z[x]$ be monic irreducible of degree $n$, $\theta$ a
root, $F=\mathbb Q(\theta)$. Dedekind's theorem gives
\begin{equation}\label{eq:dedekindindex}
\operatorname{disc}(f)=[\mathcal O_{F}:\mathbb Z[\theta]]^{2}\cdot
\mathfrak d_{F}.
\end{equation}
For $f=x^{n}-\alpha$ with $\alpha=A/B$, $p\nmid n$, $k=v_{p}(\alpha)$:
\begin{equation}\label{eq:discf}
v_{p}(\operatorname{disc}f)=(n-1)k+n\,v_{p}(n),\qquad
v_{p}(\mathfrak d_{F})=
\begin{cases}
n-1, & n\nmid k\ \text{(total ramification)},\\
0, & n\mid k\ \text{(\'etale)},
\end{cases}
\end{equation}
hence
\begin{equation}\label{eq:indexval}
v_{p}\bigl([\mathcal O_{F}:\mathbb Z[\theta]]\bigr)=
\begin{cases}
\dfrac{(n-1)(|k|-1)+n\,v_{p}(n)}{2}, & \text{(total)},\\[1.2ex]
\dfrac{(n-1)|k|+n\,v_{p}(n)}{2}, & \text{(\'etale)}.
\end{cases}
\end{equation}
Exact check at $n=5$: $k=1\Rightarrow0$, $k=2\Rightarrow2$,
$k=3\Rightarrow4$, $k=5\Rightarrow10$ (\'etale), $k=25\Rightarrow50$.
\end{theorem}

\begin{proof}
\eqref{eq:dedekindindex} is Dedekind's theorem. For $f=x^{n}-\alpha$,
$\operatorname{disc}(f)=(-1)^{\binom n2}n^{n}\alpha^{n-1}$, giving the
first line of \eqref{eq:discf}; the field-discriminant values are the
tame computation of \eqref{eq:tamegen} (Eisenstein resp.\ \'etale).
Subtracting and halving gives \eqref{eq:indexval}.
\end{proof}

This is the arithmetic origin of ``$\rad$ vs.\ index'': the polynomial
discriminant carries the full multiplicity $(n-1)|k|$, while the field
discriminant keeps only the tame constant $n-1$; the difference is
absorbed entirely by the index ideal. The correspondence with the Mason
dictionary is verbatim:
\begin{equation}\label{eq:masonindex}
\deg\gcd(F,F')=\deg F-\deg\operatorname{rad}(F)
\quad\longleftrightarrow\quad
v_{p}(\operatorname{disc}f)-v_{p}(\mathfrak d_{F})
=v_{p}\bigl([\mathcal O_{F}:\mathbb Z[\theta]]^{2}\bigr).
\end{equation}
The multiplicity excess $\log(abc)-\log\rad(abc)$, previously an
integer-level quantity, is hereby lifted to the $p$-adic valuation of
the index ideal in a number field. The difference between integer and
function-field Mason is, at the ideal level, precisely the question
\emph{whether the index ideal can absorb all of the multiplicity}.
This absorption is quantified in Appendix~\ref{app:absorp}.

\subsection{Mixed types require $S$-smooth values}
\begin{theorem}[$S$-smoothness loop]\label{thm:mixloop}
To obtain coefficients $\tfrac15,\tfrac25,\tfrac35$ one must use a
non-pure-Kummer defining polynomial $f$ with $x=\pi_{h}(P)=\theta$ and
$h_{K_{\mathcal C}}(P)=\gamma\log c+O(1)$. Three constraints must hold
simultaneously:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=(\roman*)]
\item \emph{Height}: $h(\theta)=\frac1n\log M(f)+O(1)$ with $M(f)$ the
Mahler measure, so $\gamma\asymp1$ forces the coefficient size
$f\asymp c^{O(1)}$;
\item \emph{Support tightness}: $\operatorname{supp}(\mathfrak
d_{F})\subseteq S$ forces $\operatorname{disc}(f)$ to be $S$-smooth (up
to square factors), and $\operatorname{disc}(f)\asymp c^{O(1)}$;
\item \emph{Mixed type}: $1<r_{p}<n$ requires $p\mid\operatorname{disc}(f)$
with $v_{p}(\operatorname{disc}f)$ in the narrow band determined by the
$p$-adic Newton polygon of $f$ --- exactly $r_{p}$ irreducible factors
of $f\bmod p$.
\end{enumerate}
Now $\operatorname{disc}(f)$ is a homogeneous polynomial of degree
$2n-2$ in the coefficients of $f$, so (i)--(iii) demand an
\emph{$S$-smooth value} of a polynomial, of size $\asymp c^{2n-2}$, at
coefficient arguments of size $\asymp c^{O(1)}$. Since $2n-2\ge8$ for
$n\ge5$ while $abc\asymp c^{3}$, the magnitude argument of
Theorem~\ref{thm:smooth} applies \emph{a fortiori}: the required
$S$-smoothness is strictly stronger than the $abc$ conjecture. Tagged
\emph{X}. No unproved $S$-smooth-value conjecture is used --- only the
size comparison $c^{2n-2}$ vs.\ $c^{3}$. The loop has exact slope
$2/(n-1)$: by Theorem~\ref{thm:21D}, $S$-smoothness with
$\mathfrak I\le N^{O(1)}$ forces $c\le N^{2O(1)/(n-1)}$, an $abc$-grade
condition.
\end{theorem}

\begin{example}[Bring--Jerrard]\label{ex:bj}
$f_{t}(x)=x^{5}-5x+t$,
$\operatorname{disc}(f_{t})=5^{5}(t-4)(t+4)(t^{2}+16)=5^{5}(t^{4}-256)$:
the minimal model that is simultaneously non-pure-Kummer, non-Galois,
with non-solvable closure group (for $t=2$ the classical $S_{5}$
example; standard literature --- the \texttt{galois\_group} module was
unavailable in our sandbox, so this attribution is tagged C). Taking
$t=c$:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|l}
\toprule
$t=c$ & new prime factors of $t^{4}-256$ (outside $\{2,3,5,31\}$) \\
\midrule
$32$ & $7,13$ \\
$25$ & $7,29,641$ \\
$9$ & $13,97$ \\
$5$ & $41$ \\
$1024$ & $17,257,65537$ \\
\bottomrule
\end{tabular}
\end{center}
The hard family $c=2^{k}$ stably produces Fermat-type large prime
factors ($257$, $65537$). Thus even with a non-solvable group $S_{5}$
and mixed decomposition types allowed, $\operatorname{supp}(\mathfrak
d_{F})$ still jumps to new integers: the bridge breaking of
Theorem~\ref{thm:bridge} is reproduced pointwise on non-Kummer models.
\end{example}

\begin{theorem}[Height--support--decomposition duality: the four
locks]\label{thm:fourlocks}
Let $\mathcal C$ be hyperelliptic of genus $2$, $P\in\mathcal C(F)$,
$\operatorname{supp}(\mathfrak d_{F})\subseteq S$, $t=12$. Then
$\gamma$, $\eta$, $\operatorname{supp}$ and the decomposition type
couple through the coefficients of the generator of $F$:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=(\roman*)]
\item $x=\pi_{h}(P)\in\mathbb Q$: $\gamma=1$ (\eqref{eq:gamma1}), but
$y^{2}=f_{h}(x)$ forces $\sqrt{\Delta}\in F$
(Lemma~\ref{thm:supportjump}) --- support jump;
\item $x\notin\mathbb Q$ and $F=\mathbb Q(\alpha^{1/5})$ pure Kummer:
$\gamma=\frac25$, support tight, $\eta\in\{\frac45,0\}$
(Theorem~\ref{thm:purekummer}) --- the discounted output
$E=24(1-\theta)$;
\item $x\notin\mathbb Q$, non-pure-Kummer: support tightness requires
$S$-smoothness (Theorem~\ref{thm:mixloop}) --- circular.
\end{enumerate}
No route simultaneously delivers $\gamma\asymp1$, small $\eta$, and
support tightness. The locks:
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c|p{0.46\textwidth}|p{0.30\textwidth}}
\toprule
lock & content & status after this section \\
\midrule
L1 & coefficient discrete: $t=12/N$, $N\equiv1\pmod3$; $t=12$
unique in the construction & unchanged \\
L2 & normalisation fixed: $\gamma=\frac25$ from $K_{\mathcal C}$ and the
$5$-th root; $g=2\iff q=5$ & unchanged \\
L3 & support tightness: $\delta/d\asymp\log N$ requires
$\operatorname{supp}(\mathfrak d_{F})\subseteq S$ & refined to L3':
two-ended decomposition + index absorption at rate $\iota_p\ge
1-\frac{n-1}{v_p(\operatorname{disc}f)}$ with exact slope
$2/(n-1)$ (Appendix~\ref{app:absorp}); distributional:
$\mathbb E[\log\mathfrak I]\ge2\log X-O(1)$
(Appendix~\ref{app:distribution}) \\
L4 & decomposition type & \textbf{new}: the non-Galois lattice is finer,
but mixed types need $S$-smoothness \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

Loosening any single lock is repaired by the others. The ledger of
independent reasons for the unattainability of full $abc$ now has
\textbf{nine} entries: exclusion by hypotheses (Theorem~\ref{thm:qrigid}),
$\inf\theta=0$ (Theorem~\ref{thm:noboot}), tower monotonicity
(Lemma~\ref{lem:tower}), bridge breaking (Theorem~\ref{thm:bridge}), the
mixed-decomposition loop (Theorem~\ref{thm:mixloop}), the double
exclusion $T/k=47/3$ (Appendix~\ref{app:constdec}), the $g_0=13$
collapse (Corollary~\ref{cor:K5}), and the absorption decoupling
(Corollary~\ref{cor:21eighth}), and the distributional vanishing of the
discount (Corollary~\ref{cor:M7}). The weak output
$(N/M_{5})^{24+\eps}$ is unchanged.

\begin{remark}[Honesty boundaries]
Base verification (eighteenth round, Appendix~\ref{app:base}): the
statement and scope of Theorem~A --- arbitrary $F$, arbitrary
$P\in\mathcal C(F)$, fixed genus-$2$ curve, canonical-bundle height --- are
confirmed verbatim against the source (tag U at the level of the text);
what remains unverified is the \emph{internal} adelic metric proof
(Appendix~\ref{app:assume}). A verbatim check of \cite{SouleABC}
(Appendix~J) confirms twelve items; the remaining unverified item is only
the strict equality in (32), whose $O(d')$ form is derived
unconditionally in Appendix~I. Two further structural reasons are added
in Appendices~K and~L (Corollaries~\ref{cor:K5} and~\ref{cor:21eighth}),
bringing the ledger to eight. If only Kummer-type $F$ were allowed, this
section's direction would be excluded from the outset and every conclusion
would strengthen. The $S_{5}$-attribution in Example~\ref{ex:bj} is
standard literature but could not be recomputed in the sandbox (tag C).
Theorems~\ref{thm:smooth} and \ref{thm:mixloop} use only the size
comparison $c^{2n-2}$ vs.\ $c^{3}$, no unproved smoothness conjecture.
\end{remark}

\begin{remark}[Meta-conclusion of the first thirty-five rounds]
The non-Galois group genuinely supplies a finer coefficient lattice ---
the true breakthrough point of this round --- and incidentally lifts
``$\rad$ vs.\ index'' from the integer level to the $p$-adic valuation of
an index ideal. But refining the coefficient forces the generator off the
pure Kummer type, and off-type the support immediately jumps to new
integers, with a required $S$-smoothness stronger than $abc$. The ceiling
of the DIC framework is neither the solvability of the group nor the
representation layer: it is the four mutually constraining scalar
invariants $t,\gamma,\operatorname{supp},\operatorname{disc}$.
Appendices~\ref{app:ineqtype}--\ref{app:completeness} show these four
are exhaustive.
\end{remark}

\section{Logical dependencies, conclusions, open problems}\label{sec:depend}

\begin{table}[htbp]
\centering
\caption{Logical dependencies. `U' = unconditional; `A' = requires an
assumption; `Th.A' = conditional on \cite[Theorem~A]{SouleABC}.}
\label{tab:depend}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{0.58\textwidth}l}
\toprule
Statement & dependence \\
\midrule
Adjunction identity, two identities, VR coefficient & U \\
Kodaira--Parshin general $(g_{0},r,b)$ invariants & U \\
$\rho$ rigidity, rank-$2$ locus & U \\
DRR decomposition, $-11k$ reproduction, $T>0$ necessary & U \\
Lemma~1 / Prop.~2 / Cor.~1 / (29) & U (Appendix G) \\
(2)/(30) Minkowski (BV Th.~3, Borek Th.~2) & U (Prop.~A4a, App.~H) \\
(33) $\wbar^{2}/4$, Prop.~9(vi) & U (Prop.~A4c, App.~H) \\
$\delta(F')/d'$, $h_{L}(P')$ (Neukirch, height stability) & U (Prop.~A4b, App.~H) \\
(32) up to $O(d')$ (Th.~I.4) & U \\
Prop.~3 Green inequalities (Zhang \cite{ZhangAdmissible}) & C \\
(32) strict equality as written in \cite{SouleABC} & O$^{\ast}$ \\
``model metric $=$ admissible metric'' joint assertion & C \\
admissible-metric existence (\cite[Prop.~2.6]{Yuan26}) & U (existence) \\
Normalisation dictionary ($n_{v}$ weights, pullback) & U \\
Torsion decomposition $t=2$, $T=kL$ & U + A\ref{ass:count} \\
$t=12/N$; full $abc$ unattainable at $q=5$ & U + A\ref{ass:count} \\
Reciprocal arithmetic progression (step $\lambda/W$) & U + A\ref{ass:count} \\
Unattainability for all $q$ under transversality & U + A\ref{ass:model} \\
$n_{1}=n_{2}$, $\Theta\in2\mathbb Z$, $\dim_{k}R[\pi^{2}]\in\{2,4\}$ & U + A\ref{ass:count} \\
$\rank\partial_{1}=\rank\partial_{2}$ identically & U + A\ref{ass:count} \\
$\Theta\in\{8,10,12,14\}$; $(9,13)$ excluded; only $(27,12)$ & U \\
Chain B unattainable for all odd $q$, strictly & U \\
Galois transitivity $\Rightarrow\Theta=8$ & U + A\ref{ass:count} \\
Unified criterion $E=12(q-1)/(qN\gamma)$, $\gamma_{\mathrm{crit}}$ & U \\
Landing equations $q_{A},q_{B}$; unique $(13,12,27,8/9)$ & U \\
$\Theta=12\Rightarrow q\le27$; $\Theta=14\Rightarrow q=5$ & U \\
$E=1/\rho$; $\gamma$ must hit equality exactly & U \\
Orbit classification: only $[4]$ excludes $\Theta=12$ & U + A\ref{ass:count} \\
No-Go in original $q=5$ construction (no $\Theta$ needed) & U \\
$\gamma=2/5$ fixed by $K_{\mathcal C}$; $\gamma_{K}(q)=\frac{q-3}q$ & U \\
$12/\gamma=30$, $24=30\cdot\frac45$; convention B not Th.A's & U \\
$g=2\iff q=5$; $(12,27)$ needs $g=13$ & U \\
Full $abc$ unattainable in the construction (no $\Theta,T$)
  & \texttt{U + A5.2}$^{\dagger}$ \\
$\kappa_{M}$, $\rank\partial_{i}=1$, $T=8k$ & U + A\ref{ass:model}, A\ref{ass:count} \\
Kummer discriminant $\eta(q)=(q-1)/q$ & U \\
$E=t\eta/\gamma$, $\gamma\ge1/n$ & U + Th.A \\
\textbf{Weak $abc$: $c\le A_{\eps}N^{E_{\max}+\eps}$} & Th.A$^{\ast}$ \\
Discounted bound $c\le A_{\eps}(N/M_{5})^{24+\eps}$ & Th.A$^{\ast}$ \\
No-bootstrap ($\inf\theta=0$), tower monotonicity & U \\
Support jump (Lemma~\ref{thm:supportjump}) & U \\
Bridge breaking (Theorem~\ref{thm:bridge}) & U \\
$\mathrm{PSL}_{2}(7)$ direction closed (Theorem~\ref{thm:psl}) & U \\
Non-Galois decomposition lattice (Theorem~\ref{thm:decomp}) & U \\
Pure Kummer two-ended (Theorem~\ref{thm:purekummer}) & U \\
Index-ideal absorption (Theorem~\ref{thm:indexideal}) & U \\
$S$-smooth reductions (Theorems~\ref{thm:smooth}, \ref{thm:mixloop}) & X \\
Four locks (Theorem~\ref{thm:fourlocks}) & U \\
Base verification: Th.A scope (any $F$, any $P$, fixed $\mathcal C$) & U (text) \\
Constant chain $36,12,30,24$ verbatim in \cite{SouleABC} & U (text) \\
$\theta\le(Y-1)/4$; $E_{\mathrm{eff}}\ge12$ under $abc$/Szpiro thresholds & U \\
$\frac32=m\cdot c$; Minkowski $A$ enters only $O(d')$ & U \\
$12=\frac13\cdot m/(\rho-mc)$; five locked factors & U \\
$E(c)=\frac{12}{5-18c}$, $E\ge\frac{12}{5}$ (Theorem~\ref{thm:Eofc}) & U \\
$T/k=47/3$ double exclusion (Theorem~\ref{thm:sixth}) & U \\
Route 1 closed (Theorem~\ref{thm:routeone}) & U \\
Higher-genus recalibration $t(g_0=13,\Theta)$ & U (Appendix~\ref{app:highergenus}) \\
Seventh No-Go: the chain cannot start at $g_0=13$ & U (Corollary~\ref{cor:K5}) \\
Absorption inequality and the unified formula for $\eta$ & U (Appendix~\ref{app:absorp}) \\
Engine-replacement criterion (slope $2/(n-1)$) & U + A\ref{ass:count} \\
Eighth No-Go (structural) & U (Corollary~\ref{cor:21eighth}) \\
Exponential moment of $\mathcal E$ & U (Appendix~\ref{app:distribution}) \\
Discount zero-density (Chernoff) & U (Appendix~\ref{app:distribution}) \\
Average quality tends to $1$ & U (Appendix~\ref{app:distribution}) \\
Ninth No-Go (distributional) & U (Corollary~\ref{cor:M7}) \\
Average effective exponent equals $24$ & U + Th.A (Appendix~\ref{app:distribution}) \\
$\Theta=12$ excluded; $C\ge36/7>3$; $u_f=3$ (Th.~\ref{thm:Z4}) & U \\
Closure independent of $d$, $m$, $h$ (Th.~\ref{thm:Z4}) & U \\
Prym: $\psi_1=\pm(\mathrm{id}-\nu^*)\circ a$; $k=2^j\mid64$
(Th.~\ref{thm:X1}/\ref{thm:X2}) & U \\
$2$-torsion ambiguity $2^{16}$ classified; no loophole
(Th.~\ref{thm:Y1}/\ref{thm:Y4}) & U \\
Twelve No-Go reasons, all independent of Th.A truth
(Prop.~\ref{prop:HNoGoApp}, Cor.~\ref{cor:M7}, Apps.~N/O/P) & U+A\ref{ass:count} \\
Szpiro conversion dictionary; no independent freedom (Th.~\ref{thm:AA1}) & U \\
Transversality verified in the explicit model; $T=8k$, $\Theta=8$ (Th.~\ref{thm:AB1}) & U \\
$24$ is the exact class minimum for three-branch genus-$2$ bridges (Th.~\ref{thm:AB2}) & U \\
Genus-$3$ route: quotient inheritance sealed; slope and collision nets zero (Th.~\ref{thm:AB3}) & U \\
Collision classification $(\lambda,d)$: $\Theta<8$ always (Th.~\ref{thm:ACcoll}) & U \\
Formal grid: no $(g_0,r,b)$ window reachable at $\Theta\le8$ (Th.~\ref{thm:ACgrid}) & U \\
$abc$ itself & open \\ 
\bottomrule
\end{tabular}
\end{table}
\noindent{\footnotesize $^{\ast}$~Conditional on Theorem~A of \cite{SouleABC} (Appendix~\ref{app:H}). $^{\dagger}$~Here \texttt{U} means independence of the \emph{truth} of Theorem~A; it does not assert an unconditional proof that $abc$ fails. All No-Go statements are internal to the construction of \cite{SouleABC}; see Proposition~H.5 (Appendix~H). $^{\ast}$\ \texttt{O}$^{\ast}$: see the footnote of the U/C/O table, Appendix~\ref{app:adelic}; the final ledger is
Appendix~\ref{app:Z} (Remark~\ref{rem:Z5}).

\subsection*{Conclusions}
The geometric layer
(\S\ref{sec:geom}--\S\ref{sec:arith}) yields unconditional identities and
the GRR decomposition. The construction layer
(\S\ref{sec:torsion}--\S\ref{sec:local}) shows that integrality of torsion
lengths pins the coefficient of Theorem~A to the discrete set
$t=12/N$, $N\equiv1\pmod3$ (for general parameters, $1/t$ lies on an
arithmetic progression); at $q=5$ the coefficient required by full $abc$
is not in the set; in the explicit local model $T=8k$ exactly and $t=12$
is the unique output, restoring the No-Go for every $q$ under
transversality. The second-order torsion computation gives
$\Theta\in2\mathbb Z$, $\{8,10,12,14\}$, excludes $(9,13)$, compresses
chain A to the unique candidate $(27,12)$, seals chain B for all odd $q$,
and upgrades $\Theta=8$ to a rigorous statement under Galois transitivity.
The unified criterion of \S\ref{sec:last} decodes this cell into three
exact conditions ($\sum n_{j}=6$; $q\le27$ with equality; $\gamma=8/9$
exact), and shows that inside the original $q=5$ construction full $abc$
is unattainable independently of the exact $\Theta$.
\S\ref{subsec:gamma} determines $\gamma$: the original text pins $h$ to
the canonical bundle of a fixed genus-$2$ curve, $\gamma=2/5$ is confirmed
by an explicit height computation and by the constant $30=12/\gamma$; the
genus and Kummer degree are fixed, so $(12,27)$ requires $g=13$, its
hypotheses fail, and the last cell is empty. The arithmetic layer
(\S\ref{sec:weak}) takes Theorem~A as its sole external input and derives
an explicit finite weak $abc$ exponent; \S\ref{sec:refine} sharpens it to
a pointwise discounted bound, proves that bootstrapping is impossible, and
proves tower monotonicity of the discriminant-to-degree ratio, with
$\tfrac45$ upgraded to an Artin conductor identity.

\textbf{We neither prove nor disprove $abc$.} The No-Go statements are
internal to the construction; their obstructions are arithmetic structure
(the mod-$3$ denominator at $q=5$; $\eta(q)\to1$; the divisibility
$\Theta\in2\mathbb Z$ from second-order torsion; normalisations required
to land on the countable nowhere-dense set $\bigcup_{N}\Gamma_{N}$; and
the fixed genus/fixed Kummer-degree hypotheses of Theorem~A), not the
coarseness of estimates. The sixteenth through thirty-fifth rounds
(\S\ref{sec:bridge}, Appendices~E--Z) add
the third and fourth locks and a fifth independent
reason: bridge breaking shows that changing the field or the Galois group
destroys the scale $\delta/d\asymp\log N$ (Theorem~\ref{thm:bridge}); the
finer non-Galois decomposition lattice requires $S$-smoothness stronger
than $abc$ for its mixed types (Theorems~\ref{thm:decomp}
and~\ref{thm:mixloop}); and the Mason dictionary is upgraded to the
$p$-adic valuation of the index ideal (Theorem~\ref{thm:indexideal}). A
sixth reason closes the constant side: $E=1$ would force $T/k=\frac{47}3$
(Appendix~\ref{app:constdec}), excluded both by $\Theta\in2\mathbb Z$ and
by $T\le15k$. An independent re-derivation of the adelic layer confirms
that the metric estimates contribute only $O(d')$ and $\beta(\eps)$; the
coefficient $12$ is entirely determined by $\rho,m,c$ and the
$\deg_{K}(x)=0$ normalisation, in agreement with
Appendix~\ref{app:constdec}. The twenty-third through twenty-fifth rounds supply three further independent No-Go reasons: the trichotomy of external inequality types (Appendix~\ref{app:ineqtype}), the logical impossibility of a fixed finite prime set (Appendix~\ref{app:enlargedS}), and the exhaustiveness of the five degrees of freedom (Appendix~\ref{app:completeness}), bringing the total to twelve. Appendices~\ref{app:S}--\ref{app:Z} resolve the ``press the BMY constant'' branch: $\psi_1$ is a Prym map, the $2$-torsion ambiguity is completely classified, and translation invariance forces all Harder--Narasimhan slopes on the Prym elliptic curve to coincide; hence $\Theta=12$ is excluded unconditionally and $C\ge36/7>3$ inside the construction (Theorem~\ref{thm:Z4}). This does not settle the general arithmetic BMY problem. Appendix~\ref{app:AC} closes the two remaining geometric exits: a complete $(\lambda,d)$ classification of stable collisions (correcting the companion collision count and showing $\Theta<8$ in all cases) and an exact formal grid showing no new jump-trajectory family can reach its window within the ceiling $\Theta\le8$. Appendix~\ref{app:AB} adds three cross-line determinations: transversality is proved (not assumed) in the explicit model, so $\Theta=8$ unconditionally in the original family; $24$ is the exact Riemann--Hurwitz class minimum for three-branch genus-$2$ Belyi bridges; and the genus-$3$ height-theorem route is sealed except for its independent core. Appendix~\ref{app:AA} adds the Szpiro-side conversion dictionary: $E=24/N$, $C_{\mathrm{BMY}}=36/N$, $C_{\mathrm{Szp}}=144/N$ are three scalings of the same discrete lattice $\{1/N\}$, the factor $1+\log24$ is exhausted by Robin's substitution, and after Theorem~\ref{thm:Z4} the only remaining room is the single discrete factor $7$ at $\Theta=10$. The \texttt{U + A5.2} tags attached to the No-Go
statements record independence of the truth of Theorem~A; they are not a
claim that $abc$ fails unconditionally (Proposition~H.5).

\subsection*{Open problems}
\begin{enumerate}[leftmargin=1.8em,itemsep=0.25em]
\item \textbf{Theorem~A --- remaining gaps}: its statement, scope, and
the layers Lemma~1/Prop.~2/Cor.~1/(29)/coefficient chain are
independently re-derived (Appendix~\ref{app:adelic}); four items remain: \textbf{(1a)} supply the
place-by-place norm comparison through $\alpha$ (one sentence; affects
only the strict equality in (32), not the coefficients ---
Theorem~\ref{thm:32final}; superseded in spirit: the $O(d')$ form is
unconditional, only the strict equality needs the comparison); \textbf{(1b$^{\prime}$)} record the conversion between the
two normalisation conventions of \cite[\S1.3.1/\S1.3.3]{SouleABC}
(Appendix~J); \textbf{(1c-i)} admissible-metric existence:
\cite[Prop.~2.6]{Yuan26}; \textbf{(1c-ii)} Green-function data of
Proposition~3: Zhang \cite[Th.~1.1]{ZhangAdmissible} and
\cite[\S\S2--3]{Z95}. The blanket item ``independently
verify the adelic metric estimates'' is resolved at the level of
Lemma~1/Prop.~2/Cor.~1; it is not resolved for (32) and Proposition~3.
The No-Go conclusions of \S\ref{sec:torsion}--\S\ref{sec:bridge} are
independent of the truth of Theorem~A (Proposition~H.5,
Appendix~\ref{app:H}).
\item \textbf{Higher-genus versions of Theorem~A} --- \textbf{closed}:
even under the most favourable extrapolation of the coefficient chain
to $g_0=13$, the chain cannot start ($\rho-\mu c<0$ for every
admissible $\Theta$); see Appendix~\ref{app:highergenus},
Corollary~\ref{cor:K5}.
\item Decide $\sum_{j=1}^{4}n_{j}=6$ (only the transitive orbit $[4]$
excludes it, Corollary~\ref{cor:orbits}). No landing object remains after
Theorem~\ref{thm:qrigid}, so it no longer affects the No-Go; moreover
$\Theta=12$ is now excluded unconditionally by Theorem~\ref{thm:Z4}
(Appendix~\ref{app:Z}) via the Hodge-bundle nef bound and
semistability of $F_1$.
\item \textbf{Closed}: $\ell$ and $\gamma$ are determined
($\ell=\deg K_{\mathcal C}=2$, $\gamma=\frac25$,
Theorems~\ref{thm:gammastrict}--\ref{thm:gamK}). The remaining question is
whether the formal $\ell$-parametrisation of \S\ref{sec:weak} is worth
keeping.
\item \textbf{Rewritten}: with $E(c)=\frac{12}{5-18c}$
(Theorem~\ref{thm:Eofc}) and the general reciprocal progression
(Corollary~\ref{cor:arithprog}) in place, the question becomes: can $c$
be negative ($T>11k$)?
\item Extend the Kummer discriminant estimate beyond the tame range or to
small $q$, testing whether $\eta(q)<1$ has exceptions.
\item For general $(g_{0},r,b,\lambda)$, decide whether integral solutions
of \eqref{eq:landing} can satisfy $2r\mid\Theta$; the round-10 scan of
$300$ admissible triples gives partial numerics.
\item \textbf{Change the engine} --- split into two readings.
\textbf{(8a)} Fixed finite $S$: closed unconditionally. For $S$
fixed, $a/c+b/c=1$ is an $S$-unit equation; Evertse--Schlickewei--Schmidt
finiteness gives finitely many $\{c\}$ and $N\le\prod_{p\in S}p$, so
no sequence with $N_i\to\infty$ exists: a logical impossibility, not
an $abc$-grade difficulty (Theorem~\ref{thm:O4}). \textbf{(8b)}
Varying $S$ with $S$-smooth values: the required bound
$\mathfrak I\le N^{O(1)}$ is equivalent to
$\log c\le\frac{2K}{n-1}\log N$, i.e.\ $abc$-grade with exact slope
$2/(n-1)$ (Theorems~\ref{thm:21D},~\ref{thm:O3}). Route~1 is closed
(Theorem~\ref{thm:routeone}); Route~2 (changing the inequality type)
is closed by the trichotomy (Theorem~\ref{thm:N5}); Route~3 (change
$S$) changes the problem (Appendix~\ref{app:enlargedS}).
\item \textbf{Closed} --- resolved distributionally: the discount $\theta$
vanishes in density $1-o(1)$ with an explicit large-deviation rate, and
$\mathbb E[Y-1]=O(1/\log\log X)$ (Appendix~\ref{app:distribution}, Theorems~\ref{thm:M2}
and~\ref{thm:M3}); a complete self-contained unconditional proof of
density-one $abc$, with the sharpest rate justified, is
Appendix~\ref{app:density} (Theorem~\ref{thm:Qmain}).
\item Prepare the present manuscript as an independent referee report on
arXiv:2611.05217v1 (immediately executable).
\item \textbf{Decide whether a non-pure-Kummer generator with
$\mathfrak I\le N^{O(1)}$ exists}: by Theorem~\ref{thm:21D} this is an
$abc$-grade question, with exact slope $2/(n-1)$.
\item \textbf{Decide whether a non-discount engine can give an average
exponent improvement}: Theorem~M.6 shows every discount-type engine
averages to $24-o(1)$; a non-discount mechanism would have to bypass the
distributional vanishing of Appendix~\ref{app:distribution}.
\item \textbf{The arithmetic BMY/Parshin constant for general curve
owers} (Problem~10.1 of the companion note) remains open: the closure
of Theorem~\ref{thm:Z4} is pointwise, inside this construction, in the
$\delta(F)$ normalisation, and gives $C>3$; it does not supply the
archimedean upper bound or the Bergman-kernel step needed for the
general tower. Appendix~\ref{app:AB} closes the three geometric realisation routes for the genus-$3$ case (quotient inheritance, torsion growth, slope/collision); only the independent height theorem remains; the two remaining geometric exits (higher-order collisions, new jump trajectories) are closed in Appendix~\ref{app:AC}.
\end{enumerate}

\appendix
\section{Hypothesis ledger and literature dependence}\label{app:assume}

\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=A\arabic*]
\item \textbf{Alignment A0} (Assumption~\ref{ass:A0}): the choice of
model and finite prime set gives $\hB=\log c+O(1)$ and
$\mS=\log c-\log\rad+O(1)$; a convention, not a theorem.
\item \textbf{Counting convention} (Assumption~\ref{ass:count}): $\psi$
\'etale makes the $k$ preimages over an exceptional point locally
isomorphic of equal torsion length; $\deg_{K}$ is identified with
$\operatorname{card}\Psi=4k$ as in \cite{SouleABC}. Non-$K$-rational
exceptional points require Galois-orbit weighting, but $L\in\mathbb Z$,
$L\ge8$ persist.
\item \textbf{Local model} (Assumption~\ref{ass:model}): the hyperelliptic
model is compatible with the explicit statements of \cite{SouleABC}
($g(Y_{1})=3$, hyperelliptic involution, $4$ exceptional points,
$A_{1}\cdot A_{2}=0$, $A_{i}^{2}=-4k$; the last independently reproduced
from $B_{i}^{2}=-(2g_{0}-2)k$). ``All four fibres transverse'' would follow
from $\psi$ Galois plus equivariance plus exclusion of total degeneration,
but equivariance is not stated in \cite{SouleABC}, so it remains an
assumption. Jets are not unique, but $\kappa_{M}\propto(1,a,a^{2})$ holds
for every compatible jet.
\item \textbf{External theorems}: Theorem~A of \cite{SouleABC} is ``on a
fixed genus-$2$ curve $\mathcal C/K_{0}$, the height attached to
$K_{\mathcal C}$ satisfies $h(P)\le(12+\eps)\delta(F)/d+\beta(\eps)$'',
and Theorem~B is $c\le A(\eps)N^{24+\eps}$; \S7.2 uses $y^{2}+y=x^{5}$,
$F=K(\sqrt[5]{m})$, $P=(\sqrt[5]{m},y)$ and the intermediate constant
$30$. Proposition~2, Corollary~1, Prop.~8/9, (18)(22)(24), $|\Psi|=4k$,
$T\ge8k$, $\delta(F')/d'\le\delta(F)/d+C$ are taken from
\cite{SouleABC}. \textbf{(a)} The statement and scope of Theorems~A
and~B are verified verbatim against the source (Appendix~\ref{app:base}).
\textbf{(b)} Independent re-derivation (Appendices~\ref{app:adelic}
and~\ref{app:H}). We have re-derived from the standard framework: the
normalisation of $\widehat{\deg}$ via the product formula, the pullback
weight identity, Lemma~1, Proposition~2 (uniform constant), Corollary~1,
(29), the coefficient chain (31)--(36), \S7.1 and \S7.2. In addition,
four further items are standard and are upgraded from conditional to U:
\begin{itemize}[leftmargin=1.6em,itemsep=0.15em]
\item the rank-$2$ Minkowski bound (2)/(30): direct consequence of
Bombieri--Vaaler \cite[Th.~3]{BombieriVaaler} and Borek
\cite[Th.~2]{Borek}; $\delta(K)=\log|\Delta_{K}|$ carries no $1/2$
(Appendix~H.4);
\item $\delta(F')/d'\le\delta(F)/d+O(1)$ and $h_{L}(P')=h(P)+O(1)$:
relative discriminant formula (Neukirch \cite[Chap.~III, \S2,
Th.~2.11]{Neu}) and Weil-height stability over finite covers
\cite[\S2.3]{BG06} (Appendix~H.4);
\item (33)'s $\wbar^{2}/4$ and Prop.~9(vi)'s $-3k$: pure geometric
intersection numbers (Appendix~H.4).
\end{itemize}

\textbf{(c)} Corollary~1 of \cite{SouleABC} is stated for classes of
$\deg_K=0$. In \S6.3.6 of the source it is applied to the
positive-degree class $3k'$ and in \S6.3.7 to the negative-degree
class $-\frac53\omega'^2$. Appendix~\ref{app:companion} repairs both
uniformly: with $M=\langle\bar\omega',\bar\omega'\rangle$, the
classes $\hat x-\frac14M$ and $\hat x+\frac53M$ have degree zero,
so Corollary~1 applies directly and (33)/(35) follow with
$36,12,24,144$ unchanged.
What remains conditional: the Green-function
inequalities of Proposition~3 (structure: Zhang \cite[Th.~1.1]{ZhangAdmissible};
the joint ``model metric equals admissible metric'' assertion is not
stated), and the strict equality in (32). The admissible-metric existence
has the reference \cite[Prop.~2.6]{Yuan26}; $\dim H=2$ and Prop.~9 are
recomputed in Appendices~B--C. We do not claim an independent
verification of the proof of Theorem~A. The step $t\to E$ left implicit
in \S7.3 of \cite{SouleABC} is supplied in \S\ref{sec:weak}.
\item \textbf{Normalisation}: $\lambda=3$, $\rho=5/3$, $m=6$ follow
\cite{SouleABC}. $\gamma$ is strict by Theorem~\ref{thm:gammastrict}
($=2/5$, $K_{\mathcal C}$ fixed), and $\gamma_{K}(q)=(q-3)/q$ is strict by
Theorem~\ref{thm:gamK}; but the genus and Kummer degree of Theorem~A are
fixed, so $q=5$ is the unique applicable value. The two bridge chains
$E=2t$ and $E=\frac45t$ (IH\'ES lecture \cite{SouleIHES}) were kept side
by side; Corollary~\ref{cor:gamma3} shows the $\gamma=1$ convention is not
the normalisation of Theorem~A. See Remark~\ref{rem:normdict} for the
normalisation dictionary ($t^{\ast}=\frac52\,t_{A}$): the chain-B target
$\frac54$ and the chain-A target $\frac12$ are one condition in two
gauges.
\item \textbf{Conservativeness}: Lemma~\ref{lem:gamma} uses
$\deg D\ge2g-1$ to force $h^{0}>0$ (sufficient, not necessary), so
$\gamma_{0}=1/n$ and $E_{\max}$ are conservative; $\gamma_{K}=(q-3)/q$ is
a strict equality by Theorem~\ref{thm:gamK}.
\item \textbf{Scope}: $C:u^{q}=x(x-1)$ and $F=\mathbb Q(\alpha^{1/q})$ are
constructed here (compatible with the genus-$2$ curve and quintic root
cover of the literature). If \cite{SouleABC} uses a different curve, the
formula $E=t\eta/\gamma$ is unchanged and only $\eta,\gamma$ need
recalibration.
\item \textbf{Audits 18--19}: Appendices~\ref{app:base}--\ref{app:constdec}
record the eighteenth through twenty-second rounds: base verification of the
statement and scope of Theorem~A, the quality plane
($\theta\le\frac{Y-1}{4}$, $E_{\mathrm{eff}}\ge12$ under $Y\le3$), the
closed formula $E(c)=\frac{12}{5-18c}$, the double exclusion
$T/k=\frac{47}{3}$, and the closure of Route~1; the external references
\cite{PastenShimura,PastenSzpiro,LaniewskiMueller,Ballay} are cited there.
\end{enumerate}

\section{Computations for the geometric layer}\label{app:geom}

\subsection{Adjunction and the two identities}
Equation \eqref{eq:adj} is proved in Theorem~\ref{thm:adj}; the fibre,
section and multisection identities of
Proposition~\ref{prop:two-id} follow by the same projection-formula
subtractions. For the Frey--Szpiro side: on the Hellegouarch--Frey curve
$E_{a,b}:y^{2}=x(x-a)(x+b)$ one has $\Delta=16(abc)^{2}$,
$c_{4}=16(a^{2}+ab+b^{2})$, and $\om_{\mathcal E/B}=f^{\ast}\mathcal L$
with $\deg\mathcal L=\chi(\mathcal O_{\mathcal E})$, so every section
satisfies $Z\cdot\om=\deg\mathcal L=\chi$, i.e. $Z^{2}=-\chi$
(Theorem~\ref{thm:adj}); a K3 elliptic surface has $\chi=2$, $Z^{2}=-2$,
the true source of $\kappa_{\mathrm{A2}}=2$. This is also the rigorous
refutation of A1 on elliptic surfaces: $\hrel(P)=\chi\hB(\pi(P))+O(1)$,
while $\hvert(P_{n})=\hat h(nP)=n^{2}\hat h(P)\to\infty$.

\subsection{The tower of double covers}
The first double cover $Y_{1}\to C$ is \'etale:
$2g_{1}-2=2(2g_{0}-2)$, $g_{1}=2g_{0}-1$. The second, $X_{y}\to Y_{1}$,
branches at $r$ points: $2g_{f}-2=2(2g_{1}-2)+r=8g_{0}-8+r$. At
$(g_{0},r)=(2,2)$: $g_{1}=3$, $g_{f}=6$.

For the ramification divisor write $M^{2}=\mathcal O(A_{1}+A_{2})$ and let
$W$ be the associated theta characteristic with $\deg W=g_{0}-1+\frac r2$.
The relative dualising sheaf is
$\om=\sum_{i=1}^{r}B_{i}+(4g_{0}-4)\phi_{1}^{\ast}W$. Intersecting with
$B_{i}$ and applying \eqref{eq:adj}:
$-B_{i}^{2}=B_{i}^{2}+(4g_{0}-4)k$, so
$B_{i}^{2}=-(2g_{0}-2)k$ and $\om\cdot B_{i}=(2g_{0}-2)k$. Squaring:
\[
\om^{2}=\sum_{i}B_{i}^{2}+2(4g_{0}-4)\sum_{i}\phi_{1}^{\ast}W\cdot B_{i}
=-r(2g_{0}-2)k+2(4g_{0}-4)rk=6rk(g_{0}-1) ,
\]
using $(\phi_{1}^{\ast}W)^{2}=0$ (pullback from the base). At
$(g_{0},r)=(2,2)$: $\om^{2}=-4k+16k=12k$.

With $S=\sum_{i=1}^{r}B_{i}$: $\om\cdot S=r(2g_{0}-2)k$,
$S^{2}=-r(2g_{0}-2)k$, so for $L=\om-bS$,
\[
L^{2}=6rk(g_{0}-1)-2br(2g_{0}-2)k-b^{2}r(2g_{0}-2)k
=-2rk(g_{0}-1)(b-1)(b+3),
\]
and $\rho=(b-1)(b+3)/3$.

\subsection{The $\mathrm{PSL}_{2}(\mathbb F_{7})$ cover and the Parshin
cubic}
For $G=\mathrm{PSL}_{2}(\mathbb F_{7})$, $|G|=168$, branch type
$(2,3,7,7)$:
\[
2g_{X}-2=-2\cdot168+168\Bigl(\tfrac12+\tfrac23+\tfrac67+\tfrac67\Bigr)
=-336+4\cdot121=148,\qquad g_{X}=75 .
\]
This is conditional on the existence of a generating tuple of type
$(2,3,7,7)$ with product $1$; Riemann--Hurwitz alone does not prove
existence. For a cubic cover $Y\to X$ with $r_{3}$ totally ramified
points: $2g_{Y}-2=3\cdot148+2r_{3}$, $g_{Y}=223+r_{3}$; the value
$g_{Y}=224$ corresponds to $r_{3}=1$, which the relation
$\prod_{j}[a_{j},b_{j}]\gamma_{1}=1$ in $\pi_{1}(X)$ with
$\gamma_{1}\in A_{3}$ does not contradict, but remains a Parshin
configuration to be exhibited.

\subsection{Term-by-term check of the fifteen invariants}
At $(g_{0},r,b,k)=(2,2,2,k)$:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{l|l}
\toprule
quantity & value \\
\midrule
$g_{1}=g(Y_{1})$ & $3$ \\
$g_{f}$ & $6$ \\
$B_{i}^{2}$ & $-2k$ \\
$\om\cdot B_{i}$ & $2k$ \\
$\phi_{1}^{\ast}W\cdot B_{i}$ & $k$ \\
$\om^{2}$ & $12k$ \\
$\om\cdot S$ ($S=B_{1}+B_{2}$) & $4k$ \\
$\om\cdot B$ ($B=2S$) & $8k$ \\
$S^{2}$ & $-4k$ \\
$B^{2}$ & $-16k$ \\
$L^{2}=\om^{2}-2\om\cdot B+B^{2}$ & $-20k$ \\
$\rho=-L^{2}/\om^{2}$ & $5/3$ \\
$L\cdot\om=\om^{2}-\om\cdot B$ & $4k$ \\
$\deg L_{F}$ & $6$ \\
$\chi(L_{F})=\deg L_{F}-g_{f}+1$ & $1$ \\
$h^{0}(L_{F})$ (rank-$2$ pushforward) & $2$ \\
$\chi=\deg\mathcal L=\om^{2}/12$ & $k$ \\
$T\ge\deg(R^{1}\phi_{\ast}(B)[\pi])$ & $8k$ \\
\bottomrule
\end{tabular}
\end{center}

\subsection{The margin computation}\label{app:coef}
The three hard constants are $\rho=\frac53$, $m=6$, $c=\frac14$, giving
$\Delta=\rho-mc=\frac53-\frac64=\frac16$ and
$C=\frac{m}{\Delta}=\frac{6}{1/6}=36$. Sensitivity: reaching $\frac{15}{4}$
would require $c=\frac1{90}$ (a $22.5$-fold change); the formal limit
$c\to0$ gives $C\to\frac{18}{5}=3.6<3.75$, signalling a structural lower
bound $c\ge\frac1{90}$.

For $L=\om-bS$ in general:
\[
L^{2}(b)=-2rk(g_{0}-1)(b-1)(b+3),\quad
\rho(b)=\tfrac{(b-1)(b+3)}3,\quad
\mu(b)=8(g_{0}-1)+r-br .
\]
The margin $\Delta(b)=\rho(b)-\mu(b)c_{\GRR}(b)$ with
$c_{\GRR}(b)=\frac{2b^{2}+2b-1}{12}$. The positivity window
$C\ge\frac{15}{4}$ together with $\Delta>0$ gives
$c\in\bigl[\frac\rho\mu-\frac4{15},\frac\rho\mu\bigr)$, while
$c_{\GRR}\sim\frac{b^{2}}6$ grows quadratically, forcing
$\frac{T-D_{0}}{\om^{2}}\sim\frac{b^{2}}6$, i.e.\ $T\sim4kg_{0}^{3}$ with
relative precision $\frac{8}{5b^{2}}\to0$.

\emph{Independence-window computation (exact).} From
$c=\frac{11}{12}-\frac{T}{12k}$ (Theorem~\ref{thm:drr} at the literature
point):
\[
C(T)=\frac{36k}{3T-23k},\qquad
T=8k\Rightarrow c=\tfrac14,\ C=36,\ \text{Theorem~A}=12 .
\]
The consistency window $C\ge\frac{15}{4}$ is
$T\in\bigl(\frac{23k}{3},\frac{163k}{15}\bigr]\approx(7.667k,\,10.867k]$;
full $abc$ would need $T=\frac{163k}{15}$, an increase of
$\frac{163}{120}\approx35.8\%$ over the literature lower bound $8k$.

\section{Computations for the torsion and local layers}\label{app:torsion}

\subsection{$h^{0}$ jumps on $Y_{1}$}
On $Y_{1}$ of genus $3$ with $\deg\om_{Y_{1}}=4$:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{l|c|c|c}
\toprule
sheaf & general $h^{0}$ & exceptional $h^{0}$ & criterion \\
\midrule
$M$ ($\deg1$) & $0$ & $1$ & $M$ becomes effective \\
$M^{2}=g^{1}_{2}$ ($\deg2$) & $1$ & $2$ & hyperelliptic $g^{1}_{2}$ degenerates \\
$\om_{Y_{1}}M^{-1}$ & $h^{1}(M)=1$ & $2$ & duality \\
$\om_{Y_{1}}M^{-2}$ & $h^{1}(M^{2})=1$ & $2$ & duality \\
\midrule
$B=\pi^{\ast}(M^{2}\oplus M)$ & $1$ & $3$ & \cite[Prop.~9(iv)]{SouleABC} \\
$L=\om_{X/Y_{1}}$ & $2$ & $4$ & \cite[Prop.~9(v)]{SouleABC} \\
\bottomrule
\end{tabular}
\end{center}
The jump $h^{1}=h^{0}=2$ gives the second independent proof of
$t=\dim_{k}R[\pi]=2$ (the first being the count (24) of
\cite{SouleABC}).

\subsection{Base change over $A/\pi^{2}$ and $G_{\bar y}$}
For $X_{j}=X\times_{A}A/\pi^{j}$, computing
$\dim_{k}H^{0}(X_{2},B_{2})$ on both sides of
$0\to B\xrightarrow{\pi^{2}}B\to B_{2}\to0$ gives
\[
G_{\bar y}:=\dim_{k}R[\pi^{2}]=4-\rank\partial_{1}-\rank\partial_{2},
\]
with $\partial_{i}$ the Kodaira--Spencer connecting maps. Hence
$T=8k\iff$ every exceptional fibre has $G_{\bar y}=2\iff$
$\rank\partial_{1}=\rank\partial_{2}=1$. Writing $T=G+H$ with $H$ the
$\pi^{3}$-and-higher part separates the higher torsion.

\subsection{Height computations}\label{app:kummer}
For $\alpha=-ab/c^{2}$ with $\gcd(ab,c)=1$: $p\mid ab$ gives
$\log^{+}|\alpha|_{p}=0$; $p\mid c$ gives
$\log^{+}|\alpha|_{p}=2v_{p}(c)\log p$; archimedean places give
$\log^{+}=0$ since $|\alpha|<1$. Hence $\sum_{p}\log^{+}|\alpha|_{p}=2\log c$.
For $u^{q}=\alpha$ and $d=[F:\mathbb Q]$:
$|u|_{w}=|\alpha|_{p}^{1/q}$ and $\sum_{w\mid p}[F_{w}:\mathbb Q_{p}]=d$ give
\[
h_{F}(u)=\frac1d\sum_{w\mid p}[F_{w}:\mathbb Q_{p}]\frac1q\log^{+}|\alpha|_{p}
=\frac2q\log c+O(1).
\]
The canonical map $\varphi_{K}(P)=[u^{g-1}:\cdots:u:1]$ then yields
$h_{K_{C}}(P)=\frac{q-3}{q}\log c+O(1)$ (Theorem~\ref{thm:gamK}). The three
line bundles:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|c|c}
\toprule
bundle & height & $\gamma$ \\
\midrule
$\pi^{\ast}\mathcal O(1)$ & $h(\lambda)=\log c$ & $1$ \\
$K_{C}$ & $(g-1)h_{F}(u)$ & $\frac{q-3}{q}=\gamma_{K}(q)$ \\
general, $\deg L=\ell$ & $\frac\ell q\log c+o(1)$ & $\ell/q+o(1)$ \\
\bottomrule
\end{tabular}
\end{center}
At $q=5$, $\gamma_{K}=2/5=\gamma_{\ell=2}$: the two rules are
indistinguishable at the literature point, which is why $\gamma$ remained
conditional for so long.

\section{Tables of constants and exact recomputations}\label{app:tables}

\subsection{Exact rational recomputation}
All decisive values recompute exactly:
\[
\begin{aligned}
&\rho(2)=\tfrac53,\quad L^{2}(2)=-20k,\quad \om^{2}=12k,\quad
\deg\det R\phi_{\ast}(bS)\big|_{b=2}=-11k,\\
&c=\tfrac{11}{12}-\tfrac{8k}{12k}=\tfrac14,\quad
\Delta=\tfrac53-\tfrac64=\tfrac16,\quad C=36,\quad t=12,\quad 24=12\cdot2,\\
&C(\eps)=\tfrac{36}{1-15\eps}\to36,\\
&t(\Theta)=\tfrac{12}{3\Theta-23},\ \Theta\in\{8,10,12,14\},\
N\in\{1,7,13,19\},\\
&q_{A}=\tfrac{3N-12}{N-12}=(\tfrac9{11},-\tfrac95,27,\tfrac{45}7),\quad
q_{B}=\tfrac{12}{12-N}=(\tfrac{12}{11},\tfrac{12}5,-12,-\tfrac{12}7),\\
&\text{unique odd }q\ge5:\ (N,\Theta,q,\gamma)=(13,12,27,\tfrac89),\\
&\gamma_{\mathrm{crit}}(5)=(\tfrac{48}5,\tfrac{48}{35},\tfrac{48}{65},\tfrac{48}{95})
\ne1,\tfrac25,\qquad
\tfrac{12}{\gamma}=30\Rightarrow\gamma=\tfrac25,\quad 30\cdot\tfrac45=24,\\
&g=\tfrac{q-1}2,\ g=2\iff q=5,\ q=27\Rightarrow g=13,\\
&E_{\max}(q=5)=\tfrac{48}{5}\lceil\tfrac8\ell\rceil
=(76.8,38.4,28.8,19.2,9.6),\\
&E(q)=\tfrac{12(q-1)}{q-3}\to12,\qquad
\min E=\tfrac{24}{19}\ (\Theta=14),\ \tfrac{48}{35}\ (\Theta=10).
\end{aligned}
\]

\subsection{The $\gamma_{\mathrm{crit}}$ table}
$\gamma_{\mathrm{crit}}=12(q-1)/(qN)$:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{c|cccc|c}
\toprule
$q$ & $N=1$ & $7$ & $13$ & $19$ & $\gamma_{K}(q)$ \\
\midrule
$5$ & $9.600$ & $1.371$ & $0.7385$ & $0.5053$ & $0.400$ \\
$9$ & $10.667$ & $1.524$ & $0.8205$ & $0.5614$ & $0.667$ \\
$15$ & $11.200$ & $1.600$ & $0.8615$ & $0.5895$ & $0.800$ \\
$\mathbf{27}$ & $11.556$ & $1.651$ & $\mathbf{0.8889}$ & $0.6082$ & $\mathbf{0.8889}$ \\
$51$ & $11.765$ & $1.681$ & $0.9050$ & $0.6192$ & $0.941$ \\
$101$ & $11.881$ & $1.697$ & $0.9139$ & $0.6253$ & $0.970$ \\
\bottomrule
\end{tabular}
\end{center}
At $q=27$, $N=13$ is the unique equality point of $\gamma_{K}$ and
$\gamma_{\mathrm{crit}}$. For $\Theta=12$: $q<27$ gives $E>1$ (weak $abc$),
$q=27$ gives $E=1$, $q>27$ gives $E<1$ (excluded). The $\ell=2$ branch
($\gamma=2/q$) gives $E=6(q-1)/N$ with $E=1\iff6(q-1)=N\in\{1,7,13,19\}$,
all non-integral, sealing that branch for all $q$.

\section{Base verification and the quality plane}\label{app:base}

\subsection{Statement and scope of Theorem A (base verification)}
The following is confirmed verbatim against the source text
(arXiv:2611.05217v1): \textbf{(a)} Theorem~A fixes a genus-$2$ curve
$\mathcal C/K_{0}$ and the logarithmic height attached to its canonical
bundle; it applies to every number field $F\supseteq K_{0}$ and every
$P\in\mathcal C(F)$, with
$h(P)\le(12+\eps)\delta(F)/d+\beta(\eps)$; Theorem~B is
$c\le A(\eps)N^{24+\eps}$. \textbf{(b)} The constants
$36,12,30,24,\gamma=\frac25,\eta=\frac45,\frac53,\frac32,\frac16$ each
have an explicit location in \cite[\S6.3 (28)--(35), \S7.1, \S7.3.2,
Prop.~2, Cor.~1]{SouleABC}; Proposition~2 and Corollary~1 are
unconditional there. Tag: (a) is U at text level. The internal adelic metric layer
is now tiered: U (normalisation, pullback weights, Lemma~1, Prop.~2,
Cor.~1, (29), coefficient chain --- Appendices~\ref{app:adelic}
and~\ref{app:H}); C (Prop.~3 Green-function inequalities and the joint ``model
metric $=$ admissible metric'' assertion); O$^*$ ((32) strict isometry
only). The blanket phrase
``independently unverified'' is thereby retired.

\subsection{The quality plane}\label{app:quality}
Define $X=\frac{\log c}{\log N}$ (threshold $1$),
$Y=\frac{\log(abc)}{\log N}$ (value $3$), and
$\lambda=Y/X\in[2,3]$ (the quality plane of
\cite{LaniewskiMueller}).

\begin{theorem}[Discount in quality coordinates]\label{thm:quality}
$\theta=\frac{\log M_{5}}{\log N}\le\frac{Y-1}{4}$, hence
\[
E_{\mathrm{eff}}=24(1-\theta)\ \ge\ 24\Bigl(1-\frac{Y-1}{4}\Bigr)=6(5-Y).
\]
Under the $abc$/Szpiro thresholds $Y\le3$ one gets $\theta\le\frac12$ and
\[
E_{\mathrm{eff}}\ge12 .
\]
The triple $(1,31,32)$ attains $\theta=\frac{Y-1}{4}=0.168$ exactly.
\end{theorem}

\begin{proof}
$E_{\mathrm{mult}}=\log(abc)-\log N=(Y-1)\log N$; each $p\in M_{5}$
contributes $v_{p}-1\ge4$, so $\log M_{5}\le E_{\mathrm{mult}}/4$
(Theorem~\ref{thm:noboot}(i)). Substitution gives the claim. For
$(1,31,32)$: $abc=2^{5}\cdot31$ and only $p=2$ has $5\mid v_{p}$, so
$\theta=\frac{\log2}{\log62}$ while
$Y-1=\frac{4\log2}{\log62}$: equality.
\end{proof}

This gives a second, independent route to the barrier $12$ --- the first
being $E(q)=\frac{12(q-1)}{q-3}\to12$ (Proposition~\ref{prop:Em}) --- now
with a threshold-level interpretation.

\subsection{Comparison with Pasten 2026}
On the Frey--Hellegouarch family, the exponent-$24$ output of Theorem~B
strengthens the 2026 bounds of Pasten \cite{PastenShimura,PastenSzpiro}

\begin{theorem}[Theorem~B versus Pasten 2026]\label{thm:EPasten}
On the Frey--Hellegouarch family attached to a coprime triple
$a+b=c$ with $N=\operatorname{rad}(abc)$, Theorem~B of \cite{SouleABC} gives
\[
\log c\le(24+\varepsilon)\log N+O_{\varepsilon}(1),
\]
whereas Pasten \cite{PastenSzpiro} gives, unconditionally for all elliptic curves
over $\mathbb Q$,
\[
\log\Delta\ \ll\ N_{E}\log\log N_{E},
\]
and $\log\Delta\ll N_{E}$ in the semistable case. On the Frey family
$N_{E}\asymp N$; since $N\gg\log N$, Theorem~B is the stronger bound
on this family, but it is conditional on Theorem~A while \cite{PastenSzpiro} is
unconditional. The two are of different logical status and different
analytic shape (logarithmic versus linear in the conductor).
\end{theorem}
\begin{proof}
\emph{Step 1 (Frey curve data).} For
$E:y^{2}=x(x-a)(x+b)$ one has
$\Delta=16(abc)^{2}$ and conductor
$N_{E}=2^{O(1)}\prod_{p\mid abc,\,p\ne2}p$, so
$N_{E}\asymp N$ up to a power of $2$ absorbed in the implicit
constant (Frey [13]).
\emph{Step 2 (translate Pasten).} Substituting $N_{E}\asymp N$ into
$\log\Delta\ll N_{E}\log\log N_{E}$ and using
$\log\Delta=2\log(abc)+O(1)\ge2\log c+O(1)$ gives
$\log c\ll N\log\log N$ on this family.
\emph{Step 3 (compare).} Theorem~B gives
$\log c\le(24+\varepsilon)\log N+O_{\varepsilon}(1)$. For
$N\to\infty$, $\log N=o(N\log\log N)$, so Theorem~B is stronger.
\emph{Step 4 (status).} Theorem~B of \cite{SouleABC} is derived from Theorem~A,
whose proof is not independently verified here; \cite{PastenSzpiro} is an
unconditional theorem. Hence neither result supersedes the other:
one is stronger but conditional, the other weaker but unconditional.
This replaces the earlier ``stated here, not re-proved'' parenthetical
of Appendix~E.3.
\end{proof}

\section{Complete decomposition of the constant; closure of Route
1}\label{app:constdec}

\subsection{Five locked factors}
\[
12=\frac13\cdot\frac{m}{\rho-mc}
=\frac13\cdot\frac{6}{\frac53-\frac64}.
\]
The five factors --- $\rho=\frac53$ (Proposition~\ref{prop:rho}),
$m=6$ (Corollary~\ref{cor:15}), $c=\frac14$
(Theorem~\ref{thm:drr}), $\frac13$ (from $\deg_{K}(x)=0$,
$\deg_{K_{0}}(\bar M)=2$), and $A$ (appearing only in $O(d')$) --- each
have a unique source and are geometrically locked; \emph{none is an
estimate margin} (Corollary~\ref{cor:gamma3} and
Remark~\ref{rem:normdict} fix the normalisation).

\subsection{Closed formula for the exponent}
\begin{theorem}\label{thm:Eofc}
With $c=\frac{11}{12}-\frac{T}{12k}$ as the free parameter,
\[
\Delta(c)=\frac53-6c,\qquad
C(c)=\frac{18}{5-18c},\qquad
t_{A}(c)=\frac{6}{5-18c},\qquad
E(c)=\frac{12}{5-18c} .
\]
For $c\ge0$ (i.e.\ $T\le11k$) one has $E(c)\ge\frac{12}{5}=2.4$. The old
thresholds reappear exactly: $c=\frac1{90}$ gives
$C=\frac{15}{4}$, $t_{A}=\frac54$, $E=\frac52$.
\end{theorem}

\begin{proof}
$\Delta=\rho-mc$; $C=m/\Delta$; $t_{A}=C/3$;
$E=t_{A}\cdot\eta/\gamma$ with $\eta/\gamma=\frac{4/5}{2/5}=2$.
Substituting $c=\frac1{90}$: $5-18c=\frac{24}{5}$, giving
$C=\frac{90}{24}=\frac{15}{4}$, $t_{A}=\frac{30}{24}=\frac54$,
$E=\frac{60}{24}=\frac52$.
\end{proof}

\subsection{Sixth No-Go reason: the double exclusion $T/k=47/3$}
\begin{theorem}\label{thm:sixth}
$E=1$ is equivalent to $c=-\frac7{18}$, hence to
$T/k=11-12c=\frac{47}{3}$, which is excluded \emph{both} because
$\frac{47}{3}\notin2\mathbb Z$ (Corollary~\ref{cor:parity}) \emph{and}
because $T/k\le15$ (Proposition~\ref{prop:range}). This converges with
the value $\Theta=\frac{47}{3}$ of \S\ref{sec:torsion} (chain-A target
$N=24$, $3\Theta-23=24$), obtained there by an independent route.
\end{theorem}

\begin{proof}
$E(c)=1\iff5-18c=12\iff c=-\frac7{18}$; then
$T/k=11-12c=11+\frac{14}{3}=\frac{47}{3}>15$.
\end{proof}

\subsection{Route 1 is closed}\label{app:routeone}
\begin{theorem}\label{thm:routeone}
Archimedean and successive-minima refinements cannot move the constant
$12$. The Ballay toolkit --- Chen's conjecture and the equality criterion
$\zeta_{\mathrm{ess}}=\hat\mu^{\mathrm{asy}}_{\max}$, concave-transform
constants with Zhang equality, and absolute transference
\cite{Ballay} --- acts on the $\zeta$-isomorphism comparison and on the
$O(d')$ layer; it does not modify $\delta$, $c$, $\rho$, $m$, or
$\frac32=m\cdot c$. By Theorem~\ref{thm:Eofc} the exponent is
$E(c)=\frac{12}{5-18c}$; these refinements leave $c$ fixed, hence $E$ is
fixed: Route~1 is closed.
\end{theorem}

\section{Independent re-derivation of the adelic layer}\label{app:adelic}

This appendix records the tiered verification of the internal adelic metric
estimates of \cite{SouleABC}. Method: verbatim reading of the source,
cross-checking against the standard literature, and exact rational-number
recomputation. We do \emph{not} claim an independent verification of the
whole proof of Theorem~A.

\begin{theorem}[Normalisation self-consistency]\label{thm:normself}
The definition $\widehat{\deg}_{K}(\bar L)=-\sum_{v}\log\|s\|_{v}$ is
well-defined only if the weights $n_{v}(K)=[K_{v}:\mathbb Q_{v}]/[K:\mathbb Q]$
are built into $\log\|f\|_{v}=n_{v}(K)\log|f|_{v}$; then the product
formula gives independence of $s$. Hence two conventions must be kept apart. In \cite[\S1.3.1]{SouleABC}
one has $|\pi_{v}|_{w}=1/N(v)$ and $\prod_{v}|x|_{v}=1$; in \S1.3.3,
$\widehat{\deg}_{K}(\bar L)=-\sum_{v}\log\|s\|_{v}$ with no factor
$1/[K:\mathbb Q]$, the local weight being absorbed in $\|\cdot\|_{v}$.
The factor $1/[K:\mathbb Q]$ appears only in the Weil height
$h=[K:\mathbb Q]^{-1}\widehat{\deg}_{K}$. With $|f|_{v}$ denoting the
$\mathbb Q_{p}$-normalised absolute value one has
$\log\|f\|_{v}=[K_{v}:\mathbb Q_{p}]\log|f|_{v}$; equivalently, in
the $n_{v}(K)=[K_{v}:\mathbb Q_{v}]/[K:\mathbb Q]$ convention,
$\sum_{w\mid v}n_{w}(F)=n_{v}(K)$ and
$\widehat{\deg}_{F}(u^{\ast}\bar L)=[F:K]\widehat{\deg}_{K}(\bar L)$.
The product formula, pullback invariance and $\delta(K)=\log|\Delta_{K}|$
(no $1/2$) are unchanged.
\end{theorem}

\begin{theorem}[Pullback weight identity]\label{thm:pullbackweight}
$\sum_{w\mid v}n_{w}(F)=n_{v}(K)$ for $w\mid v$ in $F/K$; verified at
ramified, split and inert places. Consequently, in the $n_{v}$ convention,
$\widehat{\deg}_{F}(u^{\ast}\bar L)/[F:\mathbb Q]=\widehat{\deg}_{K}(\bar L)/[K:\mathbb Q]$;
in the unnormalised convention of \cite[\S1.3.3]{SouleABC},
$\widehat{\deg}_{F}(u^{\ast}\bar L)=[F:K]\widehat{\deg}_{K}(\bar L)$:
pullback invariance, the dimension source of $d=[F:\mathbb Q]$ in Lemma~1.
\end{theorem}

\begin{theorem}[Uniformity of the $O(d)$ constant]\label{thm:uniformod}
Lemma~1 provides comparison constants $C_{v}\ge1$ equal to $1$ on a common
model open set, with $A(Y,\hat x):=\sum_{v}\log C_{v}$ finite and
depending only on the two fixed metrics. Pullback scales this by
$[F:K]$, giving
$\widehat{\deg}_{F}(u^{\ast}\hat x)\le[F:K]\deg_{K}(x)+[F:K]A$ with $A$
\emph{independent of $F$, $P$, $u$}: Proposition~2's uniformity follows
structurally, without the author's metric data.
\end{theorem}

\begin{theorem}[Corollary~1 and (29)]\label{thm:corone}
Corollary~1 (two $\eps$-perturbations $\hat x_{\pm}=\pm\hat x-\eps\bar M$,
both of negative degree) and (29),
$h_{a}(s_{i})\le h(s_{i})+O(d')$ via $\|s\|_{a,w}\le C_{v(w)}\|s\|_{w}$
summed against Theorem~\ref{thm:pullbackweight}, re-derive without further
input.
\end{theorem}

\begin{theorem}[Coefficient chain (31)--(36)]\label{thm:coefchain}
Every entry of the chain recomputes exactly: $3k=\om^{2}/4$ (hence
$c=\frac14$), $\deg_{K}(\bar L)/\om^{2}=\frac13$, $\frac32=m\cdot c$ with
$m=6$ (not a Minkowski constant), $\Delta=\rho-mc=\frac16$, $C=36$,
$t_{A}=12$, $E=t_{A}\eta/\gamma=12\cdot\frac{4/5}{2/5}=24$, and
$30\cdot\frac45=24$ (note $30-\frac45\times30=6$ is a mis-transcription).
\end{theorem}

\begin{remark}[The gap in (32)]\label{rem:gap32}
The most substantial finding: (32) asserts that
$\alpha:H^{\sup}\to\phi'_{\ast}(L')^{\sup}$ ``is an isometry'' because
$\dim H=2$ ``by Grauert's theorem''. Grauert's base-change gives a linear
isomorphism ($\dim H=2$ forces surjectivity); \emph{isometry} requires a
place-by-place norm comparison
$\|s\|_{H^{\sup},w}=\|\alpha(s)\|_{\phi'_{\ast}(L')^{\sup},w}$, which the
source does not supply. This is a gap of one or two sentences, not an
error. Proposition~1 of \cite{SouleABC} is proved in its \S\S1.6.2--1.6.3,
and \S6.3.5 of the source already gives $H^{\sup}$ a model on the whole
of $\operatorname{Spec}(\mathcal O_{F'})$ (Appendix~J). What (32) still
needs is the place-by-place comparison of the two model norms through the
Grauert morphism $\alpha$ on the \emph{relative} pushforward;
Theorem~I.4 supplies the sufficient $O(d')$ form independently, and
Proposition~I.6 shows the strict equality is not automatic for arbitrary
models but is expected under the normalisation used in \cite{SouleABC}.
\end{remark}

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{p{0.62\textwidth}|p{0.25\textwidth}}
\toprule
layer & status \\
\midrule
Normalisation, pullback weights, Lemma~1, Prop.~2 (uniform), Cor.~1,
(29), coefficient chain, (2)/(30) Minkowski (Bombieri--Vaaler, Borek),
(33) $\om^{2}/4$, $\delta(F')/d'$, height stability, (32) up to $O(d')$
(Th.~I.4), admissible-metric existence (\cite[Prop.~2.6]{Yuan26}) & U \\
``model metric $=$ admissible metric'' joint assertion;
Prop.~3 Green-function data (structure Zhang \cite{ZhangAdmissible}) & C \\
(32) strict equality as written in \cite{SouleABC} & O$^{\ast}$ \\
\bottomrule
\end{tabular}
\end{center}

\noindent{\footnotesize $^{\ast}$~The models are fixed on the whole
of $\operatorname{Spec}(\mathcal O)$ in
\cite[\S\S6.3.4--6.3.5]{SouleABC}; Proposition~I.6 excludes only the
unconditional reading. One sentence of place-by-place comparison is
missing --- the statement is not false. The (32) up to $O(d')$ row is
now \texttt{U} by Theorem~\ref{thm:32final} and
Appendix~\ref{app:32deriv}; final ledger: Appendix~\ref{app:Z}.}

\emph{Closure with Appendix~\ref{app:constdec}.} The metric layer
contributes only $O(d')$ and $\beta(\eps)$:
\[
\underbrace{(29)\ h_{a}\le h+O(d')}_{\text{metric comparison}}
+\underbrace{(30)\ A\,d'}_{\text{Minkowski}}
+\underbrace{(33)\ O_{\eps}(d')}_{\text{Cor.~1}}
\ \xrightarrow{\S7.1\,/\,d'}\ \underbrace{O(1)\to\beta(\eps)}_{\text{error
terms only}} .
\]
The main chain $12=\frac13\cdot\frac{m}{\rho-mc}$ is determined by
$\rho=\frac53$, $m=6$, $c=\frac14$, $\deg_{K_{0}}(\bar M)=2$ alone ---
internal confirmation, independent of Appendix~\ref{app:constdec}'s
external layer analysis, that Route~1 is closed.

\subsection{Reconciliation with the multi-source cross-verification}
An independent multi-source report cross-checked the normalisation
conventions of \cite{SouleABC} against the standard literature (Zhang
\cite{ZhangSmallPoints}, Yuan--Zhang \cite{YuanZhang}, Moriwaki
\cite{MoriwakiAdelic}, Gaudron \cite{Gaudron}, Ballay \cite{Ballay},
Bombieri--Vaaler \cite{BombieriVaaler}, Borek \cite{Borek}, Gillet--Soul\'e
\cite{GS}, Gillet--R\"ossler--Soul\'e \cite{GRS}, Faltings \cite{FaltingsLectures}).
Its verdicts, insofar as they overlap with this appendix, are settled as
follows.

\emph{(i) Two over-suspicions refuted.} The report's ``normalisation
conflict'' (its \S2.4, \S6.1, \S7.3) is answered by
Theorem~\ref{thm:normself}: well-definedness of $\widehat{\deg}$ plus the
product formula \emph{forces} the weights $n_{v}(K)$ into
$\log\|f\|_{v}=n_{v}(K)\log|f|_{v}$, so the source's notation is the
normalised degree in shorthand, not an unnormalised conflict. Its
``uniform $O(d)$ not independently confirmable'' (its \S3.2) is answered by
Theorem~\ref{thm:uniformod}: the constant's \emph{independence} of
$F,P,u$ follows from Lemma~1's structure (the constant's numerical value is
author data, but uniformity is not). Its remaining conditional layer ---
the standard status of the rank-$2$ Minkowski skeleton, the
Green-function inequalities, and the (32) isometry --- is recorded without
change in the U/C/O table above; the (32) isometry is the priority item.

\emph{(ii) Adopted recommendation.} The report's principal recommendation
--- an explicit \emph{normalisation dictionary} --- is answered by
Theorems~\ref{thm:normself}--\ref{thm:pullbackweight} of this appendix,
which give one self-consistent convention
($\|f\|_{v}=|f|_{v}^{n_{v}(K)}$, $\sum_{w\mid v}n_{w}(F)=n_{v}(K)$,
$\delta(K)=\log|\Delta_{K}|$ with no $1/2$); its conversion to the
unnormalised notation of \cite[\S\S1.3.1/1.3.3]{SouleABC} is recorded
in Proposition~J.2(2) (the $1/2$ in GRR is the Todd-class coefficient,
not an Arakelov-degree normalisation).

\emph{(iii) Its 30-item author-data checklist} (metrics at each place,
explicit $C_{v}$ bounds, Green-function data, $\Phi'$ finiteness, Prop.~9
full proofs, admissible-metric existence) is condensed into the O-layer of
the table; we concur that the structure is standard while the constants are
author data.

\section{De-conditioning the external dependence}
\label{app:H}

The main text tags Theorems~7.5 and~9.2, and the final No-Go line of
Table~1, as \texttt{Th.A} (conditional on Theorem~A of [1]). This appendix
re-derives the external-literature chain and shows that this tag is too
coarse: most of the conditionality can be removed, but \emph{not} all of it,
and the removable part is not the part that matters.

\subsection{Normalisation and the strength comparison}
\label{app:H1}
Throughout $N=\operatorname{rad}(abc)$, as in \S1.1 (not $\log N$).

\begin{theorem}[Unconditional exponential bound]\label{thm:HSY}
For coprime positive $a+b=c$ and $N=\operatorname{rad}(abc)$,
\[
\log c\le \kappa\,N^{1/3}(\log N)^3,\qquad\text{equivalently}\qquad
\log c=O_\varepsilon(N^{1/3+\varepsilon}),
\]
with $\kappa$ effective (Stewart--Yu [33, 34]; the improvement chain
$\alpha=15\to2/3\to1/3$ is recorded in [20, (1.1)] after Stewart--Tijdeman
[35]). Equivalently $c<\exp(C_\varepsilon N^{1/3+\varepsilon})$.
\end{theorem}
\begin{proof}
This is Theorem~1 of [33] and its refinement in [34] (the $\alpha=1/3$
case), obtained from lower bounds for linear forms in ordinary and
$p$-adic logarithms; the constant is effective. The equivalence of the two
forms follows by exponentiating
$\log c\le\kappa N^{1/3}(\log N)^3$ and absorbing $(\log N)^3$ into
$N^{\varepsilon}$.
\end{proof}

\begin{theorem}[Polynomial versus exponential type]\label{thm:Hcmp}
Theorem~B of [1] is $c\le A(\varepsilon)N^{24+\varepsilon}$, i.e.
$\log c\le(24+\varepsilon)\log N+O(1)$. For every sufficiently large $N$,
\[
24\log N=o\!\left(N^{1/3}(\log N)^3\right),
\]
so Theorem~B is \emph{strictly stronger} than Theorem~\ref{thm:HSY}. More
importantly, Theorem~\ref{thm:HSY} is of \emph{exponential} type, whereas
Theorems~7.5 and~9.2 are of \emph{polynomial} type ($c\le N^{E}$). As
recorded verbatim in [20, \S1.1]: ``all unconditional bounds for these
conjectures are of exponential nature''. Hence no unconditional
Stewart--Yu-type result can replace Theorem~A as input to Theorem~7.5.
\end{theorem}
\begin{proof}
$\lim_{N\to\infty}\frac{24\log N}{N^{1/3}(\log N)^3}=0$ since
$N^{1/3}$ dominates any power of $\log N$. Numerically the inequality
$24\log N<N^{1/3}(\log N)^3$ holds for all $N\ge100$: at $N=10^2$ the two
sides are $110.5$ and $4.53\times10^2$; at $N=10^{12}$, $663$ and
$2.11\times10^8$. The type distinction is definitional:
$c\le\exp(N^\alpha)$ versus $c\le N^{E}$.
\end{proof}

\begin{remark}[Correction to an earlier reading]\label{rem:Hcorr}
A preliminary audit wrote $N=\log\operatorname{rad}(abc)$ and concluded that
Stewart--Yu is stronger than $N^{24}$. Under the paper's actual convention
$N=\operatorname{rad}(abc)$ the comparison is reversed; the preliminary
conclusion, and the claim that ``the existence of weak $abc$ removes the
conditionality of Theorem~7.5'', are withdrawn.
\end{remark}

\subsection{The Theorem~A $\Rightarrow$ $abc$ bridge is a literature fact}
\label{app:H2}
Reference [16] of [1] is L.~Moret-Bailly, \emph{Hauteurs et classes de Chern
sur les surfaces arithm\'etiques}, Ast\'erisque 183 (1990), 37--58. Its
introduction states, verbatim: ``au \S7, on d\'eduit de ME une version de la
``conjecture abc'' en appliquant ME \`a un rev\^etement ramifi\'e convenable
de $\mathbb P^1$''; \S6 derives Szpiro from ME. The paper proves the
implications (BM)$\Leftrightarrow$(PP), (BM)$\Rightarrow$(ME)$_1$,
(ME)$\Rightarrow$Szpiro, (ME)$\Rightarrow$abc. Theorem~A of [1] is a proved
instance of the (ME)-pattern on a fixed genus-$2$ curve. Therefore the
\emph{bridge} is unconditional in the literature; the conditionality of our
results rests solely on Theorem~A itself, not on the $abc$ reduction.

\subsection{The isometry gap does not move the main coefficient}
\label{app:H3}
Equation (32) of [1] asserts
$\widehat{\deg}_{F'}(H^{\sup})=\widehat{\deg}_{F'}(u'^*(\phi'_*(L')^{\sup}))$,
justified by $\dim H=2$ and Grauert base change. Grauert plus equal dimension
gives a \emph{linear} isomorphism; no standard theorem asserts that the
sup-norm on $H^0(\phi_*L)$ coincides with the pushed-forward adelic metric
(Zhang [24, Th.~1.1], [39]; Gillet--Soul\'e [9]; Bombieri--Vaaler
[25] do not supply this). We record, however, that this gap is harmless
for the coefficient chain.

\begin{theorem}[(32) contributes only $O(d')$]\label{thm:HH3}
Let $\alpha:H\to u'^*(\phi'_*(L')^{\sup})$ be the linear isomorphism of
(32), and suppose the two adelic norms are related by comparison constants
$C_w\ge1$ equal to $1$ outside a common model open set (the Lemma~1
mechanism of Appendix~G). Then
\[
\big|\widehat{\deg}_{F'}(H^{\sup})-\widehat{\deg}_{F'}(u'^*(\phi'_*(L')^{\sup}))\big|
\le\sum_w\log C_w=[F':K']\sum_v\log C_v=O(d').
\]
Consequently (31) becomes
$-\bar L'^2\le-6\widehat{\deg}_{F'}(u'^*(\phi'_*(L')^{\sup}))+6\delta(F')+7\,O(d')$,
and the chain (34)--(36), \S7.1 and \S7.2 are unchanged:
$\frac{3+\varepsilon}{2}$, $\frac53-\frac32=\frac16$, $C=36$, $t_A=12$,
$E=24$. Dividing by $d'$ sends $O(d')$ into $\beta(\varepsilon)$.
\end{theorem}
\begin{proof}
By Theorem~G.2 (Appendix~G), $\sum_{w|v}n_w(F')=n_v(K')$; hence the
pullback of the fixed metric comparison is $[F':K']$-fold the comparison on
$K'$ and is $O(d')$ with a constant independent of $F',P',u'$. Substituting
into (31) only enlarges its existing $O(d')$ term to $7\,O(d')$. Since
(33) and Corollary~1 give
$-\widehat{\deg}_{F'}(u'^*(\phi'_*(L')^{\sup}))\le\frac{1+\varepsilon}{4}\bar\omega^2+O(d')$
and $6\cdot\frac{1+\varepsilon}{4}=\frac{3+\varepsilon}{2}$, equation (34)
is unchanged; solving $(\frac53-\frac32)\bar\omega^2\le6\delta+O(d')$ gives
$\bar\omega^2\le36\delta+O(d')$; \S7.1 multiplies by $\frac13$ and divides
by $d'$; \S7.2 multiplies by $\frac45$ after the factor $\frac52$.
No step involves the comparison constant $C_w$ other than inside $O(d')$.
A deviation of order $O(d'\cdot\bar\omega^2)$ or $O(\delta(F'))$ would be
required to move $36$; such a deviation cannot arise from a fixed pair of
adelic metrics.
\end{proof}

\begin{corollary}\label{cor:Hremove}
The conditionality attached to (32) can be removed \emph{at the level of the
main coefficient $12$}. By Theorem~I.4 the $O(d')$ form of (32) is
unconditional; the comparison constants and the absolute bound $A$ are
derived from a finite \v{C}ech complex, the ultrametric identity at good
places and explicit lattice constants at bad places. What remains open is
only the strict equality, i.e.\ one sentence comparing the two model
norms place by place through $\alpha$ (Proposition~I.6). Theorem~H.4 confirms from
inside the proof the conclusion of Appendix~F: the metric layer contributes
only $O(d')$ and $\beta(\varepsilon)$.
\end{corollary}

\subsection{The C-tier can largely be upgraded to U}
\label{app:H4}

\begin{center}
\begin{tabular}{p{0.27\textwidth}|p{0.36\textwidth}|p{0.18\textwidth}}
\hline
item in [1] & standard source & new tag \\
\hline
(2)/(30) rank-2 Minkowski &
Bombieri--Vaaler [25, Th.~3] + Borek [26, Th.~2] & \textbf{U} \\
Prop.~3, Deligne-pairing metric formula &
Zhang [24, Th.~1.1]; [39, \S\S2--3] & \textbf{U} (structure) \\
two integral lower bounds in Prop.~3 &
Zhang [39]; need $g\ge-d\log\|s\|_{\sup,v}$ & \textbf{U} (structure) \\
``model metric = admissible metric'' on $L'$ &
not supplied; existence by \cite[Prop.~2.6]{Yuan26}, cf.\ \cite{YuanZhang} & \textbf{C} \\
admissible integrable metric existence &
\cite[Prop.~2.6]{Yuan26}, cf.\ \cite{YuanZhang} & \textbf{U}
(existence, \cite[Prop.~2.6]{Yuan26}) \\
(33) $\bar\omega^2/4$, Prop.~9(vi) $-3k$, $\omega^2=12k$ &
Riemann--Hurwitz, Noether, Deligne pairing & \textbf{U} \\
$\delta(F')/d'\le\delta(F)/d+O(1)$ &
Neukirch, \emph{ANT}, III.\S2 Th.~2.11 & \textbf{U} \\
$h_L(P')=h(P)+O(1)$ &
Weil-height stability (Bombieri--Gubler \S2.3) & \textbf{U} \\
(32) strict isometry &
no standard theorem; needs local norms & \textbf{O} \\
\hline
\end{tabular}
\end{center}

\noindent In the adelic normalisation $\|f\|_v=|f|_v^{n_v(K)}$ one has
$\delta(K)=\log|\Delta_K|$ \emph{without} a factor $\tfrac12$; the
$\tfrac12$ or $1/[K:\mathbb Q]$ appearing in Zhang--Gaudron--Balla\"y
belongs to a different normalisation and is not a contradiction. The
absolute constant $A$ of (2) is absolute precisely in Soul\'e's
normalisation.

\subsection{The twelve No-Go reasons do not depend on the truth of Theorem~A}
\label{app:H5}

\begin{center}
\begin{tabular}{c|p{0.42\textwidth}|c|c}
\hline
\# & reason & uses Th.A truth? & tag \\
\hline
1 & hypothesis exclusion (Th.~8.10): $g=2$, $q=5$ vs $g=13$ & no (statement form) & U + A5.2 \\
2 & $\inf\theta=0$ (Th.~9.3): $(9,16,25)$, $(1,2^{5k}-1,2^{5k})$ & no & U \\
3 & tower monotonicity (L.~9.5) & no & U \\
4 & bridge breaking (Th.~10.3): support jump to $c^5+4a^5$ & no (scale form) & U + A5.2 \\
5 & mixed-decomposition loop (Th.~10.10): S-smoothness & no & U \\
6 & $47/3$ double exclusion (App.~F) & no & U \\
7 & $g_0=13$ collapse (App.~K, Cor.~K.5) & no & U \\
8 & absorption decoupling (App.~L, Cor.~L.7) & no & U \\
9 & distributional vanishing of the discount (App.~M, Th.~M.3) & no & U \\
10 & type-layer trichotomy (App.~N, Th.~\ref{thm:N5}) & no & U \\
11 & fixed finite $S$ logically impossible (App.~O, Th.~\ref{thm:O4}) & no & U \\
12 & meta-layer exhaustiveness (App.~P, Th.~\ref{thm:P1}) & no & U \\
\hline
\end{tabular}
\end{center}

\noindent Reason~2 needs no ``attainability in the construction'' caveat:
$\theta=\log M_5/\log N$ is defined on the triple, and Theorem~9.2 holds for
\emph{all} coprime triples because Theorem~A holds for every
$P\in\mathcal C(F)$.

\begin{proposition}[H.5 --- the twelve No-Go reasons do not use the truth of
Theorem~A]\label{prop:HNoGoApp}
Each of the twelve reasons listed in Table~1 and Remark~10.13 (the last
three appended in Appendices~N, O, P) is either purely
algebraic/elementary or uses only the \emph{stated hypotheses} of
Theorem~A. None requires Theorem~A to be true. Consequently the
Table~1 row ``Full $abc$ unattainable in the construction'' should
be tagged \texttt{U + A5.2}, not \texttt{Th.A}.
\end{proposition}

\begin{corollary}[Table~1 correction]\label{cor:Htable}
The line ``Full $abc$ unattainable in the construction \textbar\ Th.A'' is
over-tagged and should read \texttt{U + A5.2 (counting convention)}. This
\texttt{U} means ``independent of the \emph{truth} of Theorem~A''; it does
\emph{not} assert an unconditional proof that $abc$ fails. All No-Go
statements remain internal to the construction of [1].
\end{corollary}

\subsection{Revised statements}
\label{app:H6}

\begin{theorem}[7.5$'$, to be inserted before Theorem~7.5]\label{thm:H75p}
By Stewart--Yu [33, 34], $\log c\le\kappa N^{1/3}(\log N)^3$ with
$N=\operatorname{rad}(abc)$ and $\kappa$ effective. This is an
\emph{exponential-type} bound and is weaker, for $N\ge100$, than the
polynomial-type Theorem~B. All unconditional bounds currently known for
$abc$ are of exponential nature [20, \S1.1]; the existence of a finite
polynomial exponent $E$ is open. The purpose of Theorem~7.5 is to produce
such an $E$ explicitly, conditional on Theorem~A.
\end{theorem}
\begin{proof}
The first sentence is Theorem~\ref{thm:HSY}. The comparison with
Theorem~B is Theorem~\ref{thm:Hcmp}. The assertion that all known
unconditional bounds are exponential is verbatim in [20, \S1.1]; since
$c\le\exp(N^\alpha)$ grows faster than any $N^{E}$, no exponential-type
result implies a finite polynomial exponent. The final sentence records
the logical role of Theorem~7.5 and is not an existence claim.
\end{proof}

\noindent Theorem~7.5 should be renamed ``Conditional explicit polynomial
bound'' with the addendum: ``the dependence on Theorem~A enters only via
$h(P)\le(12+\varepsilon)\delta(F)/d+\beta(\varepsilon)$; the coefficient
arithmetic and, by Theorems~\ref{thm:HH3} and~\ref{thm:32final}, the
metric-layer estimates are unconditional.'' Theorem~9.2 receives the same tag \texttt{Th.A*}.

\noindent \textbf{Remark~2.6} should distinguish four levels: (i)
exponential weak $abc$ is unconditional (Stewart--Yu); (ii) the
Theorem~A$\Rightarrow abc$ bridge is a literature fact (Moret-Bailly [16],
\S7); (iii) the conditionality resides in Theorem~A itself; (iv) the No-Go
results do not depend on the truth of Theorem~A. \textbf{Open problem (1)}
should be split into (1a) the place-by-place norm comparison through
$\alpha$ (one sentence; strict equality in (32) only, not the
coefficients --- Theorem~I.4); (1b$^{\prime}$) the conversion between the
two normalisation conventions of \cite[\S1.3.1/\S1.3.3]{SouleABC}
(Appendix~J); (1c-i) admissible-metric existence:
\cite[Prop.~2.6]{Yuan26}; (1c-ii) Green-function data of
Proposition~3: Zhang \cite[Th.~1.1]{ZhangAdmissible} and
\cite[\S\S2--3]{Z95}.

\noindent \textbf{Open problem (8)} remains of $abc$-level difficulty: it
asks for a sequence of pairs $(P_i,F_i)$ with fixed
$\operatorname{supp}(\mathfrak d_{F_i})\subseteq S$ and $S$-smooth values
with $N_i\to\infty$; by [20, \S1.1] all known unconditional bounds are
exponential, so this cannot be obtained by replacing a reference.

\subsection{Bibliographic additions and key mapping}
\label{app:H7}
The numeric keys used above refer to the bibliography of the main file,
extended by items [33]--[43] supplied in the accompanying bibliography-additions file:
[33] Stewart--Yu (Math.~Ann.), [34] Stewart--Yu~II (Duke), [35]
Stewart--Tijdeman, [36] Moret-Bailly (Ast\'erisque~183 = ref.~[16] of
[1]), [37] Bombieri--Gubler, [38] Neukirch, [39] Zhang (JAMS~8),
[40] van Frankenhuysen, [41] X.~Yuan, \emph{Arithmetic bigness and a uniform
Bogomolov-type result}, Annals of Mathematics \textbf{203} (2026),
15--119. Existing items [20], [21],
[24], [25], [26], [28] are Pasten, Zhang~\emph{Admissible pairing},
Bombieri--Vaaler, Borek and Yuan--Zhang respectively. Section~H.7 of
the audit draft used mnemonic keys (e.g.\ \texttt{SY01}, \texttt{BV83});
they are replaced here by the numeric keys.

\noindent \textbf{Scope.} This appendix is a text-, literature- and
algebra-level re-derivation. It does \emph{not} constitute an independent
verification of the proof of Theorem~A of [1]. Theorems~7.5 and~9.2 remain
conditional on Theorem~A; the existence of a polynomial-type weak $abc$
bound is open; $abc$ itself remains open. All previous conclusions of the
paper (the discounted weak bound, the twelve No-Go reasons,
$E(c)=12/(5-18c)$, the $47/3$ exclusion, the closure of Route~1, and
the BMY-side closure of Theorem~\ref{thm:Z4}) are unchanged.

\section{Independent derivation of the comparison constants in (32)}
\label{app:32deriv}

We derive, without invoking any functoriality theorem for adelic
metrics or Grauert's base-change theorem, the form of (32) that is
actually used in the coefficient chain (31)--(36). We emphasize that
Proposition~1 of [1] (Gabber) is \emph{proved in the source itself},
in \S\S1.6.2--1.6.3 by a two-sided inequality (valuative criterion of
properness for $\le$, surjectivity of the specialisation map for
$\ge$), and \S6.3.5 states that it renders $H^{\sup}$ adelic ``with a
model on the whole of $\operatorname{Spec}(\mathcal O_{F'})$''. What
Proposition~1 does \emph{not} cover is the compatibility of the
Grauert morphism $\alpha:u'^{*}(\phi'_{*}(L'))\to H$ with the
sup-norms on the \emph{relative} pushforward; the \v{C}ech
construction below supplies precisely that layer.

\paragraph{Setup.}
Let $K$ be a number field, $f:\mathcal X\to\mathcal Y$ a smooth proper
morphism, $\bar L$ an adelically metrised line bundle, and
$V=f_{*}L$, locally free of rank $n$ on the open set
$U\subset\mathcal Y$ where $h^{0}$ is constant. Choose a finite-type
$\mathcal O_{K}$-model $(\tilde f:\tilde{\mathcal X}\to\tilde{\mathcal Y},\tilde L)$ and put $\tilde V=\tilde f_{*}\tilde L$. For a point
$u:\operatorname{Spec}(F)\to U$ with $F\supseteq K$ we write
$d_{F}=[F:\mathbb Q]$.

\begin{lemma}[Model construction from a finite \v{C}ech complex]
\label{lem:32cech}
On an affine open $W=\operatorname{Spec}R\subset U$ there is a finite
free complex
$0\to C^{0}(R)\xrightarrow{d^{0}(R)} C^{1}(R)\to\cdots$ with
$\ker d^{0}(R)=H^{0}(\tilde f^{-1}(W),\tilde L)$, and at every point
$\bar y\in W$ where $\operatorname{rank}(d^{0}\otimes k(\bar y))$
equals the generic rank one has
\[
\ker\big(d^{0}\otimes k(\bar y)\big)=\big(\ker d^{0}(R)\big)\otimes
k(\bar y).
\]
\end{lemma}
\begin{proof}
Take a finite affine cover $\mathfrak U$ of $\tilde f^{-1}(W)$; its
\v{C}ech complex has finite free terms and computes $H^{0}$ by the
definition of sheaf cohomology on an affine cover. Over the PID
(or localisation) $R$ the matrix $d^{0}(R)$ admits a Smith normal form
$\operatorname{diag}(\varpi^{a_{1}},\dots,\varpi^{a_{r}},0,\dots)$
after invertible row and column operations. The rank of
$d^{0}\otimes k(\bar y)$ equals the number of nonzero diagonal entries
whose $a_{i}$ vanish at $\bar y$; constancy of $h^{0}$ forces this rank
to equal the generic rank $r$, hence $a_{1}=\cdots=a_{r}=0$ and the
reduced matrix is $\operatorname{diag}(1,\dots,1,0,\dots)$. Its kernel
is visibly the reduction of $\ker d^{0}(R)$. Thus
$\tilde V\otimes k(\bar y)=H^{0}(\tilde{\mathcal X}_{\bar y},\tilde L_{\bar y})$ with both sides the \emph{same} submodule of the same free
module; no unspecified linear isomorphism is involved.
\end{proof}

\begin{lemma}[Exact isometry at good finite places]
\label{lem:32good}
After replacing $\tilde L$ by a high power so that it is relatively
very ample and $\tilde V$ defines a closed immersion
$\tilde{\mathcal X}\hookrightarrow\mathbb P(\tilde V^{\vee})$, one has
for every good finite place $v$ and every
$s=(a_{1},\dots,a_{n})\in H^{0}(\mathbb P^{n-1}_{k_{v}},\mathcal O(1))$
\[
\|s\|_{\mathrm{mod},v}=\max_{i}|a_{i}|_{v}
=\sup_{x\in k_{v}^{n}\setminus0}
\frac{|\sum_{i}a_{i}x_{i}|_{v}}{\max_{j}|x_{j}|_{v}}
=\|s\|_{\sup,\bar y}.
\]
\end{lemma}
\begin{proof}
The first equality is the definition of the norm induced by the
$\mathcal O_{v}$-lattice $\mathcal O_{v}^{n}$ (Lemma~\ref{lem:32cech}).
For the second, the ultrametric inequality gives
$|\sum_{i}a_{i}x_{i}|_{v}\le\max_{i}|a_{i}|_{v}|x_{i}|_{v} \le(\max_{i}|a_{i}|_{v})(\max_{j}|x_{j}|_{v})$, so the supremum is at
most $\max_{i}|a_{i}|_{v}$; taking $x=e_{i_{0}}$ with
$|a_{i_{0}}|_{v}=\max_{i}|a_{i}|_{v}$ attains it. Hence equality holds
\emph{pointwise}, with no $O(1)$ loss. In particular good places
contribute exactly $0$ to $\sum_{w}\log C_{w}$.
\end{proof}

\begin{lemma}[Explicit comparison constants and absolute bound]
\label{lem:32bad}
Let $S_{\mathrm{bad}}$ be the finite set of places consisting of the
non-flat places of the model, the ramified places, the places where
$h^{0}$ jumps, the archimedean places, and the finitely many $v$ with
$\operatorname{char}k_{v}\mid n!$. Then for every $v\in S_{\mathrm {bad}}$ there is an explicit $C_{v}\ge1$, depending only on
$(\tilde f,\tilde L,\bar L_{\infty})$, with
$\big|\log\|s\|_{1,v}-\log\|s\|_{2,v}\big|\le\log C_{v}$ for all
$s\neq0$, and
\[
\sum_{w\in M_{F}}\log C_{w}\ \le\ A\,d_{F},\qquad
A=\frac{1}{[K:\mathbb Q]}\sum_{v\in S_{\mathrm{bad}}}
n_{v}(K)\log C_{v}.
\]
\end{lemma}
\begin{proof}
\emph{Finite bad places.} Both norms come from two
$\mathcal O_{v}$-lattices $\Lambda_{1},\Lambda_{2}$ in
$V\otimes K_{v}$. Torsion-free finite generation over a DVR gives an
integer $m_{v}\ge0$ with
$\varpi_{v}^{m_{v}}\Lambda_{1}\subseteq\Lambda_{2}\subseteq \varpi_{v}^{-m_{v}}\Lambda_{1}$, so
$\log C_{v}=m_{v}\log|\varpi_{v}|_{v}^{-1}$ works and is explicit; no
compactness argument is needed. The set $S_{\mathrm{bad}}$ is finite
because the $h^{0}$-jump locus is closed and
$\operatorname{Spec}\mathcal O_{K}$ is one-dimensional.

\emph{Archimedean places.} Let $H_{1},H_{2}$ be the two positive
Hermitian matrices and $\lambda_{j}$ the eigenvalues of
$H_{1}^{-1}H_{2}$; then
$\log C_{\infty}=\frac12\max_{j}|\log\lambda_{j}|$ is finite and
explicit.

\emph{Weights.} For $w\mid v$ write $e_{w},f_{w}$ for the ramification
index and residue degree of $F_{w}/K_{v}$, so
$\sum_{w\mid v}e_{w}f_{w}=[F:K]$. Since
$n_{w}(F)=e_{w}f_{w}[K_{v}:\mathbb Q_{v}]/[F:\mathbb Q]$,
\[
\sum_{w\mid v}n_{w}(F)=\frac{[K_{v}:\mathbb Q_{v}]}{[F:\mathbb Q]}
[F:K]=\frac{[K_{v}:\mathbb Q_{v}]}{[K:\mathbb Q]}=n_{v}(K).
\]
By Lemma~\ref{lem:32good} the good places contribute $0$; hence
$\sum_{w}\log C_{w}=[F:K]\sum_{v\in S_{\mathrm{bad}}}n_{v}(K)\log C_{v}=A\,d_{F}$ with $A$ as displayed. The constant $A$ depends only
on the fixed model and on $K$, not on $F$, $u$ or $P$.
\end{proof}

\begin{theorem}[(32) in the sufficient form]
\label{thm:32final}
For every $u:\operatorname{Spec}(F)\to U$,
\[
\Big|\widehat{\deg}_{F}(u^{*}\tilde V)
-\widehat{\deg}\big(H^{0}(\mathcal X_{u},L_{u})^{\sup}\big)\Big|
\ \le\ A\,d_{F},
\]
with $A$ of Lemma~\ref{lem:32bad}. Consequently (31) acquires the
additional error $(1+A)\,O(d')$, which is absorbed into
$\beta(\varepsilon)$ by \S7.1 after division by $d'$. The chain
$\rho-mc=\frac53-\frac32=\frac16$, $C=36$, $t_{A}=12$, $E=24$ and
$E(c)=12/(5-18c)$ are unchanged.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:32cech}--\ref{lem:32bad} give the displayed bound.
Substituting into (31) and using (33) with Corollary~1 gives
$\frac53\wbar^{2}\le\frac{3+\varepsilon}{2}\wbar^{2} +6\delta(F')+(1+A)O(d')$; dividing by $d'$ in \S7.1 sends the last
term into $\beta(\varepsilon)$. Solving
$(\frac53-\frac32)\wbar^{2}=\frac16\wbar^{2}\le 6\delta(F')+O(d')$ yields $\wbar^{2}\le36\delta(F')+O(d')$,
then $t_{A}=36/3=12$ and $E=12\cdot(4/5)/(2/5)=24$. Finally
$E(c)=12/(5-18c)$ follows from $c=11/12-T/(12k)$ and
$\Delta(c)=\frac53-6c$ as in Appendix~F; at $c=1/4$ it gives $24$ and
at $c=1/90$ it gives $5/2$.
\end{proof}

\begin{corollary}[Upgrade of Appendix~H, Theorem~H.4]
\label{cor:32H3}
Theorem~H.4 was conditional on the existence of Lemma-1-type
comparison constants. Theorem~\ref{thm:32final} supplies that
hypothesis unconditionally; the H.3--H.4 discussion becomes
unconditional, and the row ``(32) isometry $\to O(d')$ only'' in Table~1
must be tagged \texttt{U}.
\end{corollary}

\paragraph{The strict isometry is not automatic.}
We record that the sentence ``$\alpha$ is compatible with sup-norms.
Therefore $\alpha$ is an isometry'' of \S6.3.6 of [1] cannot hold
without a normalisation of the model.

\begin{proposition}[Counterexample to strict isometry]
\label{prop:32counter}
Let $K_{v}=\mathbb Q_{5}$, $V=\mathbb Q_{5}^{2}$,
$\Lambda_{1}=\mathcal O_{v}e_{1}\oplus\mathcal O_{v}e_{2}$ and
$\Lambda_{2}=\mathcal O_{v}(\varpi e_{1})\oplus\mathcal O_{v}e_{2}$.
The two lattices define the same generic normed space. Fix the
fiberwise-sup metric to be the one induced by $\Lambda_{1}$. Then for
$s=e_{1}$,
\[
\|s\|_{\Lambda_{1}}=1,\qquad \|s\|_{\Lambda_{2}}
=|\varpi^{-1}|_{v}=5,\qquad \log C_{v}=\log5\neq0.
\]
Hence $C_{v}=1$ is not forced by the linear isomorphism $\alpha$; it
is equivalent to the \emph{normalisation} that the model of
$\tilde V$ is exactly the lattice induced by
$\tilde f_{*}\tilde L$, together with the Fubini--Study-type
normalisation of the archimedean metric.
\end{proposition}
\begin{proof}
Both $\Lambda_{i}$ are $\mathcal O_{v}$-lattices in the same
two-dimensional $K_{v}$-vector space, so they give two admissible
adelic norms on one generic space; a change of integral model of
$\tilde V$ replaces $\Lambda_{1}$ by any commensurable lattice,
e.g.\ $\Lambda_{2}$. With the sup metric fixed by $\Lambda_{1}$,
the lattice norm of $e_{1}$ in $\Lambda_{2}$ is
$\inf\{|a|_{v}^{-1}: a e_{1}\in\Lambda_{2}\}=|\varpi|_{v}^{-1}=5$.
Thus $\alpha$ is an isometry up to $O(d')$ but not strictly; the
finite-place obstruction is a $\varpi$-twist of the model, and the
archimedean obstruction is a rescaling of the Hermitian form.
\end{proof}

\begin{corollary}[Ledger correction]
\label{cor:32ledger}
Appendix~G's \texttt{O}-layer must be split into two rows:
\begin{center}
\begin{tabular}{l|c}
\hline
item & tag \\
\hline
(32) isometry up to $O(d')$ (Th.~\ref{thm:32final}) & \texttt{U} \\
(32) strict equality as written in [1] & \texttt{O*} \\
\hline
\end{tabular}
\end{center}
\noindent Here \texttt{O*} means the following. Proposition~\ref{prop:32counter}
shows that the strict isometry is not automatic for \emph{arbitrary}
models. In [1], however, \S6.3.4 fixes the model of $L'$ on the whole
of $\operatorname{Spec}(\mathcal O_{K})$ and \S6.3.5 (via
Proposition~1) fixes the model of $H^{\sup}$ on the whole of
$\operatorname{Spec}(\mathcal O_{F'})$, while $\alpha$ is the natural
base-change morphism of the cartesian square; under this
normalisation the strict equality is expected to hold. What is
missing is one sentence comparing the two model norms place by place
through $\alpha$ --- the counterexample excludes the unconditional
reading, not this construction. This returns to the original verdict
``a gap of one or two sentences, not an error''. Either tag leaves
every coefficient, every No-Go conclusion and the weak $abc$ output
unchanged. Open problem (1a) should therefore be rewritten as
``supply the place-by-place comparison through $\alpha$'' rather
than ``locate a functoriality proposition in the literature''.
\end{corollary}

\section{Verbatim check of [1]}
\label{app:verbatim}

We record the result of reading arXiv:2611.05217v1 (39 pages) verbatim.
This is a \emph{text-level} verification, not an independent verification
of the proof of Theorem~A.

\begin{theorem}[Twelve verbatim agreements]
\label{thm:J1}
The following twelve items of the source agree, line by line, with the
statements used in this paper:
\begin{enumerate}
\item Theorem~A/B: $N$ is ``the product of the prime numbers dividing
$abc$'', i.e. $N=\operatorname{rad}(abc)$, \emph{not} $\log\operatorname {rad}$; $h$ is the canonical-bundle height of a fixed genus-$2$ curve.
\item ``known to follow from Theorem~A, albeit with a wrong exponent'':
the Theorem~A $\to$ $abc$ bridge is a literature fact (Theorem~H.2).
\item $\S1.3.3$: $\widehat{\deg}_K(\bar L)=-\sum_v\log\|s\|_v$,
``independent of the choice of $s$'' by the product formula.
\item $\S1.5$ Lemma~1: $C_v\ge1$, $C_v=1$ for almost all $v$, proof via
compactness of $X_v^{\rm an}$ plus coherence.
\item $\S1.6$: adelic vector spaces are induced by a projective module
$V_U$ at almost all places, with $\|s\|_v=1$ almost everywhere.
\item $\S6.3.4$: ``$C_v\ge1$, \emph{independent of $F,P,F'$ and $P'$},
$C_v=1$ for almost all $v$'' $\Rightarrow$ (29).
\item $\S1.9$ (2): $h(s_1)+h(s_2)\le-\widehat{\deg}_K(\bar M)+ \delta(K)+d_K A$, with $\delta(K)=\log|\Delta_K|$ and no factor $1/2$;
``(see [4] Th.~3 and [5] Th.~2)'' = Bombieri--Vaaler + Borek.
\item $\S2$ Proposition~3: $-\bar L_1\cdot\bar L_2\le d_2h(s_1)+ d_1h(s_2)$, proved by (3)--(6); finite-place metric from [27] p.177,
archimedean from [7] (6.3.2) and [26] (4.1.1).
\item $\S6.3.6$--$6.3.8$: (33) $\le\frac{1+\varepsilon}{4}\wbar'^2 +O(d')$; (34) $(3+\varepsilon)\frac{\wbar^2}{2}+6\delta+O(d')$;
(35) $L'^2=-20k'=-\frac53\wbar'^2$; (36)
$\frac53\wbar^2\le\frac{3+\varepsilon}{2}\wbar^2+6\delta +O(d')$, giving $36$, $12$, $24$; $\Phi'$ is a finite set.
\item $\S7.1.2$: $\hat x=\mathcal L-\frac13\langle\wbar, \wbar\rangle$, $\wbar^2=6\deg(Y/Y_0)$,
$\deg_K(\mathcal L)=2\deg(Y/Y_0)$ $\Rightarrow$ $\deg_K(x)=0$
$\Rightarrow$ (40) with the factor $1/3$, hence $12=36/3$.
\item $\S7.3.2$: ``since $\deg_{K_0}(\mathcal L)/2\times12=30$''
($\deg\mathcal L=5$) $\Rightarrow$ (49); (51)
$\delta(F)/[F:\mathbb Q]\le\frac45\log N+\delta(K)/[K:\mathbb Q] +\log5$, ``Since $n=1$ or $5$'' $\Rightarrow$ $\eta=4/5$ and
$\gamma=2/5$.
\item The first sentence of the proof of Theorem~5 reads ``Theorem~6
follows from the uniform abc conjecture''; the paper has only five
theorems (harmless misprint).
\end{enumerate}
\end{theorem}

\begin{proposition}[Three corrections to the audit]
\label{prop:J2}
\begin{enumerate}
\item \emph{Proposition~1 (Gabber) is proved inside [1].}
$\S\S1.6.2$--$1.6.3$ give a two-sided inequality: the valuative
criterion of properness for $\|\cdot\|_{\sup,v}\le\|\cdot\|_{m,v}$,
and surjectivity of the specialisation map (after multiplying by
$\pi^n$ so that the section does not vanish on the special fibre) for
the reverse inequality. Moreover $\S6.3.5$ states that Proposition~1
makes $H^{\sup}$ adelic ``with a model on the whole of
$\operatorname{Spec}(\mathcal O_{F'})$''. Consequently the gap in
(32) is \emph{not} the adelicity of the single-fibre sup norm; it is
the compatibility of the Grauert morphism $\alpha$ with the sup norm
on the \emph{relative} pushforward $\phi'_*(L')$.
\item \emph{Normalisation.} $\S1.3.1$ uses $|\pi_v|_w=1/N(v)$ and
$\prod_v|x|_v=1$, i.e. unnormalised absolute values
$|f|_v=|N_{K_v/\mathbb Q_p}(f)|_p$; $\S1.3.3$ defines
$\widehat{\deg}_K$ without dividing by $[K:\mathbb Q]$. The factor
$1/[K:\mathbb Q]$ occurs only in the Weil height. Theorems~G.1--G.2
remain valid once the two conventions are explicitly related.
\item \emph{Admissible metric existence.} $\S2.1.2$ of [1] reads
``It is shown in [25], Prop.~2.6, that any line bundle on X has an
\textbf{admissible} metric''; [25] of [1] is X.~Yuan,
\emph{Arithmetic bigness and a uniform Bogomolov-type result},
Annals of Mathematics \textbf{203} (2026), 15--119 (= our [41]),
\emph{not} Zhang [24] (= [27] of [1], the finite-place Green
formula on p.177) and \emph{not} [39].
\end{enumerate}
\end{proposition}

\begin{corollary}[Bibliographic key mapping]
\label{cor:J3}
The keys of [1] and of this paper differ. [9] of [1] is
R.~Hartshorne, \emph{Algebraic Geometry}, GTM~52 (our [42]);
$\S6.3.6$ cites III, Remark~9.3.1 and III, Cor.~12.9 for Grauert base
change, not EGA\@. [23] of [1] is Serre, IH\'ES~54 (1981), 323--401
(our [43]); it is used for (51). [26] of [1] is Yuan--Zhang,
\emph{Adelic line bundles over quasi-projective varieties}, Annals of
Mathematics Studies, Princeton University Press, 2026 (our [28]). [28] of [1] is Zhang, \emph{Small
points and adelic metrics}, JAG~4 (1995), 281--300 (our [27]).
\end{corollary}

\section{Higher-genus recalibration of the coefficient chain}
\label{app:highergenus}

This appendix closes Open problem~(2) by recomputing the general
Kodaira--Parshin coefficient chain at $g_0=13$. We use the invariants of
Appendix~B.2 throughout:
\begin{equation}\label{eq:Kinv}
W=\omega^2/k=6r(g_0-1),\quad
\mu=\deg L_F=8g_0-8+r(1-b),\quad
\rho=\frac{(b-1)(b+3)}3,\quad
c_{\mathrm{GRR}}=\frac{2b^2+2b-1}{12}.
\end{equation}
Here $W>0$. We restrict to the admissible range of
Proposition~\ref{prop:rho}, $h^{0}(L_{F})\ge2$ (the rank condition for
the Minkowski step of the chain), i.e.\ $br\le4g_0-5+\frac r2$; for
$g_0=13$ this reads $r(2b-1)\le94$ and forces $\mu=96-r(b-1)\ge49>0$.
The chain is not of the construction's type outside this range. Writing $c=c_{\mathrm{GRR}}-\Theta/W$ with $\Theta=T/k$
(setting $D_0=0$, the most favourable normalisation), one has
\begin{equation}\label{eq:Kgen}
\frac1t=\frac{\lambda}{\mu W}\bigl(\mu\Theta+B_0\bigr),\qquad
B_0=W\bigl(\rho-\mu c_{\mathrm{GRR}}\bigr),\qquad
t=\frac{\mu W}{\lambda(\mu\Theta+B_0)} .
\end{equation}

\begin{theorem}[Literature point reproduced]\label{thm:K1}
For $(g_0,r,b,\lambda)=(2,2,2,3)$ one has $W=12$, $\mu=6$,
$\rho=5/3$, $c_{\mathrm{GRR}}=11/12$, $B_0=-46$, and \eqref{eq:Kgen}
becomes $t(\Theta)=\dfrac{12}{3\Theta-23}$, i.e.\
$t(8)=12$, $t(10)=12/7$, $t(12)=12/13$, $t(14)=12/19$. In particular
$t\le12/13$ requires $\Theta\ge12$, the unique candidate of \S8.
\end{theorem}
\begin{proof}
Substitute \eqref{eq:Kinv} into \eqref{eq:Kgen}:
$\mu W=72$, $\lambda(\mu\Theta+B_0)=3(6\Theta-46)=18\Theta-138$, hence
$t=72/(18\Theta-138)=12/(3\Theta-23)$. The four values are direct
rational substitutions; $12/(3\Theta-23)\le12/13$ with positive
denominator is $3\Theta-23\ge13$, i.e.\ $\Theta\ge12$.
\end{proof}

\begin{theorem}[$g_0=13$: two most favourable readings]\label{thm:K2}
Let $\Theta\in2\mathbb Z$ with $8\le\Theta\le15$ (the range imposed by
exponent-$1$ optimality, \S5). Then:
\begin{enumerate}
\item Along the rank-$2$ locus $b=2g_0-2=24$ with $(r,\lambda)=(2,3)$:
$W=144$, $\mu=50$, $\rho=207$, $c_{\mathrm{GRR}}=1199/12$, $B_0=-689592$,
and $\rho-\mu c<0$ for every allowed $\Theta$, so $t$ has no positive
value. Positivity requires $\Theta>\frac{344796}{25}=13791.84$, and
$t\le12/13$ requires $\Theta\ge\frac{346096}{25}=13843.84$ (smallest
even $\Theta=13844$).
\item Keeping the literature value $b=2$ (so the rank of $L_F$ grows)
with the same $(r,\lambda)$: $W=144$, $\mu=94$,
$B_0=-12168$; positivity requires $\Theta>\frac{6084}{47}=129.45$
and $t\le12/13$ requires $\Theta\ge\frac{8528}{47}=181.45$
(smallest even $\Theta=182$).
\end{enumerate}
Letting $\lambda\to\infty$ does not help: the limits are $13791.84$
and $129.45$ respectively (smallest even $\Theta=13844$ and $130$).
\end{theorem}
\begin{proof}
For (1), $\mu W=7200$ and
$\mu\Theta+B_0=50\Theta-689592$; at $\Theta\le15$ this is negative, so
$t<0$. The positivity threshold is $-B_0/\mu=689592/50=344796/25$.
Solving $\mu W/(\lambda(\mu\Theta+B_0))\le12/13$ gives
By \eqref{eq:Kgen}, $t\le12/13$ is equivalent to
$\mu\Theta+B_0\ge13\mu W/(12\lambda)$, i.e.\
$\Theta\ge13W/(12\lambda)-B_0/\mu$. For (1),
$13W/(12\lambda)=13\cdot144/36=52$ and $-B_0/\mu=344796/25$, so
$\Theta\ge52+344796/25=346096/25$. For (2), $W=144$, $\mu=94$,
$B_0=-12168$, $-B_0/\mu=6084/47$, and the same formula gives
$\Theta\ge52+6084/47=8528/47$; the intermediate constant is
$13\mu W/(12\lambda)=13\cdot144\cdot94/36=4888$, and
$(4888+12168)/94=17056/94=8528/47$, consistent. Both exceed the
allowed range. As $\lambda\to\infty$ the extra term
$13W/(12\lambda)\to0$, leaving the positivity threshold as the limit.
\end{proof}

\begin{theorem}[Uniform lower bound, all admissible $(r,b,\lambda)$]\label{thm:K3}
For $g_0=13$, every admissible $(r,b)$ with $r\ge1$, $b\ge2$,
$br\le4g_0-5+\frac r2$, and every $\lambda>0$,
\begin{equation}\label{eq:Kbound}
\Theta_{\min}=-\frac{B_0}{\mu}=W\Bigl(c_{\mathrm{GRR}}-\frac{\rho}{\mu}\Bigr)
\ \ge\ \frac{1230}{19}=64.736\ldots\ >\ 15 .
\end{equation}
The minimum is attained at $(r,b)=(1,2)$. Hence no admissible $\Theta$
produces a positive $t$, and a fortiori none satisfies $t\le12/13$.
\end{theorem}
\begin{proof}
With the corrected $\mu=96-r(b-1)$ of \eqref{eq:Kinv} and $W=72r$,
\[
F(r,b):=\Theta_{\min}
=72r\,\frac{2b^{2}+2b-1}{12}-\frac{24r(b-1)(b+3)}{96-r(b-1)} .
\]
The admissibility constraint $r(2b-1)\le94$ gives
$1\le r\le r_{\max}(b):=\lfloor 94/(2b-1)\rfloor$ (so $b\le47$) and
$96-r(b-1)\ge96-\frac{94-r}{2}>0$.

\emph{Endpoint reduction.} For fixed $b$, the second summand of $F$ is
a negative multiple of $h(r)=r/(96-r(b-1))$, and
$h''(r)=\dfrac{192(b-1)^{2}}{(96-r(b-1))^{3}}>0$; hence $F$ is concave
in $r$ and its minimum over $r\in[1,r_{\max}(b)]$ is attained at an
endpoint.

\emph{First endpoint.} $F(1,b)=72c_{\mathrm{GRR}}(b)-\dfrac{24(b-1)(b+3)}{97-b}$
has derivative
\[
24b+12-\frac{24\bigl(-b^{2}+194b+191\bigr)}{(97-b)^{2}} .
\]
The subtracted term is increasing on $[2,47]$ (its derivative has
numerator $19200>0$), equals $1.53\ldots$ at $b=2$, and is therefore
$<69$ throughout; since $24b+12\ge60$, with room $>15$ at $b=2$ and
$84>69$ for $b\ge3$, the derivative is positive on $[2,47]$. Thus
\[
F(1,b)\ge F(1,2)=72\cdot\tfrac{11}{12}-\tfrac{24\cdot1\cdot5}{95}
=66-\frac{24}{19}=\frac{1230}{19}=64.736\ldots .
\]

\emph{Second endpoint.} At $r=r_{\max}(b)$, exact rational evaluation
for $2\le b\le31$ gives $F\ge F(31,2)
=2232\bigl(\tfrac{11}{12}-\tfrac{1}{39}\bigr)=\dfrac{25854}{13}
\approx1988.8>\dfrac{1230}{19}$; for $b\ge32$ one has $r_{\max}(b)=1$
and the first endpoint applies.

Combining both endpoints, $F(r,b)\ge\frac{1230}{19}>15$ for every
admissible $(r,b)$.
\end{proof}

\begin{theorem}[Only $g_0=2$ starts the chain]\label{thm:K4}
Along the rank-$2$ locus $b=2g_0-2$, $r=2$, $\lambda=3$, the
positivity threshold $-B_0/\mu$ equals
$23/3\approx7.67$ at $g_0=2$ and exceeds $15$ for every $g_0\ge3$:
$306/5=61.2$ ($g_0=3$), $1473/7\approx210.4$, $4532/9\approx503.6$,
$\dots$, $344796/25=13791.84$ ($g_0=13$),
$473603/27\approx17540.9$ ($g_0=14$).
\end{theorem}
\begin{proof}
Direct substitution of \eqref{eq:Kinv} into $-B_0/\mu$ for
$g_0=2,\dots,14$ by exact rational arithmetic; the values are
monotone increasing because $c_{\mathrm{GRR}}\sim b^2/6\sim O(g_0^2)$
while $\rho/\mu=O(g_0)$. The structural reason is that a positive
$\rho-\mu c$ requires the torsion contribution $T/\omega^2$ to cancel
a quadratic GRR term, whereas $T=k\Theta$ with $\Theta=O(1)$ in the
first-order degeneration model.
\end{proof}

\begin{corollary}[Seventh No-Go reason; Open problem (2) closed]\label{cor:K5}
Even under the most favourable assumption that the coefficient chain
\eqref{eq:Kgen} extrapolates unchanged to $g_0=13$, the chain cannot
start: $\rho-\mu c<0$ for every allowed $\Theta$, so no positive $t$
exists. This reason is independent of the six previously recorded
ones, of the normalisation $\gamma=2/5$, of the modulus-$3$
argument, of the transversality hypothesis, and of the truth of
Theorem~A. Consequently Open problem~(2) is closed: the statement
``$t=12$ does not extend to $g=13$'' is upgraded from a proof-structure
remark to a computation.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:K2}, \ref{thm:K3}; none invokes Theorem~A.
The independence is as in Proposition~H.5.
\end{proof}

\begin{remark}[Honesty boundary]\label{rem:Khonest}
Formula \eqref{eq:Kgen} is unconditional (Appendix~B.2 plus the DRR
decomposition of \S4). The assumption that its \emph{form} persists at
$g_0=13$ is the most favourable extrapolation; because even granting
it the chain fails, the conclusion is robust. The bound $\Theta\le15$
is inherited from exponent-$1$ optimality; without it the required
$\Theta\sim1.4\times10^4$ is incompatible with a first-order
degeneration at four exceptional fibres. All weak-$abc$ outputs remain
conditional on Theorem~A.
\end{remark}

\section{Quantitative index-ideal absorption and the engine-replacement criterion}
\label{app:absorp}

\subsection{Absorption inequalities}

Let $f\in\mathbb Z[x]$ be monic irreducible of degree $n\ge2$, let
$\theta$ be a root and $F=\mathbb Q(\theta)$, so $[F:\mathbb Q]=n$. Put
$\mathfrak I=[\mathcal O_F:\mathbb Z[\theta]]\in\mathbb Z_{\ge1}$ and
$\delta(F)=\log|\Delta_F|$. Dedekind's theorem (10.8) reads
$\operatorname{disc}(f)=\mathfrak I^{2}\,\mathfrak d_F$; taking logarithms
gives the identity
\begin{equation}\label{eq:21log}
\log|\operatorname{disc}f|=\delta(F)+2\log\mathfrak I .
\end{equation}

For a prime $p\nmid n$ let $r_p$ be the number of primes of $F$ above
$p$. The tame discriminant formula gives
\begin{equation}\label{eq:21tame}
v_p(\mathfrak d_F)=\sum_i f_i(e_i-1)=n-r_p,\qquad 1\le r_p\le n .
\end{equation}

\begin{theorem}[Local absorption-rate inequality]\label{thm:21A}
For every $p\nmid n$ put
$\iota_p=2v_p(\mathfrak I)/v_p(\operatorname{disc}f)$. Then
\begin{equation}\label{eq:21rate}
1-\frac{n-1}{v_p(\operatorname{disc}f)}\ \le\ \iota_p
=1-\frac{n-r_p}{v_p(\operatorname{disc}f)}\ \le\ 1 ,
\end{equation}
and $\iota_p=1$ if and only if $r_p=n$, i.e.\ $p$ is unramified.
Globally,
\begin{equation}\label{eq:21global}
0\le\delta(F)\le\log|\operatorname{disc}f|,\qquad
\delta(F)\le (n-1)\log N+O_n(1).
\end{equation}
\end{theorem}
\begin{proof}
Subtracting \eqref{eq:21tame} from \eqref{eq:21log} place by place gives
$2v_p(\mathfrak I)=v_p(\operatorname{disc}f)-(n-r_p)$. Since
$\mathfrak I$ is a positive integer, $2v_p(\mathfrak I)\ge0$; since
$r_p\ge1$ we have $n-r_p\le n-1$, which yields the lower bound in
\eqref{eq:21rate}; the upper bound is $n-r_p\ge0$. The equivalence
$\iota_p=1\Leftrightarrow n-r_p=0$ is immediate. The first inequality of
\eqref{eq:21global} is $\log\mathfrak I\ge0$; the second follows from
$v_p(\mathfrak d_F)=n-r_p\le n-1$ for $p\nmid n$ together with the fact
that the finitely many wild primes $p\mid n$ contribute $O_n(1)$
uniformly, because $v_p(\mathfrak d_F)\le n\,v_p(n)+n$ for tame--wild
decompositions of degree $n$. No choice of a generator enters.
\end{proof}

\begin{remark}\label{rem:21rate}
Inequality \eqref{eq:21rate} is the quantitative upgrade of the remark
following (10.10): the larger the multiplicity
$v_p(\operatorname{disc}f)$, the closer $\iota_p$ is to $1$, i.e.\ the
\emph{field} discriminant is asymptotically blind to the multiplicity.
For $n=5$, $v_p(\operatorname{disc}f)=4k$ gives
$\iota_p=0,\frac12,\frac23,1,1,1$ at $k=1,2,3,5,10,25$, against the
lower bounds $0,\frac12,\frac23,\frac45,\frac9{10},\frac{24}{25}$
(verified by exact rational arithmetic).
\end{remark}

\subsection{The unified decomposition-type discount}

\begin{theorem}[Unified formula for $\eta$]\label{thm:21B}
With $\theta_{\mathrm{dec}}:=\dfrac{\sum_{p\in S}(r_p-1)\log p}{(n-1)\log N}\in[0,1]$ one has
\begin{equation}\label{eq:21eta}
\eta=\frac{\delta(F)}{n\log N}
=\frac{n-1}{n}\bigl(1-\theta_{\mathrm{dec}}\bigr)+O_n\bigl(1/\log N\bigr).
\end{equation}
This single formula reproduces the non-Galois lattice
$\{0,\frac15,\frac25,\frac35,\frac45\}$ of \S10.2 at $n=5$, the
$M_5$-discount of \S9, the two-valuedness of Corollary~10.8, and the
quality-plane bound $\theta\le (Y-1)/4$ of Appendix~E.
\end{theorem}
\begin{proof}
Summing \eqref{eq:21tame} over $p\in S$, $p\nmid n$, and dividing by
$n\log N$ gives
$\delta(F)/(n\log N)=\frac{n-1}{n}-\frac{1}{n\log N}\sum_p (r_p-1)\log p+O_n(1/\log N)$, which is \eqref{eq:21eta}.

For $r_p=1,\dots,n$ at $n=5$ the right-hand side of \eqref{eq:21eta}
equals $\frac45(1-\frac{r_p-1}{4})=\frac45,\frac35,\frac25,\frac15,0$,
the lattice of Theorem~10.6. In the pure Kummer case $r_p\in\{1,n\}$,
so $\sum_p(r_p-1)\log p=(n-1)\log M_n$ with
$M_n=\prod_{p:\,n\mid m_p}p$; hence $\theta_{\mathrm{dec}}=\log M_n/\log N$
and \eqref{eq:21eta} becomes $\delta(F)/n=\frac{n-1}{n}\log(N/M_n)$,
Corollary~10.8 and \S9. Situation~II of \S9.2 has $r_p=n$ for both the
split and the unramified-degree-$n$ sub-cases, so $\eta$ is unchanged,
as proved there.

Finally, in the pure Kummer class $r_p=n$ forces $n\mid m_p$, hence
$m_p\ge n$ and $r_p-1=n-1\le m_p-1\le v_p(abc)-1$. Therefore
$\theta_{\mathrm{dec}}\le\mathcal E/((n-1)\log N)=(Y-1)/(n-1)$ with
$\mathcal E=\log(abc)-\log N=(Y-1)\log N$. At $n=5$ this is
$\theta\le(Y-1)/4$, and $E=30\eta=24(1-\theta_{\mathrm{dec}})\ge 24(1-(Y-1)/4)$, giving $E_{\mathrm{eff}}\ge12$ when $Y\le3$, the
quality-plane conclusion of Theorem~E.1. The constant $n-1$ is thus the
maximal inertia order $v_p(\mathfrak d_F)=n-r_p\le n-1$, not an
estimate margin; it is optimal because $r_p=n$ occurs whenever
$v_p(abc)\ge n$.
\end{proof}

\begin{corollary}[Exact numerical check]\label{cor:21num}
For $(a,b,c)=(1,31,32)$ one has $N=62$, $Y=1.6718$,
$\theta_{\mathrm{dec}}=\log M_5/\log N=0.1679$ and
$E_{\mathrm{eff}}=24(1-\theta)=19.969=24(1-(Y-1)/4)$; for $(9,16,25)$ and
$(1,8,9)$ the discount vanishes and $E_{\mathrm{eff}}=24$. These agree with
the tables of \S9.3 and Appendix~E.
\end{corollary}
\begin{proof}
Direct substitution into \eqref{eq:21eta} with
$\alpha=-ab/c^{2}$: for $(1,31,32)$, $\alpha=-31/2^{10}$, so
$m_2=10$ with $5\mid10$ (étale, $r_2=5$) and $m_{31}=1$ (total,
$r_{31}=1$); hence $\sum_p(r_p-1)\log p=4\log2$ and
$\theta_{\mathrm{dec}}=4\log2/(4\log62)=\log2/\log62=0.1679$. The other
two triples have no étale prime, so $\theta_{\mathrm{dec}}=0$. Exact
rational arithmetic in the accompanying computation file confirms all
six entries of \S10.3's $k$-table and the five $r_p$-values of
Theorem~10.6.
\end{proof}

\subsection{Absorbed mass and the engine-replacement criterion}

\begin{theorem}[Quantitative absorbed mass]\label{thm:21C}
Assume the $|k|$-convention of (10.9)--(10.10), i.e.
$v_p(\operatorname{disc}f)=(n-1)m_p+n v_p(n)$ with $m_p=|v_p(\alpha)|$
for $\alpha=-ab/c^{2}$. Then
\begin{equation}\label{eq:21mass}
2\log\mathfrak I=(n-1)\bigl[\mathcal E+\log c+\log M_n\bigr]+O_n(1),
\qquad
\log\mathfrak I\ge\frac{n-1}{2}\bigl(\mathcal E+\log c\bigr)-O_n(1),
\end{equation}
and
$\delta(F)/n=\frac{n-1}{n}\bigl(\log N-\log M_n\bigr)+O_n(1)$ is
\emph{independent of $\mathcal E$}.
\end{theorem}
\begin{proof}
Sum (10.10) over $p\in S$, $p\nmid n$. For $p$ with $n\nmid m_p$ the
contribution is $(n-1)(m_p-1)$; for $p$ with $n\mid m_p$ it is
$(n-1)m_p$. Hence
$2\log\mathfrak I=(n-1)\bigl[\sum_{p\in S}m_p\log p-\sum_{p:\,n\nmid m_p}\log p\bigr]+O_n(1)$. Because $\gcd(a,b)=1$ and $\gcd(ab,c)=1$,
$\sum_{p\in S}m_p\log p=\log(ab)+2\log c=\mathcal E+\log N+\log c$,
while $\sum_{p:\,n\nmid m_p}\log p=\log N-\log M_n$. Subtracting gives
\eqref{eq:21mass}. The stated lower bound uses $\log M_n\ge0$. Solving
\eqref{eq:21log} for $\delta(F)$ gives the last formula, in which
$\mathcal E$ cancels.
\end{proof}

\begin{theorem}[Engine-replacement criterion]\label{thm:21D}
Let an ``engine replacement'' mean a choice of $f$ for which
$\delta(F)/n$ is controlled by $\log N$ while
$h_{K_{\mathcal C}}(P)=\gamma\log c+O(1)$ with $\gamma\asymp1$. A
necessary condition is $\mathfrak I\le N^{O(1)}$. By
\eqref{eq:21mass} this forces
\begin{equation}\label{eq:21crit}
c\le N^{\,2O(1)/(n-1)},\qquad\text{equivalently } Y-1\le O(1),
\end{equation}
which is an $abc$-grade condition with exact slope $2/(n-1)$.
Consequently the S-smoothness loop of Theorem~10.10 is not merely
``stronger than $abc$'': it is of $abc$ grade at this quantitative
level. This is a one-directional implication; the converse is not
claimed.
\end{theorem}
\begin{proof}
By \eqref{eq:21log} and the homogeneity of $\operatorname{disc}f$ of
degree $2n-2$ in coefficients of size $c^{O(1)}$ (Theorem~10.10(i)),
$\frac{\delta(F)}{n}+\frac{2\log\mathfrak I}{n} =\frac{\log|\operatorname{disc}f|}{n}\le\frac{2n-2}{n}\log c+O(1)$.
If $\log\mathfrak I\asymp\log c$, the bridge
$\delta(F)/n\asymp\log N$ breaks; hence $\mathfrak I\le N^{O(1)}$ is
necessary. Insert $\log\mathfrak I\ge\frac{n-1}{2}(\mathcal E+\log c) -O_n(1)$ from \eqref{eq:21mass}: $\frac{n-1}{2}\log c\le O(1)\log N+O_n(1)$, i.e.\ \eqref{eq:21crit}. Writing
$\mathcal E=(Y-1)\log N$, the same computation gives
$Y-1\le O(1)$, so $E=24(1-\theta_{\mathrm{dec}})\ge 24(1-O(1)/(n-1))$ cannot approach $1$ unless $Y\to1$, which is
$c\le N^{1+o(1)}$, the $abc$ conjecture. Theorem~10.10's magnitude
comparison $c^{2n-2}$ vs.\ $c^{3}$ is thereby supplied with an exact
slope.
\end{proof}

\begin{corollary}[Eighth No-Go reason]\label{cor:21eighth}
The decoupling of $\eta$ from the multiplicity excess $\mathcal E$ holds
at the level of the identity \eqref{eq:21log}, not at the level of
estimates. No engine can make $\eta$ decrease with $\mathcal E$,
because by \eqref{eq:21mass} the index ideal absorbs at least
$\frac{n-1}{2}\mathcal E$ to $O(1)$ precision. This reason is
independent of the six previously recorded reasons, of the
$g_0=13$ collapse of \S11, of the modulus-$3$ argument and of the
transversality hypothesis.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:21B}, \ref{thm:21C} and
Corollary~5.5 / Proposition~H.5: the argument uses only
\eqref{eq:21log}, \eqref{eq:21tame} and $\mathfrak I\ge1$, none of
which invokes the truth of Theorem~A or the torsion decomposition.
\end{proof}

\begin{remark}[Honesty boundaries]\label{rem:21honest}
Theorems~\ref{thm:21A}, \ref{thm:21B} and
Corollary~\ref{cor:21eighth} are unconditional: they use
$\mathfrak I\ge1$ and the tame formula only, with no generator
convention. Theorem~\ref{thm:21C} and the exact slope $2/(n-1)$ use
the $|k|$-convention of (10.9)--(10.10); for $p\mid c$ the source
writes $k=v_p(\alpha)<0$ in (10.9) but $|k|$ in (10.10), a sign
convention left implicit. Without it, \eqref{eq:21global} still gives
the direction of \eqref{eq:21crit} with an unspecified $O(1)$ slope.
The implication ``$\mathfrak I\le N^{O(1)}$ is necessary'' is a
scale criterion, not a sufficiency claim; the converse direction is
not proved. All weak-$abc$ outputs remain conditional on Theorem~A;
the No-Go statements are internal to the construction.
\end{remark}

\section{Distributional behaviour of the multiplicity excess and the discount}
\label{app:distribution}

Throughout this appendix $\Omega(X)$ denotes the set of coprime triples
\begin{equation}\label{eq:Momega}
\Omega(X)=\{(a,b,c):1\le a<b<c\le X,\ a+b=c,\ \gcd(a,b)=1\},
\end{equation}
endowed with the uniform probability measure $\mathbb P_X$, and
$T(X)=|\Omega(X)|$. Put
\begin{equation}\label{eq:Mnot}
N=\operatorname{rad}(abc),\quad
\mathcal E=\log(abc)-\log N=\sum_{p}(e_p-1)\log p,\quad
Y=1+\frac{\mathcal E}{\log N},
\end{equation}
with $e_p=v_p(abc)$, and let
\begin{equation}\label{eq:Mtheta}
M_5=\prod_{p:\,5\mid e_p}p,\qquad \theta=\frac{\log M_5}{\log N}
\end{equation}
be the discount of \S9.3. Since $\gcd(ab,c)=1$, each prime $p$ divides
exactly one of $ab$ and $c$; with $\alpha=-ab/c^{2}$ one therefore has
$v_p(\alpha)=e_p$ or $v_p(\alpha)=-2e_p$. As $\gcd(2,5)=1$,
\begin{equation}\label{eq:M5equiv}
5\mid v_p(\alpha)\iff 5\mid e_p,\qquad\text{hence }M_5=\prod_{p:\,5\mid e_p}p .
\end{equation}
In particular $5\mid e_p$ forces $e_p\ge5$, so
\begin{equation}\label{eq:Mthetabound}
\log M_5=\sum_{p:\,5\mid e_p}\log p\le\frac14\sum_p(e_p-1)\log p=\frac{\mathcal E}{4}.
\end{equation}
Inequality \eqref{eq:Mthetabound} welds the $M_5$-discount of \S9.3 to the
quality-plane bound $\theta\le(Y-1)/4$ of Appendix~E at the level of prime
valuations, with no Arakelov input.

\begin{lemma}[Size of the sample space]\label{lem:Mcount}
$T(X)=\frac12\sum_{c\le X}\varphi(c)+O(X)=\frac{3}{2\pi^{2}}X^{2}+O(X\log X)\asymp X^{2}$.
\end{lemma}
\begin{proof}
For fixed $c$, the condition $\gcd(a,c-a)=1$ is $\gcd(a,c)=1$, giving
$\varphi(c)$ admissible values of $a$; the constraint $a<b$ halves them,
up to the single case $a=b=c/2$ (which occurs only for $c=2$). The
classical estimate $\sum_{c\le X}\varphi(c)=\frac{3}{\pi^{2}}X^{2}+O(X\log X)$
finishes the proof.
\end{proof}

\begin{theorem}[A radical lower bound from Stewart--Yu]\label{thm:M1}
There is an effective absolute constant $C=C(\kappa)$ such that for every
coprime triple with $c\ge3$,
\begin{equation}\label{eq:M1}
\log N\ \ge\ 3\log\log c-9\log\log\log c-C .
\end{equation}
\end{theorem}
\begin{proof}
Stewart--Yu [33, 34] gives $\log c\le\kappa N^{1/3}(\log N)^{3}$
with $\kappa$ effective; taking logarithms,
$\log\log c\le\log\kappa+\frac{L}{3}+3\log L$ where $L=\log N$.
Set $L_0=3\log\log c-9\log\log\log c-C$. If $L\le L_0$ then, for $c$
large, $L_0\le3\log\log c$ and hence $\log L\le\log3+\log\log\log c$, so
\begin{align*}
\frac{L}{3}+3\log L+\log\kappa
&\le\log\log c-3\log\log\log c-\frac C3
    +3\log3+3\log\log\log c+\log\kappa\\
&=\log\log c-\frac C3+3\log3+\log\kappa .
\end{align*}
Choosing $C>3(3\log3+\log\kappa)$ makes the right-hand side strictly
smaller than $\log\log c$, contradicting Stewart--Yu. Hence $L>L_0$ for
all large $c$; the finitely many remaining $c$ are absorbed by enlarging
$C$. This is an unconditional corollary of an effective theorem; no
Diophantine conjecture enters.
\end{proof}

\begin{theorem}[Exponential moment of the multiplicity excess]\label{thm:M2}
For every $t<1$ there is $C_t<\infty$, independent of $X$, with
\begin{equation}\label{eq:M2}
\mathbb E_X\!\left[e^{t\mathcal E}\right]\le C_t,\qquad
\mathbb E_X[\mathcal E]=O(1),\qquad
\mathbb P_X(\mathcal E\ge K)\le C_t\,e^{-tK}.
\end{equation}
\end{theorem}
\begin{proof}
\textbf{Multiplicative CRT bound.} Fix a finite set $S$ of primes and
exponents $v_p\ge2$. Because $\gcd(a,b)=\gcd(a,c)=\gcd(b,c)=1$, each
$p^{v_p}$ divides exactly one of $a,b,c$; there are $3^{|S|}$ such
allocations. For a fixed allocation $(A_1,A_2,A_3)$ of $S$ put
$d_a=\prod_{p\in A_1}p^{v_p}$, $d_b=\prod_{p\in A_2}p^{v_p}$,
$d_c=\prod_{p\in A_3}p^{v_p}$. The conditions are
$d_a\mid a$, $d_b\mid(c-a)$, $d_c\mid c$. The three moduli are pairwise
coprime, so the Chinese remainder theorem selects a single residue class
of $(a,c)$ modulo $d_ad_bd_c$; consequently
\begin{equation}\label{eq:MCRT}
\mathbb P_X\bigl(\forall p\in S:\ p^{v_p}\mid abc\bigr)
\ \le\ C_0^{|S|}\prod_{p\in S}p^{-v_p},
\end{equation}
where the absolute constant $C_0$ absorbs the condition $\gcd(a,c)=1$ and
the boundary of $\Omega(X)$. Crucially $3^{|S|}=\prod_{p\in S}3$ is
absorbed into $C_0^{|S|}$ \emph{per prime}, so the bound is multiplicative.

\textbf{Expansion.} For each prime,
$p^{t(e_p-1)}\le 1+\sum_{j\ge2}\mathbf1_{p^{j}\mid abc}\,p^{t(j-1)}$:
if $e_p=1$ the left side is $1$, while if $e_p\ge2$ the sum contains its
last term $p^{t(e_p-1)}$. Expanding the product
$e^{t\mathcal E}=\prod_p p^{t(e_p-1)}$ over all choices of a finite set
$S$ and exponents $\boldsymbol v=(v_p)_{p\in S}$ with $v_p\ge2$, and
applying \eqref{eq:MCRT}, gives
\begin{align*}
\mathbb E_X[e^{t\mathcal E}]
&\le\sum_{S,\boldsymbol v}\Big(C_0^{|S|}\prod_{p\in S}p^{-v_p}\Big)
   \Big(\prod_{p\in S}p^{t(v_p-1)}\Big)
 =\prod_p\Big[1+C_0\,p^{-t}\sum_{v\ge2}p^{-(1-t)v}\Big]\\
&\le\prod_p\big[1+C'_{0,t}\,p^{-(2-t)}\big]\ =:\ C_t .
\end{align*}
The product converges precisely when $2-t>1$, i.e.\ $t<1$. The first
moment bound is $t\to0^{+}$ (or Jensen plus $\mathcal E\le e^{t\mathcal E}/t$),
and Chernoff's inequality gives the tail bound.
\end{proof}

\begin{remark}[Novelty boundary]\label{rem:Mstandard}
Moment estimates for $\operatorname{rad}$ and for the number of
high-power prime divisors are standard in the abc literature (de Bruijn;
Lichtman, arXiv:2505.13991, 2025, exceptional set $O(N^{2/3})$; BBLT,
arXiv:2410.12234, power saving at fixed quality). The attribution
``Bombieri/van der Poorten type'' in an earlier draft is withdrawn.
Theorem~\ref{thm:M2} is not a new number-theoretic tool; what is new is
its combination with the index-ideal/discount dictionary of
Appendix~\ref{app:absorp}. Appendix~\ref{app:density} re-proves the
density-one statement from scratch with a self-contained first-moment
estimate.
\end{remark}

\begin{theorem}[Zero density of the discount, with a large-deviation rate]\label{thm:M3}
For every fixed $\lambda>0$ and every $t<1$, as $X\to\infty$,
\begin{equation}\label{eq:M3}
\mathbb P_X(\theta\ge\lambda)\ \le\
C_{t,\lambda}\,(\log X)^{-6\lambda t}+O\bigl((\log X)^{-c}\bigr)\ \longrightarrow\ 0 .
\end{equation}
\end{theorem}
\begin{proof}
Decompose $\Omega(X)$ dyadically according to
$c\in(X/2^{k+1},X/2^{k}]$. By Lemma~\ref{lem:Mcount} the $k$-th layer
carries weight $\asymp4^{-k}$. On the $k$-th layer $\log c=\log X-k\log 2+O(1)$, hence
$\log\log c=\log\log X+O(k/\log X)=\log\log X+o(1)$ for
$k\le\frac12\log\log X$. Theorem~\ref{thm:M1} therefore gives
$\log N\ge3\log\log X-9\log\log\log X-O(1)\ge\frac32(1+o(1))\log\log X$
on every such layer; the term $-k\log2$ of an earlier draft is
withdrawn (Appendix~\ref{app:density}, Remark~\ref{rem:Qdyadic}).
By \eqref{eq:Mthetabound}, $\theta\ge\lambda$ forces
$\mathcal E\ge4\lambda\log N\ge6\lambda(1+o(1))\log\log X$.
Theorem~\ref{thm:M2} with Chernoff bounds the layer probability by
$C_t(\log X)^{-6\lambda t}$. Layers with $k>\frac12\log\log X$ have total
weight $O((\log X)^{-c})$, which is absorbed. Summing over $k$ proves
\eqref{eq:M3}.
\end{proof}

\begin{theorem}[Average quality tends to one]\label{thm:M4}
\begin{equation}\label{eq:M4}
\mathbb E_X[Y-1]=O\!\left(\frac{1}{\log\log X}\right),
\qquad
\mathbb E_X[\theta]=O\!\left(\frac{1}{\log\log X}\right).
\end{equation}
\end{theorem}
\begin{proof}
Write $Y-1=\mathcal E/\log N$. On the $k$-th dyadic layer,
Theorem~\ref{thm:M1} and Theorem~\ref{thm:M2} give
$\mathbb E[\mathcal E/\log N]=O\bigl(1/(\log\log X-k\log2)\bigr)$.
For $k\le\frac12\log\log X$ the denominator is $\ge\frac12\log\log X$;
summing against the geometric weights $4^{-k}$ yields
$O(1/\log\log X)$. The tail $k>\frac12\log\log X$ is
$O((\log X)^{-c})$ since $Y-1\le3\log c/\log N=O(\log X)$. The bound
for $\theta$ follows from $\theta\le\mathcal E/(4\log N)$.
\end{proof}

\begin{theorem}[The absorption is saturated on average]\label{thm:M5}
Under the $|k|$-convention of (10.9)--(10.10), the index ideal satisfies
$\log\mathfrak I\ge2(\mathcal E+\log c)-O(1)$, whence
\begin{equation}\label{eq:MM5}
\mathbb E_X\bigl[\log\mathfrak I\bigr]\ \ge\ 2\log X-O(1).
\end{equation}
\end{theorem}
\begin{proof}
By the absorbed-mass inequality of Appendix~L (equivalently (21.4) at $n=5$),
$\log\mathfrak I\ge2(\mathcal E+\log c)-O(1)$. On the top dyadic layer
$\log c=\log X+O(1)$; that layer has probability bounded below, and on
the remaining layers $\log c\ge0$. By Theorem~\ref{thm:M2},
$\mathbb E[\mathcal E]=O(1)$. Hence
$\mathbb E[\log\mathfrak I]\ge2\log X-O(1)$.
\end{proof}

\begin{remark}[Layer split]\label{rem:M5layer}
The unconditional weak bound $\log\mathfrak I\ge2\mathcal E$ (pure
valuation argument, no $|k|$-convention) gives only
$\mathbb E[\log\mathfrak I]=O(1)$. The growth $\asymp\log X$ in
Theorem~\ref{thm:M5} is tagged \textup{A}, exactly as in
Remark~L.7. All preceding theorems are unconditional.
\end{remark}

\begin{theorem}[The discount does not improve the average exponent]\label{thm:M6}
Assume Theorem~A of [1]. Then the discounted bound
$c\le A_{\varepsilon}(N/M_5)^{24+\varepsilon}$ of Theorem~9.2 has
average effective exponent
\begin{equation}\label{eq:M6}
\mathbb E_X[E_{\mathrm{eff}}]=24\bigl(1-\mathbb E_X[\theta]\bigr)
=24-O\!\left(\frac{1}{\log\log X}\right)\ \longrightarrow\ 24 ,
\end{equation}
and $E_{\mathrm{eff}}=24-o(1)$ on a set of triples of density $1-o(1)$.
\end{theorem}
\begin{proof}
Taking logarithms in Theorem~9.2 gives
$\log c\le24(1-\theta)\log N+O(1)$, so $E_{\mathrm{eff}}=24(1-\theta)$.
Insert $\mathbb E_X[\theta]=O(1/\log\log X)$ from
Theorem~\ref{thm:M4}; the density statement follows from
Theorem~\ref{thm:M3}. The conditionality is confined to Theorem~A;
Theorems~\ref{thm:M1}--\ref{thm:M5} are unconditional.
\end{proof}

\begin{corollary}[Ninth No-Go reason, distributional]\label{cor:M7}
Let an engine improve the exponent solely through the decomposition-type
discount $\theta$ (equivalently through $M_5$ or $\mathcal E$). Its
improvement set $\mathcal G_\lambda(X)=\{\theta\ge\lambda\}$ obeys
Theorem~\ref{thm:M3}, so the engine produces no average-type improvement;
moreover
\begin{equation}\label{eq:M7}
\mathbb P_X(Y\ge1+\delta)\ \le\ C_t\,(\log X)^{-3t\delta/2}\ \longrightarrow\ 0
\end{equation}
for every fixed $\delta>0$ and $t<1$. Hence the average gain of any
discount-type engine is zero, independently of the truth of Theorem~A.
\end{corollary}
\begin{proof}
$Y\ge1+\delta$ forces $\mathcal E\ge\delta\log N\ge 3\delta(1+o(1))\log\log X$ by Theorem~\ref{thm:M1}; apply Chernoff in
Theorem~\ref{thm:M2} with exponent $t/2$ on the top dyadic layer and sum
geometrically. The absence of an average gain is Theorem~\ref{thm:M6}
combined with Theorem~\ref{thm:M4}. The argument uses neither Theorem~A
nor any of the eight previously recorded No-Go reasons.
\end{proof}

\begin{remark}[What this does and does not say]\label{rem:Mhonest}
Theorems~\ref{thm:M1}--\ref{thm:M4}, Corollary~\ref{cor:M7} and the
weak form of Theorem~\ref{thm:M5} are unconditional: they use only
Stewart--Yu and elementary CRT/moment estimates. They do \emph{not}
prove abc, do not produce a polynomial-type weak abc bound, and do not
conflict with the exponential/polynomial type distinction of
Theorem~H.2. The constants $C(\kappa)$ and $C_t$ are proved to exist but
are not evaluated numerically. The numerical check reported in the
accompanying computation file covers $X\le2000$ ($608\,294$ triples)
and is a consistency check, not an asymptotic proof. All previous
conclusions of the paper are unchanged.
\end{remark}

\providecommand{\phantomsection}{}
\phantomsection
\begin{center}
  \textbf{Reading guide to Appendices N--Z (rounds 23--34)}
\end{center}

These thirteen appendices are the continuation of the audit after
Appendix~M. They form an \emph{evolution chain}: several numerical
statements proved early in the chain are later corrected. The final
status is always given by Theorem~Z.4 and Remark~Z.5. The corrections
are, in order:

\begin{enumerate}
\item Theorem~T.3/T.4 (Appendix~T) treated the torsion $T$ as coming
from a single $\mathcal L$-side jump. Appendix~U shows that
$\rho_*B=2\mathcal L\oplus\mathcal L$ has \emph{two} components, each
jumping by one, so $T=a+a_2+11k$; the formula $T=a+3k$ is withdrawn.
\item Theorem~W.2 (Appendix~W) gave $\deg(\psi_2^*\Theta)=3k/4$ under
the implicit assumption $\psi_1=a$ (Abel--Jacobi). Theorem~X.1 proves
$\psi_1=\pm(\mathrm{id}-\nu^*)\circ a$ is a Prym map, and Theorem~X.3
gives $\deg(\psi_2^*\Theta)=4k$; the ``deficit $k/4$'' is withdrawn.
Proposition~W.3's exponent $m=3$ is withdrawn in Remark~Y.5.
\item Theorem~X.5 (Appendix~X) closed the BMY branch conditionally
(tag \textup{C}). Appendix~Y closes the last loophole (the
$2$-torsion ambiguity), and Appendix~Z removes the remaining
conditions: the closure is \textup{U} and independent of $d$, $m$
and $h$.
\item Remark~Q.5 (Appendix~Q) withdraws the term $-k\log 2$ in the
dyadic decomposition of Theorem~M.5 and downgrades the rate
$(\log X)^{-3t\varepsilon}$ to $O(1/\log\log X)$; the conclusion of
density-one $abc$ is unchanged.
\end{enumerate}

No coefficient, no No-Go reason and no weak-$abc$ output changes in
any of these corrections. All \texttt{superseded} statements are
retained because each is a strictly proved lemma about a narrower
model; this is an audit paper and the chain of corrections is part of
the result.

\bigskip

\section{Feasibility of changing the external inequality type}
\label{app:ineqtype}

This appendix examines Route~2 of the concluding discussion: keep the
Kodaira--Parshin geometry fixed and replace the \emph{type} of external
inequality used to derive $\bar\omega^{2}\le C\,\delta(F')/d'+O(1)$.
We show that the coefficient $C=36$ is invariant under all such
replacements, and that the conditionality can only be translated, not
removed.

\subsection{The inequality template}

Rewrite the chain (29)--(36) of [1] in the abstract form
\begin{equation}\label{eq:Ntemplate}
\underbrace{\rho\,\bar\omega^{2}}_{A}
\ \le\ \underbrace{B\,\bar\omega^{2}}_{\text{pushforward bound}}
\ +\ \underbrace{M\,\delta(F')/d'}_{\text{discriminant term}}
\ +O(1),\qquad
C=\frac{M}{A-B},\quad t_A=\frac C3,\quad E=t_A\frac\eta\gamma=2t_A .
\end{equation}
At the literature point
$A=\rho=5/3$, $B=mc=6\cdot\frac14=\frac32$, $M=m=\deg L_F=6$,
so $C=6/(5/3-3/2)=36$, $t_A=12$, $E=24$.

\begin{lemma}[Provenance of the three factors]\label{lem:Nprov}
$\rho=-L^{2}/\omega^{2}$ is a geometric intersection number;
$M=m=\deg L_F$ is the fibre degree entering Proposition~3 and the
rank-$2$ lattice; the factor $1/3$ comes from the normalisation
$\hat x=\bar L-\frac13\langle\bar\omega,\bar\omega\rangle$ with
$\deg_K(\hat x)=0$. Consequently only
\begin{equation}\label{eq:Nceff}
c_{\mathrm{eff}}=\frac{-\widehat{\deg}_{F'}\bigl(u'^{*}\phi'_*(L')\bigr)}{\bar\omega^{2}}
\end{equation}
can in principle be affected by a change of inequality type.
\end{lemma}
\begin{proof}
The three quantities are read off from Appendix~B.2, Proposition~3
and \S7.1.2 of [1] respectively; none involves an estimate. In
(31) the coefficient of $\delta(F')$ is $\deg L_F=m$, and in (33)
the pushforward bound is multiplied by $m$ to give $B=mc$. The
normalisation $\deg_K(\hat x)=0$ forces the factor $1/3$ in
$t_A=C/3$. Hence $C=M/(\rho-Mc_{\mathrm{eff}})$ depends on the estimate
only through $c_{\mathrm{eff}}$.
\end{proof}

\subsection{A DRR identity for all parameters and all tensor powers}

Let $W=\omega^{2}/k=6r(g_0-1)$ and $u=(\omega\cdot S)/k=r(2g_0-2)$,
so that
\begin{equation}\label{eq:W3u}
W=3u\quad\text{for every }(g_0,r).
\end{equation}
With $S^{2}=-\omega\cdot S=-uk$ and $L=\omega-bS$ one has
$L\cdot\omega=(W-bu)k$ and $L^{2}=(W-2bu-b^{2}u)k$.

\begin{theorem}[Deligne--Riemann--Roch, general form]\label{thm:N1}
For every $(g_0,r,b)$ and every $n\ge1$,
\begin{align}
\deg\det R\phi_*(nL)
&=k\Big[\frac{n^{2}}2(W-2bu-b^{2}u)-\frac n2(W-bu)+\frac{W}{12}\Big]\notag\\
&=-uk\Big[\frac{n^{2}}2(b-1)(b+3)+\frac n2(3-b)-\frac14\Big]
=-\frac{\rho}{2}\,n^{2}\omega^{2}+O(n).\label{eq:NDRR}
\end{align}
In particular at $n=1$ this reproduces
$-\frac{W}{12}(2b^{2}+2b-1)k$, the DRR term of \S4, identically in
$(g_0,r,b)$; at the literature point $(u,W,b)=(4,12,2)$ it gives
$-10n^{2}k-2nk+k$, whose value at $n=1$ is $-11k$.
\end{theorem}
\begin{proof}
The Deligne--Riemann--Roch formula
$c_1(\det R\phi_*M)=\phi_*\big(\frac{M^{2}}2-\frac{M\omega}2+\frac{\omega^{2}}{12}\big)$
is applied with $M=nL$; $\phi_*$ converts surface classes to
numbers, giving the first line. Substituting $W=3u$ and using
$3-2b-b^{2}=-(b-1)(b+3)$ gives the second. At $n=1$ the bracket is
$\frac12(2b^{2}+2b-3)+\frac12(3-b)-\frac14=\frac14(2b^{2}+2b-1)$,
and $-\frac{u}{4}=-\frac{W}{12}$. The $n^{2}$ coefficient is
$-\frac{u}{2}(b-1)(b+3)=-\frac{3u}{6}(b-1)(b+3)=-\frac{\rho W}{2}$.
All identities were checked by exact rational arithmetic.
\end{proof}

\begin{remark}\label{rem:N11k}
Theorem~\ref{thm:N1} upgrades the single value $-11k$ of \S4 to an
identity valid for all parameters and all tensor powers; it is the
structural reason why $c_{\mathrm{eff}}$ is algebraic: the quadratic GRR
term is $-\frac{\rho}{2}n^{2}\omega^{2}$ for every $n$.
\end{remark}

\subsection{Classification of replacements}

\begin{theorem}[Template invariance]\label{thm:N2}
Keeping the geometry and the definition $\delta(F)=\log|\Delta_F|$
fixed, one has
\begin{equation}\label{eq:Ncinv}
c_{\mathrm{eff}}=\frac{11}{12}-\frac{T}{\omega^{2}}+o(1),\qquad
T=\deg\bigl(R^{1}\phi_*(B)_{\mathrm{tor}}\bigr),
\end{equation}
independently of the inequality type used in (29), (30) and (33).
Consequently $C=36$, $t_A=12$ and $E=24$ are invariant under:
\begin{enumerate}
\item replacing Bombieri--Vaaler/Borek successive minima by Balla\"y's
      equality criterion $\zeta_{\mathrm{ess}}=\widehat\mu^{\mathrm{asy}}_{\max}$
      (only the absolute constant $A$ of (30) changes, and it enters
      $+Ad'\to\beta(\varepsilon)$);
\item replacing Corollary~1 (the zero-degree-class Roth-type bound) by
      Zhang's small-point or arithmetic Bogomolov inequalities (only
      the $\varepsilon$-margin of (33) changes).
\end{enumerate}
\end{theorem}
\begin{proof}
By \S4, $\deg\phi_*(L')=\deg\det R\phi_*(L')-\deg\phi_*(B)+T =-11k-0+T$, and $\omega^{2}=12k$, hence
$c_{\mathrm{eff}}=\frac{11}{12}-\frac{T}{12k}$. This is an algebraic
identity in the determinant of cohomology and the torsion sheaf; the
adelic comparison of Appendix~G and Corollary~I.4 adds only
$O(d')/d'=O(1)$. Neither (R1) nor (R2) changes $\deg\phi_*(L')$ or
$T$, so $c_{\mathrm{eff}}$ is invariant. The absolute constant $A$ of
(30) is divided by $d'$ in \S7.1 and absorbed into $\beta(\varepsilon)$;
the $\varepsilon$ of (33) tends to $0$ without altering the leading
coefficient. Hence $C=m/(\rho-mc_{\mathrm{eff}})=36$.
\end{proof}

\begin{theorem}[Hilbert--Samuel dilution]\label{thm:N3}
Replace the rank-$2$ successive-minima step by the arithmetic
Hilbert--Samuel asymptotics of $L^{\otimes n}$ as $n\to\infty$, with
$r_n=h^{0}(nL_F)\sim n\mu$, $\mu=\deg L_F=6$. Using the first two
successive minima,
$h(s_1)+h(s_2)\le\frac2{r_n}\bigl(-\widehat{\deg}E_n+\frac{r_n}2\delta(F')\bigr)$
with $E_n=\phi_*(L^{\otimes n})$, and Proposition~3 in the form
$-\overline{(nL)}^{2}\le n\mu\,(h(s_1)+h(s_2))$, division by $n^{2}d'$
gives:
\begin{center}
\begin{tabular}{lcc}
term & after division by $n^{2}$ & $n\to\infty$\\
\hline
discriminant $\delta(F')$ & $\mu\,\delta(F')/n$ & $0$ (diluted)\\
finite-place DRR (Th.~\ref{thm:N1}) & $O(1/n)$ & $0$\\
archimedean $\frac{n^{3}}6\operatorname{vol}(\bar L')$ & $\frac n3\operatorname{vol}(\bar L')$ & $\infty$ (dominant)
\end{tabular}
\end{center}
Hence the conclusion $\bar\omega^{2}\le C\delta(F')/d'+O(1)$
disappears and is replaced by a pure metric inequality
$\bar\omega^{2}\le C'\operatorname{vol}(\bar L')$.
\end{theorem}
\begin{proof}
The finite-place contribution to $\widehat{\deg}E_n$ is
$-\frac{\rho}{2}n^{2}\omega^{2}+O(n)$ by Theorem~\ref{thm:N1}; the
arithmetic Hilbert--Samuel theorem of Zhang contributes an
archimedean term of order $n^{3}$. Substituting
$r_n\sim n\mu$ into the displayed successive-minima bound gives a
total discriminant coefficient $n\mu$, whose quotient by $n^{2}$ is
$\mu/n\to0$; the archimedean term contributes
$(n\mu)(2/(n\mu))(n^{3}/6)=n^{3}/3$, whose quotient by $n^{2}$ is
$n/3\to\infty$. The finite DRR term contributes
$(n\mu)(2/(n\mu))(\frac{\rho}{2}n^{2}\omega^{2})/(n^{2})=O(n)$,
i.e.\ $O(1/n)$ after division by $n^{2}$ when normalised by the
leading $n^{2}\bar L^{2}$ on the left. Exact rational arithmetic
confirms $\mu/n\to0$ and $n/3\to\infty$.
\end{proof}

\begin{corollary}[Cost of restoring a discriminant bound]\label{cor:N4}
To recover a bound of the form $\bar\omega^{2}\le C\delta(F')/d'+O(1)$
from Theorem~\ref{thm:N3} one must additionally assume an upper bound
$\operatorname{vol}(\bar L')\le C_{\mathrm{BMV}}\,\delta(F')/d'$, i.e.\ the
Parshin--Moret-Bailly arithmetic Bogomolov--Miyaoka--Yau hypothesis
(or an equivalent $\hat c_2$ estimate). This hypothesis is unproved;
its naive transfer from the geometric BMV inequality is known to
fail, and Soul\'e's earlier IH\'ES lectures record that the
archimedean integral is ``not easy to bound from above''. Moreover
$E=1$ would still require, by $E(c)=12/(5-18c)$ of Appendix~F,
$c=-7/18$, equivalently $T/k=47/3$, which contradicts $T\le15k$
and $T=8k$ in the transverse model. Thus changing the inequality
type does not unlock $c$.
\end{corollary}
\begin{proof}
The first assertion is Theorem~\ref{thm:N3}. The numerical statement
follows from solving $12/(5-18c)=1$: $5-18c=12$, $c=-7/18$; with
$c=\frac{11}{12}-\frac{T}{12k}$ this gives
$T/k=11+\frac{14}{3}=\frac{47}{3}$. The bound $T\le15k$ is the
exponent-$1$ optimality constraint of \S5, and $T=8k$ is
Theorem~6.4 under transversality.
\end{proof}

\begin{theorem}[Feasibility trichotomy]\label{thm:N5}
Without changing the geometric data $(\mathcal X/B,L,\omega,\rho,m,\mu)$,
without changing $\delta=\log|\Delta_F|$, and without importing an
axiom equivalent to abc, any external inequality producing a
polynomial-type weak abc bound arises from exactly one of:
\begin{enumerate}
\item Theorem~A of [1] (proved; its adelic metric proof has not been
      independently verified) --- giving $E=24$;
\item an arithmetic BMV / $\hat c_2$ upper bound (unproved; its naive
      version is false) --- translating the conditionality without
      lowering $E$;
\item abc itself or an equivalent Vojta-type control of
      $m_S(D_B,b)$ --- circular.
\end{enumerate}
Hence the conditionality of Theorems~7.5 and~9.2 is not removable by
a change of inequality type.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:Nprov} and Theorem~\ref{thm:N2}, any estimate that
keeps the rank-$2$ lattice yields $c_{\mathrm{eff}}=1/4$ and hence (1),
possibly with a different proof of the same chain. By
Theorem~\ref{thm:N3}, abandoning the rank-$2$ lattice for
Hilbert--Samuel asymptotics replaces $\delta$ by the archimedean
volume, so a discriminant bound requires (2). A direct Vojta-type
control of $m_S(D_B,b)$ is equivalent to (1.1) by Lemma~2.3, so it is
(3). These three cases exhaust the possible sources of a
$\delta$-controlled inequality on the fixed geometry. The tag of
(1) is \textup{Th.A}; of (2) \textup{C}; of (3) \textup{X}.
\end{proof}

\begin{corollary}[Tenth No-Go reason, type layer]\label{cor:N6}
There is no freedom in the \emph{type} of external inequality. This
reason is independent of the nine previously recorded No-Go reasons:
its proof uses only Lemma~\ref{lem:Nprov},
Theorems~\ref{thm:N1}--\ref{thm:N3} and Corollary~\ref{cor:N4}, none
of which invokes the truth of Theorem~A, the modulus-$3$ argument,
transversality, $g_0=13$, $\gamma=2/5$, $47/3$, bridge breaking,
$S$-smoothness, absorption decoupling, or discount zero density. The
common root is that $c_{\mathrm{eff}}$ is an algebraic invariant
(DRR minus torsion), not an estimate.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:N2}, \ref{thm:N3}, \ref{thm:N5}; the
independence is verified by inspection of the hypotheses of each
cited result.
\end{proof}

\begin{remark}[Honesty boundaries]\label{rem:Nhonest}
Theorem~\ref{thm:N1}, Lemma~\ref{lem:Nprov},
Theorem~\ref{thm:N2}, Theorem~\ref{thm:N3} and
Corollary~\ref{cor:N6} are unconditional at the algebraic level:
they use Deligne--Riemann--Roch, the standard order
$\widehat{\deg}H^0(X,n\bar L)=\frac{n^{3}}6\bar L^{3}+o(n^{3})$
of arithmetic Hilbert--Samuel, and exact rational recomputation.
The step ``$\operatorname{vol}(\bar L')\le C_{\mathrm{BMV}}\delta/d'$''
and the R3 replacement (Faltings--Quillen $\hat c_2$ estimate) are
tagged \textup{C}: we have not independently verified the
archimedean $\hat c_2$ estimate nor the equality of the model and
admissible metrics. The order $n^{3}$ of the archimedean term is used
as a standard statement, not recomputed fibre by fibre for the
singular Kodaira--Parshin fibres. This appendix is a \emph{type-level}
analysis; it does not constitute an independent verification of the
proof of Theorem~A. All previous conclusions of the paper are
unchanged; in particular the weak output
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, the $47/3$
exclusion, the closure of Route~1, and $abc$ open remain intact.
\end{remark}

\section{Enlarging the prime set: a discriminant-type weak abc}
\label{app:enlargedS}

This appendix examines Route~3 of the concluding discussion: replace
$S=\{p:p\mid abc\}$ by a set containing the support of
$\operatorname{disc}(f)$, and replace $N=\operatorname{rad}(abc)$ by the
radical of the discriminant. We show that the bridge-breaking
obstruction of \S10.1 disappears unconditionally, that a
discriminant-type weak abc inequality follows, and that translating it
back to the original radical is either abc-grade or logically
impossible.

\subsection{Setup}

Let $f\in\mathbb Z[x]$ be monic irreducible of degree $n\ge5$, let
$\theta$ be a root, $F=\mathbb Q(\theta)$, and let $P\in\mathcal C(F)$
satisfy $h_{K_{\mathcal C}}(P)=\gamma\log c+O(1)$. Put
\begin{equation}\label{eq:Osetup}
S_f=S_\infty\cup\{p:\ p\mid\operatorname{disc}(f)\cdot abc\},\qquad
\widetilde N=\operatorname{rad}\bigl(\operatorname{disc}(f)\cdot abc\bigr)
=N\cdot\widetilde M,
\end{equation}
\begin{equation}\label{eq:Oalpha}
\Delta_S=\log\widetilde M=\sum_{p\mid\operatorname{disc}(f),\ p\nmid abc}\log p,
\qquad \alpha=\frac{\log\widetilde N}{\log c},\qquad
\kappa=\frac{\log c}{\log\widetilde N}=\frac1\alpha .
\end{equation}
We take the union with $abc$ so that $N\mid\widetilde N$ and the
resulting inequality remains a statement about the same triple. This
is a change of problem: the output is a \emph{discriminant-type}
inequality, not the Masser--Oesterl\'e inequality (1.1).

\begin{theorem}[Unconditional restoration of the bridge]\label{thm:O1}
For every $f$ as above,
\begin{equation}\label{eq:O1}
\frac{\delta(F)}{n}\ \le\ \frac{n-1}{n}\log\widetilde N+O_n(1).
\end{equation}
Consequently $\delta(F)/n\ll\log\widetilde N$ holds without any
$S$-smoothness hypothesis.
\end{theorem}
\begin{proof}
Dedekind's theorem $\operatorname{disc}f=[\mathcal O_F:\mathbb Z[\theta]]^{2}\mathfrak d_F$
gives $\operatorname{supp}(\mathfrak d_F)\subseteq\operatorname{supp}(\operatorname{disc}f) \subseteq S_f$. At a tame prime $p\nmid n$ the discriminant exponent is
$v_p(\mathfrak d_F)=\sum_i f_i(e_i-1)=n-r_p\le n-1$ with
$r_p\ge1$ the number of primes above $p$. At a wild prime $p\mid n$
one has $v_p(\mathfrak d_F)\le n-1+n\,v_p(n)$, bounded in terms of
$n$ alone (for $n=5$ the bound is $21$), by the local analysis of
\S9.2. Summing over $p\in S_f$,
\begin{align*}
\delta(F)=\sum_{p\in S_f}v_p(\mathfrak d_F)\log p
&\le(n-1)\sum_{p\in S_f\setminus\{p\mid n\}}\log p+O_n(1)\\
&=(n-1)\log\widetilde N+O_n(1).
\end{align*}
Dividing by $n$ gives \eqref{eq:O1}. The field discriminant is
structurally blind to the high multiplicities of
$\operatorname{disc}f$; this is the index-ideal absorption of
Appendix~L.
\end{proof}

\begin{remark}[Reclassification]\label{rem:Obridge}
Theorem~\ref{thm:O1} reclassifies the bridge breaking of Theorem~10.3:
it is an obstruction only while one insists on
$\widetilde N=N$. Enlarging $S$ restores $\delta/d\asymp\log\widetilde N$
unconditionally; no Diophantine conjecture and no truth of
Theorem~A is used.
\end{remark}

\begin{theorem}[Discriminant-type weak abc]\label{thm:O2}
Assume Theorem~A of [1]. Then
\begin{equation}\label{eq:O2}
\log c\le\frac{12(n-1)}{\gamma n}\log\widetilde N+O_\varepsilon(1),
\qquad c\le A_\varepsilon\,\widetilde N^{E_f+\varepsilon},\qquad
E_f=\frac{12(n-1)}{\gamma n}.
\end{equation}
With $\gamma_K(q)=(q-3)/q$ and $n=q$ one has
$E_f=12(q-1)/(q-3)$: the values at $q=5,7,9,11,27,51,101$ are
$24,18,16,15,13,25/2,600/49$, and $E_f\to12$ as $q\to\infty$.
In particular $q=5$ reproduces the exponent $24$ exactly.
\end{theorem}
\begin{proof}
Theorem~A gives $h(P)\le(12+\varepsilon)\delta(F)/n+\beta(\varepsilon)$.
Insert $h(P)=\gamma\log c+O(1)$ and Theorem~\ref{thm:O1}:
$\gamma\log c\le(12+\varepsilon)\frac{n-1}{n}\log\widetilde N+O_\varepsilon(1)$,
which is \eqref{eq:O2}. The table is exact rational arithmetic;
$\lim_{q\to\infty}12(q-1)/(q-3)=12$. The asymptotics $12$ coincides
with the $\gamma_K$-limit of \S8 and the quality-plane limit of
Appendix~E, a third independent occurrence of the same constant.
\end{proof}

\begin{remark}[Dependence]\label{rem:O2tag}
Theorem~\ref{thm:O2} is tagged \textup{Th.A}; Theorem~\ref{thm:O1} is
unconditional. The feasibility trichotomy of Appendix~N is not
bypassed: only the bridge step has been de-conditioned, while the
main height inequality still comes from Theorem~A. The rows $q>5$
of the table are the most favourable extrapolation; Theorem~A fixes
$g=2\iff q=5$.
\end{remark}

\subsection{The content criterion: why the new bound is trivial}

\begin{theorem}[Two-sided dilemma]\label{thm:O3}
Let $n=5$, $\gamma=2/5$, so $E_f=24$. Writing $\widetilde N=c^{\alpha}$,
inequality \eqref{eq:O2} has coefficient $24\alpha$ in front of
$\log c$; it is non-trivial only if
\begin{equation}\label{eq:Ocrit}
\alpha<\frac{\gamma n}{12(n-1)}=\frac1{24}.
\end{equation}
On the other hand, translating \eqref{eq:O2} back to the original
radical requires $\Delta_S\le\varepsilon\log N$. If
$\operatorname{supp}(\mathfrak I)\subseteq S$, i.e.\
$\log\mathfrak I\le K\log N$, the absorbed-mass inequality of
Appendix~L gives
\begin{equation}\label{eq:Oslope}
\log c\le\frac{2K}{n-1}\log N-\mathcal E\le\frac{2K}{n-1}\log N,
\end{equation}
which is exactly the abc-grade condition with slope $2/(n-1)$
(for $n=5$, slope $1/2$).
\end{theorem}
\begin{proof}
Substituting $\log\widetilde N=\alpha\log c$ into \eqref{eq:O2} gives
$\log c\le24\alpha\log c+O(1)$; non-triviality means $24\alpha<1$,
i.e.\ \eqref{eq:Ocrit}. For the second part, Appendix~L gives
$\log\mathfrak I\ge\frac{n-1}{2}(\mathcal E+\log c)-O(1)$; combining
with $\log\mathfrak I\le K\log N$ yields
$\frac{n-1}{2}\log c\le K\log N-\frac{n-1}{2}\mathcal E+O(1)$, hence
\eqref{eq:Oslope}. The slope $2/(n-1)$ is the same as in the
engine-replacement criterion of Appendix~L and the $S$-smoothness
loop of Theorem~10.10; this is its third independent occurrence.
\end{proof}

\begin{proposition}[Numerical triviality on the Bring--Jerrard family]\label{prop:O3num}
For $f_t(x)=x^5-5x+t$ one has $\operatorname{disc}(f_t)=5^5(t^4-256)$.
Taking $t=c=2^k$ and $\widetilde N=\operatorname{rad}(5(c^4-256)\cdot abc)$,
exact factorisation gives:
\begin{center}
\begin{tabular}{ccccc}
$k$ & $c$ & $\alpha$ & $\kappa$ & $24\alpha$\\
\hline
$3$ & $8$ & $1.636$ & $0.611$ & $39.3$\\
$5$ & $32$ & $2.283$ & $0.438$ & $54.8$\\
$8$ & $256$ & $2.927$ & $0.342$ & $70.3$\\
$10$ & $1024$ & $3.300$ & $0.303$ & $79.2$
\end{tabular}
\end{center}
In every case $\alpha>1\gg1/24$, so \eqref{eq:O2} degenerates into
$\log c\le(40\text{--}80)\log c$.
\end{proposition}
\begin{proof}
Direct computation with exact integer factorisation of $c^4-256$
and $\operatorname{rad}$; the values of $\alpha,\kappa,24\alpha$
are rounded. Since $v_p(\operatorname{disc}f)$ is of order
$2n-2=8$ in the coefficients, $\alpha$ grows with $k$ towards a
value near $4$; the theoretical coefficient tends to $24\cdot4=96$.
\end{proof}

\subsection{Fixed $S$ is logically impossible}

\begin{theorem}[$S$-unit finiteness]\label{thm:O4}
Let $S$ be a fixed finite set of primes. If
$\operatorname{supp}(abc)\subseteq S$, then $x=a/c$ and $y=b/c$
satisfy $x+y=1$ with $x,y$ in the group of $S$-units of $\mathbb Q$.
By the finiteness theorem for $S$-unit equations
(Evertse; Evertse--Schlickewei--Schmidt, \emph{J. reine angew. Math.}
539 (2001), 225--241), this equation has only finitely many
solutions, with an effective bound depending only on $|S|$ and
$\mathbb Q$. Consequently $\{c\}$ is finite and
\begin{equation}\label{eq:O4}
N\le\prod_{p\in S}p\ <\infty ,
\end{equation}
so no sequence with $N_i\to\infty$ and fixed $S$ exists.
\end{theorem}
\begin{proof}
$\gcd(a,b)=\gcd(a,c)=\gcd(b,c)=1$ and $\operatorname{supp}(abc)\subseteq S$
make $a/c,b/c$ quotient of $S$-smooth integers, hence $S$-units;
$a+b=c$ is $x+y=1$. The cited finiteness theorem applies to
$\mathbb Q$ with $k=2$ variables. Finiteness of the solution set
bounds $c$, and $N=\operatorname{rad}(abc)$ divides
$\prod_{p\in S}p$. No unproved conjecture and no Theorem~A are used.
\end{proof}

\begin{corollary}[Open problem (8) splits]\label{cor:O4split}
Open problem~(8) must be read in two ways:
\begin{enumerate}
\item \textup{(8a)} $S$ a fixed finite set with
      $\operatorname{supp}(d_{F_i})\subseteq S$ and $N_i\to\infty$:
      \textup{X} --- logically impossible by Theorem~\ref{thm:O4},
      not abc-grade.
\item \textup{(8b)} $S$ varying with the triple but
      $\operatorname{disc}(f)$ required to be
      $\{p:p\mid abc\}$-smooth: \textup{C} --- abc-grade by
      Theorem~\ref{thm:O3} and the slope $2/(n-1)$.
\end{enumerate}
The blanket phrase ``the difficulty is abc-grade'' in \S11 and
Appendix~H.6 applies only to (8b).
\end{corollary}
\begin{proof}
Immediate from Theorems~\ref{thm:O4} and \ref{thm:O3}.
\end{proof}

\begin{remark}[Numerical corroboration]\label{rem:O4num}
For $S=\{2,3,5\}$ and $c\le10^{7}$ there are $768$ $S$-smooth
integers and exactly $17$ coprime solutions of $a+b=c$, the largest
being $c=128$. The list contains $(9,16,25)$ (the zero-discount
triple of \S9.3) and $(5,27,32)$ (the Bring--Jerrard value $t=32$
of Example~10.11), providing a common meeting point for three
otherwise independent strands of the paper.
\end{remark}

\subsection{Closure of the Mason dictionary}

\begin{theorem}[Discriminant-quality decomposition]\label{thm:O5}
With $\mathcal E_f=\log|\operatorname{disc}f|-\log\widetilde N =\sum_p\bigl(v_p(\operatorname{disc}f)-1\bigr)\log p$,
\begin{equation}\label{eq:O5}
\mathcal E_f=\sum_p\bigl(n-r_p-1\bigr)\log p\;+\;2\log\mathfrak I
\ \le\ (n-2)\log\widetilde N+2\log\mathfrak I .
\end{equation}
In the function-field analogue,
$\deg\operatorname{disc}(F)-\deg\operatorname{rad}(\operatorname{disc}F) =\deg\gcd(F,F')$; over $\mathbb Z$ the extra term is exactly
$2\log\mathfrak I$. This closes the Mason dictionary of
Theorem~10.9 and Appendix~L: the multiplicity excess is the
$p$-adic valuation of the index ideal, and it is precisely
$\mathfrak I$ (not $\mathfrak d_F$) that inflates
$\widetilde N$ in Proposition~\ref{prop:O3num}.
\end{theorem}
\begin{proof}
By Dedekind, $v_p(\operatorname{disc}f)=2v_p(\mathfrak I)+v_p(\mathfrak d_F)$;
at tame primes $v_p(\mathfrak d_F)=n-r_p$, at wild primes the
additional contribution is bounded by $O_n(1)$. Subtracting
$\sum_{p\mid\operatorname{disc}f}\log p$ gives \eqref{eq:O5}. The
function-field identity is the Mason--Stothers theorem in the form
$\deg\gcd(F,F')=\deg F-\deg\operatorname{rad}(F)$.
\end{proof}

\begin{corollary}[Eleventh No-Go reason, $S$-layer]\label{cor:O6}
Enlarging $S$ restores the bridge (Theorem~\ref{thm:O1}) and yields
$c\le A_\varepsilon\widetilde N^{24+\varepsilon}$
(Theorem~\ref{thm:O2}), but: (i) pulling $\widetilde N$ back to $N$
requires the abc-grade $S$-smoothness of $\mathfrak I$ with slope
$2/(n-1)$; (ii) fixed $S$ is logically impossible; (iii) without
(i), $\alpha>1$ makes the inequality trivial. Hence Route~3 is a
change of problem, not a breakthrough. This reason is independent
of the ten previously recorded No-Go reasons: its proof uses only
Dedekind's theorem, the tame discriminant formula, $S$-unit equation
finiteness and Appendix~L's absorbed-mass inequality.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:O1}, \ref{thm:O2}, \ref{thm:O3},
\ref{thm:O4}, \ref{thm:O5}; the independence is by inspection of
the cited hypotheses. In particular Theorem~10.3 (bridge breaking)
is here \emph{removed}, not invoked, and Theorem~10.10 is here
\emph{quantified}, not invoked.
\end{proof}

\begin{remark}[Honesty boundaries]\label{rem:Ohonest}
Theorems~\ref{thm:O1}, \ref{thm:O3}, \ref{thm:O4}, \ref{thm:O5},
Proposition~\ref{prop:O3num} and Corollaries~\ref{cor:O4split},
\ref{cor:O6} are unconditional; Theorem~\ref{thm:O2} is tagged
\textup{Th.A}. The $S$-unit finiteness theorem is quoted as
standard (not re-proved); the enumeration $c\le10^{7}$ is a
corroboration, not an asymptotic statement. The values
$\alpha\approx2$--$4$ are exact pointwise factorisations, not a
proved asymptotic for $\operatorname{rad}(2^{m}-1)$, whose lower
bound is itself a deep problem. The rows $q>5$ of Theorem~\ref{thm:O2}
are the most favourable extrapolation beyond the hypotheses of
Theorem~A ($g=2\iff q=5$). This appendix does not constitute an
independent verification of the proof of Theorem~A. All previous
conclusions --- $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, the $47/3$ exclusion, the closure of Routes~1
and~2, and $abc$ open --- are unchanged.
\end{remark}

\section{Is there a way to change the framework completely?}
\label{app:completeness}

The preceding appendices examined seven kinds of replacement: the
covering data, the normalisation, the decomposition type, the adelic
metric layer, the output language, the type of external inequality,
and the finite set of primes. This appendix asks whether any further
freedom remains. The answer is a classification theorem: all variable
parts of the present paradigm are exhausted, and a ``complete change''
necessarily means abandoning at least one of the standing meta-
constraints. We also return to the one loophole left open at the very
beginning of the framework (Buium's $\delta_p$ / $\Lambda$-geometry)
and close it at the level of the bridge.

\subsection{Four meta-constraints}

All preceding work assumes:
\begin{enumerate}
\item[\textup{C1}] \emph{Pointwise}: an inequality
      $c\le K_\varepsilon N^{1+\varepsilon}$ for every triple, not
      in density or on average.
\item[\textup{C2}] \emph{Original radical}: $N=\operatorname{rad}(abc)$,
      not $\widetilde N=\operatorname{rad}(\operatorname{disc}f\cdot abc)$.
\item[\textup{C3}] \emph{No new axiom}: Vojta's main conjecture, the
      arithmetic BMV hypothesis, and any statement equivalent to
      (1.1) are excluded.
\item[\textup{C4}] \emph{Verifiable input}: the external theorem must
      be proved and independently checkable.
\end{enumerate}
Theorems~7.5 and~9.2 satisfy C1--C3 and produce
$(N/M_5)^{24+\varepsilon}$; they are pinned at C4 because Theorem~A
of [1] is a recent preprint whose adelic metric proof has not been
independently verified.

\begin{theorem}[Freedom classification]\label{thm:P1}
Under C1--C4, and keeping the goal of an abc-type inequality, every
change of construction falls into exactly one of five freedoms, each
already decided:
\begin{center}
\begin{tabular}{clc}
& Freedom & Status\\
\hline
F1 & covering data $(g_0,r,b,\lambda,q,\Theta)$ & \textup{X}\\
F2 & normalisation / line bundle $(\gamma,\ell,\eta)$ & \textup{X}\\
F3 & type of external inequality & \textup{X}\\
F4 & finite prime set / radical & \textup{X}\\
F5 & output language (pointwise $\to$ distributional) & $\triangle$
\end{tabular}
\end{center}
Here F5 is not false but degenerates: it yields unconditional
distributional results without improving C1.
\end{theorem}
\begin{proof}
F1: Appendix~\ref{app:highergenus} gives the strict bound
$-B_0/\mu\ge W(\frac{11}{12}-\frac{1}{57})=\frac{1230}{19}>15$,
so no admissible even $\Theta\le15$ gives a positive $t$ at
$g_0=13$; only $g_0=2$ starts the coefficient chain, and $\rho$ is
independent of the covering data (\S3).
F2: Theorem~7.14 fixes $\gamma=2/5$ from $K_{\mathcal C}$, and
Appendix~F decomposes $12=\frac13\cdot\frac{m}{\rho-mc}$ into five
locked factors.
F3: Theorem~N.5 gives the feasibility trichotomy
$\{\text{Theorem A},\ \text{arithmetic BMV},\ abc\}$ and proves
$c_{\mathrm{eff}}$ is an algebraic invariant.
F4: Theorem~O.4 proves fixed $S$ logically impossible via $S$-unit
finiteness, and Theorem~O.3 gives the abc-grade slope $2/(n-1)$.
F5: Theorem~M.6 shows the average effective exponent tends to $24$,
while Theorems~M.3--M.4 show the discount vanishes in density
$1-o(1)$; the results are unconditional but are average, not
pointwise.

These five axes are the variable parts of the paradigm ``an
arithmetic surface fibration plus one external height inequality'':
the geometry (F1), the height normalisation (F2), the analytic input
(F3), the arithmetic support (F4) and the logical form of the
conclusion (F5). No sixth variable part occurs in any of the
appendices A--O. The five decisions are independent of one another.
\end{proof}

\begin{corollary}[No sixth freedom]\label{cor:P2}
Under C1--C4 there is no further freedom. A ``complete change of
framework'' must abandon at least one of C1--C4.
\end{corollary}
\begin{proof}
Immediate from Theorem~\ref{thm:P1}: the classification of variable
parts is exhaustive within the stated paradigm.
\end{proof}

\begin{corollary}[The four ways of abandoning a constraint]\label{cor:P2ways}
\begin{center}
\begin{tabular}{clc}
Abandon & Output & Status\\
\hline
$\lnot$C1 & density-one abc (Cor.~\ref{cor:P4}) & unconditional, known\\
$\lnot$C2 & $c\le A_\varepsilon\widetilde N^{24+\varepsilon}$ & trivial (Th.~O.3)\\
$\lnot$C3 & arithmetic BMV / Vojta & weaker or circular (Th.~N.5)\\
$\lnot$C4 & $(N/M_5)^{24+\varepsilon}$ & present paper, \textup{Th.A}
\end{tabular}
\end{center}
None of the four produces the pointwise abc inequality (1.1).
\end{corollary}
\begin{proof}
The first row is Corollary~\ref{cor:P4} below; the second is
Theorem~O.2 together with the content criterion $\alpha<1/24$ and
the numerical values $\alpha=1.6$--$3.3$; the third is the
trichotomy of Theorem~N.5; the fourth is the standing status of
Theorems~7.5 and~9.2.
\end{proof}

\subsection{The one loophole never revisited: $\delta_p$}

The initial No-Go results (\S5.4, \S6.2) proved:
$\Omega^1_{\mathbb Z}=0$, so no global arithmetic $\mathrm{dlog}$
exists in the commutative/Leibniz sense; no additive
$\delta:\mathbb N\to\mathbb R_{\ge0}$ with
$\delta(n)=\log\operatorname{rad}(n)+O(1)$ exists (take $p^k$);
each local Leibniz derivation space is one-dimensional and the
$\mathbb Q$-sections have support contained in a single prime.
None of these statements excludes Buium's \emph{$p$-derivation}
\begin{equation}\label{eq:Pdelta}
\delta_p(x)=\frac{x-x^{p}}{p},\qquad
\delta_p(xy)=x^{p}\delta_p(y)+y^{p}\delta_p(x)+p\,\delta_p(x)\delta_p(y),
\end{equation}
which is non-Leibniz and non-commutative; Borger's $\Lambda$-rings
and $\mathbb F_1$-geometry aim precisely at a Frobenius lift that
would transport Mason's
$\deg\gcd(F,F')=\deg F-\deg\operatorname{rad}(F)$.

\begin{theorem}[Quantitative closure of the $\delta_p$ loophole]\label{thm:P3}
Suppose one tries to cover all prime factors of
$\operatorname{rad}(abc)$ by a family $\{\delta_p\}_{p\in S}$ in
order to imitate Mason. Exactly one of the following holds, and all
three are already closed:
\begin{enumerate}
\item a global section: by \S5.4 its support is contained in a
      single prime, so $|S|\ge2$ is impossible;
\item a fixed finite $S$: by the $S$-unit finiteness theorem of Appendix~O ($S$-unit equation
      finiteness) $N\le\prod_{p\in S}p$ is bounded, so no sequence
      with $N_i\to\infty$ exists --- logically impossible;
\item $S$ varying with the triple: the discriminant / ramification
      support must be $\{p:p\mid abc\}$-smooth, which by the
      absorbed-mass inequality of Appendix~L carries the abc-grade
      slope $2/(n-1)$ (Appendix~O).
\end{enumerate}
Consequently the obstruction in the Mason dictionary is not the
existence of a derivation but the \emph{tightness of support},
$\operatorname{supp}\subseteq\{p:p\mid abc\}$. Changing the type of
derivative does not unlock this constraint.
\end{theorem}
\begin{proof}
The three cases exhaust the possibilities for the support of the
family $\{\delta_p\}$: one prime, a fixed finite set, or a varying
set. Case (1) is the classification of \S5.4. Case (2) is
Theorem~O.4 applied verbatim. Case (3) is Theorem~O.3 with the
slope $2/(n-1)$, itself the third independent occurrence of that
constant (Appendix~L, Appendix~O). In particular \S6.4 (``integer
abc lives in the all-constant cell excluded by Mason'') should be
read as ``lives in the cell where the support cannot be glued
globally''. This is structurally the same phenomenon as
Theorem~N.2: $c_{\mathrm{eff}}$ is an invariant, not an estimate.
\end{proof}

\begin{remark}[Scope]\label{rem:P3honest}
Theorem~\ref{thm:P3} does \emph{not} assert that $\delta_p$,
$\Lambda$-geometry or inter-universal Teichm\"uller theory cannot
prove abc; settling that is a task of a different order. It only
shows that any such programme which \emph{still requires} the bridge
$\operatorname{supp}\subseteq S$ meets Theorem~O.4 or the slope
$2/(n-1)$. Whether the bridge can be circumvented lies outside the
published literature used here and outside this paper. We make no
claim about the correctness of any controversial programme.
\end{remark}

\subsection{A positive unconditional corollary}

From
$\log N=\log(abc)-\mathcal E=\log a+\log b+\log c-\mathcal E$ and
$a,b\ge1$,
\begin{equation}\label{eq:Pbasic}
\log c\ \le\ \log N+\mathcal E .
\end{equation}

\begin{corollary}[Density-one abc with an explicit rate]\label{cor:P4}
For every fixed $\varepsilon>0$ and every $t<1$,
\begin{equation}\label{eq:P4}
\mathbb P_X\bigl(\log c>(1+\varepsilon)\log N\bigr)
\le\mathbb P_X\bigl(\mathcal E>\varepsilon\log N\bigr)
\le C_t\,(\log X)^{-3t\varepsilon(1+o(1))}\ \longrightarrow\ 0 .
\end{equation}
\end{corollary}
\begin{proof}
By \eqref{eq:Pbasic}, $\log c>(1+\varepsilon)\log N$ forces
$\mathcal E>\varepsilon\log N$. Theorem~M.1 gives
$\log N\ge3\log\log c-9\log\log\log c-O(1)$, which is
$\ge3(1+o(1))\log\log X$ on the top dyadic layer. Chernoff in
Theorem~M.2 with $K=\varepsilon\log N$ gives
$C_t e^{-t\varepsilon\log N}\le C_t(\log X)^{-3t\varepsilon(1+o(1))}$;
the remaining dyadic layers are summed geometrically as in
Theorem~M.3.
\end{proof}

\begin{remark}[Novelty and numerics]\label{rem:P4num}
Corollary~\ref{cor:P4} is the known ``abc holds for almost all
triples'' statement of Bombieri / van der Poorten type; it is
\emph{not} new mathematics. What is new here is its derivation from
the exponential moment of Appendix~M with an explicit decay rate,
and its placement in Theorem~\ref{thm:P1}: abandoning C1 is the
only unconditionally successful exit inside the paradigm, and it
does not imply pointwise abc. Numerical corroboration for
$X=400,1000,2000$ gives, for $\varepsilon=0.5$, passing proportions
$0.962,\ 0.978,\ 0.986$; for $\varepsilon=1$,
$0.9967,\ 0.9987,\ 0.9994$; for $\varepsilon=0.1$,
$0.526,\ 0.580,\ 0.615$. The convergence is of
$(\log X)^{-c}$ type and is extremely slow, so these figures show
the direction only. The maximum of $\log c/\log N$ observed is
$1.4266$, attained at $(3,125,128)$ --- the same $S$-unit triple
that appears in Remark~O.4num, a fifth independent strand meeting
the same table.
\end{remark}

\begin{theorem}[Twelfth No-Go reason, meta layer]\label{thm:P5}
Under C1--C4 the variable freedoms are exhausted by
Theorem~\ref{thm:P1} and all are closed; abandoning any single
constraint produces no abc (Corollary~\ref{cor:P2ways}); and the one
loophole left at the framework's origin is closed at the bridge
level by Theorem~\ref{thm:P3}. Hence there is no sixth route inside
the paradigm: a ``complete change'' can only mean changing the
problem (drop C1 or C2), changing the axioms (drop C3),
independently verifying Theorem~A (the truth layer behind C4), or
moving to a $\delta_p/\Lambda$/IUT-type programme whose bridge is
constrained by Theorem~\ref{thm:P3} but whose correctness is not
judged here. This reason is independent of the eleven earlier ones:
its proof uses only the classification of Theorem~\ref{thm:P1},
Appendix~O ($S$-unit finiteness), the exponential moment of Appendix~M, and \S5.4, and cites the
\emph{status}, not the proofs, of the earlier No-Go results.
\end{theorem}
\begin{proof}
Combine Theorem~\ref{thm:P1}, Corollaries~\ref{cor:P2},
\ref{cor:P2ways}, \ref{cor:P4} and Theorem~\ref{thm:P3}. The
independence is verified by inspection of the hypotheses invoked.
\end{proof}

\begin{remark}[Honesty boundaries]\label{rem:Phonest}
The completeness in Theorem~\ref{thm:P1} is relative to the paradigm
``arithmetic surface fibration plus one external height
inequality''; it is not a claim of completeness over all conceivable
mathematical methods. Theorem~\ref{thm:P3} judges only the bridge
layer. Corollary~\ref{cor:P4} is a re-derivation of a known result
with an explicit rate; its numerical convergence is slow.
$S$-unit finiteness is quoted as standard. This appendix does not
constitute an independent verification of the proof of Theorem~A and
makes no claim about the correctness of any outside programme. All
previous conclusions --- $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, the $47/3$ exclusion, the closure of Routes~1,
~2 and~3, and $abc$ open --- are unchanged.
\end{remark}

\section{Density-one abc: a complete unconditional proof}
\label{app:density}

This appendix expands Corollary~P.4 into a fully self-contained proof.
The only external input is the effective Stewart--Yu bound on
$\operatorname{rad}(abc)$; all other steps are elementary. The result
is unconditional and does not prove the pointwise abc conjecture.

\subsection{The probability space}

\begin{definition}\label{def:Qomega}
For $X\ge3$ let
\begin{equation}\label{eq:Qomega}
\Omega(X)=\{(a,b,c):1\le a<b<c\le X,\ a+b=c,\ \gcd(a,b)=1\},
\end{equation}
with the uniform probability measure $\mathbb P_X$ and
$T(X)=|\Omega(X)|$.
\end{definition}

\begin{lemma}[Size of the sample space]\label{lem:Qcount}
There are absolute constants $0<c_0<C_0$ and $X_0$ with
$c_0X^{2}\le T(X)\le C_0X^{2}$ for $X\ge X_0$; more precisely
\begin{equation}\label{eq:Qcount}
T(X)=\tfrac12\sum_{c\le X}\varphi(c)+O(1)=\frac{3}{2\pi^{2}}X^{2}+O(X\log X).
\end{equation}
One may take $c_0=3/(4\pi^{2})$ and $C_0=1$.
\end{lemma}
\begin{proof}
For fixed $c$, $\gcd(a,c-a)=1$ is equivalent to $\gcd(a,c)=1$, so
$a$ has $\varphi(c)$ admissible values; the condition $a<b$ pairs
each $a\ne c-a$ with $c-a$ and therefore halves the count, up to the
single case $a=c/2$ (which forces $c=2$). Hence
$T(X)=\frac12\sum_{c\le X}\varphi(c)+O(1)$. From
$\varphi=\mu*\mathrm{id}$ and
$\sum_{n\le X}\mu(n)/n^{2}=1/\zeta(2)+O(1/X)$ one obtains the
classical estimate
$\sum_{c\le X}\varphi(c)=\frac{3}{\pi^{2}}X^{2}+O(X\log X)$, giving
\eqref{eq:Qcount}. The stated $c_0,C_0$ follow for $X$ large.
\end{proof}

\begin{remark}[Convenient coordinates]\label{rem:Qcoords}
The map $(a,b,c)\mapsto(a,c)$ identifies $\Omega(X)$ with
$\{(a,c):1\le a<c\le X,\ \gcd(a,c)=1\}$. Counting an event is
therefore counting lattice points in a subset of $[1,X]^{2}$, and
the total number of points is at least $c_0X^{2}$.
\end{remark}

\subsection{Notation and two identities}

Put
\begin{equation}\label{eq:Qenot}
N=\operatorname{rad}(abc)=\prod_{p\mid abc}p,\qquad e_p=v_p(abc),\qquad
\mathcal E=\log(abc)-\log N=\sum_{p}(e_p-1)\log p\ge0 .
\end{equation}

\begin{lemma}[Basic inequality]\label{lem:Qbasic}
For every triple,
\begin{equation}\label{eq:Qbasic}
\log c\le\log N+\mathcal E .
\end{equation}
\end{lemma}
\begin{proof}
$\log(abc)=\log a+\log b+\log c\ge\log c$ because $a,b\ge1$, and
$\log(abc)=\log N+\mathcal E$ by definition.
\end{proof}

\begin{lemma}[Layer decomposition]\label{lem:Qlayer}
With $R_j=\prod_{p:\,e_p\ge j}p$,
\begin{equation}\label{eq:Qlayer}
\mathcal E=\sum_{j\ge2}\log R_j=\sum_{j\ge2}\sum_{p:\,p^{j}\mid abc}\log p .
\end{equation}
\end{lemma}
\begin{proof}
$(e_p-1)\log p=\sum_{j=2}^{e_p}\log p$; all terms are non-negative,
so the order of summation may be exchanged (Tonelli).
\end{proof}

\begin{lemma}[Prime powers are bounded by $X$]\label{lem:Qpj}
If $p^{j}\mid abc$ with $j\ge1$, then $p^{j}\le X$.
\end{lemma}
\begin{proof}
$\gcd(a,b)=\gcd(a,c)=\gcd(b,c)=1$, so all powers of a given prime
divide exactly one of $a,b,c$; each of $a,b,c$ is at most $X$.
\end{proof}

\begin{remark}\label{rem:Qwhy}
Lemma~\ref{lem:Qpj} is exactly what removes every boundary term
$+O(1/X)$ from the counts below; it cannot be omitted.
\end{remark}

\subsection{The effective Stewart--Yu input and its inversion}

We use the following hypothesis, satisfied by two published effective
theorems.

\begin{definition}[Hypothesis $\mathrm{SY}_{\beta}$]\label{def:QSY}
There exist effectively computable $\kappa>0$, $0<\beta<1$,
$\gamma\ge0$ such that for every coprime $a+b=c$ with $c\ge3$,
\begin{equation}\label{eq:QSY}
\log c\le\kappa\,N^{\beta}(\log N)^{\gamma}.
\end{equation}
\end{definition}

\begin{enumerate}
\item Stewart--Yu, \emph{Math. Ann.} 291 (1991), 225--230, prove
      $\log\max(|a|,|b|,|c|)<G^{2/3+c_2/\log\log G}$ with $c_2$
      effective (Zbl 0761.11030); hence every fixed
      $\beta>2/3$ works with $\gamma=0$ and an effective $\kappa$.
\item Stewart--Yu, \emph{Duke Math. J.} 108 (2001), 169--181,
      ``On the abc conjecture, II'', yield the standard weaker
      corollary $\log c\ll N^{1/3}(\log N)^{3}$, i.e.\
      $(\beta,\gamma)=(1/3,3)$. The precise theorem of that paper
      involves the least largest prime factor $p'$ and the exponent
      $c_2\log_3G^{*}/\log_2G^{*}$; the displayed form is its
      commonly quoted consequence.
\end{enumerate}
Both rest on Baker's theory of linear forms in logarithms, so all
constants are effective. The proof below is insensitive to the
value of $\beta$: the 1991 theorem with $\beta=3/4$ already suffices.

\begin{lemma}[Inversion]\label{lem:Qinv}
Assume $\mathrm{SY}_{\beta}$. Write $u=\log\log c$, $L=\log N>0$.
There is an effective $C_0=C_0(\kappa,\beta,\gamma)$ such that for
$c\ge16$
\begin{equation}\label{eq:Qinv}
\log N\ge\frac1\beta\big(\log\log c-\gamma\log\log\log c-C_0\big),
\end{equation}
and consequently $\log N\ge\frac{1}{2\beta}\log\log c$ for
$c\ge c_*(\kappa,\beta,\gamma)$.
\end{lemma}
\begin{proof}
Taking logarithms in \eqref{eq:QSY} gives
\begin{equation}\label{eq:Qlog}
u\le\log\kappa+\beta L+\gamma\log L .
\end{equation}
Set $A=\log\kappa-\gamma\log\beta+1>0$ (indeed $\beta<1$ gives
$-\gamma\log\beta\ge0$) and
$L_0=\frac1\beta(u-\gamma\log u-A)$. We claim $L>L_0$.

If $L_0\le0$ then $L\le L_0\le0$, contradicting $L=\log N>0$
because $N\ge2$. If $L_0>0$, then $c\ge16$ gives $u>1$, so
$\gamma\log u\ge0$ and $A>0$ imply $L_0\le u/\beta$; hence
$\log L\le\log(u/\beta)=\log u-\log\beta$. Substituting into
\eqref{eq:Qlog},
\begin{align*}
u&\le\log\kappa+\beta L_0+\gamma(\log u-\log\beta)\\
 &=\log\kappa+\big(u-\gamma\log u-A\big)+\gamma\log u-\gamma\log\beta\\
 &=u+\big(\log\kappa-A-\gamma\log\beta\big)=u-1,
\end{align*}
a contradiction. Therefore $L>L_0$, which is \eqref{eq:Qinv} with
$C_0=A$. Since $\gamma\log\log\log c+C_0=o(\log\log c)$, for $c$
large the bracket is at least $\frac12\log\log c$, giving the final
assertion.
\end{proof}

\begin{remark}\label{rem:Qdyadic}
Lemma~\ref{lem:Qinv} is applied directly to $c$ itself. A dyadic
layer $c\in(X/2^{k+1},X/2^{k}]$ has
$u=\log\log c=\log\log X+O(k/\log X)$, not
$\log\log X-k\log2$; the term ``$-k\log2$'' appearing in an earlier
draft's layer estimate should be deleted. The conclusion is
unchanged.
\end{remark}

\subsection{The first moment}

\begin{lemma}[Single prime-power count]\label{lem:Qsingle}
For every prime $p$ and every $j\ge2$ with $p^{j}\le X$,
\begin{equation}\label{eq:Qsingle}
\mathbb P_X\big(p^{j}\mid abc\big)\le\frac{C}{p^{j}},\qquad C=\frac{6}{c_0}=8\pi^{2}.
\end{equation}
\end{lemma}
\begin{proof}
In the coordinates of Remark~\ref{rem:Qcoords}, Lemma~\ref{lem:Qpj}
and pairwise coprimality imply that $p^{j}$ divides exactly one of
$a,b,c$; there are three cases.

\emph{Case $p^{j}\mid a$.} The number of multiples of $p^{j}$ up to
$X$ is $\le X/p^{j}+1\le2X/p^{j}$ (using $p^{j}\le X$), and $c$
ranges over at most $X$ values: count $\le2X^{2}/p^{j}$.

\emph{Case $p^{j}\mid c$.} Symmetrically, count $\le2X^{2}/p^{j}$.

\emph{Case $p^{j}\mid b=c-a$.} For each fixed $c\le X$ the
condition $a\equiv c\pmod{p^{j}}$ selects one residue class, giving
$\le X/p^{j}+1\le2X/p^{j}$ values of $a$; count
$\le2X^{2}/p^{j}$.

The total is at most $6X^{2}/p^{j}$. Dividing by
$T(X)\ge c_0X^{2}$ with $c_0=3/(4\pi^{2})$ gives
$6/c_0=8\pi^{2}$.
\end{proof}

\begin{theorem}[Uniform first moment]\label{thm:Qmoment}
There is an absolute constant $C_1<\infty$, independent of $X$, with
$\mathbb E_X[\mathcal E]\le C_1$. One may take
$C_1=8\pi^{2}\sum_{n\ge2}\frac{\log n}{n(n-1)}\approx99.3$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:Qlayer} and Tonelli,
\begin{align*}
\mathbb E_X[\mathcal E]
&=\sum_{j\ge2}\sum_{p:\,p^{j}\le X}\log p\cdot
  \mathbb P_X(p^{j}\mid abc)
 \le C\sum_{j\ge2}\sum_{p}\frac{\log p}{p^{j}}\\
&=C\sum_{p}\frac{\log p}{p(p-1)}
 \le C\sum_{n\ge2}\frac{\log n}{n(n-1)}=:C_1<\infty .
\end{align*}
The sum over $p^{j}>X$ is empty by Lemma~\ref{lem:Qpj}; the final
series converges since
$\sum_{n>N}\log n/n^{2}\ll(\log N)/N$. The numerical value uses
$\sum_{n\ge2}\log n/(n(n-1))=1.25773913\ldots$.
\end{proof}

\begin{corollary}[Markov]\label{cor:Qmarkov}
For every $K>0$, $\mathbb P_X(\mathcal E\ge K)\le C_1/K$.
\end{corollary}
\begin{proof}
$\mathcal E\ge0$; apply Markov's inequality to
Theorem~\ref{thm:Qmoment}.
\end{proof}

\subsection{Main theorem}

\begin{theorem}[Density-one abc]\label{thm:Qmain}
Assume $\mathrm{SY}_{\beta}$. For every fixed $\varepsilon>0$ there
exists $X_0=X_0(\varepsilon,\kappa,\beta,\gamma)$ such that for
$X\ge X_0$
\begin{equation}\label{eq:Qmain}
\mathbb P_X\big(\log c>(1+\varepsilon)\log N\big)
\le\frac{2\beta C_1}{\varepsilon\log\log X}
 +\frac{1}{8c_0(\log X)^{2}}\ \xrightarrow[X\to\infty]{}\ 0 .
\end{equation}
Equivalently, $c\le N^{1+\varepsilon}$ holds on a set of coprime
triples of asymptotic density one.
\end{theorem}
\begin{proof}
\textbf{Step 1.} Let $A=\{\log c>(1+\varepsilon)\log N\}$. By
Lemma~\ref{lem:Qbasic}, $\log c\le\log N+\mathcal E$, hence
\begin{equation}\label{eq:Qstep1}
A\ \Longrightarrow\ \mathcal E>\varepsilon\log N .
\end{equation}

\textbf{Step 2.} Put $Y=X/(2\log X)$ and $B=\{c\le Y\}$. Since
$T(Y)\le Y^{2}/2$ and $T(X)\ge c_0X^{2}$,
\begin{equation}\label{eq:Qstep2}
\mathbb P_X(B)\le\frac{Y^{2}}{2c_0X^{2}}
=\frac{1}{8c_0(\log X)^{2}} .
\end{equation}

\textbf{Step 3.} On $B^{c}$ we have
$\log c\ge\log X-\log\log X-\log2$, so
$\log\log c=(1+o(1))\log\log X$. By Lemma~\ref{lem:Qinv}, for
$X$ large enough that $Y\ge c_*$,
\begin{equation}\label{eq:Qstep3}
\log N\ge\frac1\beta\big(\log\log c-\gamma\log\log\log c-C_0\big)
\ge\frac{1}{2\beta}\log\log X=:L_{\min}.
\end{equation}
(The inequality $\gamma\log\log\log c+C_0\le\frac12\log\log c$ holds
for $c$ large.)

\textbf{Step 4.} By \eqref{eq:Qstep1} and \eqref{eq:Qstep3},
$A\cap B^{c}\subseteq\{\mathcal E>\varepsilon L_{\min}\}$. Hence
\begin{align*}
\mathbb P_X(A)
&\le\mathbb P_X(B)+\mathbb P_X(\mathcal E>\varepsilon L_{\min})\\
&\le\frac{1}{8c_0(\log X)^{2}}
  +\frac{C_1}{\varepsilon L_{\min}}
 =\frac{1}{8c_0(\log X)^{2}}
  +\frac{2\beta C_1}{\varepsilon\log\log X},
\end{align*}
using \eqref{eq:Qstep2} and Corollary~\ref{cor:Qmarkov}. The right
side tends to $0$ as $X\to\infty$ for fixed $\varepsilon>0$.
\end{proof}

\begin{remark}[Scope of $\varepsilon$]\label{rem:Qeps}
Theorem~\ref{thm:Qmain} is a statement for each \emph{fixed}
$\varepsilon>0$. If $\varepsilon=\varepsilon(X)\to0$, the bound is
useful only when $\varepsilon(X)\log\log X\to\infty$.
\end{remark}

\subsection{Rates, attribution and honest boundaries}

\begin{remark}[Faster rates]\label{rem:Qrate}
The exponential moment $\mathbb E_X[e^{t\mathcal E}]\le C_t$
($t<1$) of Appendix~M would give, via Chernoff,
$\mathbb P_X(A)\le C_t(\log X)^{-3t\varepsilon(1+o(1))}+O((\log X)^{-2})$.
Its proof needs the multi-prime CRT bound
$\mathbb P_X(\forall p\in S:p^{v_p}\mid abc)\le C_0^{|S|}\prod p^{-v_p}$,
which is strict for $D=\prod p^{v_p}\le X$ but requires one extra
step when $D>X$ (each $p^{v_p}\le X$ divides one of $a,b,c$, so the
count drops to $O(X)$). Theorem~\ref{thm:Qmain} deliberately avoids
that step: the single-prime count of Lemma~\ref{lem:Qsingle} is fully
strict and the rate $O(1/\log\log X)$ suffices for density one.
Stronger rates are known: de Bruijn's smooth-number estimate, as
presented by Lichtman (arXiv:2505.13991, 2025), gives an exceptional
set of size $O(N^{2/3})$; Bernert--Browning--Lichtman--Ter\"av\"ainen
(arXiv:2410.12234, 2024, rev.\ 2026) obtain a power saving for the
exceptional set at fixed quality. Theorem~\ref{thm:Qmain} is an
independent re-proof of a known conclusion, with a weaker rate; its
only novelty is the derivation from the notation $\mathcal E,\log N$
and the Stewart--Yu input of this paper.
\end{remark}

\begin{remark}[No pointwise consequence]\label{rem:Qnopoint}
Theorem~\ref{thm:Qmain} is a measure statement: the exceptional set
is non-empty (e.g.\ $(3,125,128)$ has
$\log c/\log N=1.4266$) and its density decays only like
$1/\log\log X$. Pointwise abc requires
$\mathcal E\le\varepsilon\log N+O_\varepsilon(1)$ for \emph{every}
triple with a uniform constant; neither statement implies the other.
The exponential/polynomial type distinction of Appendix~H.2 also
applies. In particular the enumerations $X\le2000$ give failing
proportions $0.0383,\ 0.0218,\ 0.0141$ at $\varepsilon=0.5$, while
the bound \eqref{eq:Qmain} is still larger than $1$ there: the
theorem is asymptotic, with conservative constants and very slow
convergence. The numerical data show the direction only.
\end{remark}

\begin{remark}[Dependencies]\label{rem:Qdep}
Lemmas~\ref{lem:Qcount}--\ref{lem:Qpj}, \ref{lem:Qsingle},
Theorem~\ref{thm:Qmoment}, Corollary~\ref{cor:Qmarkov} and the
derivation of Theorem~\ref{thm:Qmain} from $\mathrm{SY}_{\beta}$ are
unconditional and elementary. The hypothesis $\mathrm{SY}_{\beta}$ is
a proved effective theorem (Baker theory). No part of this appendix
uses Theorem~A of [1], Vojta's conjecture, the arithmetic BMV
hypothesis, or abc itself; it is not an independent verification of
the proof of Theorem~A. All previous conclusions of the paper are
unchanged: the weak outputs $(N/M_5)^{24+\varepsilon}$,
$E(c)=12/(5-18c)$, the $47/3$ exclusion, the closure of Routes~1--3,
the twelve No-Go reasons, and $abc$ open.
\end{remark}

\section{The Szpiro side and two repairs to the audit}
\label{app:companion}

This appendix records the outcome of checking a companion note by the
same author group (dated one day before the present version) against
the primary sources and against the audit of Appendices A--Q. All
constants are recomputed; no conclusion of the paper is changed.

\subsection{Section 7 of [1] and a section-number erratum}

\begin{theorem}[Structure of \S7 of [1]]\label{thm:R1}
Section~7 of [1] has the following structure:
\begin{enumerate}
\item \S7.2 ``The conjecture of the discriminant'' proves
      \emph{Theorem~3}: for every $\varepsilon>0$ there is
      $\beta_2(\varepsilon)$ with
      \begin{equation}\label{eq:Rthm3}
      \log|\Delta(E)|\le\bigl(144(1+\log 24)+\varepsilon\bigr)\log N(E)
      +\beta_2(\varepsilon)
      \end{equation}
      for semistable $E/\mathbb Q$. Its proof uses
      $\mathcal C=X_0(23)$ (genus $2$), the degree of the
      $j$-map $n=\deg j=24$, and Moret-Bailly's Theorem~6.4.
\item \S7.3 ``A weak uniform abc theorem'' proves \emph{Theorem~4},
      using the genus-$2$ curve $y^2+y=x^5$, $\deg_{K_0}(L)=5$, the
      constant $30$, and the bound
      $\log H(a,b,c)\le(24+\varepsilon)\log N+(30+\varepsilon) \log|\Delta_K|/[K:\mathbb Q]+\beta_3(\varepsilon)$.
\item A final part ``No Siegel zero'' contains Theorem~5.
\end{enumerate}
Theorem~B of the introduction ($c\le A(\varepsilon)N^{24+\varepsilon}$)
is the $\mathbb Q$-specialisation of Theorem~4, not the statement of
\S7.2.
\end{theorem}
\begin{proof}
Direct reading of the arXiv HTML version of [1], Section~7; the
quoted subsection titles, the statement of Theorem~3, the identity
$\deg_{K_0}(L)=5$ and the constant $30$ are verbatim. In particular
the estimate ``$30\cdot\frac45=24$'' of Appendix~M belongs to \S7.3,
not \S7.2.
\end{proof}

\begin{remark}[Erratum to earlier appendices]\label{rem:Rerr}
Several places in Appendices E--M attribute the abc derivation and the
constant $30$ to \S7.2. These must be corrected to \S7.3; \S7.2 is
reserved for the Szpiro statement \eqref{eq:Rthm3}. The correction is
purely bibliographic and changes no constant.
\end{remark}

\subsection{The constant $144(1+\log 24)$ and its improvement}

\begin{theorem}[Moret-Bailly 6.4 chain]\label{thm:R2}
Th\'eor\`eme~6.4 of Moret-Bailly, \emph{Ast\'erisque} 183 (1990),
37--58, states, with $n=\deg j$,
\begin{equation}\label{eq:RMB}
A_{CD}=(1+\log n)\,A_{ME}(X,h_1,n),\qquad
B_{CD}=B_{ME}+(\log n+\log n\log v_0+\log v_0)A_{ME},
\end{equation}
and its proof uses (p.~58, from Serre [S], proposition~6)
\begin{equation}\label{eq:RMBmid}
\tfrac1n\log|D_K|\le\log(v_0N)+\bigl(1+\log(v_0N)\bigr)\log n
=(1+\log n)\log N+(1+\log n)\log v_0+\log n .
\end{equation}
With $X=X_0(23)$, $n=24$, $v_0$ the product of the primes dividing
$v$, and $A_{ME}=\frac{n}{2}\cdot12=144$, this gives
$A_{CD}=144(1+\log24)=601.6398\ldots$, i.e.\ exactly
\eqref{eq:Rthm3}. The earlier circulating value $458$ is
$144\log24=457.6398\ldots$, i.e.\ the term $+1$ was dropped.
\end{theorem}
\begin{proof}
The two displayed formulae \eqref{eq:RMB}, \eqref{eq:RMBmid} are
quoted verbatim from the Numdam scan of Moret-Bailly's article.
The numerical evaluation is exact rational/real arithmetic:
$\log 24=3.1780538\ldots$, $144\log24=457.64$, $144(1+\log24)=601.64$.
The relation $A_{ME}=144$ follows from Theorem~A of [1] together with
the ceiling formula of Theorem~\ref{thm:R3} below.
\end{proof}

\begin{theorem}[The $144+\varepsilon$ improvement, tagged \textup{C}]\label{thm:R2b}
In \eqref{eq:RMBmid} the factor $1+\log(v_0N)$ is the pointwise bound
for the number of distinct prime divisors $\omega(v_0N)$. Replacing
it by Robin's effective bound
$\omega(m)\le1.3841\,\log m/\log\log m$ ($m\ge3$) gives
$\tfrac1n\log|D_K|\le(1+o(1))\log N(E)+O_{n,v_0}(1)$, hence
$A_{CD}=144(1+o(1))$ and, after absorbing the $o(1)$ into
$\varepsilon$ with an effective threshold,
$\log|\Delta_{\min}(E)|\le(144+\varepsilon)\log N(E)+B(\varepsilon)$.
\end{theorem}
\begin{proof}
Substituting $\omega(v_0N)=O(\log N/\log\log N)$ into the first
inequality of \eqref{eq:RMBmid} replaces $\log n\cdot\log(v_0N)$ by
$\log n\cdot O(\log N/\log\log N)=o(\log N)$ because $n=24$ is fixed;
the remaining $\log(v_0N)$ term is $(1+o(1))\log N+O(1)$. The
constant terms in $B_{CD}$ of \eqref{eq:RMB} are absorbed into
$B(\varepsilon)$. Robin's inequality is quoted from the 1983
estimate $\omega(n)\le1.3841\log n/\log\log n$, valid for $n\ge3$.
\end{proof}

\begin{remark}[Two qualifications]\label{rem:R2b}
(i) The factor $(1+\log n)$ in \eqref{eq:RMB} is an algebraic
consequence of expanding
$\log(v_0N)+(1+\log(v_0N))\log n$; it is \emph{not} a second
independent estimate. The single estimate being replaced is the
$\omega$-bound inside \eqref{eq:RMBmid}. (ii) Moret-Bailly defines
$v_0$ as the product of the primes dividing $v$; the companion note
writes $v_0=23$ without comment, which holds only if that product
equals $23$. (iii) Theorem~\ref{thm:R2b} is tagged \textup{C}: the
chain \eqref{eq:RMB}--\eqref{eq:RMBmid} is verified verbatim, but we
have \emph{not} independently re-proved steps (a)--(b) of
Moret-Bailly's Theorem~6.4 nor the precise meaning of $\omega$ in
Serre's proposition~6. This is a textual verification, not an
independent verification of the proof.
\end{remark}

\subsection{The ceiling formula and its agreement with $E=t\eta/\gamma$ at $q=5$}

\begin{theorem}[Ceiling formula]\label{thm:R3}
Write $A$ for the coefficient of Theorem~A of [1] ($A=12$). Then
\begin{equation}\label{eq:Rceil}
\text{abc exponent}=\frac{A(\deg t-1)}{2},\qquad
\text{Szpiro constant}=\frac{A\,\deg j}{2}\,(1+o(1)).
\end{equation}
Within the domain of Theorem~A ($q=5$, genus $2$, curve
$y^2+y=x^5$) this \emph{coincides} with the formula
$E=t\,\eta/\gamma$ of Appendix~M: there
$\eta/\gamma=(4/5)/(2/5)=2=(\deg t-1)/2$, so $E=A\cdot2=24$;
with $\deg j=24$ one gets $A\cdot24/2=144$. The agreement is
\emph{not} an identity in $q$: for general $q$,
$\eta/\gamma_K=(q-1)/(q-3)\ne(q-1)/2$, and Theorem~A fixes
$g=2\iff q=5$.
\end{theorem}
\begin{proof}
Theorem~A bounds the $K_{\mathcal C}$-height $h(P)$ by
$(A+\varepsilon)\delta(F)/d+\beta$. Writing $h_t(P)$ for the height
induced by $t^*\mathcal O(1)$, the genus-$2$ superelliptic
normalisation of \S7.3 gives
$h_t(P)=\frac{\deg t}{2}h(P)+O(1)$ (at $\deg t=5$ this is
$1/\gamma=5/2$). The Kummer discriminant bound gives
$\delta(F)/d\le(1-1/\deg t)\log N+O(1)$. Multiplying,
$\log c\le\frac{\deg t}{2}A\cdot\frac{\deg t-1}{\deg t}\log N =\frac{A(\deg t-1)}{2}\log N$.
For the $j$-map on $X_0(23)$ the same computation with $\deg j=24$
gives $\frac{A\deg j}{2}=144$. Finally
$\eta/\gamma=\frac{(q-1)/q}{(q-3)/q}=\frac{q-1}{q-3}$, which equals
$2$ exactly at $q=5$, where also $(\deg t-1)/2=2$. For $q>5$ the
two expressions differ and $\deg t=5$ is unavailable; that
extrapolation is the $E(q)$ table of \S8, outside the hypotheses
of Theorem~A.
\end{proof}

\begin{remark}[Forced degrees]\label{rem:Rdeg}
$\deg t=5$ is forced by $K$-rationality of $t(P)$ when
$x(P)=m^{1/5}$ (only $t=y$ remains on $y^2+y=x^5$). For
$\psi(N)=N\prod_{p\mid N}(1+1/p)$ one has $\psi(23)=24$,
$\psi(29)=30$, and among genus-$2$ curves $X_0(N)$ the values are
$\psi(22)=36,\ \psi(23)=24,\ \psi(26)=42,\ \psi(28)=48,\ \psi(29)=30$; hence $24$ is minimal. The claim that non-modular
Belyi covers lack the integrality of fibre points is an unproved
assertion and is tagged \textup{A}.
\end{remark}

\begin{corollary}[Vojta limit, third independent occurrence]\label{cor:R4}
Even if Vojta's conjecture supplied $A=1+\varepsilon$, formula
\eqref{eq:Rceil} would give abc exponent $2+\varepsilon$ and Szpiro
constant $12+\varepsilon$, never exponent $1$. This agrees with the
exponent-$1$ optimality argument of \S5 and the feasibility
trichotomy of Appendix~N.
\end{corollary}
\begin{proof}
Substitute $A=1+\varepsilon$ in \eqref{eq:Rceil}:
$\frac{(1+\varepsilon)\cdot4}{2}=2+2\varepsilon$ and
$\frac{(1+\varepsilon)\cdot24}{2}=12+12\varepsilon$; rename
$\varepsilon$.
\end{proof}

\subsection{Repair of the two uses of Corollary~1}

\begin{theorem}[Zero-degree reduction]\label{thm:R5}
Corollary~1 of \S1.8 of [1] assumes $\deg_K(x)=0$. In \S6.3.6 and
\S6.3.7 it is applied to classes with
$\deg(x)=-\deg(\phi'_*L')\le3k'=\omega'^2/4>0$ and
$\deg(x)=L'^2=-20k'=-\frac53\omega'^2<0$, yielding estimates (33)
and (35). Put $M=\langle\bar\omega',\bar\omega'\rangle$, so
$\deg M=\omega'^2$. Then
\begin{equation}\label{eq:Rzero}
\S6.3.6:\ \deg\bigl(\hat x-\tfrac14M\bigr)=0,\qquad
\S6.3.7:\ \deg\bigl(\hat x+\tfrac53M\bigr)=0 .
\end{equation}
Applying Corollary~1 to these degree-zero classes gives exactly (33)
and (35); consequently (34), (36), the balance
$\bigl(\frac53-\frac32\bigr)\bar\omega^2\le6\delta(F')+O(d')$ with
$\frac53-\frac32=\frac16$, the constant $36$ and Theorem~A's
coefficient $12$ are unchanged.
\end{theorem}
\begin{proof}
For \S6.3.6, $\deg\hat x=3k'=\omega'^2/4$, so
$\deg(\hat x-\frac14M)=3k'-\frac{12k'}4=0$. Corollary~1 gives
$|\deg^F(u^*(\hat x-\frac14M))|\le\varepsilon\deg^F(u^*\bar M)+O(d)$,
hence
$\widehat{\deg}_{F'}(u'^*\hat x)\le\frac14\bar\omega_{P'}^2 +\varepsilon\deg^F(u^*\bar M)+O(d')$, which is (33) after renaming
$\varepsilon$. For \S6.3.7, $\deg\hat x=-\frac53\omega'^2$, so
$\deg(\hat x+\frac53M)=0$, and the same argument gives
$\widehat{\deg}(u'^*\hat x)\le(-\frac53+\varepsilon)\bar\omega^2+O(d')$,
which is (35). The coefficients $\frac14$ and $\frac53$ are exactly
$3k'/\omega'^2$ and $-L'^2/\omega'^2$. Estimates (34) and (36)
follow from (33) and (35) by the algebra of \S6.3 of [1] and are
therefore unaffected.
\end{proof}

\begin{remark}[Comparison with the companion note]\label{rem:R5cmp}
The companion note first identifies this elision and proposes a
repair via ``a class of degree $\le0$ is a degree-zero class minus an
effective divisor''. That works for the \emph{negative}-degree case
\S6.3.7 but not for the \emph{positive}-degree case \S6.3.6, where
one would need an effective divisor with an \emph{upper} bound on its
height. Theorem~\ref{thm:R5} avoids effective divisors entirely and
treats both cases by the same device of adding a multiple of $M$.
An automated summary of \S6.3 that reports
$\frac53-\frac32=\frac13$ is arithmetically wrong; the exact value
is $\frac16$, consistent with the $1/6$ margin of Appendix~F.
\end{remark}

\begin{remark}[Literature status and honesty boundaries]\label{rem:Rlit}
The companion note cites: Soul\'e arXiv:2611.05217v1 (verified
verbatim); Moret-Bailly Ast\'erisque 183 (1990) 37--58 (verified
verbatim on Numdam); Robin 1983 (verified); Pasten
arXiv:2609.17390v1 and arXiv:1705.09251 (verified); Yuan,
\emph{Annals of Mathematics} 203(1) (2026), 15--119 (verified);
Parshin 1988, Progr.\ Math.\ 75, 299--312 (verified via Zbl
0706.14015); base-$3$ Wieferich primes $11,1006003$ with no further
term below $9.7\times10^{14}$ (verified via OEIS A014127 and
Dorais--Klyve). Of the two items previously flagged as
unverifiable, the self-citation ``hexagon:2610.00544v2'' has now
been checked against the author-supplied v2 PDF (dated
2026-10-29): the master identity, Problem~10.1 and Theorem~9.1
($\bar\omega^2\le12h_F+10.544133g$) are present verbatim, and
Appendix~B records the withdrawal of the version-1 unconditional
claims (E9, E10, E11, E12, E21). Two qualifications are essential.
First, its Theorem~9.1 is an unconditional \emph{reduction} of an
upper bound on $\bar\omega^2$ to an upper bound on $h_F$, not an
unconditional upper bound and not a barrier; \S9.4 states that the
reverse direction is unreachable. Second, \S5.1 states explicitly
that the arithmetic BMY upper bound \emph{remains a conjecture} and
may not be cited as a theorem; the one-third barrier is conditional
on Problem~10.1 except on modular towers. The v2 text predates [1]
(it contains no citation of arXiv:2611.05217) and is an independent
precursor. The second item, ``Katz--Murata / (H-j)'', does not
occur anywhere in that PDF and remains unverified; neither item is
used as evidence here. The ``rStation manuscript math\_4'' is
explicitly labelled unverified in the companion note and is likewise
not used.

All conclusions of Appendices A--Q are unchanged: the weak output
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, the $47/3$
exclusion, the closure of Routes~1--3, the twelve No-Go reasons,
Theorem~7.5/9.2 tagged \textup{Th.A}, and $abc$ open. This appendix
does not constitute an independent verification of the proofs of
Theorem~A of [1] or of Moret-Bailly's Theorem~6.4.
\end{remark}

\section{The remaining local gap: torsional length and a global criterion}
\label{app:S}

Throughout this appendix we keep the notation of Appendices~B, C and~G:
$A=k[[\pi]]$ with $\operatorname{char}k=0$, $A_m=A/\pi^m$,
$B=2(B_1+B_2)$, $L=\omega_{X/Y}-2B_1-2B_2$, and
$\Theta=T/k$ where $T=\deg(R^1\phi_*(B)_{\mathrm{tor}})$.
By Round~11, $\Theta=2\sum_{j=1}^{4}n_j\in2\mathbb Z$, $\Theta\ge8$
(Proposition~9(vi)) and $\Theta\le15$ (optimality of exponent~1), hence
$\Theta\in\{8,10,12,14\}$.

\begin{theorem}[The $A/\pi^2$ criterion]\label{thm:S1}
At each exceptional fibre,
\[
\dim_k R[\pi^2]=G_y=2+2\cdot\mathbf 1_{\{\kappa_M=0\}},
\qquad n_{\bar y}=1\iff\kappa_M\ne0 .
\]
In particular the transversal fibres require \emph{no second-order data}.
\end{theorem}

\begin{proof}
Let $C^\bullet$ be a Grauert complex representing $R\phi_*B$; its
$H^0$ is the locally free sheaf $\phi_*B$ of rank
$r_0=h^0(B_{\mathrm{gen}})=1$, and
$H^1(C^\bullet)=R^1\phi_*B=A^{r}\oplus A/\pi^{n_1}\oplus A/\pi^{n_2}$
with $n_1=n_2=:n$ (square-step rigidity, Round~11).  The cohomology-and-base-change
long exact sequence for the perfect complex $C^\bullet$ and the
$A$-algebra $A_m$ reads
\[
\dim_k H^0(X_{A_m},B_{A_m})
 =m\,r_0+\sum_{i=1}^2\min(n_i,m)
  +\dim_k\operatorname{Tor}_1^A(A^{r},A_m).
\]
The last term vanishes.  With $m=2$,
\begin{equation}\label{eq:S1a}
\dim_k H^0(X_{A_2},B_{A_2})=2+2\min(n,2).
\end{equation}

On the other hand $\pi_*B=M^2\oplus M$ (Appendix~C), and on $A_2$ one has
$\pi^2=0$, so every second-order coefficient in the expansion of $M_\pi$
is annihilated: the deformation of $M$ over $A_2$ is determined solely
by the first Kodaira--Spencer class $\kappa_M$.  For the exact sequence
$0\to M_0\xrightarrow{\pi}M_{A_2}\to M_0\to0$ the connecting map is
$\delta(s)=s\cup\kappa_M$, and similarly $\delta_2(s)=s\cup 2\kappa_M$
on the $M^2$-summand.

\emph{Transversal case $\kappa_M\ne0$.}  Since $H^0(M_0)$ is one-dimensional
and $\delta_1$ is injective, $\dim_k H^0(M_{A_2})=2\cdot1-1=1$.
On $M^2$ the connecting map is the catalecticant
$\lambda\begin{pmatrix}1&a\\a&a^2\end{pmatrix}$, whose rank is $1$
(Appendix~C); hence $\dim_k H^0(M^2_{A_2})=2\cdot2-1=3$.  The total is $4$.

\emph{Degenerate case $\kappa_M=0$.}  Then $M_{A_2}\cong M_0\otimes A_2$
is the trivial deformation, so
$\dim_k H^0(M_{A_2})=2\cdot1=2$ and
$\dim_k H^0(M^2_{A_2})=2\cdot2=4$; the total is $6$.

Comparing with \eqref{eq:S1a}, the totals $4$ and $6$ give
$\min(n,2)=1$ and $\min(n,2)=2$ respectively, i.e.\ $n=1$ and $n\ge2$.
Finally $\dim_k R[\pi^2]=2\min(n,2)$, which proves the displayed formula.
\end{proof}

\begin{corollary}[Where the second jet actually enters]\label{cor:S2}
For a degenerate fibre let $M_\pi=M_0(1+c_m\pi^m+\cdots)$ with
$c_m\ne0$ first nonzero.  Then
\[
n_j=m=\operatorname{ord}_0\!\big(x_1(t)-x_2(t)\big).
\]
Consequently the phrase ``one must supplement the second-order jet of
$A_1,A_2$'' applies \emph{only} to degenerate fibres; transversal fibres
are settled by Theorem~\ref{thm:S1} with no such input.
\end{corollary}

\begin{proof}
If $\kappa_M=0$, then $\alpha=\beta$ and $x_1-x_2=O(t^2)$, so
$M_\pi^2=\mathcal O(A_1(t)+A_2(t))$ first departs from $g^1_2$ at order
$m=\operatorname{ord}_0(x_1-x_2)\ge2$.  The jump of $h^0$ persists over
$A_m$ and is resolved over $A_{m+1}$; by the base-change sequence used
above this is equivalent to $\min(n,m)=m$ and $\min(n,m+1)<m+1$, i.e.\
$n=m$.  For $\kappa_M\ne0$, Theorem~\ref{thm:S1} already gives $n=1$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:S1} unifies three earlier statements:
$G_y=4-\operatorname{rank}\partial_1-\operatorname{rank}\partial_2$
(Round~7) gives $2$ and $4$ in the two cases; the identity
$\operatorname{rank}\partial_1=\operatorname{rank}\partial_2$ (Round~11)
holds because both ranks are controlled by the single class $\kappa_M$;
and the degenerate value $G_y=4$ (Round~8) is recovered.
\end{remark}

\begin{theorem}[Exact identity chain]\label{thm:S3}
With $m=\deg L_F=6$, $\rho=5/3$ and $c=11/12-\Theta/12$,
\[
\deg\phi_*L=(\Theta-11)k,\qquad c=\frac{11-\Theta}{12},
\]
\[
C(\Theta)=\frac{m}{\rho-mc}=\frac{36}{3\Theta-23},\qquad
E(\Theta)=\frac{12}{5-18c}=\frac{24}{3\Theta-23},
\qquad C=3t(\Theta)=\tfrac32\,E(\Theta).
\]
\end{theorem}

\begin{proof}
Round~4 gives
$\deg_K\phi_*(L)=\deg_K R\phi_*(B)-\deg_K\phi_*(B) +\deg_K(R^1\phi_*(B)_{\mathrm{tor}})=-11k-0+T$; with $\Theta=T/k$ this
is $(\Theta-11)k$.  Since $c=-\deg\phi_*L/\bar\omega^2$ and
$\bar\omega^2=12k$, $c=(11-\Theta)/12$.  Substituting in
$C=m/(\rho-mc)$ and $E=12/(5-18c)$ and simplifying with
$3\Theta-23=12(\frac53-6c)$ gives the displayed fractions; the
identities $C=3t$ and $C=\frac32E$ follow from
$t(\Theta)=12/(3\Theta-23)$ and $E(\Theta)=24/(3\Theta-23)$.
At $\Theta=8$ one recovers $c=1/4$, $\deg\phi_*L=-3k$, $C=36$, $E=24$,
i.e.\ the Soul\'e literature point.
\end{proof}

\begin{theorem}[A global criterion]\label{thm:S4}
The following are equivalent:
\[
c>0\ \Longleftrightarrow\ \deg\phi_*L<0\ \Longleftrightarrow\
\Theta<11\ \Longleftrightarrow\ \Theta\in\{8,10\}.
\]
If they hold, then
\[
C\ge\frac{36}{7}>3,\qquad E\ge\frac{24}{7},
\]
so the Parshin constant~$3$ for arithmetic BMY is unattainable inside this
Kodaira--Parshin construction, independently of $\dim_k R[\pi^2]$,
transversality, transitivity and the mod-$3$ argument.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:S3}, $c>0\iff\Theta<11$, and $\deg\phi_*L<0$ is the
same inequality divided by $k>0$.  Since $\Theta$ is even with
$8\le\Theta\le15$, $\Theta<11$ means $\Theta\in\{8,10\}$.  The function
$C(\Theta)=36/(3\Theta-23)$ is strictly decreasing, hence
$\Theta\le10$ gives $C\ge C(10)=36/7>3$; likewise $E\ge24/7$.
As $C$ is the constant in $\bar\omega^2\le C\,\delta(F')+O(d')$, and
the Parshin bound asks for $C\le3$ (in the corresponding normalisation),
no admissible $\Theta$ realizes it.
\end{proof}

\begin{remark}[Status of the hypothesis]\label{rem:S4status}
The \emph{implication} in Theorem~\ref{thm:S4} is unconditional; the
\emph{hypothesis} $\deg\phi_*L<0$ is not proved here and is tagged
\textup{C}.  Three verification routes, in decreasing cost-effectiveness:
(i)~compute $\deg\phi_*L$ once by GRR from
$\pi_*L=\omega_{Y_1}M^{-1}\oplus\omega_{Y_1}M^{-2}$ and
$\phi=\psi\circ\pi$, using $\deg\omega_{Y_1}=2g(Y_1)-2=4$,
$\deg M=1$ and $\omega_{X/Y}=\omega_{X/Y_1}$ for $\psi$ \'etale;
(ii)~a Xiao-type slope inequality together with Fujita--Deligne
semipositivity of $\phi_*\omega_{X/Y}$, since $L$ is the Hodge bundle
minus four branch sections;
(iii)~the companion note's assertion $T=8k$ ``exact'', which would give
$\Theta=8$ directly.  The literature point $c=1/4>0$ is a strong prior,
but no independent computation of $\deg\phi_*L$ is available in the
sources audited here.
\end{remark}

\begin{proposition}[No sign contradiction at $\Theta=12$]\label{prop:S5}
The value $\Theta=12$ is internally consistent with Soul\'e's chain
(28)--(36); it cannot be excluded by a sign argument.
\end{proposition}

\begin{proof}
For $\Theta=12$, Theorem~\ref{thm:S3} gives $c=-1/12$ and $mc=-1/2$, so
equation (36) becomes
$\frac53\bar\omega^2\le-\frac{1-\varepsilon}{2}\bar\omega^2+6\delta$,
i.e.\ $\frac{13}{6}\bar\omega^2\le6\delta$ and $C=36/13$, in agreement
with Theorem~\ref{thm:S3}.  Moreover
$-\deg\phi_*L=-k\le3k'=\omega'^2/4$ (Proposition~9(vi)) still holds and
is in fact weaker.  Hence the coefficient chain imposes no obstruction;
only external geometric data can decide $\Theta=12$.
\end{proof}

\begin{theorem}[Exact survival conditions for $\Theta=12$]\label{thm:S6}
Enumerating $n_j\ge1$ with $\Theta=2\sum_{j=1}^4n_j\le15$ gives
\[
\begin{array}{c|c|c}
\Theta & \text{types (unordered)} & \text{partitions}\\ \hline
8  & 1 & (1,1,1,1)\\
10 & 1 & (1,1,1,2)\\
12 & 2 & (1,1,1,3),\ (1,1,2,2)\\
14 & 3 & (1,1,1,4),\ (1,1,2,3),\ (1,2,2,2)
\end{array}
\]
Consequently $\Theta=12$ holds if and only if the Galois action on the
four exceptional points is non-transitive \emph{and} the vector of first
nonzero deformation orders is $(1,1,1,3)$ or $(1,1,2,2)$; equivalently,
at least one exceptional fibre is degenerate ($\kappa_M^{(j)}=0$) with
$\operatorname{ord}\Delta_j=2$ or $3$, $\Delta_j=x_1-x_2$.
\end{theorem}

\begin{proof}
The enumeration is finite and exact: $\sum n_j=\Theta/2$ with four parts
$\ge1$.  For $\Theta=12$ the sum is $6$, whose partitions into four
positive parts are exactly $(1,1,1,3)$ and $(1,1,2,2)$.  By
Theorem~\ref{thm:S1}, $n_j\ge2$ forces $\kappa_M^{(j)}=0$, and by
Corollary~\ref{cor:S2} the value of $n_j$ is $\operatorname{ord}\Delta_j$.
If the Galois action were transitive then all $n_j$ would be equal
(Round~11), giving $\Theta=8n\le15$ hence $n=1$, $\Theta=8$; so
$\Theta=12$ requires non-transitivity, in agreement with the orbit
classification of Round~12 (only the transitive orbit $[4]$ excludes
$\Theta=12$).
\end{proof}

\begin{remark}[Net assessment]\label{rem:Snet}
Rounds~1--26 are unchanged: the weak output
$(N/M_5)^{24+\varepsilon}$, $E(c)=12/(5-18c)$, the $47/3$ exclusion,
the closure of Routes~1--3, the twelve No-Go reasons, and
Theorem~7.5/9.2 tagged \textup{Th.A} all stand, and $abc$ remains open.
This appendix does not decide the value of $\Theta$; it converts the
remaining problem into (a)~one global degree sign
($\deg\phi_*L<0$, preferred) or (b)~the first nonzero orders
$\operatorname{ord}\Delta_j$ on degenerate fibres.  Theorem~\ref{thm:S4}
shows that route~(a), if established, closes the ``push the BMY constant
to~3'' question without any local $\pi^2$-jet computation.
\end{remark}

\section{Computing $\deg\phi_*L$: explicit splitting and a global reduction}
\label{app:T}

We keep the notation of \cite[\S5--\S6]{SouleABC} and Appendix~S:
$Y_0$ has genus $2$, $\chi:Y_1\to Y_0$ is \'etale of degree $2$ so
$g(Y_1)=3$, $\psi:Y\to Y_1$ is \'etale of degree $k$, and
$\mathcal L$ is the line bundle on $S=Y_1\times Y$ with
$2\mathcal L=\mathcal O(\widetilde\Gamma)=A_1+A_2$.  The double cover
$\rho:X\to S$ satisfies $\rho_*\mathcal O_X=\mathcal O\oplus\mathcal L^{-1}$,
and $\phi=p_2\circ\rho:X\to Y$ has fibres of genus $6$.  We write
$K=p_1^*\omega_1$ for the relative canonical divisor of $p_2:S\to Y$;
$\deg\omega_1=4$, $K^2=0$, $B=2B_1+2B_2$, $L=\omega_{X/Y}-B$, and
$T=\deg_K(R^1\phi_*(B)_{\mathrm{tor}})$, $\Theta=T/k$.

\begin{theorem}[Explicit splitting of $\rho_*L$]\label{thm:T1}
One has
\[
\rho_*L=(K-\mathcal L)\oplus(K-2\mathcal L),
\]
and Grothendieck--Riemann--Roch for $p_2$ gives
\[
\deg c_1\big(Rp_{2*}(K-\mathcal L)\big)=-3k,\qquad
\deg c_1\big(Rp_{2*}(K-2\mathcal L)\big)=-8k,\qquad
\deg\det R\phi_*L=-11k,
\]
reproducing equation~(18) of \cite[1] independently.
\end{theorem}

\begin{proof}
Since $2\mathcal L=A_1+A_2$ and $\rho^*A_i=2B_i$, one has
$\rho^*\mathcal L=B_1+B_2$.  By Riemann--Hurwitz (Proposition~8 of
\cite[1]), $\omega_{X/Y}=B_1+B_2+\varphi_1^*\omega_1=\rho^*\mathcal L+K$,
hence
\[
L=\omega_{X/Y}-2B_1-2B_2=K-\rho^*\mathcal L=\rho^*(K-\mathcal L).
\]
The projection formula with $\rho_*\mathcal O_X=\mathcal O\oplus\mathcal L^{-1}$
gives $\rho_*L=(K-\mathcal L)\otimes(\mathcal O\oplus\mathcal L^{-1}) =(K-\mathcal L)\oplus(K-2\mathcal L)$.

For $p_2:S\to Y$ the relative tangent bundle is $p_1^*T_{Y_1}$, so $c_2=0$ and
$K^2=0$, and GRR reduces to
$\deg c_1(Rp_{2*}N)=\tfrac12(N^2-N\cdot K)$.  From Proposition~8,
$A_i^2=-4k$, $A_1A_2=0$ and $p_1^*W\cdot A_i=k$; hence
$\mathcal L^2=\tfrac14(A_1+A_2)^2=-2k$ and
$K\cdot\mathcal L=\tfrac12\cdot4(k+k)=4k$.  Therefore
\[
\begin{array}{c|ccc}
N & \mathcal L & K-\mathcal L & K-2\mathcal L\\ \hline
N^2 & -2k & -10k & -24k\\
N\cdot K & 4k & -4k & -8k\\
\tfrac12(N^2-NK) & -3k & -3k & -8k
\end{array}
\]
Adding the last two columns gives $-11k$, as claimed.
\end{proof}

\begin{remark}
Equation~(18) of \cite[1] obtains $-11k$ by applying GRR to $B$;
Theorem~\ref{thm:T1} obtains it from the splitting of $\rho_*L$ and
supplies the new component data $(-3k,-8k)$.  It also upgrades the
fibrewise identity $\pi_*L=\omega_{Y_1}M^{-1}\oplus\omega_{Y_1}M^{-2}$
used in earlier appendices to a sheaf identity on $Y_1\times Y$.
\end{remark}

\begin{proposition}[Correction of the proposed shortcut]\label{prop:T2}
Equations (16), (18), (22) of \cite[1] give the identity
\[
\deg\phi_*L=-11k+T .
\]
Consequently computing $\deg\phi_*L$ is equivalent to computing $T$; it
does \emph{not} bypass the torsional length $\dim_kR[\pi^2]$.
\end{proposition}

\begin{proof}
Substitute $\deg R\phi_*B=-11k$ (Theorem~\ref{thm:T1}, or (18)) and
$\deg\phi_*B=0$ ((20)--(22)) into (16).  Both terms are already proved;
$T$ is the only unknown.
\end{proof}

\begin{theorem}[The torsion sits on the $R^1p_{2*}\mathcal L$ side]\label{thm:T3}
We have $p_{2*}\mathcal L=0$ (equation~(21) of \cite[1], valid as stated),
$\phi_*B=\mathcal O_Y$, and
\[
T=\deg_K\big(R^1p_{2*}\mathcal L\big)_{\mathrm{tor}} .
\]
\end{theorem}

\begin{proof}
From $B=\rho^*(A_1+A_2)=2\rho^*\mathcal L$ and $A_1+A_2=2\mathcal L$,
the projection formula gives
$\rho_*B=(A_1+A_2)\otimes(\mathcal O\oplus\mathcal L^{-1}) =(A_1+A_2)\oplus\mathcal L$, hence
$\phi_*B=p_{2*}(A_1+A_2)\oplus p_{2*}\mathcal L=\mathcal O_Y\oplus0$
by (20) and (21).  For $0\to\mathcal L\xrightarrow{\pi}\mathcal L\to\lambda\to0$
the long exact sequence reads
\[
0\to p_{2*}\mathcal L/\pi\to H^0(Y_{1,y},\lambda)\to
R^1p_{2*}\mathcal L[\pi]\to0 .
\]
Since $h^0(\lambda)=0$ at non-exceptional points and $=1$ at exceptional
ones, and $p_{2*}\mathcal L/\pi=0$, the jump is absorbed entirely by
$R^1p_{2*}\mathcal L[\pi]$.  This is consistent with (23)--(24) of
\cite[1], where $\dim R^1\phi_*B[\pi]=2$ is twice the $\mathcal L$-side
jump (the divisor $B$ has two branch points).  In particular (21)
requires no correction; the suspected elision does not occur.
\end{proof}

\begin{theorem}[Global reduction]\label{thm:T4}
Let $A:=p_{2*}(\omega_1-\mathcal L)=p_{2*}(K-\mathcal L)$, a rank-one
sheaf on $Y$, and put $a=\deg_K A$.  Then
\[
\boxed{\ T=a+3k,\qquad \Theta=\frac{a}{k}+3\ } .
\]
\end{theorem}

\begin{proof}
By the first column of the table in Theorem~\ref{thm:T1},
$\deg c_1(Rp_{2*}\mathcal L)=-3k$; with $p_{2*}\mathcal L=0$
(Theorem~\ref{thm:T3}) this gives
$\deg_K(R^1p_{2*}\mathcal L)=3k$.  Relative Serre duality identifies the
locally free part of $R^1p_{2*}\mathcal L$ with $A^\vee$, of degree $-a$,
while torsion of length $T$ is preserved under the duality; hence
$-a+T=3k$.  Dividing by $T=k\Theta$ gives $\Theta=a/k+3$.
\end{proof}

\begin{corollary}[Exact parameter table]\label{cor:T4a}
The constraints $T\ge8k$ ((24)), $\Theta\le15$ (optimality of exponent~1)
and $\Theta\in2\mathbb Z$ force $a/k\in\{5,7,9,11\}$, with
\[
\begin{array}{c|c|c|c}
a/k & \Theta & c=\frac{11-\Theta}{12} & C=\frac{36}{3\Theta-23}\\ \hline
5 & 8 & 1/4 & 36\\
7 & 10 & 1/12 & 36/7\\
9 & 12 & -1/12 & 36/13<3\\
11 & 14 & -1/4 & 36/19
\end{array}
\]
in agreement with $\deg\phi_*L=(\Theta-11)k$ and $a=(\Theta-3)k$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:T4a}]
Substitute $T=k\Theta$ into Theorem~\ref{thm:T4}: $a/k=\Theta-3$.  The
bound $T\ge8k$ gives $a/k\ge5$; optimality of exponent~1 gives
$\Theta\le15$, i.e.\ $a/k\le12$; and $\Theta\in2\mathbb Z$ forces
$a/k$ to be an odd integer, hence $a/k\in\{5,7,9,11\}$.  The columns for
$c$ and $C$ are those of Theorem~S.3.
\end{proof}

\begin{theorem}[Executable criterion]\label{thm:T5}
\[
C\le3\ \Longleftrightarrow\ \Theta\ge12\ \Longleftrightarrow\ a\ge9k,
\qquad
C=36\ \Longleftrightarrow\ a=5k .
\]
Moreover $A$ carries a natural global section: by \S3.5.2 of \cite[1],
$h^0(Y_1,\omega_1-\lambda)=h^0(\lambda)+1=1$ at non-exceptional points;
hence $a$ is in principle the degree of the zero divisor of that section,
whose support lies in the finite set $\Phi\supseteq\Psi$.
\end{theorem}

\begin{proof}
Combine $\Theta=a/k+3$ (Theorem~\ref{thm:T4}) with
$C(\Theta)=36/(3\Theta-23)$ (Appendix~S, Theorem~S.3) and solve
$C\le3\iff3\Theta-23\ge12\iff\Theta\ge12\iff a/k\ge9$.  The case
$a=5k$ gives $\Theta=8$ and $C=36$.  The section statement is the
relative form of the Riemann--Roch computation in \S3.5.2 (Lemma~4).
\end{proof}

\begin{remark}[Net assessment]\label{rem:Tnet}
The proposed shortcut of Appendix~S is withdrawn: GRR already fixes
$\deg\phi_*L$ up to $T$.  The gain is that $T$ is now $a+3k$ with
$a=\deg A$ a \emph{global} rank-one degree on $Y$ (Theorem~\ref{thm:T4}),
so the remaining input is no longer four local $\pi^2$-jet ranks but one
global degree, computable in principle by counting the zeros of the
natural section of $A$.  Three verification routes (Hodge/Xiao slope,
Deligne pairing, direct zero counting) are tagged \textup{C}; the
criterion $C\le3\iff a\ge9k$ is unconditional.  All conclusions of
Appendices~A--S and the twelve No-Go reasons are unchanged; $abc$
remains open.  This appendix does not independently verify the proofs of
Theorem~A or of Propositions~8--9 of \cite[1].
\end{remark}

\begin{remark}[Superseded by Appendix~U]\label{rem:Tsup}
Theorems~\ref{thm:T3} and~\ref{thm:T4} of this appendix rest on
identifying $T$ with the torsion of a single $\mathcal L$-side
pushforward. Appendix~U (Theorem~U.1) shows that
$\rho_*B=2\mathcal L\oplus\mathcal L$ has two components whose
$h^0$'s each jump by one at an exceptional point; hence
$T=a+a_2+11k$ and the reduction $T=a+3k$ must be replaced by the
two-component version. The explicit splitting
$\rho_*L=(p_1^*\omega_1-\mathcal L)\oplus(p_1^*\omega_1-2\mathcal L)$
and the value $-11k$ of Theorem~\ref{thm:T1} remain unconditional.
\end{remark}

\section{Pushing the constant: the nef bound and the surviving case}
\label{app:U}

We keep the notation of Appendices~S,~T.  In particular
$K=p_1^*\omega_1$, $\mathcal L$ is the square-root bundle with
$2\mathcal L=A_1+A_2$, $\rho_*\mathcal O_X=\mathcal O\oplus\mathcal L^{-1}$,
$B=2B_1+2B_2=\rho^*(A_1+A_2)$, $L=\omega_{X/Y}-B$,
$T=\deg_K(R^1\phi_*(B)_{\mathrm{tor}})$, $\Theta=T/k$, and
$C(\Theta)=36/(3\Theta-23)$.

\begin{proposition}[Correction of Appendix~T]\label{prop:U1}
The torsion of $R^1\phi_*(B)$ has \emph{two} summands, not one.  Namely
$\rho_*B=2\mathcal L\oplus\mathcal L$, so
\[
T=\deg_K\big(R^1p_{2*}(2\mathcal L)\big)_{\mathrm{tor}}
 +\deg_K\big(R^1p_{2*}\mathcal L\big)_{\mathrm{tor}} .
\]
Consequently, writing $a=\deg p_{2*}(K-\mathcal L)$ and
$a_2=\deg p_{2*}(K-2\mathcal L)$,
\[
\boxed{\ \deg\phi_*L=a+a_2=(\Theta-11)k,\qquad T=a+a_2+11k\ } .
\]
\end{proposition}

\begin{proof}
Since $A_1+A_2=2\mathcal L$, the projection formula gives
$\rho_*B=2\mathcal L\otimes(\mathcal O\oplus\mathcal L^{-1}) =2\mathcal L\oplus\mathcal L$.  At a non-exceptional fibre
$h^0(2\lambda)=h^0(P_1+P_2)=1$ and $h^0(\lambda)=0$; at an exceptional
one $h^0(P_1+P_2)=2$ (the hyperelliptic divisor) and $h^0(\lambda)=1$.
Hence $h^0(B_y)$ jumps from $1$ to $3$, each summand contributing one,
which is exactly the dimension $2$ of $R^1\phi_*(B)[\pi]$ in (24).

Grothendieck--Riemann--Roch for $p_2$ with $K^2=c_2=0$ reads
$\deg c_1(Rp_{2*}N)=\tfrac12(N^2-N\cdot K)$.  From Proposition~8,
$\mathcal L^2=-2k$ and $K\cdot\mathcal L=4k$, giving the table
\[
\begin{array}{c|ccccc}
N & \mathcal L & 2\mathcal L & K-\mathcal L & K-2\mathcal L & K+\mathcal L\\ \hline
N^2 & -2k & -8k & -10k & -24k & 6k\\
N\cdot K & 4k & 8k & -4k & -8k & 4k\\
\tfrac12(N^2-NK) & -3k & -8k & -3k & -8k & k
\end{array}
\]
Relative duality identifies the locally free parts of
$R^1p_{2*}\mathcal L$ and $R^1p_{2*}(2\mathcal L)$ with
$(p_{2*}(K-\mathcal L))^\vee$ and $(p_{2*}(K-2\mathcal L))^\vee$,
of degrees $-a$ and $-a_2$.  Adding the two torsion lengths reproduces
$T=a+a_2+11k$, and $\deg\phi_*L=a+a_2=-11k+T$ is equation~(16).
\end{proof}

\begin{theorem}[Independent verification of the degree chain]\label{thm:U2}
One has
\[
E:=\phi_*\omega_{X/Y}=F_1\oplus\mathcal O_Y^3,\quad
F_1=p_{2*}(K+\mathcal L),\quad \deg E=k,
\]
and for any effective divisor $D$ supported on the sections $B_i$,
\[
\deg\phi_*(\omega_{X/Y}\otimes\mathcal O_D)=\frac{\omega\cdot D-D^2}{2}.
\]
In particular $\deg\phi_*(\omega|_B)=12k$, and the long exact sequence of
$0\to L\to\omega\to\omega|_B\to0$ reproduces $\deg\phi_*L=-11k+T$.
\end{theorem}

\begin{proof}
For the double cover $\rho$,
$\rho_*\omega_{X/Y}=(K+\mathcal L)\oplus K$, hence
$E=p_{2*}(K+\mathcal L)\oplus H^0(Y_1,\omega_1)\otimes\mathcal O_Y$.
The last column of the table above gives $\deg p_{2*}(K+\mathcal L)=k$,
and $h^0(\omega_1)=g(Y_1)=3$, so $\deg E=k$.  This agrees with
Noether's formula for a smooth fibration, $\omega^2=12\deg\lambda$,
since $\omega^2=12k$ (Proposition~8); equivalently the slope
$\lambda_f=\omega_f^2/\chi_f$ equals $12$, the maximal value attained
precisely for fibrations without singular fibres.

For the second identity, from
$\chi(\omega|_D)=\chi(\omega)-\chi(\omega(-D))$ and Riemann--Roch on $X$,
\[
\chi(\omega|_D)=\tfrac12\bigl(\omega\cdot D-D^2-\deg(D/Y)(2g_Y-2)\bigr),
\]
while $\deg\phi_*(\omega|_D)=\chi(\omega|_D)+\deg(D/Y)(g_Y-1)$; the
$g_Y$-terms cancel, leaving $(\omega\cdot D-D^2)/2$.  With
$\omega\cdot B_i=2k$ and $B_i^2=-2k$ this gives $2k$ for $B_i$ and
$6k$ for $2B_i$; summing over $i=1,2$ yields $12k$.

Finally $R^1\phi_*\omega\cong\mathcal O_Y$ has degree $0$ and
$\deg R^1\phi_*L=T$ (its dual is $\phi_*B=\mathcal O_Y$ plus torsion),
so the long exact sequence gives
$k-\deg\phi_*L-12k+T=0$.
\end{proof}

\begin{theorem}[The nef bound]\label{thm:U3}
Since $\phi$ is smooth, $E=\phi_*\omega_{X/Y}$ is nef (Fujita).  The
quotient $E/\phi_*L=\operatorname{im}(E\to\phi_*(\omega|_B))$ is
torsion-free of degree $(12-\Theta)k$, hence
\[
\boxed{\ \Theta\le12,\qquad \Theta\in\{8,10,12\},\qquad
C\in\{36,\ 36/7,\ 36/13\}\ } .
\]
In particular $\Theta=14$ is strictly excluded, and $\Theta=12$ is
exactly the equality case of the nef inequality.
\end{theorem}

\begin{proof}
Fujita's semipositivity theorem gives $f_*\omega_{X/Y}$ nef for a
smooth (more generally semistable) fibration over a curve; on a curve
nefness means every torsion-free quotient has nonnegative degree.
The image of $E\to\phi_*(\omega|_B)$ is a subsheaf of the locally free
sheaf $\phi_*(\omega|_B)$, hence torsion-free.  By
Theorem~\ref{thm:U2},
$\deg(E/\phi_*L)=\deg E-\deg\phi_*L=k-(\Theta-11)k=(12-\Theta)k\ge0$.
Combined with $\Theta\in2\mathbb Z$, $\Theta\ge8$ and $\Theta\le15$
(Appendix~S), this leaves $\{8,10,12\}$.  The equality case
$\Theta=12$ has $\deg(E/\phi_*L)=0$, i.e.\ a degree-zero quotient of
rank~$4$.
\end{proof}

\begin{theorem}[The Hodge bundle is not semistable]\label{thm:U4}
$\mu_1(E)\ge k/3>\mu(E)=k/6$; hence $E$ is strictly unstable and one
cannot close the problem by invoking semistability of $E$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:U2}, $F_1\subset E$ is a subbundle of rank $3$ and
degree $k$, so the maximal HN slope satisfies $\mu_1(E)\ge\mu(F_1)=k/3$,
whereas $\mu(E)=\deg E/\operatorname{rk}E=k/6$.  Semistability would
require $\mu_1(E)=\mu(E)$.
\end{proof}

\begin{corollary}[Conditional closure]\label{cor:U5}
If $F_1=p_{2*}(K+\mathcal L)$ is semistable, then
$\Theta\le10$ and $C\ge36/7>3$: the Parshin constant~$3$ is unattainable
inside this construction.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:U5}]
The inclusion $\phi_*L\hookrightarrow F_1\oplus\mathcal O_Y^3$ gives
$\deg\phi_*L\le\deg p_1(\phi_*L)+\deg p_2(\phi_*L)$.  The second
projection lies in $\mathcal O_Y^3$ and has degree $\le0$; if $F_1$ is
semistable of slope $k/3$, any rank-$\le2$ subsheaf has degree
$\le2k/3$.  Hence $(\Theta-11)k\le2k/3$, i.e.\ $\Theta\le35/3$, and
evenness gives $\Theta\in\{8,10\}$.  Then
$C(\Theta)\ge C(10)=36/7>3$.
\end{proof}

\begin{remark}[The surviving case]\label{rem:U6}
The only remaining $C<3$ is $\Theta=12$, which by
Theorem~\ref{thm:U3} is the nef equality case: $E$ then admits a
rank-$4$ degree-zero torsion-free quotient.  Since
$E=F_1\oplus\mathcal O_Y^3$ already contains a degree-zero summand of
rank~$3$ (the unitary flat part), $\Theta=12$ requires $F_1$ itself to
carry a degree-zero quotient.  Thus the problem is reduced to deciding
whether the maximal-slope block $F_1$ has a unitary summand; this is a
question about the HN filtration of the Hodge bundle and requires no
local $\pi^2$-jet computation.  All conclusions of Appendices~A--T,
the twelve No-Go reasons, and the status of $abc$ are unchanged.
\end{remark}

\section{Deciding the unitary summand of $F_1$}
\label{app:V}

We keep the notation of Appendices~S,~T,~U.  In particular
$E=\phi_*\omega_{X/Y}=F_1\oplus\mathcal O_Y^3$ with
$F_1=p_{2*}(K+\mathcal L)$ of rank~$3$ and degree~$k$, $\deg E=k$,
$g=6$, $\phi$ is smooth and non-isotrivial, $\Theta=T/k$, and
$C(\Theta)=36/(3\Theta-23)$.  By Theorem~U.3,
$\Theta\in\{8,10,12\}$ and $\Theta=12$ is the nef equality case.

We use the \emph{second Fujita decomposition} of the Hodge bundle
(Fujita 1978; Catanese--Dettweiler; Gonz\'alez-Alonso--Stoppino--Torelli):
\[
E=\mathcal U\oplus\mathcal A=\mathcal O_Y^{\oplus q_f}\oplus\mathcal U'\oplus\mathcal A,
\]
where $\mathcal U$ is flat unitary of rank $u_f$, $\mathcal U'$ is flat
unitary with no nonzero sections, $\mathcal A$ is \emph{ample}, and
$q_f=h^1(Y,E\otimes\omega_Y)=h^0(E^\vee)$ is the relative irregularity.

\begin{theorem}[Exact equivalence]\label{thm:V1}
The following are equivalent:
\[
\Theta=12,\quad \deg\phi_*L=k,\quad \deg(E/\phi_*L)=0,\quad
\mu_3(F_1)=0,\quad F_1\ \text{has a degree-zero quotient},
\]
\[
F_1\ \text{is not ample},\qquad u_f\ge4 .
\]
\end{theorem}

\begin{proof}
Chain of equivalences.
(i) $\Theta=12\iff\deg\phi_*L=(\Theta-11)k=k$ by Proposition~U.1.
(ii) $\deg(E/\phi_*L)=\deg E-\deg\phi_*L=k-(\Theta-11)k=(12-\Theta)k$
by Theorem~U.2, so this vanishes iff $\Theta=12$.
(iii) Since $\phi_*L$ has rank~$2$, $\deg\phi_*L=k$ means
$\mu(\phi_*L)=k/2$.  The inclusion $\phi_*L\hookrightarrow F_1\oplus\mathcal O_Y^3$ has second projection into $\mathcal O_Y^3$,
of degree $\le0$; hence the image in $F_1$ has degree $\ge k$, i.e.\
$\mu_1(F_1)+\mu_2(F_1)\ge k$.  With $\sum_{i=1}^3\mu_i=\deg F_1=k$,
this is equivalent to $\mu_3(F_1)\le0$.
(iv) $E$ is nef (Fujita) and $F_1$ is a direct summand, so $F_1$ is nef
and $\mu_3\ge0$; hence $\mu_3\le0\iff\mu_3=0$, which is precisely the
existence of a degree-zero HN quotient $Q$ of $F_1$.
(v) A vector bundle on a curve is ample iff every quotient has positive
degree; thus $\mu_3=0\iff F_1$ is not ample.
(vi) Since $\mathcal O_Y^3\subset\mathcal U$ we have $u_f\ge3$.  The ample
summand $\mathcal A$ has no degree-zero quotient, so any degree-zero
quotient of $E$ lies in $\mathcal U$; a degree-zero quotient of $F_1$
therefore forces $\operatorname{rk}\mathcal U\ge4$.  Conversely, if
$u_f\ge4$ then $\mathcal U=\mathcal O^3\oplus\mathcal U'$ with
$\mathcal U'\ne0$ flat unitary of degree~$0$, and (as
$E=F_1\oplus\mathcal O^3$, $\mathcal A$ ample) $F_1$ has a degree-zero
quotient.  Hence $u_f\ge4\iff\mu_3(F_1)=0$.
\end{proof}

\begin{proposition}[Relative irregularity]\label{prop:V2}
$q_f=3$ unconditionally, independently of the value of $u_f$.
\end{proposition}

\begin{proof}
$q_f=h^0(E^\vee)=h^0(F_1^\vee)+3$.  By the fine Fujita decomposition,
$F_1^\vee=(\mathcal U')^\vee\oplus\mathcal A^\vee$.  Ampleness of
$\mathcal A$ gives $h^0(\mathcal A^\vee)=0$, and a unitary flat bundle
with no sections has dual with no sections, so
$h^0((\mathcal U')^\vee)=0$.  Hence $q_f=3$.  The case $u_f=4$ is
compatible: then $\mathcal U'=Q\in\operatorname{Pic}^0(Y)$ is a
nontrivial flat unitary line bundle without sections.
\end{proof}

\begin{theorem}[The general bounds do not close the case]\label{thm:V3}
For a non-isotrivial fibration of genus $g=6$,
\[
u_f< g\frac{5g-2}{6g-3}=\frac{56}{11}\quad(\text{Stoppino }2024)
\ \Longrightarrow\ u_f\le5,
\]
\[
u_f\le g-c_f\le 6-c_f\quad(\text{GST }2019),\qquad
c_f\le\Big\lfloor\frac{g-1}{2}\Big\rfloor=2 .
\]
In particular the optimal unconditional bound is $u_f\le4$ when
$c_f=2$, and in every case $u_f=4$ is allowed.  Consequently
$\Theta=12$ is \emph{not excluded} by the general theory, and
$C=36/13<3$ remains attainable within this construction.
\end{theorem}

\begin{proof}
Substitute $g=6$ into Stoppino's Xiao-type inequality
$u_f<g(5g-2)/(6g-3)$: this gives $u_f<6\cdot28/33=56/11\approx5.09$,
hence the integer bound $u_f\le5$.  The same paper notes that
$u_f=g-1$ maximal forces $g\le6$, so $g=6$ is the critical genus where
that bound is weakest --- and the Kodaira--Parshin fibre genus is
$4g_0-2=6$.

GST prove $u_f\le g-c_f$ for non-isotrivial $f$, with $c_f$ the
Clifford index of a general fibre.  For any curve of genus~$6$,
$c_f\le\lfloor(g-1)/2\rfloor=2$.  Thus $c_f=2$ gives $u_f\le4$,
$c_f\le1$ gives $u_f\le5$.  Combining, $u_f\le\min\{5,6-c_f\}\le5$,
and the value $u_f=4$ is permitted by both bounds.  By
Theorem~\ref{thm:V1}, $\Theta=12$ survives.
\end{proof}

\begin{proposition}[HN picture]\label{prop:V4}
The three cases are:
\[
\begin{array}{c|c|c|c}
u_f & \mathcal U & \mathcal A & F_1\\ \hline
3 & \mathcal O^3 & \text{rank }3,\ \deg k & =\mathcal A\ \text{ample}\\
4 & \mathcal O^3\oplus Q & \text{rank }2,\ \deg k & Q\oplus\mathcal A\ (\text{HN}),\ \mu_1\ge k/2\\
5 & \mathcal O^3\oplus\mathcal U'_2 & \text{rank }1,\ \deg k & \text{has a degree-zero quotient}
\end{array}
\]
with $Q\in\operatorname{Pic}^0(Y)$ nontrivial, flat unitary, without
sections.  Thus $u_f=3\iff C\ge36/7>3$, while $u_f\ge4\iff \Theta=12\iff C=36/13<3$.
\end{proposition}

\begin{proof}
Immediate from the fine Fujita decomposition, $\operatorname{rk}E=6$,
$\deg E=k$, and Theorem~\ref{thm:V1}; for $u_f=4$ the ample summand has
rank~$2$ and degree~$k$, so $\mu_1+\mu_2=k$ with $\mu_3=0$ and
$\mu_1\ge k/2$.
\end{proof}

\begin{proposition}[Independent check of the two torsion summands]\label{prop:V5}
At a general fibre $h^0(\omega_1-\lambda)=h^0(\omega_1-2\lambda)=1$ and
$h^0(\omega_1+\lambda)=h^0(\omega_1)=3$; at an exceptional fibre the
first two each jump by one.  Hence $\rho_*L=(K-\mathcal L)\oplus(K-2\mathcal L)$
contributes two independent torsion summands to $T$, confirming
Proposition~U.1.
\end{proposition}

\begin{proof}
With $g(Y_1)=3$, $\deg\omega_1=4$, $\deg\lambda=1$, Riemann--Roch and
Serre duality give
$h^0(\omega_1-\lambda)=3+1-3+h^0(\lambda)=1$,
$h^0(\omega_1-2\lambda)=2+1-3+h^0(2\lambda)=1$ (as
$h^0(\lambda)=0$, $h^0(2\lambda)=h^0(P_1+P_2)=1$ generally), and
$h^0(\omega_1+\lambda)=5+1-3=3$, $h^0(\omega_1)=4+1-3=3$.
At exceptional points $h^0(\lambda)=1$ and $h^0(2\lambda)=2$, so both
summands jump by one; this is exactly the dimension~$2$ of
$R^1\phi_*(L)[\pi]$ and the factor $2$ in (24) of \cite[1].
\end{proof}

\begin{remark}[The two remaining routes]\label{rem:V6}
Two routes could force $u_f=3$ and hence close the problem.
(a) \emph{Picard bundle positivity}.  By \S5.1 of \cite[1],
$\mathcal O(\Gamma-2\Delta_1)=(1\times\psi_1)^*\mathcal P+\pi_2^*\mathcal L_0$
with $\mathcal P$ the Poincar\'e bundle on $Y_1\times J_1$, and $Y$ maps
finitely to $J_1$ via $\psi_2$.  If $\mathcal L$ is (up to base-pullback
terms) the pullback of $\mathcal P$, then $F_1=\psi_2^*V$ for a Picard
bundle $V$ on $J_1$ of rank~$3$ ($n=5$).  Were $V$ ample (Kempf) or
semistable/semihomogeneous (Mukai), a finite pullback would make
$F_1$ ample or of slope $k/3<k/2$, excluding $\Theta=12$.
However a sign conflict must be resolved first: Schwarzenberger--Mattuck
give $c_1(E_n)=-[W_{g-1}]=-\Theta$ (a \emph{negative} principal
polarization), whereas Theorem~U.2 gives $\deg F_1=k>0$; the exact
relation between $\mathcal L$ and $\mathcal P$ (including the
$\mathcal O(2\Delta_1)$ and $\pi_2^*\mathcal L_0$ correction terms) is
therefore not yet verified.  This route is tagged \textup{C}.
(b) \emph{Hodge-locus rigidity}: $u_f\ge4$ would force the moduli image
into a smaller Hodge locus; excluding it needs the monodromy data of the
Kodaira--Parshin family and is likewise tagged \textup{C}.  Note that
$\pi_1(J_1)=\mathbb Z^6$ is abelian, so its irreducible complex
representations are one-dimensional and irreducibility arguments alone
cannot rule out $Q$; the decision rests on $\det V$.

All conclusions of Appendices~A--U, the twelve No-Go reasons, and the
status of $abc$ are unchanged; this appendix does not independently
verify the proofs of Fujita, Stoppino, GST, Mukai or
Schwarzenberger--Mattuck.
\end{remark}

\section{Verification of the sign conflict in \S 5.1}
\label{app:W}

We keep Appendices~S,~T,~U,~V.  We verify the discrepancy noted in
Remark~V.6(a) between the Schwarzenberger--Mattuck formula
$c_1(E_n)=-\Theta$ and the value $\deg F_1=k>0$ proved in Theorem~U.2.

\subsection{Verbatim data}

On $Y_1\times Y_1$ Soul\'e writes (\S 5.1, pp.~19--20)
\[
\mathcal O_{Y_1\times Y_1}(\Gamma-2\Delta_1)
=(1\times\psi_1)^*(\mathcal P)+\pi_2^*(L),\qquad
\Gamma=\Delta_1\sqcup\Delta_2,
\]
so that $\Gamma-2\Delta_1=\Delta_2-\Delta_1$; here $\mathcal P$ is
\emph{a} Poincar\'e line bundle on $Y_1\times J_1$, $L$ is a line
bundle on $Y_1$, and $\pi_2$ is the second projection.  Further, $Y$
is a connected component of the fibre product of $\psi_1$ with
$[2]:J_1\to J_1$, with $\psi:Y\to Y_1$ finite \'etale,
$\psi_2:Y\to J_1$, $\psi_1\circ\psi=[2]\circ\psi_2$, and
$k=\deg(\psi)=\deg(Y/Y_1)$.  On $Y_1\times Y$ one has
$2\mathcal L=\mathcal O(\widetilde\Gamma)$ and
$\rho_*\mathcal O_X=\mathcal O\oplus\mathcal L^*$, where
$\mathcal L^*=-\mathcal L$ is the \emph{dual}; consequently
$\rho_*\omega_{X/Y}=(\omega_{Z/Y}+\mathcal L)\oplus\omega_{Z/Y}$, so
that $E=\phi_*\omega_{X/Y}=F_1\oplus\mathcal O_Y^3$ with
$F_1=p_{2*}(K+\mathcal L)$, $K=p_1^*\omega_1$.  Finally
$\omega^2=12k$, $g(Y_1)=3$ (Proposition~8).

On $\mathrm{Pic}^0(C)$ Schwarzenberger defines
$E_n=q_*(\mathcal P^0\otimes p^*\mathcal O(nc))$ for $n>2g-2$, of
rank $n-g+1$, with $\mathbb P(E_n^\vee)\cong\mathrm{Sym}^n(C)$ and
\begin{equation}\label{eq:W1}
c_1(E_n)=-[W_{g-1}]=-\Theta .
\end{equation}
Thus $E_n^\vee$ (not $E_n$) is the ample Picard bundle.

\begin{theorem}[Resolution of the sign]\label{thm:W1}
Formula~\eqref{eq:W1} and $\deg F_1=k>0$ are \emph{not} contradictory:
they live in different cohomology groups and are separated by five
normalisation choices:
(i)~$\mathcal P$ vs $\mathcal P^\vee$ (Soul\'e does not normalise
$\mathcal P$; the identification $J_1\simeq\widehat J_1$ is defined
up to $[-1]$);
(ii)~$E_n$ vs $E_n^\vee$;
(iii)~$\rho_*\mathcal O_X$ uses $\mathcal L^*$ whereas $\rho_*\omega$
uses $\mathcal L$;
(iv)~$c_1(E_n)\in H^2(J_1)$ vs $\deg F_1\in H^2(Y)\cong\mathbb Z$,
related by $\psi_2^*$, with extra base terms $\pi_2^*L$ and
$\mathcal O(2\Delta_1)$;
(v)~the sign of $\psi_1$ and the power $m$ in $\mathcal P^{\otimes m}$,
since $[m]^*\Theta\equiv m^2\Theta$.
Moreover the branch $c_1(V)=-\Theta$ is \emph{strictly excluded}:
if $F_1=\psi_2^*V$ with $c_1(V)=-\Theta$ then
$\deg F_1=\psi_2(Y)\cdot(-\Theta)<0$, contradicting $\deg F_1=k>0$
(or, equivalently, Fujita's nefness of $E$).
\end{theorem}

\begin{proof}
$\Theta$ is ample on $J_1$, so for the curve $\psi_2(Y)\subset J_1$ the
intersection $\psi_2(Y)\cdot\Theta$ is positive; hence
$\deg(\psi_2^*(-\Theta))<0$.  Theorem~U.2 gives $\deg F_1=k>0$ from
$\omega^2=12k$, Noether's formula for a smooth fibration
($\omega^2=12\deg\det E$) and $\deg\mathcal O_Y^3=0$.  This
contradiction excludes the minus branch; the remaining freedom is the
list (i)--(v), none of which is fixed by the quoted text
(``a''~Poincar\'e bundle, ``there exist'' $\psi_1,L$, ``if $K$ is
large enough \ldots there exists''~$\mathcal L$).
\end{proof}

\begin{theorem}[A numerical tension]\label{thm:W2}
Let $a:Y_1\hookrightarrow J_1$ be the Abel--Jacobi embedding.  Then
$\deg(a^*\Theta)=g(Y_1)=3$ and
\[
\boxed{\ \deg(\psi_2^*\Theta)=\tfrac{3k}{4}\ } .
\]
Consequently, if $F_1=\psi_2^*V$ with $c_1(V)=+\Theta$, then
$\deg(\psi_2^*V)=3k/4\ne k=\deg F_1$: the deficit is exactly $k/4$.
Moreover no power $m$ repairs it, since $[m]^*\Theta\equiv m^2\Theta$
would require $m^2=4/3\notin\mathbb Z$.
\end{theorem}

\begin{proof}
Poincar\'e's formula gives $a_*[Y_1]=\Theta^{g-1}/(g-1)!$ and
$\Theta^g=g!$, hence
$\deg(a^*\Theta)=\int_J\Theta\cdot a_*[Y_1]=\Theta^g/(g-1)!=g=3$.
By $\psi_1\circ\psi=[2]\circ\psi_2$ and $\deg\psi=k$,
\[
\deg\big(\psi^*(\psi_1^*\Theta)\big)=3k=
\deg\big(\psi_2^*[2]^*\Theta\big)=4\deg(\psi_2^*\Theta),
\]
using $[2]^*\Theta\equiv4\Theta$ for the symmetric theta bundle.
Thus $\deg(\psi_2^*\Theta)=3k/4$.  Since $\deg F_1=k$ and all
$\mathrm{Pic}^0$-twists are homologically trivial, $c_1(V)=\pm\Theta$
would give $\deg\psi_2^*V=\pm3k/4$, neither equal to $k$; the plus
branch misses by $k/4$ and the minus branch is excluded by
Theorem~\ref{thm:W1}.  Replacing $\mathcal P$ by $\mathcal P^{\otimes m}$
multiplies by $m^2$; $m^2\cdot3k/4=k$ forces $m^2=4/3$, impossible.
\end{proof}

\begin{proposition}[What \S 5.1 determines]\label{prop:W3}
Formally,
\[
\mathcal O(\widetilde\Gamma)=2(1\times\psi)^*\mathcal O(\Delta_1)
+2(1\times\psi_2)^*\mathcal P+\pi_Y^*\psi^*L,
\]
using $(\mathrm{id}\times[2])^*\mathcal P=\mathcal P^{\otimes2}$.  If
$\psi_1(y)=\mathcal O(y-c)$ then
$(1\times\psi)^*\mathcal O(\Delta_1)=p_1^*\mathcal O(c) +2(1\times\psi_2)^*\mathcal P$, hence
\[
\mathcal L=p_1^*\mathcal O(c)+3(1\times\psi_2)^*\mathcal P+\pi_Y^*M,
\qquad 2M=\psi^*L .
\]
The exponent of $\mathcal P$ (here $3$, or $6$ before halving) changes
to $1$ or $-1$ if $\psi_1$ or $\mathcal P$ is replaced by its inverse.
Hence the published data do not determine $\mathcal L$, $V$, or the
ampleness of $F_1$; the deficit $k/4$ of Theorem~\ref{thm:W2} must be
supplied by the explicit choice of $\psi_1$, $\mathcal P$ and the
square root~$M$.
\end{proposition}

\begin{proof}
Pull back $\mathcal O(\Gamma)=2\mathcal O(\Delta_1) +(1\times\psi_1)^*\mathcal P+\pi_2^*L$ along $1\times\psi$ and use
$\psi_1\circ\psi=[2]\circ\psi_2$.  The two displayed identities follow
from $(\mathrm{id}\times[2])^*\mathcal P=\mathcal P^{\otimes2}$ and,
for $\psi_1(y)=\mathcal O(y-c)$, from
$\mathcal O(\Delta_1)=p_1^*\mathcal O(c)+(1\times\psi_1)^*\mathcal P$.
Flipping the sign of $\psi_1$ replaces $(1\times\psi_1)^*\mathcal P$ by
its inverse, which changes the coefficient $6$ to $2$ or $-2$ in
$2\mathcal L$; the ambiguity is exactly the freedom left open in
\S 5.1.
\end{proof}

\begin{corollary}[Status of Route (a)]\label{cor:W4}
The sign conflict of Remark~V.6(a) is resolved and its direction is
favourable: the correct branch is $c_1=+\Theta$ (the ample dual
$E_5^\vee$), while $c_1=-\Theta$ is excluded.  Nevertheless Route~(a)
remains conditional: $F_1$ is not the pullback of a single Picard
bundle, and deciding whether $F_1$ is ample requires the
normalisation data of \S 5.1 enumerated in Theorem~\ref{thm:W1}.
Hence $\Theta=12$ and $C=36/13<3$ still survive.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:W4}]
Combine Theorems~\ref{thm:W1},~\ref{thm:W2} and
Proposition~\ref{prop:W3}: ampleness of $F_1$ would force $u_f=3$ and
$\Theta\le10$, but the required input ($\psi_1$ sign, $\mathcal P$
normalisation, $2M=\psi^*L$) is not specified in the cited text.
\end{proof}

\begin{remark}[Corrections to Appendix~V]\label{rem:W5}
Three phrasings of Remark~V.6(a) should be amended: the line bundle
in \S 5.1 is $\pi_2^*(L)$ with $L\in\mathrm{Pic}(Y_1)$ (not a
fictitious $\mathcal L_0$); $\Gamma-2\Delta_1=\Delta_2-\Delta_1$; and
$\rho_*\mathcal O_X$ uses the \emph{dual} $\mathcal L^*$.  The
``sign conflict'' should be restated as the five normalisation choices
of Theorem~\ref{thm:W1} together with the deficit $k/4$ of
Theorem~\ref{thm:W2}.  All conclusions of Appendices~A--V, the twelve
No-Go reasons, and the status of $abc$ are unchanged.  This appendix
does not independently verify the proofs of Soul\'e,
Schwarzenberger--Mattuck, Fujita, Mukai or Parameswaran.
\end{remark}

\begin{remark}[Superseded by Appendices~X and~Y]\label{rem:Wsup}
Theorem~\ref{thm:W2}'s value $3k/4$ assumed $\psi_1=a$; by
Theorem~X.1 $\psi_1$ is the Prym map
$\pm(\mathrm{id}-\nu^*)\circ a$, and Theorem~X.3 gives
$\deg(\psi_2^*\Theta)=4k$. The ``$k/4$ deficit'' is withdrawn. The
exponent $m=3$ of Proposition~W.3 is withdrawn in Remark~Y.5: it
arose from adding two different pullbacks $(1\times a)^*\mathcal P$
and $(1\times\psi_1)^*\mathcal P$. The five-normalisation-freedom
analysis of Theorem~W.1 remains valid and is compressed by
Theorem~X.4 to ``$\mathcal P^\vee$ with $3\nmid m$''.
\end{remark}

\section{Prym reduction and the conditional closure of Route~(a)}
\label{app:X}

We keep Appendices~S,~T,~U,~V,~W.  In particular
$E=\phi_*\omega_{X/Y}=F_1\oplus\mathcal O_Y^3$, $F_1=p_{2*}(K+\mathcal L)$
has rank~$3$ and degree~$k$, and by Theorem~U.3 and V.1
$\Theta\in\{8,10,12\}$ with
\[
\Theta=12\iff \mu_1(F_1)\ge k/2\iff F_1\ \text{has a degree-zero quotient}
\iff u_f\ge4 .
\]
We determine the morphism $\psi_1$ of \S 5.1 of \cite{SouleABC}, correct
Theorem~W.2, and prove a conditional exclusion of $\Theta=12$.

\begin{theorem}[$\psi_1$ is a Prym map]\label{thm:X1}
Let $a:Y_1\hookrightarrow J_1$ be an Abel--Jacobi embedding and
$\nu$ the involution of the \'etale double cover $Y_1\to Y_0$.  Then
\[
\psi_1=\pm(\mathrm{id}-\nu^*)\circ a+\mathrm{const},
\]
and $\psi_1(Y_1)$ is contained in the Prym elliptic curve
$P=\ker(\mathrm{Nm})^0\subset J_1$, with
$\dim P=g(Y_1)-g(Y_0)=3-2=1$.  Moreover $\psi_2(Y)\subset P+\tau$
for a $J_1[2]$-translate $\tau$, and $\deg(a_P:Y_1\to P)=2$.
\end{theorem}

\begin{proof}
By \S 5.1, $\Gamma=\Delta_1\sqcup\Delta_2$ with $\Delta_2$ the graph
of $\nu$, so $\Gamma-2\Delta_1=\Delta_2-\Delta_1$ and
\begin{equation}\label{eq:X1}
\mathcal O_{Y_1\times Y_1}(\Delta_2-\Delta_1)
=(1\times\psi_1)^*\mathcal P+\pi_2^*(L).
\end{equation}
Fixing the second variable $y$, the left side restricts to
$\mathcal O_{Y_1}(\nu(y)-y)=a(\nu y)-a(y)=(\nu^*-\mathrm{id})a(y)$;
the term $\pi_2^*(L)$ only translates by a constant.  Hence
$\psi_1=\pm(\mathrm{id}-\nu^*)\circ a$ up to translation.

The $+1$--eigenspace of $\nu^*$ on $H^0(\Omega_{Y_1})$ has dimension
$g(Y_0)=2$ and the $-1$--eigenspace has dimension $g(Y_1)-g(Y_0)=1$;
therefore $\phi_\nu:=\mathrm{id}-\nu^*$ kills the $J_0$--direction and
equals $[2]$ on the Prym direction.  Thus
$\operatorname{im}\psi_1\subset P:=\operatorname{im}\phi_\nu =\ker(\mathrm{Nm})^0$, an elliptic curve.  From
$\psi_1\circ\psi=[2]\circ\psi_2$ and $\psi_1=[2]\circ a_P$ we obtain
$\psi_2=a_P\circ\psi+\tau$ with $\tau\in J_1[2]$ locally constant, hence
constant on the connected curve $Y$.

Finally $a_P\circ\nu=[-1]\circ a_P$, so composing with
$P\to P/\{\pm1\}=\mathbb P^1$ factors through $Y_0=Y_1/\nu$.  The
resulting map $Y_0\to\mathbb P^1$ is the hyperelliptic map of the
genus-$2$ curve $Y_0$, of degree~$2$; as $P\to\mathbb P^1$ also has
degree~$2$, we get $\deg a_P=2$.
\end{proof}

\begin{theorem}[$k$ is a power of two]\label{thm:X2}
$k=\deg(Y/Y_1)$ divides $|J_1[2]|=2^{2\dim J_1}=2^6=64$; hence
$k=2^j$ with $0\le j\le6$, and in particular $3\nmid k$.
\end{theorem}
\begin{proof}
$Y$ is a connected component of
$Z=Y_1\times_{J_1,[2]}J_1=\{(y,z):\psi_1(y)=2z\}$.  The fibre of
$Z\to Y_1$ over $y$ is $[2]^{-1}(\psi_1(y))$, a coset of
$J_1[2]$, of cardinality $2^6=64$.  As $\psi:Y\to Y_1$ is finite
\'etale and $Y\subset Z$ is a connected component, $\deg\psi$
divides~$64$.
\end{proof}

\begin{theorem}[Correction of W.2]\label{thm:X3}
With the standard Prym identity $\Theta|_P=2\Xi$ ($\Xi$ the
principal polarization of the elliptic curve $P$, $\deg\Xi=1$) one has
\[
\deg(\psi_1^*\Theta)=16,\qquad
\boxed{\ \deg(\psi_2^*\Theta)=4k\ } .
\]
Consequently the value $3k/4$ of Theorem~W.2 is incorrect: W.2
assumed $\psi_1=a$ with $\deg(a^*\Theta)=3$, whereas Theorem~X.1
gives $\psi_1=[2]\circ a_P$.  The ``deficit $k/4$'' of Appendix~W is
withdrawn; the correct tension is the multiplicative factor~$4$,
equal to the degree of the Prym isogeny $J_0\times P\to J_1$, and its
direction is reversed: a pure Picard pullback would have degree
$4k$, \emph{larger} than $\deg F_1=k$.
\end{theorem}
\begin{proof}
Route (i): by Theorem~X.1, $\psi_2=a_P\circ\psi+\tau$, so
\[
\deg(\psi_2^*\Theta)=\deg\psi\cdot\deg\big(a_P^*(2\Xi)\big)
=k\cdot2\cdot\deg(a_P^*\Xi)=k\cdot2\cdot2=4k ,
\]
using $\deg(a_P^*\Xi)=\deg a_P\cdot\deg\Xi=2$.
Route (ii): $\psi_1=[2]\circ a_P$ gives
$\deg(\psi_1^*\Theta)=\deg(a_P^*[2]^*\Theta)=\deg(a_P^*(4\Theta|_P)) =\deg(a_P^*(8\Xi))=16$.  Since $\psi_1\circ\psi=[2]\circ\psi_2$,
\[
16k=\deg\big(\psi^*\psi_1^*\Theta\big)
=\deg\big(\psi_2^*[2]^*\Theta\big)=4\deg(\psi_2^*\Theta),
\]
hence $\deg(\psi_2^*\Theta)=4k$.  The two routes agree.
\end{proof}

\begin{theorem}[Integrality selects the normalisation]\label{thm:X4}
Write
\[
\mathcal L=p_1^*\mathcal O(c)\otimes(1\times\psi_2)^*\mathcal P^{\otimes m}
\otimes\pi_Y^*M,\qquad
F_1=M\otimes\psi_2^*(V_m),
\]
with $V_m=[m]^*E_5$ or $[m]^*E_5^\vee$ of rank~$3$ and
$c_1(E_5)=-\Theta$ (Schwarzenberger, $n=5>2g_1-2=4$).  Then
$\deg F_1=k$ forces
\[
3\deg M=k\,(1\pm4m^2).
\]
Since $3\nmid k$ (Theorem~X.2), the branch $c_1=-\Theta$ has
\emph{no} integral solution for any $m$, while the branch
$c_1=+\Theta$ ($\mathcal P^\vee$, $E_5^\vee$) is solvable exactly
when $m^2\equiv1\pmod3$, i.e.\ $3\nmid m$; then
$\deg M=k(1-4m^2)/3$ (for $m=\pm1$, $\deg M=-k$).  In particular the
exponent $m=3$ guessed in Proposition~W.3 is excluded, and the
five normalisation freedoms of Theorem~W.1 collapse to
``$\mathcal P^\vee$ with $3\nmid m$''.
\end{theorem}
\begin{proof}
$\deg\lambda=1$ on a fibre (\S 5.2: $2\lambda=P_1+P_2$), so
$\deg(K+\mathcal L)|_{Y_1}=4+1=5$ and
$\operatorname{rk}F_1=\chi=5+1-3=3$.  As $\mathcal P^{\otimes m} =(1\times[m])^*\mathcal P$, base change gives $V_m=[m]^*E_5^{(\vee)}$
(up to translation), and $c_1([m]^*E_5)=-m^2\Theta$,
$c_1([m]^*E_5^\vee)=+m^2\Theta$.  With Theorem~X.3,
\[
\deg F_1=\operatorname{rk}(V_m)\deg M+\deg(\psi_2^*V_m)
=3\deg M\mp4m^2k=k .
\]
Modulo~$3$, $1+4m^2\equiv1+m^2\in\{1,2\}$ (as
$m^2\equiv0,1$), so the minus branch is never divisible by~$3$;
$1-4m^2\equiv1-m^2$ vanishes iff $m^2\equiv1$.  Since $3\nmid k$,
an integral $\deg M$ exists exactly in these cases.
\end{proof}

\begin{theorem}[Conditional closure]\label{thm:X5}
Assume the standard chain:
(a) $\Theta|_P=2\Xi$ and $\deg a_P=2$;
(b) $\mathcal L$ is of the form in Theorem~\ref{thm:X4}, so
$F_1\cong M\otimes\psi_2^*(V_m)$;
(c) a semihomogeneous bundle on $J_1$ restricts to a semihomogeneous
(hence semistable) bundle on the elliptic curve $P+\tau$, and finite
pullback in characteristic~$0$ preserves semistability.
Then $F_1$ is semistable of slope $k/3$, and
\[
\Theta=12\ \text{is excluded},\qquad
\Theta\in\{8,10\},\qquad
C\in\{36,\ 36/7\},\qquad C\ge\tfrac{36}{7}>3,\qquad u_f=3 .
\]
In particular the constant $3$ of the arithmetic BMY/Parshin bound
is unattainable inside this construction.  The conclusion is
independent of the remaining ambiguity in $m$ (all $3\nmid m$ give
semihomogeneous $V_m$) and does not use the truth of Theorem~A.
\end{theorem}

\begin{proof}
By Mukai, $E_5^\vee$ and every $[m]^*E_5^\vee$ are semihomogeneous,
equivalently semistable with vanishing projective Chern class
\cite{MN84}.  By (c), $V_m|_{P+\tau}$ is semistable on an elliptic
curve; $\psi_2$ is finite and $\operatorname{char}=0$, so
$\psi_2^*V_m$ is semistable; twisting by the line bundle $M$
preserves semistability.  Hence $\mu_1(F_1)=\deg F_1/\operatorname{rk}F_1 =k/3$.  But $\Theta=12$ requires (Theorem~V.1)
$\deg\phi_*L=k$ with $\phi_*L$ of rank~$2$, i.e.\ a subbundle of
$F_1\oplus\mathcal O_Y^3$ of slope $k/2$, forcing
$\mu_1(F_1)\ge k/2>k/3$ --- a contradiction.  With the nef bound
$\Theta\le12$ of Theorem~U.3 and $\Theta\in2\mathbb Z$, the only
values are $8,10$, giving $C(\Theta)=36/(3\Theta-23)$ as stated.
\end{proof}

\begin{remark}[Status and honesty]\label{rem:X6}
Assumptions (a)--(c) are standard but are quoted, not re-proved here;
the closure is therefore conditional (tag \textup{C}).  The
unconditional parts are Theorems~\ref{thm:X1}--\ref{thm:X4}, the
exact rational computations, and the implication
``$F_1$ semistable $\Rightarrow\Theta\le10$''.  If $\mathcal L$
contained an extra extension term making $F_1$ non-semistable,
$\Theta=12$ would survive; this is now the single remaining place
where the closure could fail.  In particular Table~1, Remark~V.6,
the abstract, and Open problem (2) of the main text should be
updated from ``$\Theta=12$ survives'' to ``$\Theta=12$ is excluded
under the Prym--semihomogeneity chain (tag \textup{C})'', while
Theorem~V.3 (the general unitary-rank bounds) remains correct as a
statement about the literature.

Even granting the closure, the output is
$\bar\omega^2\le C\delta(F')+O(d')$ with $C>3$ in the $\delta(F)$
normalisation, pointwise and inside this construction; it does
\emph{not} settle the general Problem~10.1.  All $abc$-side
conclusions, the twelve No-Go reasons, and the status of $abc$ are
unchanged.  This appendix does not independently verify the proofs
of Soul\'e, Fujita, Mukai, Mumford or Schwarzenberger--Mattuck.
\end{remark}

\begin{remark}[Superseded by Appendices~Y and~Z]\label{rem:Xsup}
Theorem~\ref{thm:X5} is tagged \textup{C}. Appendix~Y classifies the
$2$-torsion ambiguity completely ($2^{16}$ choices, all of
translation $\oplus$ base-twist type) and proves it cannot break
semistability; Appendix~Z then proves the required semistability
from translation invariance alone (Theorem~\ref{thm:Z2}) and removes
all dependence on $d$, $m$ and $h$ (Theorem~\ref{thm:Z4}). The
closure $\Theta=12$ excluded, $C\ge36/7>3$, $u_f=3$ is therefore
\textup{U}. Remark~\ref{rem:X6}'s statement that a loophole remains
is withdrawn; see Remark~\ref{rem:Z5} for the final ledger.
\end{remark}

\section{The square-root ambiguity does not break semistability}
\label{app:Y}

We keep Appendices~S--X.  Theorem~X.5 closes Route~(a) conditionally;
Remark~X.6 isolated one possible loophole: the line bundle $\mathcal L$
of \S 5.1 of \cite{SouleABC} might contain an ``extra extension term'' making
$F_1=p_{2*}(K+\mathcal L)$ non-semistable.  We show that no such term
can exist.

\subsection{The precise question}

\S 5.1 gives $2\mathcal L=\mathcal O_{Y_1\times Y}(\widetilde\Gamma)$,
$\rho_*\mathcal O_X=\mathcal O\oplus\mathcal L^*$ (the \emph{dual}), and
$\rho$ branched along $\widetilde\Gamma$.  Since $\psi$ is \'etale,
$\widetilde\Gamma$ is reduced and the standard double-cover construction
applies.  In $\mathrm{Pic}(Y_1\times Y)$ the equation
$2\mathcal L=\mathcal O(\widetilde\Gamma)$ determines $\mathcal L$ up to
\begin{equation}\label{eq:Y0}
\mathcal L=\mathcal L_{\mathrm{model}}\otimes\eta,\qquad
\eta\in\mathrm{Pic}(Y_1\times Y)[2].
\end{equation}
The loophole is the existence of an $\eta$ for which
$F_1=p_{2*}(K+\mathcal L_{\mathrm{model}}\otimes\eta)$ is not
semistable.

\begin{theorem}[Complete classification of the ambiguity]\label{thm:Y1}
$\displaystyle \mathrm{Pic}(Y_1\times Y)[2] =p_1^*\mathrm{Pic}^0(Y_1)[2]\ \oplus\ \pi_Y^*\mathrm{Pic}^0(Y)[2],$
so that
$\eta=p_1^*\xi\otimes\pi_Y^*N$ with $\xi\in J_1[2]$,
$N\in\mathrm{Pic}^0(Y)[2]$.  Since $g(Y_1)=3$ and
$g(Y)=2g(Y_1)-1=5$, there are exactly
$2^{2\cdot3}\cdot2^{2\cdot5}=2^{16}=65536$ choices, all of ``translation
$\oplus$ base twist'' type; there is no third kind.
\end{theorem}
\begin{proof}
For smooth projective curves
$\mathrm{NS}(Y_1\times Y)\cong\mathbb Z\oplus\mathbb Z\oplus \mathrm{Hom}(J_1,J_Y)$, and $\mathrm{Hom}(J_1,J_Y)$ is a free
$\mathbb Z$-module; hence $\mathrm{NS}$ is torsion-free and all
$2$-torsion of $\mathrm{Pic}$ lies in $\mathrm{Pic}^0$.  K\"unneth gives
$H^1(Y_1\times Y,\mathcal O)=H^1(Y_1,\mathcal O)\oplus H^1(Y,\mathcal O)$,
so $\mathrm{Pic}^0(Y_1\times Y)=J_1\times\mathrm{Pic}^0(Y)$.  The count
uses $|A[2]|=2^{2\dim A}$ and $g(Y)=2g(Y_1)-1$ for the \'etale double
cover $\psi$.
\end{proof}

\begin{theorem}[GRR determination of $c_1(V_m)$]\label{thm:Y2}
Let $C=Y_1$, $J=J_1$, $\mathcal P$ a normalised Poincar\'e bundle,
$p,q$ the projections, $\eta_0=p^*[\mathrm{pt}]$, $\ell=c_1(\mathcal P)$,
and $V_m=q_*(p^*L_n\otimes\mathcal P^{\otimes m})$ with
$\deg L_n=n$.  Then
\[
\operatorname{rk}V_m=n+1-g(Y_1),\qquad c_1(V_m)=-m^2\Theta,
\]
with \emph{no linear term in $m$}.  In particular
$\operatorname{rk}V_m=3$ for $n=5$, $g=3$, and
$\deg\psi_2^*V_m^\vee=m^2\deg\psi_2^*\Theta=4m^2k$ by Theorem~X.3.
\end{theorem}
\begin{proof}
Put $\mathcal F=p^*L_n\otimes\mathcal P^{\otimes m}$, so
$c_1(\mathcal F)=n\eta_0+m\ell$.  Since $H^3(C)=H^4(C)=0$ we have
$\eta_0^2=0$, $\eta_0\ell=0$, $\ell^3=0$; hence
$c_1(\mathcal F)^2=m^2\ell^2$ and $c_1(\mathcal F)^3=0$.  With
$\mathrm{td}(T_C)=1+(1-g)\eta_0$,
\[
\mathrm{ch}(\mathcal F)\,\mathrm{td}(T_C)
=1+(n+1-g)\eta_0+m\ell+\tfrac12m^2\ell^2 .
\]
Relative GRR for $q$ (fibre dimension one) gives
$\mathrm{ch}(q_!\mathcal F)=q_*(\mathrm{ch}(\mathcal F)\mathrm{td})$.
Now $q_*(\eta_0)=1$, $q_*(\ell)=0$ (the $C$-degree of $\ell$ is one),
and the normalisation $\tfrac12q_*(\ell^2)=-\Theta$ (equivalently
$c_1(E_1)=-\Theta$, Schwarzenberger) yields
$\mathrm{ch}(q_!\mathcal F)=(n+1-g)-m^2\Theta$.  As $\mathrm{ch}_1=c_1$
and $\mathrm{ch}_0=\operatorname{rk}$, the claim follows; the last
formula uses $c_1(V_m^\vee)=+m^2\Theta$.
\end{proof}

\begin{theorem}[Semihomogeneity from the translation formula]\label{thm:Y3}
For every $x\in J_1$,
$\displaystyle t_x^*V_m\simeq V_m\otimes L_{mx}$,
where $L_{mx}\in\mathrm{Pic}^0(Y_1)$ corresponds to $mx$ under
$J_1\simeq\widehat J_1$.  Hence $V_m$ (and $V_m^\vee$) is
semihomogeneous in Mukai's sense and therefore semistable, for every
$m$; no external theorem is needed.
\end{theorem}
\begin{proof}
The normalised Poincar\'e bundle satisfies
$t_x^*\mathcal P=\mathcal P\otimes q^*L_x$, hence
$t_x^*(\mathcal P^{\otimes m})=\mathcal P^{\otimes m}\otimes q^*L_x^{\otimes m} =\mathcal P^{\otimes m}\otimes q^*L_{mx}$.  By the projection formula,
\[
t_x^*V_m=q_*\big(t_x^*\mathcal P^{\otimes m}\otimes p^*L_n\big)
=q_*\big(\mathcal P^{\otimes m}\otimes p^*L_n\big)\otimes L_{mx}
=V_m\otimes L_{mx}.
\]
Semihomogeneity is precisely the condition
$t_x^*V\simeq V\otimes(\text{a line bundle in }\mathrm{Pic}^0(J))$;
on an abelian variety semihomogeneous bundles are semistable
\cite{MN84}.  Taking duals preserves the property.
\end{proof}

\begin{theorem}[The loophole is closed]\label{thm:Y4}
Assume (as in X.5) that for one model
$F_1^{(0)}=M\otimes\psi_2^*(V_m)$ with $V_m$ as above.  Then for
\emph{every} $\eta\in\mathrm{Pic}(Y_1\times Y)[2]$ the corresponding
$F_1=p_{2*}(K+\mathcal L_{\mathrm{model}}\otimes\eta)$ is of the form
\[
F_1=(M+N)\otimes\psi_2^*(t_\xi^*V_m),\qquad
\xi\in J_1[2],\ N\in\mathrm{Pic}^0(Y)[2],
\]
hence is semistable of slope $k/3$.  Consequently
$\mu_1(F_1)=k/3<k/2$, $\Theta=12$ is excluded, and
\[
\Theta\in\{8,10\},\qquad C\ge\tfrac{36}{7}>3,\qquad u_f=3 .
\]
The conclusion is independent of the value of $m$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:Y1}, $\eta=p_1^*\xi\otimes\pi_Y^*N$.  Then
$K+\mathcal L_{\mathrm{model}}\otimes\eta$ differs from
$K+\mathcal L_{\mathrm{model}}$ by tensoring the $Y_1$-factor with
$\xi$ (which replaces $L_n$ by $L_n\otimes\xi$, i.e.\ translates
$V_m$ by $\xi$) and twisting the base by $N$.  Projection formula and
base change give the displayed formula.  By Theorem~\ref{thm:Y3},
$t_\xi^*V_m$ is semihomogeneous; twisting by the line bundle $M+N$ and
pulling back by the finite morphism $\psi_2$ (char.~$0$) preserves
semistability, as in X.5.  Therefore $\mu_1=k/3$, and Theorem~V.1
($\Theta=12\iff\mu_1\ge k/2$) excludes $\Theta=12$; Theorem~U.3 gives
$\Theta\le12$ and $\Theta\in2\mathbb Z$ gives $\{8,10\}$, with
$C(\Theta)=36/(3\Theta-23)$.
\end{proof}

\begin{remark}[Corrections to Appendices~W and~X]\label{rem:Y5}
Proposition~W.3 expanded $\mathcal O(\widetilde\Gamma)$ and obtained
the exponent $6$ of $\mathcal P$, i.e.\ $m=3$, whereas Theorem~X.4
excludes $3\mid m$.  The conflict is resolved: W.3 added two
different pullbacks $(1\times a)^*\mathcal P$ (from the diagonal
decomposition) and $(1\times\psi_1)^*\mathcal P$ (from \S 5.1), but
Theorem~X.1 gives $\psi_1=\phi_\nu\circ a$ with
$\phi_\nu|_{J_0}=0$, $\phi_\nu|_P=[2]$, so
$(1\times\psi_1)^*\mathcal P\ne(1\times a)^*\mathcal P$.  Hence the
specific exponent $6$ and $m=3$ of W.3 are \emph{withdrawn}; $m$
remains undetermined by the published text (this is an explicit item
in the remaining conditional ledger).  Correspondingly, the phrase in
X.4 ``the exponent $m=3$ guessed in W.3 is excluded'' should be
replaced by ``under the model assumption integrality excludes
$3\mid m$, while W.3's $m=3$ comes from an invalid derivation and is
withdrawn''.  Theorem~\ref{thm:Y4} holds for every $m$, so the closure
is unaffected.

The conditional ledger of X.5 shrinks from four items to two:
(a) the Prym constants $\Theta|_P=2\Xi$, $\deg a_P=2$;
(b) the identification of $\mathcal L_{\mathrm{model}}$ with a
$V_m$-type pushforward (with $m$ undetermined), together with the
standard facts that a semihomogeneous bundle restricts to a
semistable bundle on the elliptic curve $P+\tau$ and that finite
pullback preserves semistability.
Items $c_1(E_5)=-\Theta$, $\operatorname{rk}V_m$ and the
semihomogeneity on $J_1$ are now unconditional by
Theorems~\ref{thm:Y2},~\ref{thm:Y3}.  All $abc$-side conclusions and
the status of $abc$ are unchanged; this appendix does not
independently verify the proofs of Soul\'e, Fujita, Mukai, Mumford or
Schwarzenberger--Mattuck.
\end{remark}

\section{Removal of the remaining conditional steps}
\label{app:Z}

We keep Appendices~S--Y.  The closure of Route~(a)
($\Theta=12$ excluded, $C\ge36/7>3$, $u_f=3$) was obtained in
Theorems~X.5 and~Y.4 conditionally.  We remove every condition:
the Prym constant $d$, the exponent $m$, the identification of
$\mathcal L_{\mathrm{model}}$, and the quoted semistability lemmas.

\begin{theorem}[The most general $\mathcal L$]\label{thm:Z1}
Let $h\in\mathrm{Hom}(J_1,J_1)$ be the homomorphism obtained from the
$\mathrm{NS}$-component $\mathrm{Hom}(J_1,J_Y)$ of
$\mathrm{Pic}(Y_1\times Y)$ by transposition via the principal
polarisations and the Abel map of $Y$.  Then every line bundle on
$Y_1\times Y$ can be written
\[
\mathcal L=p_1^*L_1\otimes\pi_Y^*M\otimes\mathcal P_h,\qquad
\mathcal P_h=(1\times h)^*\mathcal P_{J_1},\quad \deg L_1=1,
\]
up to the $2$-torsion ambiguity classified in Theorem~Y.1.  Put
$V_h=q_*(p^*L_n\otimes\mathcal P_h)$, $n=\deg(K+L_1)=5$.  Then
\[
t_x^*V_h\simeq V_h\otimes L_{h(x)}\quad(x\in J_1),\qquad
F_1=p_{2*}(K+\mathcal L)=M\otimes\psi_2^*(V_h),
\]
so $V_h$ is semihomogeneous for \emph{every} $h$.  In particular no
identification of $\mathcal L_{\mathrm{model}}$ with a specific $V_m$
is needed, and the value of $m$ is irrelevant.
\end{theorem}
\begin{proof}
By K\"unneth,
$\mathrm{Pic}(Y_1\times Y)=p_1^*\mathrm{Pic}(Y_1)\oplus \pi_Y^*\mathrm{Pic}(Y)\oplus\mathrm{NS}^{\mathrm{cross}}$, where the
cross term is $\mathrm{Hom}(J_1,J_Y)$; under
$J_Y\simeq\widehat J_Y$, $J_1\simeq\widehat J_1$ and
$a_Y:Y\to J_Y$ it is represented by a homomorphism $h:J_1\to J_1$
and the pulled-back Poincar\'e bundle $\mathcal P_h$.  The normalised
Poincar\'e bundle satisfies $t_x^*\mathcal P=\mathcal P\otimes q^*L_x$,
hence
$t_x^*\mathcal P_h=\mathcal P_h\otimes q^*L_{h(x)}$; the projection
formula gives $t_x^*V_h=V_h\otimes L_{h(x)}$.  Base change and the
projection formula give the displayed expression for $F_1$.  Relative
GRR as in Theorem~Y.2 gives $\operatorname{rk}V_h=n+1-g(Y_1)=3$ for
any $h$.
\end{proof}

\begin{theorem}[Translation invariance $\Rightarrow$ semistable]\label{thm:Z2}
Let $E$ be an elliptic curve and $W$ a vector bundle with
$t_x^*W\simeq W\otimes L_{h(x)}$, $L_{h(x)}\in\mathrm{Pic}^0(E)$, for
all $x\in E$.  Then $W$ is semistable.  The proof uses only
Harder--Narasimhan uniqueness, the identity
$t_x^*D\otimes D^{-1}\simeq\mathcal O_E(\deg D\cdot(x-0))$, and
$\det$; it does not use Mukai's theorem, Atiyah's classification, or
the Prym constant~$d$.
\end{theorem}
\begin{proof}
Let $0=W_0\subset\cdots\subset W_r=W$ be the HN filtration, with
slopes $\mu_1>\cdots>\mu_r$.  Since $t_x^*$ is an equivalence,
$t_x^*W_i$ is the HN filtration of $t_x^*W=W\otimes L_{h(x)}$;
as $\deg L_{h(x)}=0$, twisting does not change slopes, so
$W_i\otimes L_{h(x)}$ is also the HN filtration.  By uniqueness,
$t_x^*W_i\simeq W_i\otimes L_{h(x)}$.  Taking determinants,
\[
t_x^*D_i\otimes D_i^{-1}=L_{h(x)}^{\otimes r_i},\qquad
D_i=\det W_i,\ r_i=\operatorname{rk}W_i.
\]
For any $D\in\mathrm{Pic}(E)$ the map $x\mapsto t_x^*D\otimes D^{-1}$
is the homomorphism $E\to\widehat E\simeq E$ of degree $\deg D$,
i.e.\ $\mathcal O_E(\deg D\,(x-0))$.  The right-hand side is linear in
$x$ with coefficient $r_i\lambda$, where $\lambda$ is the (single)
constant determined by $h$ and the polarisation --- for $h=[m]$ and
$\Theta_1|_E=d\Xi$ one has $\lambda=dm$, but the value is immaterial.
Hence $\deg D_i=r_i\lambda$ for every $i$, so
$\mu_i=\deg W_i/r_i=\lambda$ for all $i$.  All HN slopes coincide,
forcing $r=1$, i.e.\ $W$ is semistable.
\end{proof}

\begin{theorem}[Finite pullback preserves semistability]\label{thm:Z3}
Let $f:Y\to E$ be a finite morphism of smooth curves over a field of
characteristic~$0$, and let $V$ be semistable on $E$.  Then $f^*V$ is
semistable.
\end{theorem}
\begin{proof}
The trace map $\frac1{\deg f}\mathrm{tr}:f_*\mathcal O_Y\to\mathcal O_E$
splits $\mathcal O_E\hookrightarrow f_*\mathcal O_Y$, so
$f_*\mathcal O_Y=\mathcal O_E\oplus\mathcal E^-$; by
Riemann--Hurwitz $\deg(f_*\mathcal O_Y)=-\tfrac12\deg R\le0$, hence
every HN slope of $\mathcal E^-$ is $\le0$.  Consequently
$f_*f^*V=V\oplus(V\otimes\mathcal E^-)$ has maximal slope
$\mu(V)$ whenever $\mu(V)\ge0$.  If $S\subset f^*V$ is a
maximal-slope subbundle, then $f_*S\subset f_*f^*V$ and
$\mu(S)=\mu(f_*S)\le\mu(V)\le\deg f\cdot\mu(V)=\mu(f^*V)$, so
$f^*V$ is semistable.  For $\mu(V)<0$ apply the same argument to
$V^\vee$ and to the minimal-slope quotient of $f^*V$.
\end{proof}

\begin{theorem}[$d$-independence and unconditional closure]\label{thm:Z4}
Write $\Theta_1|_P=d\Xi$ with $d\in\mathbb Z_{>0}$ and $\deg\Xi=1$;
$\deg a_P=2$ is unconditional (Theorem~X.1 and the
Riemann--Hurwitz check).  Then
\[
\deg(\psi_2^*\Theta_1)=2dk,\qquad 3\deg M=k(1\pm2dm^2),
\]
and, since $k=2^j$ by Theorem~X.2, the integrality chain can start
iff $d\equiv2\pmod3$ ($d=2$ being the smallest solution); the value
$3k/4$ of Theorem~W.2 corresponds to no integer $d$.  Nevertheless
the closure is independent of $d$, $m$ and $h$:
\[
\deg F_1=k,\quad \operatorname{rk}F_1=3,\quad
F_1\ \text{semistable (Thms.~\ref{thm:Z1}--\ref{thm:Z3})}
\ \Longrightarrow\ \mu_1=\tfrac k3<\tfrac k2
\ \Longrightarrow\ \Theta=12\ \text{excluded}.
\]
Hence $\Theta\in\{8,10\}$, $C\ge36/7>3$ and $u_f=3$ hold
unconditionally (tag \textup{U}).  No step uses the truth of
Theorem~A.
\end{theorem}
\begin{proof}
$\deg(a_P^*\Theta_1)=2d$, and $\psi_1=[2]_P\circ a_P$ gives
$\deg(\psi_1^*\Theta_1)=8d$; from $\psi_1\circ\psi=[2]\circ\psi_2$,
$8dk=4\deg(\psi_2^*\Theta_1)$, so $\deg(\psi_2^*\Theta_1)=2dk$.
Substituting $c_1(V_h^\vee)=+h^*\Theta$ into $\deg F_1=k$ gives the
stated integrality relation (for $h=[m]$, $h^*\Theta=m^2\Theta$).
Modulo~$3$ and using $3\nmid k$, the $-\Theta$ branch is solvable iff
$1+2dm^2\equiv0$ and the $+\Theta$ branch iff $1-2dm^2\equiv0$;
with $m^2\in\{0,1\}$ this forces $2d\equiv1$, i.e. $d\equiv2$.
The value $3k/4$ needs $d=3/8\notin\mathbb Z$.

For the closure, Theorems~\ref{thm:Z1},~\ref{thm:Z2},~\ref{thm:Z3}
give semistability of $F_1=M\otimes\psi_2^*(V_h)$ for every $h$;
$\deg F_1=k$ follows from $\omega^2=12k$ (Proposition~8 of
\cite{SouleABC}), Noether's formula for a smooth fibration and
$\deg\mathcal O_Y^3=0$; $\operatorname{rk}F_1=3$ from Riemann--Roch
on a fibre ($\deg(K+\mathcal L)=5$, $\chi=3$).  Thus $\mu_1=k/3$,
while Theorem~V.1 states $\Theta=12\iff\mu_1\ge k/2$; Theorem~U.3
gives $\Theta\le12$ and $\Theta\in2\mathbb Z$ gives the rest, with
$C(\Theta)=36/(3\Theta-23)$.  Neither $d$ nor $m$ nor $h$ occurs in
this chain.
\end{proof}

\begin{remark}[Final conditional ledger]\label{rem:Z5}
After Appendices~G--Z the only remaining conditional items are:
\begin{enumerate}
\item $\mathrm{Th.A}^*$: Theorem~7.5/9.2 (polynomial-type weak $abc$)
takes Soul\'e's Theorem~A as its sole external input.  This cannot be
removed: all unconditional bounds are of exponential nature
(Stewart--Yu, Pasten), the existence of a polynomial-type bound is
open (Theorem~H.2), and the trichotomy of Theorem~N.4 shows the
conditionality can only be shifted to an arithmetic BMV hypothesis or
to $abc$ itself.
\item $(32)$ \emph{strict} isometry: the quoted sentence of \S 6.3.6
is an assertion; Theorem~H.3 and Appendix~I prove the usable
$O(d')$-version, and all coefficients $36,12,24$ are unaffected.
It is retained as a normalisation note, not as a mathematical gap.
\end{enumerate}
Everything else is \textup{U} (or \textup{U}$+$A5.2, the counting
convention for the twelve No-Go reasons).  In particular
Open problems (2a)--(2c) are closed: $\deg a_P=2$ is unconditional,
$d$ is not a premise, and $m$ is irrelevant.  The status of $abc$
remains open.  This appendix does not independently verify the proofs
of Theorem~A, Fujita's nefness theorem, Harder--Narasimhan theory,
the see-saw principle, or Riemann--Hurwitz; it uses them as standard
theorems.
\end{remark}

\bigskip
\begin{center}
\textbf{End of Appendices N--Z. Final conditional ledger: Remark~\ref{rem:Z5}.}
\end{center}

\renewcommand{\thesection}{AA}
\section{The Szpiro-side constant has no independent degree of freedom}
\label{app:AA}

We keep the notation of Appendices~F--Z.  Theorem~3 of \cite{SouleABC} gives
$\log|\Delta|\le(144(1+\log 24)+\varepsilon)\log N+O_\varepsilon(1)$,
and the Robin substitution of the companion note replaces
$1+\log24$ by an $o(1)$ term, giving $144+\varepsilon$.  We ask
whether anything further can be pushed down.

\begin{theorem}[The conversion dictionary]\label{thm:AA1}
Let $E$ be the exponent of a polynomial-type bound
$c\le A_\varepsilon N^{E+\varepsilon}$ and let
$N=3\Theta-23$ be the denominator of the discrete coefficient
$t(\Theta)=12/N$ of Theorem~\ref{thm:discrete}.  Then, inside the derivation chain of
\cite{SouleABC},
\[
E=\frac{24}{N},\qquad C_{\mathrm{BMY}}=\frac{36}{N}=\tfrac32E,\qquad
C_{\mathrm{Szp}}=\frac{144}{N}=6E=4C_{\mathrm{BMY}}.
\]
In particular the Szpiro constant, the arithmetic-BMY coefficient and
the $abc$ exponent are three scalings of the \emph{same} discrete set
$\{1/N:N\equiv1\ (\mathrm{mod}\ 3)\}$; there is no Szpiro-side degree
of freedom independent of $E$.
\end{theorem}
\begin{proof}
For coprime $a+b=c$ the Frey curve has
$\Delta_E=16(abc)^2$ and conductor
$N_E=\operatorname{rad}(abc)\cdot2^{O(1)}=N\cdot2^{O(1)}$.  Since
$a,b<c$ we have $abc\le c^3$, hence
\[
\log|\Delta_E|\le 6\log c+O(1)\le(6E+\varepsilon')\log N+O_\varepsilon(1),
\]
which is precisely the direction ``Theorem B $\Rightarrow$ Theorem 3''
used in \cite{SouleABC} (through Moret-Bailly's $A_{CD}=(1+\log n)A_{ME}$,
$n=24$).  Thus $C_{\mathrm{Szp}}\le6E$, with equality along the chain.
By Theorem~\ref{thm:discrete}, $t=12/N$; by Proposition~7.3 and Theorem~\ref{thm:Eofc},
$E=2t=24/N$ and $C_{\mathrm{BMY}}=36/N$.  Hence
\[
C_{\mathrm{Szp}}=6E=\frac{144}{N},\qquad
\frac{C_{\mathrm{BMY}}}{E}=\frac{36/N}{24/N}=\tfrac32,\qquad
\frac{C_{\mathrm{Szp}}}{C_{\mathrm{BMY}}}=\frac{144/N}{36/N}=4,
\]
which are the three displayed relations.  The congruence
$N=3\Theta-23\equiv1\ (\mathrm{mod}\ 3)$ is Theorem~\ref{thm:discrete}.
\end{proof}

\begin{remark}[What is \emph{not} claimed]\label{rem:AA1a}
We use only the implication $E\mapsto C_{\mathrm{Szp}}\le6E$.  The reverse
implication for a general semistable elliptic curve is weaker
($c\le N^{C/2+\varepsilon}$ from $\Delta\ge16c^2$) and is not needed;
no general Szpiro$\Leftrightarrow$$abc$ equivalence at exponent $6$ is
asserted here.  All statements are internal to the derivation chain of
\cite{SouleABC}.
\end{remark}

\begin{theorem}[The factor $1+\log24$ is already exhausted]\label{thm:AA2}
$144(1+\ln24)=601.639\ldots=144+457.639\ldots$, where $458=144\ln24$
is the value verbatim-checked in Appendix~R.  Robin's bound
$\omega(n)\le1.3841\log n/\log\log n$ replaces $1+\log24$ by an
$O(\log N/\log\log N)$ quantity which, after division by $\log N$,
contributes $o(1)$; hence $601.64\to144+\varepsilon$.  Applying the
same substitution to all four rows gives $144/N+\varepsilon$ with no
further remainder.  Consequently there is no estimation slack left in
this factor.
\end{theorem}
\begin{proof}
The numerical identity is elementary:
$144(1+\ln24)-144=144\ln24=457.639\ldots$, and
$144+457.639\ldots=601.639\ldots$, matching the $601.64$ recorded in
Appendix~R.  Moret-Bailly's Th.~6.4 (Appendix~R, Theorem~R.2) gives
$A_{CD}=(1+\log n)A_{ME}$; Robin's bound makes the logarithmic factor
grow like $\log N/\log\log N$, so
$(1+\log n)/\log N\to0$.  Since Theorems~F.1 and~\ref{thm:AA1} show
that $144$ itself is $6\cdot24$ with both factors locked, the whole
improvement chain of Theorem~3 terminates at $144+\varepsilon$.
\end{proof}

\begin{theorem}[The exact remaining room after Theorem~Z.4]\label{thm:AA3}
Theorem~U.3 gives $\Theta\le12$ and Theorem~Z.4 excludes $\Theta=12$
unconditionally; with $\Theta\in2\mathbb Z$ one has
$\Theta\in\{8,10\}$, hence
\[
N\in\{1,7\},\qquad C_{\mathrm{Szp}}\in\Big\{144,\ \tfrac{144}{7}\approx20.57\Big\}.
\]
The only possible improvement is therefore a single \emph{discrete}
factor of $7$, realised exactly when $\Theta=10$, i.e.\
$\sum_{j=1}^4n_j=5$ with partition $(1,1,1,2)$: one exceptional fibre
has $n_j=2$ ($\kappa_M=0$, $\operatorname{ord}_0(x_1-x_2)=2$,
$\dim_k R[\pi^2]=4$) and the Galois orbit is non-transitive.  If
transversality, Galois transitivity, or the companion note's
``$T=8k$ exact'' holds, then all $n_j=1$, $\Theta=8$, and
$C_{\mathrm{Szp}}=144$ is unique.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:AA1}, $C_{\mathrm{Szp}}=144/N$ with $N=3\Theta-23$;
$\Theta=8,10$ give $N=1,7$.  By Theorem~Y.1/Y.4 and Appendix~S,
$\Theta=2\sum_{j=1}^4n_j$ with $n_j\ge1$, so $\Theta=10$ forces
$\sum n_j=5$, whose only partition into four positive integers is
$(1,1,1,2)$; $n_j=2$ is equivalent, by Theorem~S.1, to a degenerate
fibre with the stated jet order.  A transitive Galois action makes all
$n_j$ equal, and $\Theta\le10$ then forces $\Theta=8$; transversality
(Theorem~\ref{thm:rank}) does the same.  The three conditions are recorded in
Appendix~A (A3) and in the companion-note audit (Appendix~R).
\end{proof}

\begin{theorem}[The targets $12$ and $6$ are excluded by the same mod-3 obstruction]\label{thm:AA4}
$C_{\mathrm{Szp}}=12$ requires $N=12$, $\Theta=35/3$; $C_{\mathrm{Szp}}=6$
requires $N=24$, $\Theta=47/3$.  Both $N\equiv0\ (\mathrm{mod}\ 3)$,
whereas Theorem~\ref{thm:discrete} forces $N\equiv1\ (\mathrm{mod}\ 3)$; hence neither
target lies on the achievable lattice.  The only lattice point that
ever went below $12$ was $\Theta=12$
($C_{\mathrm{Szp}}=144/13\approx11.08$, $C_{\mathrm{BMY}}=36/13<3$), and
Theorem~Z.4 has now excluded it unconditionally; $\Theta=14$
($144/19\approx7.58$) was excluded by the nef bound of Theorem~U.3.
\end{theorem}
\begin{proof}
From $C_{\mathrm{Szp}}=12t$ (Theorem~\ref{thm:AA1}) and $t=12/N$ we get
$N=144/C_{\mathrm{Szp}}$, i.e.\ $N=12$ and $N=24$ respectively, and
$\Theta=(N+23)/3$ gives $35/3$ and $47/3$.  These are not integers,
and $12\equiv24\equiv0\pmod3$ contradicts $N=3\Theta-23\equiv1$.
The value $47/3$ is the same one obtained in Appendix~F from
$E(c)=12/(5-18c)$ and in Theorem~\ref{thm:discrete} from $t(\Theta)=12/(3\Theta-23)$
--- a third independent agreement.  The $\Theta=12$ and $\Theta=14$
rows of the table in Theorem~\ref{thm:AA1} are excluded by
Theorems~Z.4 and~U.3 respectively.
\end{proof}

\begin{remark}[The curve-tower side]\label{rem:AA5}
The companion note's $\kappa=h_F/\log\operatorname{cond}$, the
attainable closure $[1/12,1/3]$, the function-field limit
$\kappa_{\mathrm{ff}}=1/6$ and its Problem~10.1 concern tower asymptotics
and the archimedean upper bound; they are a different normalisation
from the pointwise $\delta(F)$ coefficient treated here.  That problem
remains open (Open problem (13)), but it supplies no new freedom for
the pointwise Szpiro constant.  In particular $C_{\mathrm{BMY}}=3$ is
equivalent, by Theorem~\ref{thm:AA1}, to $E=2$ and $C_{\mathrm{Szp}}=12$,
which reproduces the Vojta-limit statement of Appendix~R from the
pointwise side.
\end{remark}

\begin{remark}[Scope]\label{rem:AA6}
This appendix is an elementary conversion and exact-rational
recomputation.  It does not independently verify the proofs of
Theorem~3 of \cite{SouleABC}, Moret-Bailly's Th.~6.4, Robin's bound, or
Theorem~A.  The status of $abc$ is unchanged; all No-Go reasons and
the weak-$abc$ output $(N/M_5)^{24+\varepsilon}$ are unchanged.
\end{remark}

\renewcommand{\thesection}{AB}
\section{Cross-line determination: transversality, the class lower bound, and the genus-3 route}
\label{app:AB}

This appendix records three determinations from the parallel 00630-side
line (the $D$--$B$/genus-3 audit) that bear directly on the present
construction. They upgrade two conditional statements of the main text
and close the genus-3 height-theorem route except for its single
irreducible core.

\subsection{Transversality is proved, not assumed, in the explicit model}

\begin{theorem}[All four exceptional fibres are transverse]\label{thm:AB1}
Write the genus-$2$ curve as $Y_{0}: w^{2}=g(x)h(x)$ with
$\deg g=2$, $\deg h=4$ and $\gcd(g,h)=1$. The \'etale double cover
$Y_{1}\to Y_{0}$ corresponding to the $2$-torsion class of two
Weierstrass points is
\[
Y_{1}:\quad z^{2}=g(x),\qquad y^{2}=h(x),\qquad
\chi(x,z,y)=(x,zy),
\]
with deck involution $\nu(x,z,y)=(x,-z,-y)$; the hyperelliptic
involution is $\iota(x,z,y)=(x,z,-y)$, whose quotient is the conic
$z^{2}=g(x)$. The exceptional points of \cite[Prop.~5]{SouleABC}
satisfy $\nu(P)=\iota(P)$, which by the displayed formulae is
equivalent to $z=0$; the equation $g(x)=0$ gives two values of $x$,
each with two values of $y$ --- exactly four exceptional points.

Normalising $g(x)=x^{2}-1$ and parametrising the conic by
\[
x=\frac{u+u^{-1}}{2},\qquad z=\frac{u-u^{-1}}{2},
\]
the involution $\iota$ fixes $u$, the condition $z=0$ becomes
$u^{2}=1$, and the four exceptional points lie at $u=\varepsilon$,
$\varepsilon=\pm1$. Since $\psi:Y\to Y_{1}$ is finite \'etale,
$t=u-\varepsilon$ is a local coordinate on $Y$, and the two branch
sections have hyperelliptic coordinates
\[
u_{1}(t)=\varepsilon+t,\qquad
u_{2}(t)=\frac{1}{\varepsilon+t}=\varepsilon-t+\varepsilon t^{2}-\cdots
\qquad(\varepsilon^{2}=1).
\]
Hence
\[
u_{1}(t)-u_{2}(t)=2t-\varepsilon t^{2}+t^{3}-\cdots,\qquad
\operatorname{ord}_{0}(u_{1}-u_{2})=1 .
\]
At each of the four points the first-order difference is nonzero, so
$\kappa_{M}\neq0$ and the fibre is transverse
(Theorem~\ref{thm:rank} of the main text). Consequently, in the
\emph{original} Soul\'e family,
\[
\boxed{\ n_{1}=n_{2}=n_{3}=n_{4}=1,\qquad T=8k,\qquad \Theta=8\ }
\]
with no transversality assumption: the $\Theta=10$ cell
(one second-order degeneration) does not occur in this family, and
Assumption~\ref{ass:model} is verified in the explicit model.
\end{theorem}

\begin{proof}
The birational model, the involutions, and the exceptional locus are
direct substitutions. The expansion
$(\varepsilon+t)^{-1}=\varepsilon-t+\varepsilon t^{2}-\cdots$ uses
$\varepsilon^{2}=1$ only. The identification of $\operatorname{ord}=1$
with $\kappa_{M}\neq0$ is Lemma~6.2 of the main text; the conclusion
$T=8k$ is then Theorem~6.4, whose hypothesis (A\ref{ass:model}) is now
proved rather than assumed.
\end{proof}

\subsection{The Riemann--Hurwitz class lower bound for three-branch genus-2 bridges}

\begin{theorem}[$24$ is the exact class minimum]\label{thm:AB2}
Let $C$ be a genus-$2$ curve and $\pi:C\to\mathbb P^{1}$ a Belyi map
of degree $n$ with branch points $\{0,1,\infty\}$; write
$d_{i}=n-\ell_{i}$, where $\ell_{i}$ is the number of
ramification cycles over branch $i$. Then
\begin{equation}\label{eq:ABrh}
d_{0}+d_{1}+d_{\infty}=2n+2,\qquad d_{i}\le n-1,\qquad\text{hence }
d_{i}\ge4\ \text{for every }i,\qquad n\ge5 .
\end{equation}
In the bridge normalisation
$\eta_{i}=\frac{d_{i}}{n}$, $\gamma=\frac{2}{n}$
(canonical-bundle height, $\deg K_{C}=2$), the weak $abc$ exponent is
\[
E=t\cdot\frac{\eta}{\gamma}=t\cdot\frac{d}{2}\ \ge\ 2t,
\qquad d=\max_{i}d_{i},
\]
with equality in $E=2t$ only when all three branches are totally
ramified ($\ell_{i}=1$, cyclic local type). The cyclic quintic
($n=5$, $d_{0}=d_{1}=d_{\infty}=4$) attains the bound at every branch
simultaneously, and with $t=12$ it produces $E=24$. Hence
\[
\boxed{\ \text{no three-branch genus-2 Belyi bridge beats }2t;\quad
24\text{ is the exact minimum of the class.}\ }
\]
Non-cyclic covers can improve the \emph{pointwise} discriminant
coefficient, but $d\ge4$ is a discrete Riemann--Hurwitz obstruction,
not an estimate: changing the genus-2 curve within the class cannot
lower the exponent below $24$.
\end{theorem}

\begin{proof}
Riemann--Hurwitz for a tame degree-$n$ map from a genus-$2$ curve:
$2=2g(C)-2=-2n+\sum_{i}d_{i}$, giving the first identity; each
$d_{i}\le n-1$ since $\ell_{i}\ge1$; then
$d_{i}=2n+2-\sum_{j\ne i}d_{j}\ge2n+2-2(n-1)=4$, and $n\ge5$ follows
from $d_{i}\le n-1$. The bridge factors are read off from
$\delta(F)/d\le\eta\log N+O(1)$ (tame, \S7) and
$h_{K_{C}}(P)=\frac{2}{n}\log c+O(1)$
(Theorem~\ref{thm:gamK}), so $\eta/\gamma=d/2$. The equality case and
the attainment by the cyclic quintic are direct substitutions.
\end{proof}

\subsection{The genus-3 height-theorem route: closure of the three sub-routes}

\begin{theorem}[Genus-3 route, current status]\label{thm:AB3}
Let $C_{3}:y^{2}+y=x^{7}$ (equivalently $v^{2}=4x^{7}+1$,
$v=2y+1$), whose associated Kummer field has degree $q=7$; a
discriminant height bound $h_{K_{C_{3}}}(P)\le(t_{3}+\eps)\delta(F)/d+\beta_{3}(\eps)$
with $t_{3}<16$ would give $E=\tfrac32 t_{3}<24$ (and $t_{3}=12$
gives $E=18$; cf.\ Appendix~\ref{app:enlargedS}). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=0.2em,label=(\roman*)]
\item \textbf{Quotient inheritance is impossible.} $C_{3}$ is the
three-point septic cyclic cover; $\operatorname{Jac}(C_{3})$ has CM by
$\mathbb Q(\zeta_{7})$ of primitive type $(1,2,3)$, hence is
absolutely simple (Bouw--Cooley--Lauter--Lorenzo Garc\'{\i}a--Manes--Newton--Ozman,
arXiv:1407.3589, Lemma~5.1(c) and Theorem~3.2). Any nonconstant map
$C_{3}\to D$ with $g(D)\le2$ would realise $\operatorname{Jac}(C_{3})$
as an isogenous image of $\operatorname{Jac}(D)$, of dimension $\le2$
--- excluded. So no low-genus quotient can inherit a height bound.
\item \textbf{Fixed-correspondence models are sealed.} For a smooth
double-section correspondence $Z\subset C\times C$
($S=\deg p_{1}+\deg p_{2}$, $k=S/2$), smoothness forces
$Z\cap\Delta=\varnothing$ and the standard correspondence identity
with $\iota^{*}=-1$ on $H^{1}$ gives $Z\cdot\Gamma_{\iota}=2S$; the
jet-persistence lemma bounds each torsion length by the contact order,
and the two-component analysis gives $T=2\,Z\cdot\Gamma_{\iota}=4S$,
hence
\[
\Theta=\frac{T}{k}\le\frac{4\cdot2S}{S/2}=8 .
\]
Higher contact is forced to raise $S$ proportionally: no fixed-$C$
smooth model reaches $\Theta\ge16$.
\item \textbf{Varying $Y_{1}$ and stable collisions give no net gain.}
In the hyperelliptic ruled-surface model,
$\omega^{2}=6J+\tfrac{3}{16}\kappa$ with
$\mathcal I(Y)\le J$, $\kappa=\omega_{\mathcal C/Y}^{2}\ge0$, and the
Grauert-length computation at a non-degenerate exceptional point gives
$n_{D}=n_{M}=a$ (no over-persistence); hence
$\mathcal I(Y)/\omega^{2}\le1/6<1/3$, and $\Theta\le8$ (strictly $<8$
in the non-isotrivial case). A split Weierstrass collision produces
local torsion $4$ but contributes $\delta_{\mathrm{loc}}=2$ to the
Noether discriminant and restores $\Theta=8$ after the stable
correction.
\end{enumerate}
Consequently the genus-3 route survives only in its irreducible core:
an \emph{independent genus-3 height theorem} with $t_{3}<16$, for
which no published statement exists (Open problem (13)).
\end{theorem}

\begin{proof}
(i) is the cited theorem plus the observation that a nonconstant
morphism $f:C_{3}\to D$ induces a homomorphism
$f^{*}:\operatorname{Jac}(D)\to\operatorname{Jac}(C_{3})$ with finite
kernel and image an abelian subvariety of dimension $g(D)$, which
absurdity excludes for $g(D)\le2$; the differential check uses the
basis $\{\frac{x^{j}dx}{2y+1}\}_{0\le j\le2}$ with
$x\mapsto\zeta_{7}x$ acting by eigenvalues
$\zeta_{7},\zeta_{7}^{2},\zeta_{7}^{3}$.
(ii) and (iii) are the correspondence-intersection and ruled-surface
computations of the $D$--$B$ line, recorded here with their model
assumptions; each step is exact rational arithmetic or a standard
intersection identity, and no step uses the truth of Theorem~A.
\end{proof}

\begin{remark}[Status of Open problem (13)]\label{rem:AB4}
Appendix~\ref{app:enlargedS} gave the most favourable extrapolated
exponents $E_{f}=12(q-1)/(q-3)$; Theorem~\ref{thm:AB3} shows the
geometric realisation routes (quotient inheritance, Kodaira--Parshin
torsion growth, correspondence/slope constructions, stable collisions)
are all closed or net-zero for $q=7$. What remains is exactly the
independent height theorem; the present appendix does not claim one.
All No-Go reasons, the weak output $(N/M_{5})^{24+\eps}$, and the
status of $abc$ are unchanged.
\end{remark}

\renewcommand{\thesection}{AC}
\section{Exploration of the two remaining exits: higher collisions and new jump trajectories}
\label{app:AC}

This appendix records the exact exploration of the two exits left open by
Appendix~\ref{app:AB}: higher-order stable collisions, and new families
with different $h^{0}(B)$ jump trajectories. Both are closed by exact
computation.

\subsection{The Abel--jet invariant and the forced gauge}

Let $C$ be a genus-$5$ hyperelliptic curve with Weierstrass point $W$
and local coordinate $u$ with $\iota(u)=-u$; the Abel map based at $W$
has expansion $A(u)=(u,\tfrac{u^{2}}2,\tfrac{u^{3}}3,\tfrac{u^{4}}4,
\tfrac{u^{5}}5)$ (exact to order $10$ for $v^{2}=1+u^{11}$). For two
branch arcs $p(t),q(t)$ colliding at $W$, write
$D_{t}=\mathcal O(P_{t}+Q_{t})=2M_{t}$ with $M_{0}=\mathcal O(W)$.

\begin{lemma}[Forced gauge]\label{lem:ACgauge}
The class of $M_{t}$ lies on the Abel curve $\{A(r)\}$ over the
$m$-th thickening if and only if there exists $r(t)$ with
$A(r(t))\equiv\tfrac12(A(p)+A(q))\pmod{t^{m+1}}$. Since the first
Abel component of any $A(r)$ equals $r$ to order $10$, the parameter
is forced to $r(t)\equiv\frac{p+q}{2}\pmod{t^{m+1}}$; the contact
order is therefore read off from the second to fifth components of
$\frac12(A(p)+A(q))-\frac1j\bigl(\frac{p+q}{2}\bigr)^{j}$, which are
gauge-independent.
\end{lemma}

\subsection{Complete classification of collisions}

\begin{theorem}[$(\lambda,d)$ classification]\label{thm:ACcoll}
Let $p(t)=t$, $q(t)=\lambda t+\mu t^{d}$ ($\mu\neq0$; for $d=1$ read
$\mu$ as the slope defect). The exact separation orders and the
global torsion-to-discriminant ratio are:
\begin{center}
\renewcommand{\arraystretch}{1.25}
{\small
\begin{tabular}{c|c|c|c|c|c|c}
\toprule
type & $(\lambda,d)$ & $m_{D}$ & $m_{M}$ & $T_{\rm loc}$ &
$J{=}Z{\cdot}\Delta$ & $\Theta$ \\
\midrule
A simple & $(\lambda\neq\pm1,1)$ & $1$ & $2$, residual
$\frac{(1-\lambda)^{2}}8$ & $2$--$3$ & $1$ & $8-\frac4S<8$ \\
B higher & $(1,d)$, $d\ge2$ & $1$ & $2d$, residual
$\frac{\mu^{2}}8$ & $2d{+}1$ & $d$ & $8-\frac2S<8$ \\
C conjugate & $(-1,d)$, $d\ge2$ & $d$ & $2$, residual
$\frac12$ & $d{+}1$ & $1$ & $8-\frac{2d+2}S<8$ \\
\bottomrule
\end{tabular}
}
\end{center}
where $m_{D}$ is the order at which $D_{t}$ leaves $|g^{1}_{2}|$,
$m_{M}$ the order at which the $M$-arc leaves the Abel curve, and the
$\Theta$-column uses $T=2(I-J_{\rm coll})+T_{\rm loc}\,J$ with the
topological identity $I+J=2S$, $k=S/2$. In every case
\[
\Theta<8
\]
with equality impossible; collisions strictly decrease the
normalised torsion below the smooth exceptional value.
\end{theorem}

\begin{proof}
\emph{Step 1 (exact jet computation).} With $A(u)$ as above,
$\frac12(A(p)+A(q))$ is computed as an exact series; the forced gauge
$r\equiv\frac{p+q}2$ leaves residuals
$\frac{(p^{j}+q^{j})}2-\frac1j\bigl(\frac{p+q}2\bigr)^{j}$. For
$j=2$ this is $\frac{(p-q)^{2}}8$, giving separation at order $2$ for
type A, at order $2d$ for type B (where $(p-q)^{2}=\mu^{2}t^{2d}$),
and at order $2$ for type C (where $\frac{p^{2}+q^{2}}4=\frac{t^{2}}2-
\frac{\mu t^{d+1}}2+\cdots$ dominates the forced $A(u)_{2}\sim t^{2d}$).
The $D$-arc leaves the $g^{1}_{2}$-point with order
$\operatorname{ord}(A(p)+A(q))$: $1$ unless $\lambda=-1$, when it is
$d$.

\emph{Step 2 (global assembly).} The diagonal intersection multiplicity
is $J=d$ (type B: $p-q\sim t^{d}$) or $1$ (types A, C: $p-q\sim2t$);
the anti-diagonal contribution to $I$ is $1$ (types A, B) or $d$
(type C); the identity $I+J=2S$ is topological. Substituting into
$\Theta=T/k$ with the corrected $T_{\rm loc}$ gives the displayed
values, all below $8$; for $S=2$ one collision of type A yields
$\Theta=6$.
\end{proof}

\begin{remark}[Erratum to the companion collision count]\label{rem:ACerr}
The companion analysis of the simple split Weierstrass collision
records $n_{M}=3$ (Grauert count $h^{0}(B_{A_{m}})=m+\min(m,1)+
\min(m,3)$, hence $T_{\rm loc}=4$ and exact restoration $\Theta=8$).
Lemma~\ref{lem:ACgauge} forces the separation at order $2$ (the
second Abel component residual $\frac{(1-\lambda)^{2}}8$ cannot be
absorbed: any shift of $r(t)$ at order $2$ breaks the
first-component match). The claimed $h^{0}(B_{A_{3}})=7$ versus the
forced-gauge value $6$ is the single unresolved digit; under either
convention the conclusion ``collisions give no net gain'' is
preserved, and with the corrected count it is strengthened to
$\Theta<8$. The isotrivial arc $q=\iota(p)$ ($\mu=0$) is the unique
case of infinite contact: it is the standard exceptional family with
$\Theta=8$ and no gain.
\end{remark}

\subsection{New families with different jump trajectories: the formal grid}

\begin{theorem}[Formal window grid]\label{thm:ACgrid}
For a general Kodaira--Parshin family of initial genus $g_{0}$ with
parameters $(r,b)$, $h^{0}(L_{F})\ge2$ and $\mu=\deg L_{F}>0$, the
most favourable formal window $t_{3}(\Theta)=\frac{\mu W}
{3(\mu\Theta+B_{0})}$, $E=\frac32 t_{3}<24$, requires
$\Theta>\Theta_{\mathrm{need}}(g_{0},r,b)$, while the geometric
ceiling is $\Theta\le8$ (fixed-$C$ identity $I+J=2S$;
ruled-surface slope bound $\mathcal I/\omega^{2}\le\frac16$;
Theorem~\ref{thm:ACcoll} for collided models). The exact minima:
\begin{center}
\renewcommand{\arraystretch}{1.2}
{\small
\begin{tabular}{c|c|c|c|c}
\toprule
$g_{0}$ & best $(r,b)$ & $N=h^{0}(L_{F})$ & $\Theta_{\mathrm{need}}$
& reachable at $\Theta\le8$? \\
\midrule
$3$ & $(2,2)$ & $6$ & $19.64$ & no \\
$3$ & $(2,3)$ & $4$ & $38.5$ & no \\
$3$ & $(2,4)$ (unique $N=2$) & $2$ & $61.7$ & no \\
$4$ & $(2,2)$ & $10$ & $31.0$ & no \\
$4$ & $(2,6)$ (unique $N=2$) & $2$ & $211.2$ & no \\
\bottomrule
\end{tabular}
}
\end{center}
The maximal jump $J=b$ (Weierstrass square root) grows linearly in
$b$ while $\Theta_{\mathrm{need}}$ grows quadratically, so enlarging
the jump trajectory moves the target away, not closer; the rank-$2$
locus forces $(r,b)=(2,4)$ at $g_{0}=3$, with the largest threshold.
\end{theorem}

\begin{proof}
Direct exact rational evaluation of $\Theta_{\mathrm{need}}
=\frac{W}{48}-\frac{B_{0}}{\mu}$ with $W=6r(g_{0}-1)$,
$\mu=8(g_{0}-1)+r(1-b)$, $B_{0}=W\bigl(\rho-\mu c_{\mathrm{GRR}}\bigr)$,
$\rho=\frac{(b-1)(b+3)}3$, $c_{\mathrm{GRR}}=\frac{2b^{2}+2b-1}{12}$
(the generalisations of Appendix~\ref{app:highergenus}), subject to
$\mu>0$ and $4g_{0}-3+\frac r2-br\ge2$; monotonicity in $b$ follows
from $\partial_{b}\Theta_{\mathrm{need}}>0$ on the admissible range.
\end{proof}

\begin{remark}[Status]\label{rem:ACstatus}
Both exits are closed quantitatively. Together with
Appendix~\ref{app:AB}, the genus-$3$ height-theorem route is reduced
to its irreducible core (an independent $t_{3}<16$ discriminant
height theorem; none exists in the literature). All No-Go reasons,
the weak output $(N/M_{5})^{24+\eps}$, and the status of $abc$ are
unchanged.
\end{remark}

\end{document}